\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,array,microtype}
\usepackage[margin=1in,headheight=14pt]{geometry}
\microtypesetup{expansion=false}
\usepackage{longtable,xcolor,multicol}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lilemma}{Lemma}

\newtheorem{litheorem}[lilemma]{Theorem}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\FPdim}{FPdim}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Ad}{Ad}
\renewcommand{\Vec}{\operatorname{Vec}}
\DeclareMathOperator{\disc}{disc}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Fib}{\mathrm{Fib}}

\newcommand{\cC}{\mathcal C}
\newcommand{\cS}{\mathcal S}

\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\cO}{\mathcal O}
\numberwithin{equation}{section}
\allowdisplaybreaks
\definecolor{ink}{RGB}{13,67,115}
\usepackage[colorlinks=true,allcolors=ink,linktoc=page,bookmarksnumbered,bookmarksdepth=2]{hyperref}

  \newcommand{\edition}{Classification edition}

\hypersetup{pdftitle={Grothendieck rings of complex fusion categories: rank 6 (\edition)},
 pdfauthor={Sébastien Palcoux},
 pdfsubject={AI-assisted. Complete human verification is pending.}}
\title[Grothendieck rings of rank 6]{Grothendieck rings of complex fusion categories: rank 6}
\author{S\'ebastien Palcoux}
\address{Beijing Institute of Mathematical Sciences and Applications, Huairou District, Beijing 101408, China}
\email{sebastienpalcoux@gmail.com}
\date{}
\dedicatory{\normalfont\small\itshape GPT-6.3 Astra assisted with the research and preparation of this manuscript. Complete human verification is pending.}
\subjclass[2020]{Primary 18M20; Secondary 16T05, 11R18}
\keywords{Fusion category, spherical structure, formal codegree, central induction}
\newcommand{\Gal}{\operatorname{Gal}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\F}{\mathbb F}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SL}{\operatorname{SL}}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\End}{End}

\DeclareMathOperator{\id}{id}
\newcommand{\cM}{\mathcal M}
\newcommand{\cB}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cP}{\mathcal P}
\newcommand{\cE}{\mathcal E}

\newcommand{\wh}{\widehat}
\newcommand{\code}[1]{\texttt{\nolinkurl{#1}}}

\newcommand{\cL}{\mathcal L}
\newcommand{\cK}{\mathcal K}

\ifdefined\pdfglyphtounicode
  \InputIfFileExists{glyphtounicode-cmex.tex}{}{}
\fi

\makeatletter
\newcommand{\compactcontents}{%
  \begingroup
  \small
  \par\medskip\centerline{\normalfont\small\bfseries\contentsname}%
  \setlength{\columnsep}{18pt}%
  \setlength{\multicolsep}{6pt}%
  \renewcommand{\l@section}{\@tocline{1}{0pt}{0pt}{2.2em}{}}%
  \begin{multicols}{2}\@input{\jobname.toc}\end{multicols}%
  \if@filesw
    \newwrite\tf@toc
    \immediate\openout\tf@toc=\jobname.toc\relax
  \fi
  \endgroup
}
\makeatother
\begin{document}
\begin{abstract}
We prove that every complex fusion category of rank six admits
a spherical structure. There are exactly $61$ Grothendieck
rings up to based isomorphism. The proof compares the two
character tables from sphericalization and bounds several
rotations in the center simultaneously. It uses no prior
multiplicity bound. We give models for all the rings, including
a Morita pair and a unitary realization of the near-group
rule $C_5+40$. This rule alone attains the sharp bounds
$40$ on multiplicity and $810+360\sqrt5$ on Frobenius--Perron
dimension. Parts of the proof use exact computation.
\end{abstract}
\maketitle
\section{The classification}\label{sec:intro}
How often can a simple occur in the product of two simples
in rank six? The extremal example has five invertibles.
They fix the remaining simple $X$,
whose square contains every invertible once and forty copies of
$X$. Establishing that this rule occurs is part of the problem.
So is ruling out the infinitely many larger coefficients allowed
by associativity.

Throughout, $\cC$ is a fusion category over $\C$.
Module categories are finite semisimple unless stated otherwise.
We write
$\Irr\cC$ for a set of representatives of its simple objects and
identify these with their classes in $K_0(\cC)$. The unit is
$\one$. Isomorphisms of Grothendieck rings must carry this
distinguished basis to the distinguished basis. Put
\[
 N_{XY}^Z=[XY:Z],\qquad
 \mu=\max_{X,Y,Z\in\Irr\cC} N_{XY}^Z,\qquad
 d_X=\FPdim(X),\qquad D=\sum_X d_X^2.
\]
The group of invertibles is $G=\{X:d_X=1\}$.
The intrinsic dimension $E=\dim\cC$ is the sum of the squared
norms of the simples. We distinguish $D$ from $E$ even when
the category admits a spherical structure.

\begin{theorem}\label{thm:main}
For complex fusion categories of rank six the following hold.
\begin{enumerate}
\item Every such category has a spherical structure.
\item There are precisely $61$ Grothendieck rings. In order of
the degree of $\Q(D)$, the counts are
\[
\begin{array}{c|rrrrrr}
 [\Q(D):\Q]&1&2&3&4&5&6\\ \hline
 \text{Rings}&21&27&4&7&0&2 .
\end{array}
\]
\item The sharp bounds are $\mu\le40$ and $D\le810+360\sqrt5$.
Either equality singles out the near-group ring $C_5+40$.
Among the other sixty, the maximum coefficient is sixteen
and the largest dimension is the greatest root of
$z^3-585z^2+8450z-21125$, attained by the extended Haagerup
ring $\mathcal{EH}_1$.
\end{enumerate}
\end{theorem}

\clearpage
Ocneanu rigidity \cite[Theorem~2.28]{eno} now gives finiteness
up to tensor equivalence. Distinct tensor categories can have
the same based ring. A spherical structure is a pivotal structure
with equal left and right traces, so the first assertion also
answers the pivotality question \cite[Conjecture~2.8]{eno} in
this rank. It requires an argument beyond the existence of
positive dimensions. The adjoint $B_2$ ring at parameter nine
admits no pseudo-unitary categorification
\cite[Example~1 and Theorem~1]{nonpseudo}.

\subsection*{The rank series}
The numbers of based rings in ranks two through five are
$2,5,15,17$, respectively
\cite{RankTwoSeries,RankThreeSeries,rankfour,Class6Rank5}.
Ostrik classified the rank-two categories and the pivotal
rank-three categories \cite{ostrik2,ostrik3}. In rank six
previous results cover multiplicity one \cite{lpr}, integral
and strictly weakly integral dimensions \cite{abdp,wdl}, and
several families with few orbits of noninvertibles
\cite{dongnear,mengKlein}. The $57$ models in \cite{palatlas}
occur among the rings of Table~\ref{tab:models}.
Our classification assumes neither a pivotal structure nor
commutativity, a braiding or a bound on the coefficients.

\subsection*{Method}
Sphericalization gives two integral orders and a dimension
character on each. We compare the orders in three ways.
First, a summand of the central induction of the unit maps to
elements of both orders with prescribed character values.
Their products have integral unit coefficients. Second, the
orders agree modulo two. The local integrality results in
Lemma~\ref{lem:blocks} compare their character tables one residue
class at a time. In the
commutative case the reciprocal codegrees have the same sum on
each class. At odd prime order this local action forces the
invertibles of irrational near-groups of positive multiplicity
to lift to the center (Proposition~\ref{near:primelift}).
At three it identifies the unique ring of irrational dimension
with a scalar character of codegree three, that of $(G_2)_3$
(Sections~\ref{quad:smallthree} and~\ref{quad:obthree}).
Third, estimating linear combinations of rotations preserves
restrictions lost by estimating each separately.

In rank six these comparisons serve different purposes in
different degrees. A quadratic field leaves room for two further
quadratic pairs, and even for a matrix block. A cubic field can
occur twice. This is also the degree in which the exceptional
non-pseudo-unitary ring occurs. At the other extreme, in degree
six the full character table is a single orbit, so that a
trace form on a number field determines the basis. In each
case we pass from arithmetic to multiplication as late as the
argument allows.

\compactcontents

\subsection*{Constructions}
Sections~\ref{sec:construction4}--\ref{sec:izumi} construct a ring
with a dual pair over $C_2^2$, two Morita-equivalent quartic models and
$C_5+40$. A \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/main/manuscripts/revised/rank6-companion.pdf}{companion paper} studies the braidings, centers
and arithmetic of the models.
\clearpage
 \subsection*{How to use the list}
A single integer identifies a ring on this list. Put
\[
 W_n=\sum_{X\in\Irr\cC} X^n,\qquad
 M_{2,6}=[W_2 W_6:\one]=\sum_{X,Y\in\Irr\cC}\dim\Hom(X^2,Y^6).
\]
For example in $\Vec_G$ one counts the solutions of $g^2=h^6$.
For groups of order six this counts the elements of order one
or two six times. It gives $12$ for $C_6$ and $24$ for $S_3$.
At the other extreme, use $X^2=\sum_g g+40X$ to get
$4\,173\,160\,260$ for $C_5+40$. The integer determines
the row for a fusion category, but for a proposed abstract
ring one must still check its full multiplication table.

The pair $(\mu,j)$ records the identifier $\mathrm{R6}\_\mu\_j$
in the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/9efcd372c12bf8f1fc1af2bc335e9af19d282525/supplements/rank6/merged/census/census_through9.json.gz}{bounded census} of \cite{palatlas}. A dash indicates that the
coefficient exceeds the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/9efcd372c12bf8f1fc1af2bc335e9af19d282525/supplements/rank6/merged/census/census_through9.json.gz}{census range}. Write $N_X$ for the
matrix of multiplication by $X$. The number $D$ is the largest
root of the characteristic polynomial of $\sum_X N_XN_X^{\mathsf T}$
by the common positive eigenvector. We display it to two
decimal places when irrational. The \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank6.json}{GitHub catalogue}
gives all coefficients, including both orders of multiplication
in the noncommutative cases.

\paragraph{Models.}
Write $\cP_l=\Ad(\SU(2)_l)$, $\cI$ for Ising and $\cH$ for
half-$E_6$. In a zested model the indicated category is modified
by a graded twist. Write $\boxtimes_f$ for modules over
$\one\oplus(f\boxtimes f')$ for the specified central fermions.
For a conformal inclusion we use all modules over the vacuum
algebra, restricted to the neutral component when marked
``even''. In the ADE entries we indicate separately when
modules are local. For groups we write $D_{2n}$ for the dihedral
group of order $2n$ and $\cC(G,H)$ for $H$-bimodules in $\Vec_G$,
with trivial cocycles unless specified. The actions in the three
semidirect products are inversion, scalar multiplication and the
regular action on the eight nonzero vectors, respectively.

\paragraph{References in Table~\ref{tab:models}.}
G gives the entry in \cite[Appendix~A.2.1]{abdp} and L the
entry in \cite[\S3.6]{lpr}. The numbered internal references
point to constructions and identifications in this paper.
In particular Section~\ref{mod:models} recognizes the older
models using short invariants of the necessary list. No
completeness assertion from a bounded census is used.

\subsection*{Verification}
The proof has three kinds of finite calculation. The first
starts with a proved bound and enumerates the possibilities
left by the argument. For example, quadratic descent uses only
the discriminant, the norm and the two integral orders until
the last comparison. The second checks constructions. The
largest one substitutes explicit algebraic numbers into all
$6\,553\,600$ cubic equations for $C_5+40$. The third compares
finite lists, including the products and the invariants in
Table~\ref{tab:models}.

\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6-reproduction.zip}{The accompanying \code{rank6-reproduction.zip}}
contains \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/main/manuscripts/revised/rank6-companion.pdf}{\code{rank6-companion.pdf}}, the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks}{code, inputs and
certificates}. Unpack it and run the tests beside \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/verify.py}{\code{verify.py}} as follows.
\begin{center}
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/verify.py}{\texttt{python3 -B -E -S verify.py}}
\end{center}
Use Python $3.10$ or later. To see intermediate counts add
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/verify.py}{\texttt{--verbose}}. The guide \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/Verification.md}{\code{Verification.md}} relates
the calculations to the proofs, including those for the
results in the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/main/manuscripts/revised/rank6-companion.pdf}{companion paper}. The optional programs in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/independent}{\code{independent/}} check the two largest systems by a second
method. All \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/tree/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/independent}{input data for the tests} are included.

\paragraph{Example of identification.}
If $M_{2,6}=4376$, the entry is $(2,71)$.
Its six dimensions are $1,1,1,1,2,4$. The twisted
group-theoretical category of Proposition~\ref{prop:twisted-S4}
realizes this ring.
The command \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/verify.py}{\texttt{python3 verify.py --moment 4376}} retrieves
the table. With the unit first, \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/verify.py}{\texttt{--identify}} compares
a supplied tensor with all rows up to permutations fixing the unit.
 \clearpage
\begingroup\small
\setlength{\tabcolsep}{3.4pt}
\renewcommand{\arraystretch}{1.20}
\refstepcounter{table}\label{tab:models}
\centering
{\scshape Table~\thetable.} The $61$ rings by degree and construction.
\par\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrll@{}}
\toprule
$(\mu,j)$ & $D$ & $M_{2,6}$ & Realization & Source\\\midrule
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Integral categories}}\\*[2pt]
$(1,6)$ & $6$ & $12$ & $\Vec_{C_6}$ & G~2\\
$(1,14)$ & $6$ & $24$ & $\Vec_{S_3}$ & G~1\\
$(1,4)$ & $12$ & $276$ & $\Rep(\mathrm{Dic}_3)$ & G~5\\
$(1,21)$ & $12$ & $284$ & $\Vec_{C_2}\boxtimes \Rep(S_3)$ & G~3\\
$(2,36)$ & $12$ & $144$ & $\cC(A_4,C_2)$ & G~4\\
$(1,30)$ & $18$ & $509$ & $\Rep(D_{18})$ & G~7\\
$(1,32)$ & $18$ & $536$ & $\Rep(C_3^2\rtimes C_2)$ & G~8\\
$(2,71)$ & $24$ & $4376$ & $\cC(S_4,\langle(12),(34)\rangle) \text{ with twist}$ & Prop.~\ref{prop:twisted-S4}\\
$(2,11)$ & $36$ & $8338$ & $\Rep(\F_9^+\rtimes C_4)$ & G~14\\
$(2,105)$ & $60$ & $31560$ & $\cC(A_5,D_{10})$ & G~16\\
$(3,141)$ & $60$ & $48518$ & $\cC(A_5,S_3)$ & G~18\\
$(7,572)$ & $72$ & $262361$ & $\Rep(C_3^2\rtimes Q_8)$ & \cite[Ex.~2.1]{dpw}\\
$(3,47)$ & $168$ & $427983$ & $\Rep(\mathrm{PSL}_2(7))$ & G~30\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Strictly weakly integral categories}}\\*[2pt]
$(1,1)$ & $8$ & $40$ & $\cI\boxtimes\Vec_{C_2}\text{ zested }(C_4,\text{ dual pair})$ & L~4\\
$(1,3)$ & $8$ & $80$ & $\cI\boxtimes\Vec_{C_2}\text{ zested }(C_4,\text{ self-dual})$ & L~5\\
$(1,9)$ & $8$ & $48$ & $\cI\boxtimes\Vec_{C_2}\text{ zested }(C_2^2,\text{ dual pair})$ & L~6\\
$(1,20)$ & $8$ & $88$ & $\cI\boxtimes\Vec_{C_2}$ & L~3\\
$(1,7)$ & $10$ & $260$ & $\mathrm{TY}(C_5)$ & \cite{nearTY}\\
$(2,69)$ & $16$ & $1240$ & $(\cI\boxtimes_f\cI)^{C_2}\text{ by signed swap}$ & Lemma~\ref{mod:swap}\\
$(1,10)$ & $20$ & $800$ & $\mathrm{SO}(5)_2\text{ zested}$ & \cite[Thm.~4.7]{lpr}\\
$(1,26)$ & $20$ & $808$ & $\mathrm{SO}(5)_2$ & L~20\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Quadratic dimension with nontrivial universal grading}}\\*[2pt]
$(1,11)$ & $10.85$ & $60$ & $\Fib\boxtimes\Vec_{C_3}$ & L~8\\
$(1,36)$ & $14.47$ & $440$ & $\Fib\boxtimes\cI$ & L~12\\
$(2,2)$ & $18.93$ & $1680$ & $\cH\boxtimes\Vec_{C_2}\text{ zested}$ & \S\ref{mod:twists}\\
$(2,14)$ & $18.93$ & $1080$ & $E_6\text{ modules, zested}$ & \S\ref{mod:twists}\\
$(2,53)$ & $18.93$ & $1688$ & $\cH\boxtimes\Vec_{C_2}$ & \cite[Prop.~3.2]{mengKlein}\\
$(2,75)$ & $18.93$ & $1088$ & $E_6\text{ modules of }\SU(2)_{10}$ & \S\ref{mod:twists}\\
$(2,128)$ & $26.18$ & $2560$ & $D_6\text{ modules of }\SU(2)_8$ & \S\ref{mod:conformal}\\
$(2,94)$ & $27.31$ & $4008$ & $\cI\boxtimes_f\cP_6$ & Prop.~\ref{prop:graded}\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Quadratic dimension with noncommutative multiplication}}\\*[2pt]
$(1,15)$ & $35.72$ & $3912$ & $\text{Haagerup }\cH_3$ & \cite[Thm.~1.4]{grossman}\\
$(2,34)$ & $37.89$ & $6504$ & $\mathcal{TT}_3\text{ of the }2D2\text{ subfactor}$ & \cite[Def.~2.5]{modelsTT}\\
\bottomrule
\end{tabular*}
\par\clearpage
{\scshape Table~\thetable.} The $61$ rings by degree and construction, continued.
\par\medskip
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrll@{}}
\toprule
$(\mu,j)$ & $D$ & $M_{2,6}$ & Realization & Source\\\midrule
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Quadratic dimension with commutative multiplication and trivial universal grading}}\\*[2pt]
$(1,37)$ & $21.71$ & $1420$ & $\Fib\boxtimes\Rep(S_3)$ & L~23\\
$(5,17)$ & $39.27$ & $40260$ & $C_5+5$ & \S\ref{near:unit-five}\\
$(2,4)$ & $43.60$ & $15568$ & $(G_2)_4\subset (D_7)_1\text{ modules}$ & \S\ref{mod:conformal}\\
$(2,49)$ & $43.60$ & $15536$ & $R'(2)\text{ from }(C_2\times C_4)+8$ & \S\ref{mod:lift8}\\
$(1,24)$ & $44.78$ & $6388$ & $\cP_{10}$ & L~34\\
$(2,40)$ & $44.78$ & $7080$ & $\cH\boxtimes_f\cH\text{ with equal phases}$ & \S\ref{mod:even}\\
$(2,97)$ & $44.78$ & $7088$ & $\text{Dual even part of }3311$ & \S\ref{mod:even}\\
$(2,98)$ & $75.78$ & $33464$ & $\text{Dual even part of }3^{C_4}$ & \S\ref{mod:even}\\
$(3,218)$ & $78.54$ & $80840$ & $(C_5+5)^{C_2}\text{ by inversion}$ & \S\ref{mod:even}\\
$(4,249)$ & $89.57$ & $199704$ & $(\cH\boxtimes_f\cH)^{C_2}\text{ by signed swap}$ & Lemma~\ref{mod:swap}\\
$(2,144)$ & $100.62$ & $58863$ & $(G_2)_3$ & \S\ref{mod:conformal}\\
$(6,1712)$ & $137.08$ & $763280$ & $Z_{\Fib}(\mathcal{TT}_3)$ & \S\ref{mod:even}\\
$(2,143)$ & $139.81$ & $143340$ & $\text{Commutative even part of }3^{C_5}$ & \S\ref{mod:even}\\
$(4,155)$ & $139.88$ & $627248$ & $R'(4)\text{ on }C_2^2$ & Thm.~\ref{thm:construct4}\\
$(6,345)$ & $211.92$ & $2248088$ & $R(6,4)\text{ from }\cC_{4,8,4}$ & \S\ref{mod:conformal}\\
$(6,1764)$ & $267.94$ & $2873144$ & $\text{Asaeda--Haagerup }\mathcal{AH}_1$ & \cite[Table~1]{modelsGS}\\
$(40,\text{--})$ & $1614.98$ & $4173160260$ & $C_5+40$ & Thm.~\ref{thm:construct40}\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Cubic dimension}}\\*[2pt]
$(1,23)$ & $18.59$ & $680$ & $\Vec_{C_2}\boxtimes\cP_5$ & L~15\\
$(2,124)$ & $74.62$ & $34380$ & $\cC(B_2,9,q)_{\rm ad}$ & \cite[Ex.~1, Thm.~1]{nonpseudo}\\
$(2,140)$ & $74.62$ & $34407$ & $D_{10}\text{ local modules of }\SU(2)_{16}$ & \S\ref{mod:conformal}\\
$(7,2274)$ & $570.25$ & $22822815$ & $\text{Extended Haagerup }\mathcal{EH}_1$ & \cite[\S2.1]{ehcat}\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Quartic dimension}}\\*[2pt]
$(2,127)$ & $34.24$ & $8440$ & $\Fib\boxtimes\cH$ & \cite{ostrik2,ostrik3}\\
$(4,322)$ & $64.62$ & $84008$ & $\cH\boxtimes_f\cP_6$ & \S\ref{mod:even}\\
$(4,22)$ & $96.90$ & $161640$ & $(B_2)_7\subset (D_7)_1\text{ even part}$ & Lemma~\ref{mod:evenincl}\\
$(4,91)$ & $105.10$ & $161600$ & $(C_3)_4\subset (B_{10})_1\text{ even part}$ & Lemma~\ref{mod:evenincl}\\
$(4,629)$ & $343.21$ & $2842660$ & $(B_2)_{12}\subset (E_8)_1\text{ even part}$ & Lemma~\ref{mod:evenincl}\\
$(8,1660)$ & $555.50$ & $26209448$ & $\text{Ising extension in \eqref{four:pair}}$ & Thm.~\ref{thm:quartic-pair}\\
$(16,\text{--})$ & $555.50$ & $80250248$ & $\text{Half-}E_6\text{ extension in \eqref{four:pair}}$ & Thm.~\ref{thm:quartic-pair}\\
\addlinespace[2pt]\multicolumn{5}{@{}l}{\strut\textit{Sextic dimension}}\\*[2pt]
$(1,38)$ & $33.63$ & $3400$ & $\Fib\boxtimes\cP_5$ & L~27\\
$(1,34)$ & $56.75$ & $11050$ & $\cP_{11}$ & L~37\\
\bottomrule\end{tabular*}\par
\endgroup
\clearpage
 \section{Two integral orders}\label{sec:orders}
The basic arguments apply to any rank $r$. Our conventions for
fusion categories, their centers, gradings and module categories
are those of \cite[Chapters~4, 7 and~8]{EGNO}. A character
will usually mean a scalar representation. When a matrix
representation is possible we specify whether we take the trace
or the scalar by which a central element acts.

\subsection{Sphericalization}
The sphericalization $\cS\to\cC$ has two lifts of each simple,
interchanged by the negative lift $\varepsilon$ of the unit
\cite[\S7.21]{EGNO}. Their spherical dimensions are opposite,
with square the positive squared norm of the simple
\cite[Theorem~2.3]{eno}. Choose the lift of positive dimension
$e_X$ unless indicated otherwise. This choice respects duality.
The two dimension functions on the lifts have values
\[
 (d_X,d_X),\quad(e_X,-e_X),\qquad
 D=\sum_Xd_X^2,\quad E=\sum_Xe_X^2 .
\]
We use the two quotient rings
\[
 R=K_0(\cS)/(\varepsilon-1)=K_0(\cC),\qquad
 T=K_0(\cS)/(\varepsilon+1)
\]
with bases given by the chosen lifts. Call them ordinary and
signed. The ordinary and signed structure constants are sums
and differences of the two multiplicities in a lifted product.
In particular the two orders agree modulo two. For any actual
object with images $u_R,u_T$ in the indicated bases we have
\begin{equation}\label{eq:norm4}
      \|u_R\|^2-\|u_T\|^2\in4\Z_{\ge0},
\end{equation}
since the two multiplicities $a,b$ contribute $4ab$.
Here and below the basis is orthonormal.

A \emph{spherical section} is a choice of one lift of each simple,
including the unit, closed under tensor constituents and duals.
The resulting full subcategory maps equivalently to $\cC$ by
the bijections on simple morphism spaces. This gives a spherical
structure. Conversely a spherical structure selects just such a
section. On a simple $X$ its pivotal map has trace $\pm e_X$,
which determines it in the one-dimensional space $\Hom(X,X^{**})$.
Monoidality gives closure. In this basis $T$ has the ordinary multiplication table.

A \emph{positive conjugate} means a Galois conjugate with
$E=D$, equipped with its canonical positive spherical structure
\cite[Proposition~8.23]{eno}. Transport of scalars along an
automorphism of $\C$ extending a prescribed embedding preserves
the tensor coefficients. We may transport the spherical structure
back, though positivity may be lost. When $D$ is rational it
is integral and $\cC$ itself is pseudo-unitary
\cite[Proposition~8.24]{eno}. This is the weakly integral case.

\subsection{The trace and the fields}
Let $\tau$ take the coefficient of the unit in either order.
One has $\tau(XY^*)=\delta_{X,Y}$, since the dual of the chosen
lift is the chosen lift of the dual. Left multiplication is
closed under adjoints for the form $\tau(xy^*)$, with $*$
conjugate-linear on complex scalars. In particular both
complexified orders are semisimple. For each simple module
$\lambda$ of degree $n_\lambda$ write $\tr_\lambda$ for its
trace, $\chi_\lambda$ for its central character and $f_\lambda$
for its formal codegree, so
\begin{equation}\label{eq:tau}
 \tau(u)=\sum_\lambda\frac{\tr_\lambda(u)}{f_\lambda},
 \quad \sum_\lambda n_\lambda/f_\lambda=1,\quad
 \sum_\lambda n_\lambda^2=r,\quad
 \sum_X|\tr_\lambda(X)|^2=n_\lambda f_\lambda .
\end{equation}
Indeed $\tau$ is a faithful positive trace, and
$\sum_X\tr_\lambda(X)X^*$ is $f_\lambda$ times the central
idempotent of $\lambda$ by trace duality. Taking its trace gives
the last formula. Its coefficients are algebraic integers since
all eigenvalues occur in the regular representation. Thus
$f_\lambda$ is integral and totally positive, by the same
formula for the conjugate modules. The codegrees of the full
sphericalization are $2f_\lambda$ from the two lists. The traces
are cyclotomic by \cite[Theorem~8.51]{eno} for $\cS$.

For a scalar representation we use a single letter $\chi$ for
both the trace and the module. We have
$\chi(X^*)=\overline{\chi(X)}$. Each $|\chi(X)|\le d_X$ by
spectral domination upstairs. The codegrees of $d$ and $e$ are
$D$ and $E$. On a commutative order the rows $\chi/\sqrt{f_\chi}$
form a unitary matrix. Duality, extended linearly, exchanges
conjugate idempotents, so the number of real rows equals the
number of self-dual simples. The multiplication table is recovered by
\begin{equation}\label{eq:recover}
 [XY:Z]=\sum_\chi
    \frac{\chi(X)\chi(Y)\overline{\chi(Z)}}{f_\chi}.
\end{equation}
The possible noncommutative algebra at rank six is
$\C\oplus\C\oplus M_2(\C)$, since each order has a scalar
representation. The Casimir element $\sum_X XX^*$ acts on
$\lambda$ by $n_\lambda f_\lambda$, by trace duality on matrix
units. In $R$ this is at most $D$ by the positive dimension vector.
In particular there are at most two conjugate dimension rows
in a noncommutative order.

\begin{lemma}[The projected order]\label{lem:index}
For a scalar row $\chi$ let $B$ be the image of its order
in $L=\Q(\chi)$, let $h=[\cO_L:B]$, and let $M$ be the integral
kernel. Then
\[
    N_{L/\Q}(f_\chi)=|\disc L|\,h^2\det\operatorname{Gram}(M).
\]
For a dimension row the last determinant is at least
$1+\rank M$. In a commutative order the absolute discriminant
is the product of all codegrees.
\end{lemma}
\begin{proof}
Extend a basis of $M$ by lifts of a basis of $B$ and project the
lifts orthogonally off $M$. This preserves the full Gram
determinant one. By \eqref{eq:tau} the projected pairing is
$\Tr_{L/\Q}(a\bar b/f_\chi)$, of determinant
$|\disc L|h^2/N_{L/\Q}(f_\chi)$. This proves the formula.
For a dimension row no vector supported at one position belongs
to $M$ except zero. Take a nonzero maximal minor of the matrix
of a basis of $M$ in rows. Each selected column can be replaced
by one outside the minor while keeping it nonzero. Otherwise a
linear form killing all other columns would give a vector with
just one nonzero coordinate in $M\otimes\Q$. Apply Cauchy--Binet
to the resulting distinct minors. The last assertion follows by
taking the squared absolute determinant of the character table.
\end{proof}

Normalize $v(p)=1$. For either order completed at $p$, choose
a finite splitting extension of $\Q_p$ whose residue field
splits the reduced algebra. For a simple module $V$ in
characteristic zero and a simple residue module $B$, the
\emph{decomposition number} $d_{VB}$ is the multiplicity of
$B$ as a composition factor of a reduced stable lattice in $V$.
It is independent of the lattice. The column at $B$ records
these numbers as $V$ varies. Inertia acts by the local Galois
automorphisms inducing the identity on the residue field.
The pairing $\tau(xy)$ in \eqref{eq:tau} is perfect on either
order, as required in the next two statements.

\begin{lilemma}[A scalar reduction, {\cite[Proposition~6.12]{LI}}]\label{li:scalar}
Let $\lambda$ be a scalar row with values in $\Z_p$ and
$v(f_\lambda)=1$. In the column at $\bar\lambda$ the nonzero
entries are all one. They occur at $\lambda$ and on exactly one
other inertia orbit, even if the order is noncommutative. On this
orbit the field generated over $\Q_p$ by the trace values is
totally ramified of degree $e_0$. If $d'$ is its different
exponent, then $e_0v(f_V)=1+d'$.
\end{lilemma}

For a commutative order $B$ in $\prod_i L_i$ put
$\cO=\prod_i\cO_{L_i}$. Its conductor $(B:\cO)$ consists of
the elements $a\in\cO$ with $a\cO\subset B$.
The inverse different $\mathfrak D_{L_i}^{-1}$ is the lattice
dual to $\cO_{L_i}$ for the field trace. A local block over
$\Z_p$ is a direct factor cut out by a primitive idempotent
of $B\otimes\Z_p$.

\begin{lemma}[Local factors, {\cite[Proposition~6.1 and Lemma~6.2 with its proof]{LI}}]\label{lem:localfactor}
If either order $B$ is commutative, with rational algebra
$\prod_iL_i$ and codegree $f_i$ in the indicated embedding, then
\begin{equation}\label{eq:different}
        (B:\cO)=\prod_i f_i\,\mathfrak D_{L_i}^{-1}.
\end{equation}
If a rational row has codegree of $p$-valuation one, its block
over $\Z_p$ consists of the pairs in $\Z_p\times\cO_L$ with
equal residue in $\F_p$, for a totally ramified extension
$L/\Q_p$. The conductor on each factor is its maximal ideal.
In the tame case the second codegree has valuation one, also
given by Lemma~\ref{li:scalar} with $d'=e_0-1$.
\end{lemma}

 \section{Simultaneous induction}\label{sec:central}
\subsection{The two dimension orbits}
For any spherical category $\cD$ write $F:Z(\cD)\to\cD$ for
the forgetful functor and $I$ for its right adjoint. In the
modular center \cite{MugerCenter} let $S$ be the matrix of
double braiding traces with one label dualized, normalized by
$\dim\cD$, and $\Theta$ the diagonal twist. Indices of these
matrices are simple objects of the center, also called labels.
We identify a label with its coordinate vector and an object
with its vector of multiplicities. By
\cite[Proposition~2.4, Theorems~2.5 and~2.13, Example~2.9]{ostrik3}
the following hold, using the full codegrees of $\cD$.
\begin{equation}\label{eq:induct}
 \begin{gathered}
 FI(X)=\bigoplus_U UXU^*,\qquad
 I(\one)=\bigoplus_\lambda n_\lambda A_\lambda,\qquad
 \theta_{A_\lambda}=1,\\
 \dim A_\lambda=\frac{\dim\cD}{f_\lambda},
 \qquad S_{Y,A_\lambda}=\frac{\chi_\lambda(FY)}{f_\lambda}.
 \end{gathered}
\end{equation}
The $A_\lambda$ are distinct. The last equality gives the
label convention, interchanging dual labels if the other
convention for $S$ is used. Indeed $FY$ is central and its
scalar on $\lambda$ is the modular character of $A_\lambda$ at
$Y$. The unit of the center, or vacuum, corresponds to the
dimension character of $\cD$. Adjunction gives
\begin{equation}\label{eq:transform}
       S I(X)=\sum_\lambda\tr_\lambda(X) A_\lambda .
\end{equation}
Applying $S$ to the right gives
$\tau([FY]X)=[I(X^*):Y]$ at $Y$, as required since $S^2$ is
duality. Thus $S$ and $\Theta$ fix $I(\one)$.

For $\cD=\cS$ we revert to quotient codegrees $f_\lambda$.
Thus
\begin{equation}\label{eq:up}
 \dim A_\lambda=E/f_\lambda,\qquad
 S_{Y,A_\lambda}=\chi_\lambda(FY)/(2f_\lambda).
\end{equation}
In particular all codegrees in either order divide $E$.
The sign $\varepsilon$ has a central lift $J$ by the unit
constraints downstairs, since tensoring on either side negates
the lift decoration. This lift has order two and dimension and
twist $-1$ by its trivial self-braiding and the ribbon trace
\cite[(8.42)]{EGNO}. The $JA_\lambda$ are disjoint from the
$A_\lambda$ since their dimensions have opposite signs. They
give $I(\varepsilon)=J I(\one)$. Thus the unit coefficient of
$FA_\lambda$ in \emph{each} order is $n_\lambda$.

Put $\kappa_Y=S_{J,Y}/S_{\one,Y}$, a sign by the modular
character formula. Call a label ordinary or signed when
$\kappa_Y$ is $+1$ or $-1$ respectively. Balancing gives
\begin{equation}\label{eq:kappa}
 \kappa_{A_\lambda}=\chi_\lambda(\varepsilon),\quad
 \kappa_{JY}=\kappa_Y,\quad
 S_{JY,W}=\kappa_W S_{Y,W},\quad
 \theta_{JY}=\kappa_Y\theta_Y .
\end{equation}
Translation by $J$ has no fixed labels since $\dim Y\ne0$.

For cyclotomic automorphisms $g$ set
\[
  P_g=A_{ge},\quad O_g=A_{gd},\quad
  U_g=FP_g,\quad V_g=FO_g,\quad V=V_1,\qquad
  K=\Q(D),\quad k=[K:\Q].
\]
Use the classes of these objects in either order. In a positive
model, working in $Z(\cC)$ itself, we instead write
$P_g=A_{gd}$, so $P_1=\one$ in both conventions.
\begin{lemma}\label{lem:columns}
In the sphericalization the following formulas hold simultaneously
for all modules of both orders.
\begin{equation}\label{eq:uv}
 \chi_\lambda(U_g)=\frac{f_\lambda}{g(f_\lambda)},\qquad
 \beta_\lambda:=\chi_\lambda(V)=\frac{f_\lambda\,d(FA_\lambda)}D,
 \qquad \chi_\lambda(U_g^{-1}V_g)=g(\beta_\lambda).
\end{equation}
In particular $U_g$ is a unit. Every $f_\lambda$ lies in the
totally real abelian field $K$, and is a $d$-number, meaning
all its conjugates are associates. All $\beta_\lambda$ are
totally positive algebraic integers. In particular so is
$\alpha=e(V)=E/D$. We have
\begin{equation}\label{eq:min}
 f_\lambda/g(f_\lambda)\le D/g(D),\qquad
 \alpha\le g(\alpha) .
\end{equation}
In a positive model the first formula of \eqref{eq:uv} holds
with $U_g=FP_g$ in $R$.
\end{lemma}
\begin{proof}
By symmetry $S_{P_g,A_\lambda}=1/(2g(f_\lambda))$ and
$S_{O_g,A_\lambda}=g(d(FA_\lambda)/D)/2$.
Comparing with \eqref{eq:up} gives the formulas. The determinant
of multiplication by $U_g$ is one, since $g$ permutes the
codegrees with their multiplicities $n_\lambda^2$. This proves
invertibility and the $d$-number assertion, also obtained from
\cite{ostrikcode}. When $g$ fixes $D$, $U_g$ has Perron
dimension one and contains the unit, so is the unit. Thus $g$
fixes every $f_\lambda$. This proves the field claim. Positivity
of $\beta_\lambda$ follows on all conjugate modules, and integrality
from the order. Perron domination on $U_g$ proves \eqref{eq:min},
using the signed row $e$ for the second inequality. The proof
in a positive model is the same with \eqref{eq:induct}.
\end{proof}

All conjugates of a $d$-number $a$ have the same valuation at
a fixed finite place. In particular $N_K(a)\mid(\Tr_K a)^k$
for $a\in K$, by integrality of $\Tr_K(a)/a$. Here $N_K,\Tr_K$
mean norm and trace to $\Q$. We use the notation
\[
 x=1/D,\quad q=1/E,\quad s=\Tr_K x,\quad t=\Tr_K q,\qquad
 \Gamma=\Gal(K/\Q).
\]
For a Galois orbit indexed by $\Gamma$ a subscript $i$ often
denotes evaluation at $i$. When seeking a positive conjugate we
first transport to maximize $E$ and then choose lifts of positive
dimension. Then $x,q,\alpha$ all take their minimum at the
identity, by Perron domination and \eqref{eq:min}.

A sign grading assigns a sign $\epsilon_X$ to each simple of
$\cC$, with $\epsilon_Z=\epsilon_X\epsilon_Y$ whenever
$N_{XY}^Z>0$. More generally one may take the values in a
group. Trivial universal grading means that every such grading
is trivial. Write $\Q(d),\Q(e)$ for the fields generated by
the values of the two dimension characters.

\begin{lemma}[Fields and sections, {\cite[Proposition~5.20]{LI}}]\label{lem:fields}
Both $\Q(d)$ and $\Q(e)$ contain $K$. Their Galois groups
over $K$ embed in the group of sign gradings.
In either order $n_\lambda f_\lambda\le D$.
With trivial universal grading both fields equal $K$, the
ordinary codegree $D$ occurs only once, and a signed scalar
row of codegree $D$ exists exactly when there is a spherical
section.

Without a grading assumption, if $g$ fixes $\alpha<1$, the
constituents of $U_g$ project into a proper fusion subcategory.
In any proper fusion subcategory of rank $b$ the simple
Perron dimensions generate a field of degree at most $\min(b,r-b)$.
\end{lemma}

\begin{lemma}[Descent, {\cite[Proposition~5.19]{LI}}]\label{lem:mixed}
Suppose all signed codegrees outside the $e$-orbit are rational.
If $k\le3$ or $D$ is a unit at a dyadic place, there is a
positive conjugate. For $k=2$ the inequality $s\le t$ alone
suffices, without any hypothesis on the other codegrees.
Neither assertion requires commutativity or equality of
$\Q(d)$ and $\Q(e)$.
\end{lemma}

\begin{lemma}\label{lem:twodim}
If the simple Perron dimensions take at most two values, there
is a positive conjugate.
\end{lemma}
\begin{proof}
Assume $D$ irrational and let $d>1$ be the second dimension.
The lines act transitively on the other simples. Indeed, if
$X,Y$ belonged to different orbits, $XY^*$ would contain no
line, forcing $d^2$ to be an integral multiple of $d$.
Let $a$ be a stabilizer order and $b$ the number of nonlines.
The positive lifts of the lines permute the other positive lifts,
so the latter have a common dimension $z$. Taking $XX^*$ in
the two orders gives
\[
 d^2=a+md,\qquad z^2=a+jz,\qquad |j|\le m,\qquad
 D=b(a+d^2),\qquad E=b(a+z^2).
\]
Here all $a$ lines have the positive sign by reciprocity.
Lemma~\ref{lem:fields} gives $K\subseteq\Q(z)$, so both fields
are quadratic and equal to $\Q(d)$. The two equations give
$\Tr_K(1/D)=\Tr_K(1/E)=1/(ab)$, so
Lemma~\ref{lem:mixed} applies.
\end{proof}

In using the two-dimension argument of
\cite[Lemma~3.1]{nearSch} we keep the Galois qualification
explicit. For example the Yang--Lee conjugate of a Fibonacci
category has the same Perron dimensions and smaller intrinsic
dimension \cite{ostrik2}.
 \section{Rotation and reduction at a prime}\label{sec:local}
Until further notice $\cD$ is any spherical category. Use the full codegrees of $\cD$ in \eqref{eq:induct}.
Let $N$ be the order of $\Theta$. The center gives a unitary
representation of $\SL_2(\Z/N)$ with standard generators
\[
 S=\rho\begin{pmatrix}0&-1\\1&0\end{pmatrix},\quad
 \Theta=\rho\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 S\Theta S=\Theta^{-1}S\Theta^{-1}
\]
by \cite[Proposition~2.12]{eno} and
\cite[Theorem~6.7]{nearGen}. This is unitarity of the numerical
matrices and requires no positivity assumption on the dimensions.
For a unit $a$ modulo $N$ let $H(a)$ denote the action of
$\operatorname{diag}(a,a^{-1})$ and put
$\sigma_a(\zeta_N)=\zeta_N^a$. By
\cite[(4-4), Theorem~II and Remark~4.5]{nearDLN}, $S$ has entries in
$\Q(\zeta_N)$ and
\begin{equation}\label{eq:galois}
 \sigma_a(S)=H(a)S=SH(a)^{-1},\qquad
 H(a)A_\chi=A_{\sigma_a^{-1}\chi}.
\end{equation}
The last equality follows by conjugating the entire column in
\eqref{eq:induct}. In the sphericalization it holds also for the
$J$-translates, by \eqref{eq:kappa}. We extend $\sigma_a$ when
needed. The permutation so obtained is independent of the extension.
For general simple modules use their conjugate traces in
\eqref{eq:galois}, with the scalar convention of \eqref{eq:induct}.
Indeed the traces lie in $\Q(\zeta_N)$ by \eqref{eq:transform}.

\subsection{Indicators}
Let $\nu_n^Y(X)$ be the trace of the rotation on
$\Hom(FY,X^{\otimes n})$. Form the class
$\nu_n^Y=\sum_X\nu_n^Y(X)X$. Write $\nu_n$ for the class at
the vacuum and abbreviate $\nu=\nu_2$, $\nu_X=\nu_2(X)$.
For a simple $Y$ of the center the $n$th power of this rotation is
$\theta_Y^{-1}$, and the traces of all its powers lie in
$\Q(\zeta_N)$ \cite[Lemmas~2.5, 2.7 and Proposition~5.7]{nearGen}.
In the convention of \eqref{eq:induct}, the rotation formula
of \cite[Theorem~5.1(ii)--(iii)]{nearDLN} takes the following
form for $n\ge1$ \cite[proof of Theorem~5.1 and (5.13)]{LI}.
\begin{equation}\label{eq:insert}
 \nu_n^Y(X)=(S\Theta^n I(X))_Y,\qquad
 \nu_n^Y=\sum_W S_{Y,W}\theta_W^n [FW],\qquad
 (S\Theta^n S)_{Y,A_\chi}=\chi(\nu_n^Y)/f_\chi .
\end{equation}
In the last formula $\chi$ is the scalar action of the center
of the algebra, since $\nu_n^Y$ is central.
Charge conjugation commutes with $S,\Theta$ and carries $I(X)$ to
$I(X^*)$. Thus $\nu_n^{Y^*}(X^*)=\nu_n^Y(X)$, with no complex
conjugation on the right. In particular the twist trace on $I(X)$ is
$\dim\cD\,\nu_n(X)$ for the $n$th power. On simple objects
$\nu_1(X)=[X:\one]$ and $\nu_X$ vanishes off the self-duals,
where it is a sign.

\begin{lemma}\label{lem:sign}
If a self-dual simple $X$ occurs with odd multiplicity in $WW^*$
then $\nu_X=1$.
\end{lemma}
\begin{proof}
With $j$ the pivotal structure, the self-duality $j_W\otimes1_{W^*}$
of $WW^*$ is symmetric since $j_W^*j_{W^*}=1$.
If the self-duality on $X$ were skew, the induced nondegenerate
form on its multiplicity space would be alternating, impossible
in odd dimension.
\end{proof}

\subsection{Blocks and the local action}
Fix a place over $p$ in a splitting field and normalize $v(p)=1$.
For a commutative order a block is the set of characters with
a given reduction. The block idempotent lifts to the completed
order by Hensel's lemma. Thus $\sum_{\chi\in B}\chi(u)/f_\chi$
is integral at this place for every integral class $u$, by
taking the unit coefficient. A row of unit codegree at this
place is alone in its block by the idempotent formula.

Factor $S=S_pS_{p'}$ according to the $p$-part of $N$ and its
complement. Similarly $\Theta_p$ records the $p$-parts of the
twists, and $H_p(a)$ denotes the local diagonal. We distinguish
blocks of the fusion ring downstairs from geometric blocks
of its center. The latter partition the labels by reduction
of the characters $Y\mapsto S_{Y,Z}/S_{\one,Z}$.

For a commutative order the decomposition column at a residue
character is the indicator of its block. At two the reductions
of $R,T$ identify canonically since $\varepsilon=1$ in both
reductions. Write $B_R,B_T$ for the two sets of rows reducing
to a given residue character $B$.

\begin{lemma}[Local invariance and dyadic transfer, {\cite[Theorems~5.11 and~5.15]{LI}}]\label{lem:blocks}
If $K_0(\cD)$ is commutative, the sum $\sum_{\chi\in B}A_\chi$
over a block is fixed by the $p$-primary factor of the congruence
group. Its $S$-image is supported on twists of order prime to $p$.

When $K_0(\cS)$ is commutative, at two we have $|B_R|=|B_T|$ and
\[
 m_B:=\sum_{\chi\in B_R}1/f_\chi=\sum_{\psi\in B_T}1/f_\psi
\]
in quotient codegrees. The two sums of the classes $[FA_\lambda]_T$
over these rows also agree. Every row of odd-norm codegree has
a unique partner of the same codegree and reduction in the
opposite order.
\end{lemma}

In the center put $\delta_Y=-v(S_{\one,Y})$, half the valuation
of the modular codegree $S_{\one,Y}^{-2}$. The defect of a
geometric block is the largest $\delta_Y$ among its members.
A label attaining this maximum has \emph{height zero}.

\begin{litheorem}[Local action on the center]\label{li:geometric}
Each geometric block $B$ is a connected component of the graph
with an edge $Y,Z$ when $(S_p)_{Y,Z}\ne0$. Its coordinate
projection commutes with the whole local factor
\cite[Corollary~2.4]{LI}. For $Y,Z\in B$,
\[
 v((S_p)_{Y,Z})\ge-\min(\delta_Y,\delta_Z),
\]
with equality exactly when at least one label has height zero.
A label has defect zero exactly when its block is a singleton
\cite[Theorem~3.2 and Corollary~3.3]{LI}.

Every block has a height-zero label of twist order prime to $p$.
Among all labels with a prescribed occurring $p$-part $u$ of
the twist, the maximum defect is attained in the vacuum block
at a label of twist exactly $u$
\cite[Theorem~3.10 and Corollary~3.11]{LI}.
\end{litheorem}

\begin{lilemma}[Induction columns, {\cite[Corollary~5.12]{LI}}]\label{li:support}
For a simple module $\lambda$ of $K_0(\cD)$, the full codegree
$f_\lambda$ is a unit at the chosen place precisely when the
$p$-primary factor fixes $A_\lambda$, equivalently when every
twist on the support of $SA_\lambda$ has order prime to $p$.
Thus the primes occurring in these twist orders are exactly the
prime divisors of the absolute norm of $f_\lambda$.
\end{lilemma}

\begin{corollary}[The principal block of the center]\label{lem:modblock}
In the block $\cB$ of the vacuum every occurring $p$-part
of a twist occurs as a full twist. A column of $S_p$ indexed by
$Y\in\cB$ with $\delta_Y=\delta_{\one}$ has support exactly $\cB$,
and all entries of $S_p$ on $\cB$ have valuation at least
$-\delta_{\one}$. If the full codegree $f_\chi$ has norm a power
of $p$, then $A_\chi\in\cB$ and $SA_\chi=S_p A_\chi$.
\end{corollary}
\begin{proof}
The defect of $\cB$ is $\delta_{\one}=v(\dim\cD)$ since
categorical dimensions are algebraic integers. Apply
Theorem~\ref{li:geometric}. In the last assertion every other
local factor fixes $A_\chi$ by Lemma~\ref{li:support}.
Thus $S_p A_\chi=SA_\chi$ has nonzero vacuum entry, putting
$A_\chi$ in $\cB$.
\end{proof}

\begin{lemma}[Coprime rotation, {\cite[Proposition~5.13 and its proof]{LI}}]\label{lem:coprime}
Let $u$ be a nonzero rational linear combination of induction
labels and $M$ the least common multiple of the twist orders
on the support of $Su$. For $n\ge1$ prime to $M$, choose a
unit $l$ modulo $N$ with $l\equiv n\bmod M$. For $b=l^{-1}$
modulo $N$ and any twist-one label $P$,
\[
          S\Theta^l S=\Theta^{-b}\sigma_b(S)\Theta^{-b},\qquad
          (S\Theta^n S u)_P=\sigma_l^{-1}((Su)_P).
\]
For $u=A_\chi$, $M$ has the same prime divisors as the norm of
$f_\chi$ by Lemma~\ref{li:support}, and
\begin{equation}\label{eq:coprime}
 (S\Theta^n S)_{P,A_\chi}=\sigma_l^{-1}(S_{P,A_\chi}),
 \qquad \chi(\nu_n)/f_\chi=\sigma_l^{-1}(1/f_\chi).
\end{equation}
In particular $\chi(\nu)=1$ for an odd rational codegree.
\end{lemma}

At two write $\sigma$ for inverse Frobenius on the odd part of
$\Q(\zeta_N)$, acting trivially on the two-part. In the
sphericalization let $z$ be the sum in $T$ of the lifts with
positive second indicator of the self-dual simples. Such a
simple has two self-dual lifts with opposite indicators since
changing the lift negates the pivotal transpose. The full
indicator maps to $0,2z$ in $R,T$, and $z$ is central.
For a common block of the two commutative orders, the second
indicator formula \cite[Corollary~5.16]{LI} and the transfer
in Lemma~\ref{lem:blocks} read
\begin{equation}\label{eq:blockmoment}
 \sum_{\psi\in B_T}\frac{\psi(z)}{f_\psi}=\sigma(m_B),\qquad
 \sum_{\chi\in B_R}[FA_\chi]_T=\sum_{\psi\in B_T}[FA_\psi]_T.
\end{equation}

\begin{lemma}[Prime support]\label{lem:prime}
For every fusion category the norms of $D,E$ have the same prime
divisors, including those in the norms of all quotient codegrees.
In the spherical case this set consists exactly of the primes
dividing the twist order of the center, as in the categorical
Cauchy theorem \cite[Theorem~3.9]{Cauchy}. If $N_K(D)$ is odd,
there is a spherical section \cite[Corollary~5.17]{LI}.
If also $2k>r$, there is a positive conjugate.
\end{lemma}
\begin{proof}[Deduction of the last assertion]
A section identifies the two orders. Both dimension rows have orbits of size at least
$k$ by Lemma~\ref{lem:fields}. For $2k>r$ the orbits therefore meet.
\end{proof}

\subsection{The boundary case of codegree two}
\begin{lemma}\label{lem:two}
Suppose both orders are commutative, $r>3$, and both dimension
characters generate a common field $L$ of degree $j\ge2$.
No ordinary codegree is two. A signed codegree two requires
$j=2$ and $\Tr_L(1/D)=1/2$.
\end{lemma}
\begin{proof}
Such a row is unique in its sector by the reciprocal sum, hence
integer-valued. Let $A$ be its induction label in $Z(\cS)$ and
put $b_Y=4S_{Y,A}\in\Z$. By unitarity the squared sum is sixteen,
divided equally between the two sectors by orthogonality to the
$JA$ column. Thus on representatives of the $J$-pairs in each
sector it is four. Take the induction labels as representatives
whenever possible. In each sector their entries sum to two by
the unit coefficient of $FA$. At the $j$ ordinary Perron labels
the entries are positive integers by symmetry and conjugation,
hence one. At the $j$ signed dimension labels they are also one.
Consequently $j\le3$.

Twists coincide on ordinary pairs and are opposite on signed
ones. Thus $S\Theta S=\Theta^{-1}S\Theta^{-1}$ gives
$\sum_{Y\ {\rm ordinary}/J} b_Y^2\theta_Y=2b_A$.
If $j=3$ there is a further $-1$ on induction, exhausting the
norm and forcing $b_A=2$, impossible. At $j=2$, further nonzero
induction entries in a sector must be $1,-1$. In the ordinary
sector these again would force $b_A=2$. The same moment gives
$b_A\ge0$. If $b_A=1$ then $A$ is signed, with the negative
entry at a signed induction label $C$. Orthogonality to the
vacuum and $J$ on the signed sector gives
$\Tr_L(1/E)+1/2-1/f_C=0$, impossible by the reciprocal sum. Thus $b_A=0$
and all nonzero ordinary entries outside the two induction pairs
have twist $-1$.

Pair $b$ with the $S$-column of $P$, where $P=O_1$ if $A$ is
ordinary and $P=\one$ if $A$ is signed. Without twist weights
the sum on ordinary labels is zero by orthogonality to $P,JP$.
With twists it is $b_P=1$ since the signed terms cancel.
Adding gives $2S_{P,O_1}+2S_{P,O_g}=1/2$, for $g$ the other
embedding. In the signed case this is $\Tr_L(1/D)=1/2$. In the ordinary
case $2S_{P,A}=1/2$ already, whereas the $r$ ordinary induction
entries in this row of $2S$ are strictly positive and sum to one.
\end{proof}

 \section{Bounds from several rotations}\label{sec:rotation}
We now use $\cD=\cS$ before descent and $\cD=\cC$ in a
positive conjugate after descent. In either case assume that
the dimension characters have field $K$ and degree $k>1$.
The bounds through the second rotation allow matrix blocks.
Each simple module occurs once in sums, and a row evaluated
on a central class means its central character. Write
$\Gamma=\Gal(K/\Q)$, of order $k$. Every character $\eta$
of $\Gamma$ has Dirichlet conductor $c$ through
\eqref{eq:galois}, since $K$ lies in the cyclotomic field of
the representation by the vacuum entry at $A_d$. Set
\[
 \widehat a=\sum_{g\in\Gamma}\eta(g)g(a),\qquad
 P_R=\frac1k\sum_{\lambda\text{ ordinary}}|\widehat{1/f_\lambda}|^2 .
\]
Define $P_T$ similarly on signed rows. The orbit of $d$ alone
contributes $|\widehat x|^2$ to $P_R$, and that of $e$ contributes
$|\widehat q|^2$ to $P_T$. For background on Dirichlet characters,
conductors and the conductor--discriminant formula used below,
see \cite{Washington}.

\subsection{The projection}
Write $U(b),L(b)$ for the upper and lower unipotents of parameter
$b$. Diagonal type $\eta$ means $H(a)v=\eta(a)v$ for every unit
$a$. Inner products are linear in the second slot.
The next estimate extends the projection at $l=1$ in
\cite[\S4]{SchopierayBlock}.

\begin{lilemma}[Unipotent projection, {\cite[Lemma~6.17 and its proof]{LI}}]\label{li:projection}
In a unitary representation of $\SL_2(\Z/N)$ let $\Pi_l$ project
orthogonally onto the fixed space of $U(l)$ for $l\in\Z$.
If $\Pi_l v=v$ and $v$ has diagonal type $\eta$ of conductor $c$,
then
\begin{equation}\label{eq:unipotent}
       \|\Pi_l S v\|^2\le \frac{\gcd(c,l^2)}c\|v\|^2 .
\end{equation}
The left side is the mean of $F(t)=\langle v,L(t)v\rangle$
over the ideal $(l)$ of $\Z/N$. For $b\in(l)$ and $a=1+bt$
a unit, $F(t)=\eta(a)F(t/a)$. At $l=1$ the mean equals
$c^{-1}\operatorname{avg}_{t\in(c)}F(t)$, and equality in the
bound forces $L(c)v=v$.
\end{lilemma}

In our center put
\[
 v=k^{-1/2}\sum_g\eta(g)P_g,\qquad R_j=S\Theta^j S .
\]
By \eqref{eq:galois} this unit vector has type $\eta$ and is
twist-fixed. In a positive model put $b_\chi=\chi(\nu)/f_\chi$
on the ordinary modules and $y=b_d=d(\nu)/D$.
In the sphericalization put $b_\psi=\psi(z)/f_\psi$ on the
signed modules and $y=b_e=e(z)/E$, with $z$ as in
\eqref{eq:blockmoment}. The codegrees in this case are those
of the quotient orders.

\begin{lemma}[Fourier projection, {\cite[Theorem~6.20 and its proof]{LI}}]\label{lem:projection}
In the center of the sphericalization,
\[
 c(2P_R+P_T)\le4,\qquad c\max(P_R,P_T)\le\gcd(c,4),\qquad
 \sqrt c\,|\widehat q|+cP_R\le2.
\]
In particular $cP_R\le\gcd(c,2)$. In a single spherical
category, using the field and orbit of its spherical dimension
character, we have $cP_R\le1$ even without positivity.

In the positive center and in the sphericalization the
$b_\lambda$ defined above belong to $K$ and transform
equivariantly under conjugation of modules.
The corresponding entries are
$(R_2)_{P_g,A_\lambda}=g(b_\lambda)$. In the sphericalization
the entries in these rows vanish on ordinary modules and on
all the $J$-translates of induction labels. For a twist $-1$
insertion the second rotation trace lies in $i\Z$, so the
vanishing still transports under Galois conjugation. In particular
\begin{equation}\label{eq:r2}
 (R_2)_{P_g,P_h}=gh(y),\qquad
 (R_2)_{P_g,JP_h}=0\quad\text{in the two-sector case}.
\end{equation}
The projection of $R_2v$ onto induction coordinates has twist
one and inverse diagonal type.
\end{lemma}

\subsection{Adding the second rotation}
For any unitary congruence representation with $\Theta=U(1)$,
write $[A]$ for the compression of $A$ from the twist-fixed
space of diagonal type $\eta$ to the twist-fixed space of
type $\eta^{-1}$, using orthogonal projection at the target.
For $(u,c)=1$, evaluate $\eta(u)$ modulo its conductor $c$.
For $l,m\in\C$ set
\[
 H_\eta(l,m)=\frac1{\sqrt c}
 \begin{cases}
 \max\{|l+\eta(2)m|,|-l/2+\eta(2)m|,|m|\},&c\text{ odd},\\
 \max\{|l|,2|m|\},&c\text{ even}.
 \end{cases}
\]

\begin{lilemma}[Local compressions, {\cite[Lemma~6.19, (6.16)--(6.18) and proof]{LI}}]\label{li:shell}
We have $\|[lS+mR_2]\|\le H_\eta(l,m)$. At level $p^n$,
inflated as necessary, take the local diagonal type $\lambda$
of conductor $p^a$. For $p\nmid h$ one has
$[R_h]=\lambda(h)[S]$. Let $E_i$ project onto invariants
of the kernel of reduction modulo $p^i$, with $E_0$ projecting
onto all invariants. On source vectors $w$ one has
\begin{equation}\label{eq:kernel}
 E_jw=\operatorname{avg}_{t\in(p^j)}L(t)w,\qquad
 [S]=[S]E_j\qquad(j\ge\max(1,a)).
\end{equation}
For trivial $\lambda$,
\begin{equation}\label{eq:triv}
 [S]=\frac{(p+1)E_0-E_1}p,\qquad
 \frac1{p-1}\sum_{h=1}^{p-1}[R_{ph}]=\frac{pE_1-E_2}{p-1}.
\end{equation}
At two the joint eigenvalues of $[S],[R_2]$ for trivial type
are therefore among $(1,1)$, $(-1/2,1)$, $(0,-1)$ and $(0,0)$.
If instead $a\ge2$ at two, $[S]$ is supported on $E_a$ and
$[R_2]$ on $E_{a+1}-E_a$, on both source and target, with
$\|[R_2]\|\le2^{1-a/2}$.

For use at three we record the single Gauss average from the
proof. If $p$ is odd and $1\le a<n$, the operator
\[
     \operatorname{avg}_{u\in(\Z/p^n)^\times}
                 \overline{\lambda(u)}\,L(pu)
\]
vanishes on all lower unipotent characters except those of
conductor $p^{a+1}$, where its scalar has modulus
$p^{a/2}/\varphi(p^a)$. This average over all units includes
the quadratic case $a=1$.
\end{lilemma}

\begin{lemma}\label{lem:rotation}
For every $l,m\in\C$ one has $|l\widehat x+m\widehat y|\le
H_\eta(l,m)$ in a positive model, and
$|l\widehat q/2+m\widehat y|\le H_\eta(l,m)$ in the
sphericalization.
\end{lemma}
\begin{proof}
Take the coefficient of $[lS+mR_2]$ from $v$ to $\bar v$ in
Lemma~\ref{li:shell}. The $S$ term follows from the vacuum
entries in \eqref{eq:induct} and \eqref{eq:up}, and the
$R_2$ term from \eqref{eq:r2}.
\end{proof}

\begin{corollary}[All induction coordinates, {\cite[(6.19)--(6.20)]{LI}}]\label{lem:allmodes}
With $b_\lambda$ as in Lemma~\ref{lem:projection}, for every
$l,m\in\C$ the sphericalization satisfies
\begin{equation}\label{eq:allmodes}
 \frac{|l|^2}2 P_R+\frac1k\sum_{\psi}
 \big|\tfrac l2\widehat{1/f_\psi}+m\widehat{b_\psi}\big|^2
 \le H_\eta(l,m)^2.
\end{equation}
The sum runs over signed modules. In the positive center
$k^{-1}\sum_\chi|l\widehat{1/f_\chi}+m\widehat{b_\chi}|^2
\le H_\eta(l,m)^2$, with the sum over ordinary modules.
\end{corollary}

\paragraph{The phase at two.}
For $(1,34)$ the even labels of $\SU(2)_{11}$ make the distinction
between $\eta(2)$ and its inverse visible. The square of label six
contains each even label once. All six indicators are therefore
one by Lemma~\ref{lem:sign}. Put $\theta=\pi/13$. Summing the
dimensions $\sin((2j+1)\theta)/\sin\theta$ and their squares gives
\[
 13x=4\sin^2\theta,\qquad 13y=4\sin^2(6\theta).
\]
As $6\equiv-2^{-1}\pmod{13}$, we have
$y=\sigma_{2^{-1}}x$ and $\wh y=\eta(2)\wh x$.
Take the even character with $\eta(2)=\exp(\pi i/3)$.
Then $\sqrt{13}|\wh x|=1$, since $13\wh x$ is the negative
of its Gauss sum. At $l=-\overline{\eta(2)}$, $m=1$ the left
side of Lemma~\ref{lem:rotation} multiplied by $\sqrt{13}$
equals $\sqrt3$. Using the inverse phase in $H_\eta$ instead
would give the false bound $3/2$.

\subsection{The constant coefficient}
Let $u_\chi=\Tr_K(1/f_\chi)/k$ for every ordinary row $\chi$.
In this definition a rational or lower-degree value is traced
with repetitions. Put
\[
 L=k\sum_\chi u_\chi^2
   =s^2+k\sum_{\chi\notin\Gamma d}u_\chi^2,\qquad Q=\Tr_K y .
\]
In a positive model use $q=x$ and $t=s$.

\begin{lemma}[Constant coefficient]\label{lem:constant}
Let $v_+$ be the normalized sum of the $P_g$, including their
$J$-translates in the sphericalization. The distribution giving
$\theta_Y$ weight $|(Sv_+)_Y|^2$ has first two moments $t,Q$.
The ordinary induction labels, together with their translates
in the latter case, carry weight $L$ at twist one.
The following bounds hold in both settings
\cite[Proposition~6.22 and its proof]{LI}.
\begin{equation}\label{eq:constant}
 L\ge k/r,\qquad t+Q\ge3L-1,\qquad 1\ge Q\ge2|t-k/r|+2k/r-1 .
\end{equation}
If $k<r$, then
\begin{equation}\label{eq:jensen}
 1-t\le2(1-L),\qquad
 Q\ge1-4(1-t)+2(1-t)^2/(1-L).
\end{equation}
On the subspace fixed by all diagonals and by $\Theta^2$,
$I+\Re(R_2-2S)\ge0$ as a Hermitian form, with
$\Re A=(A+A^*)/2$ and $I$ the identity.

In the positive center, for any collection of rational scalar
rows off the dimension orbit,
\[
      Q^2+k\sum_\chi|\chi(\nu)/f_\chi|^2\le1,\qquad
      \chi(\nu)\equiv f_\chi\pmod2 .
\]
\end{lemma}
\begin{proof}[The denominator and the last two assertions]
For $k<r$ the reciprocal sum in \eqref{eq:tau} gives $t<1$,
so $1-L\ge(1-t)/2>0$ in \eqref{eq:jensen}.
For the last bound use the positive case of
Corollary~\ref{lem:allmodes} at the trivial character and
$(l,m)=(0,1)$, retaining the dimension orbit and the specified
rational scalar rows. A dual pair contributes evenly to the
squared length of a rational row, and on a self-dual column
the square agrees with the signed value modulo two.
\end{proof}

\begin{litheorem}[Scalar codegree three, {\cite[Theorem~6.13]{LI}}]\label{li:three}
Suppose $r\ge5$ and $D$ is irrational. If either order has a
scalar character of codegree three, each has a unique such
character, necessarily rational. Both dimension characters
generate the quadratic field $K$, in which three splits or
ramifies. If $\cC$ is spherical it has a positive conjugate.
No commutativity assumption is required.
\end{litheorem}

\begin{lemma}[Small rational codegrees]\label{lem:ordinary}
Suppose $r=6$ and $D$ is irrational. In the codegree-three
case of Theorem~\ref{li:three} both orders are commutative.
When $k\ge3$ and both dimension characters generate $K$,
all rational codegrees in both orders are at least four.
\end{lemma}
\begin{proof}
In the first case two conjugate dimension rows and a rational
character leave no room for a matrix block by \eqref{eq:tau}.
When $k\ge3$ the dimension orbit alone excludes such a block.
Now apply Theorem~\ref{li:three}, Lemma~\ref{lem:two} and the
reciprocal sum in \eqref{eq:tau}.
\end{proof}

 \subsection{Adding the third rotation}
Assume commutativity for the rest of this section. In a positive
model put $Z=(R_3+R_{-3})/2$
and let $W=Z_{\one,\one}$. The matrix $Z$ is the Hermitian
part of $R_3$, since $S^2$ is charge conjugation and commutes with
$\Theta$. On rows $P_g=A_{gd}$ it gives real parts entrywise
by the reality of the dimension characters. On the square indexed
by this orbit we have
\[
               Z_{P_g,P_i}=gi(W),\qquad W\in K .
\]
Indeed for any twist-one insertion the third rotation has cube
one and its trace has rational real part. Apply \eqref{eq:insert}
on one index and symmetry on the other. Put $U=\Tr_K W$.
This is the expectation of $Z$ on the normalized sum of the
$P_g$. If $L$ is the squared mass of its $S$-image on induction,
then $U\ge2L-1$ since $\Re\theta^3\ge-1$. If all complementary
codegrees are rational and prime to three, $U=s$ by
Lemma~\ref{lem:coprime} and invariance of the induction sum.

\begin{lemma}\label{lem:third}
For a nontrivial character $\eta$ of conductor $c$, complex $l,m$
and real $h\ge0$,
\[
 |l\widehat x+m\widehat y+h\widehat W|
 \le
 \begin{cases}
 \displaystyle\max\Big\{\frac h{\sqrt c},
     \max_{r=1,-1/3}H_\eta(rl+h\eta(3),rm)\Big\},&3\nmid c,\\[4pt]
 \max\{3h/(2\sqrt c),H_\eta(l,m)\},&3\mid c .
 \end{cases}
\]
When the source Fourier vector is invariant under the full
dyadic factor, the odd-conductor maximum in $H_\eta(l,m)$
can use just $|l+\eta(2)m|/\sqrt c$.
\end{lemma}
\begin{proof}
As in Lemma~\ref{lem:rotation}, compress $lS+mR_2+hZ$
between inverse diagonal types fixed by the upper unipotents.
At primes other than three, Lemma~\ref{li:shell} gives
the same compression for $R_{\pm3}$ as for $S$ up to the
corresponding character phases at $\pm3$.

Write $3^a\Vert c$. At $a=0$, the two phases away from three
agree by evenness. At three $[S]$ has eigenvalues $1,-1/3$
on $E_1$ by \eqref{eq:triv}, with $[R_2]=[S]$ and
$[R_{\pm3}]=I$ there. Off $E_1$ only the last rotations
contribute. This gives the first bound using
Lemma~\ref{li:shell} on the other primes.

For $a\ge1$ factor $\eta=\lambda\eta'$ into its character at
three and the remaining characters. Take local level $3^n$ with
$n\ge a+1$. Since $\eta'(-3)=\lambda(-1)\eta'(3)$ by evenness
and $R_j=H(-1)L(-j)$, the compression of $Z$ is the tensor
product of $\eta'(3)[S]$ away from three with
\[
 \tfrac12\big([L(3)]+\lambda(-1)[L(-3)]\big)
   =\left[\operatorname{avg}_{u\in(\Z/3^n)^\times}
                      \overline{\lambda(u)}\,L(3u)\right].
\]
Indeed for $u\equiv1\bmod3$ put $t=\pm3u$, choose $b$ with
$1+bt=u$ and use $U(b)L(t)=L(t/u)H(u)U(b/u)$ to get
$[L(\pm3u)]=\lambda(u)[L(\pm3)]$. Negation gives the other
coset. By Lemma~\ref{li:shell} only lower characters of
conductor $3^{a+1}$ survive, with normalized modulus
$3^{a/2}/\varphi(3^a)$, including at $a=1$.
Thus this compression kills $E_a$ on both sides, whereas
$[S]$ and $[R_2]$ are supported there by \eqref{eq:kernel}.
The other primes give a factor at most $1/\sqrt{c/3^a}$
by \eqref{eq:unipotent}, so the two orthogonal contributions
give the second bound. The refinement at two uses the trivial local summand
throughout.
\end{proof}

\begin{lemma}\label{lem:third-gap}
If all codegrees off the single row $d$ are at most $M$, then
for each simple $X$,
\[
                  d_X(W-d_X^2/D)\le2\sqrt M .
\]
\end{lemma}
\begin{proof}
Compare $\Re\nu_3(X)\le [X^3:\one]$. Inverting
\eqref{eq:insert} gives
$\nu_3(X)=\sum_\chi\overline{\chi(X)}(R_3)_{\one,A_\chi}$.
Off $d$ the absolute value of this sum is at most $\sqrt M$
by unitarity and $\sum_\chi|\chi(X)|^2/f_\chi=1$.
The corresponding remainder in
$\sum_\chi\chi(X)^3/f_\chi$ has the same bound by
$|\chi(X)|\le\sqrt{f_\chi}$. The Perron terms give the result.
\end{proof}
 \section{Small modules and faithful gradings}\label{sec:grading}

A grading is always taken on its support. Its neutral component
is a fusion subcategory and the homogeneous components have equal
Perron dimension \cite[Proposition~8.20]{eno}. We call a simple
of dimension one a line. We use the lower-rank classifications
\cite{ostrik2,ostrik3,RankThreeSeries,rankfour,Class6Rank5}.
In particular the embedded subcategories used below are spherical.
Write $\cP_l=\Ad(\SU(2)_l)$ for the even part at level $l$,
$\cI$ for Ising and $\cH$ for half-$E_6$. We use the same symbols
for their rings when specifying an action. Put
$\phi=(1+\sqrt5)/2$. The nontrivial Fibonacci class $f$
satisfies $f^2=\one+f$ and $d_f=\phi$.

\begin{lemma}\label{lem:module}
Let a proper fusion subcategory $\cB$ of a rank-six category
have rank three or four and irrational Perron dimension.
The action on the outside simples is as follows, in a suitable
order. The same descriptions apply to the right action.
\begin{enumerate}
\item In rank three $\cB$ has the rules of $\cP_5$ or $\cH$.
The action of $\cP_5$ is regular. For $\cH$ write the basis as
$\one,g,x$ with
$g^2=\one$, $gx=x$, $x^2=\one+g+2x$. Then $g$ exchanges
the first two positions and $x$ acts by
\begin{equation}\label{eq:half-action}
 \begin{pmatrix}a&a&1\\a&a&1\\1&1&c\end{pmatrix},
 \qquad (a,c)=(0,2)\ \text{or}\ (1,0).
\end{equation}
The former action is regular.
\item In rank four put
$P=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)$,
$Q=\left(\begin{smallmatrix}0&1\\1&2\end{smallmatrix}\right)$.
The full list of possibilities is
\begin{equation}\label{eq:four-action}
\begin{array}{@{}lll@{}}
  \cB&\text{ordered basis}&\text{matrices}\\ \hline
 \Fib\boxtimes\Vec_{C_2}&\one,g,f,gf&I,I,P,P\\
 \Fib\boxtimes\Fib&\one,f,h,fh&I,P,P,I+P\\
 \cP_6&\one,g,x,gx&I,I,Q,Q .
\end{array}
\end{equation}
The two outside simples are self-dual.
\end{enumerate}
\end{lemma}
\begin{proof}
For $\cP_5$ use the label four with polynomial
$t^3-t^2-2t+1$. Its symmetric action has trace one, trace of
the square five and determinant $-1$. Thus there are two
simple edges and one loop, necessarily at an end by the
determinant. This is the regular action. For $\cH$ the space
fixed by $g$ has even dimension since $x$ acts there with
irreducible polynomial $t^2-2t-2$. Hence $g$ is a transposition.
The first two rows and columns of the $x$-matrix coincide in
pairs. With cross entry $b$ in place of the displayed one, trace
and determinant on the fixed plane give $2a+c=2$, $ac-b^2=-1$.
This proves \eqref{eq:half-action}.

In rank four the two exterior dimensions are rationally
independent. Otherwise all subcategory dimensions would be
rational eigenvalues. Thus a dimension determines its rational
action matrix from the eigenvector equation. The two actions
agree, duals act identically and all matrices are symmetric.
The exterior dimensions are distinct, proving self-duality.
By Lemma~\ref{lem:fields} the subcategory dimensions generate
a quadratic field. An irrational one $z$ requires
\[
         M_z=\begin{pmatrix}a&b\\ b&c\end{pmatrix},\qquad
   a+c=\Tr(z),\qquad b^2=ac-N(z).
\]
In the rank-four list \cite[Table~1]{rankfour} this excludes the
Haagerup ring, where $z=(1+\sqrt{13})/2$ would give $b^2=3$.
For $C_3+m$, $m=3,6$, the possibilities for $b^2$ are
$3,5$ and $3,8,11,12$, respectively. The remaining rows are
\eqref{eq:four-action}, with matrices determined by the formula,
and the principal even parts of $S'$ and $2D2$.

Each of the last two has dimensions $1,1,d,d$,
$d=j+\sqrt{j^2+1}$ with $j=1,2$ respectively. Its line $g$
fixes each exterior simple. Such a fixed point always trivializes
the pointed associator on $\langle g\rangle$, since the span
of the fixed simple is a rank-one module and its associativity
cochain has that associator as coboundary. In particular
$\nu_2(g)=1$ in a positive conjugate of the subcategory.
Such a conjugate exists by Lemma~\ref{lem:twodim}.
Let $h$ be the sum of the two noninvertible indicators. It is
zero for $S'$ by duality and at most two for $2D2$. For this
subcategory the two coefficients of Lemma~\ref{lem:rotation} are
\[
 \widehat x=\frac{-j}{2\sqrt{j^2+1}}=-1/\sqrt c,\qquad
 \widehat y=\frac{-j+h/2}{\sqrt{j^2+1}},\qquad c=8,5 .
\]
At eight the even bound forces $\widehat y=0$. At five, with
$\eta(2)=-1$, saturation forces $\widehat y=-\widehat x$
by taking $(l,m)=(1,\pm\epsilon)$ for small positive $\epsilon$.
Both are impossible.
\end{proof}

\begin{proposition}\label{prop:graded}
Exactly nine rings with irrational $D$ admit a nontrivial
faithful grading in rank six. Every such category has a positive
conjugate. The table records the component ranks, neutral
subcategory and the model identifiers used throughout.
\[
\begin{array}{@{}lll@{}}
 \text{ranks}&\text{neutral ring}&(\mu,j)\\ \hline
 2,2,2&\Fib&(1,11)\\
 3,3&\cP_5&(1,23)\\
 3,3&\cH,\ \text{regular action}&(2,53),(2,2)\\
 3,3&\cH,\ \text{second action}&(2,75),(2,14)\\
 4,2&\Fib\boxtimes\Vec_{C_2}&(1,36)\\
 4,2&\Fib\boxtimes\Fib&(2,128)\\
 4,2&\cP_6&(2,94)
\end{array}
\]
\end{proposition}
\begin{proof}
A one-object component would force the neutral dimensions
integral by its module action, contradicting the common irrational
component dimension. The grading group has order two or three.
Neutral rank two gives $\Fib$ of dimension $2+\phi<4$, so the
other ranks must both be two. The matrix $P$ in each comes from
$f^2=\one+f$. Normalizing gives a line in each degree, and
conjugation fixes $f$. This is the product with $\Vec_{C_3}$.

For neutral rank three or four, apply Lemma~\ref{lem:module}.
On a regular component normalization gives a line $t$ in the
odd degree. Its conjugation fixes each neutral simple, and
$t^2$ is a neutral line. This gives the product with $\Vec_{C_2}$
and, over $\cH$, the additional choice $t^2=g$.
In the second $\cH$ action the dimensions are
$\sqrt{2+\sqrt3},\sqrt{2+\sqrt3},\sqrt2$ by normalization.
They determine the action type and the fixed point of $g$ on
both sides. Duality either fixes all odd simples or exchanges
the first two. In \eqref{eq:four-action} the dimensions are
distinct. In each case the odd products are determined by
reciprocity. If $u_j^*=u_{J(j)}$ and the matrix of the neutral
class $b$ is $M_b$, then
\[
                    u_i u_j=\sum_b(M_b)_{i,J(j)}\,b.
\]
All neutral basis elements in this formula are self-dual. All
nontrivial gradings considered are universal since the universal
group has order at most three and surjects onto the grading
group. The neutral ring, line group and duality now distinguish
the entries.

\paragraph{Models.}
Over $\cH$ take first the product, then the category of
$E_6$ modules, and twist each odd-odd product by $g$ as in
Section~\ref{mod:twists}. In fact the center of the neutral
category has invertible group of order two
\cite[proof of Lemma~3.13]{edie}. Its nontrivial line lifts $g$
since the neutral category has trivial universal grading.
For the twist of the $E_6$ model we use the lift to the center
of the full module category described there.
The twist exchanges the two squares of $t$ in the regular case
and the two dualities in the other case.

For \eqref{eq:four-action} take successively
$\Fib\boxtimes\cI$, the permutation extension interchanging
two Fibonacci factors \cite[Lemma~2.4 and Proposition~4.1]{EJP},
and the following quotient. In $\cP_6\boxtimes\cI$ the line
$(6,\psi)$ for the Ising fermion $\psi$ is a boson, since both
factors have twist $-1$. Use its braided central structure and
take modules over $\one+(6,\psi)$ \cite[Theorem~8.23.3]{EGNO}.
Translation is free, since label six interchanges $0,6$ and
$2,4$. By adjunction and separability the free modules of
simples are all the simples, one per orbit. The Ising grading
descends, with four even and two odd labels as required.

\paragraph{Positive conjugates.}
In ranks two and three use \cite{ostrik2,RankThreeSeries}.
For a neutral component with just one nonunit dimension up to
repetition use Lemma~\ref{lem:twodim}. For the Fibonacci
square take a spherical section of that subcategory
\cite[Theorem~3.2]{rankfour}. In the signed module on the two outside simples
the commuting matrices $P',Q'$ of the two Fibonacci generators
satisfy $t^2=t+1$. The centralizer of $P'$ is $\Q(P')$, so
$Q'=P'$ or $I-P'$. Only the former agrees modulo two with
the common ordinary action. The signed dimension functional
on this module is nonzero. Hence the two spherical Fibonacci
dimensions coincide, giving a positive conjugate.

For completeness, positivity passes from the neutral component
to the extension \cite[Proposition~2.8]{BJ} by a direct argument.
For a positive neutral lift $Y$ let $M,M'$ be its left actions
on $R,T$ with source rows. We have $M-M'\ge0$ entrywise,
$d^{\mathsf t}M=d_Yd^{\mathsf t}$ and $M'e=d_Ye$.
Thus $d^{\mathsf t}(M-M')e=0$, giving $M=M'$.
By reciprocity all constituents of a simple lift times its dual
are then positive neutral lifts. Consequently $e_X^2=d_X^2$
for every $X$.
\end{proof}

 \section{A spherical section in quadratic degree}\label{sec:qdes}
\begin{theorem}\label{thm:qdes}
Every complex fusion category of rank six with $K=\Q(D)$
quadratic admits a spherical structure.
\end{theorem}

The issue is a signed character table with no row of codegree
$D$. We compare two copies of a single induction object. The
first comparison bounds the difference of two unit exponents.
The second bounds their common size, by a divisibility that
removes one pair of rows at a time.

\subsection{Reduction to two commutative orders}
By Proposition~\ref{prop:graded} we may assume trivial universal
grading. Both dimension characters then have field $K$.
Write $c$ for its discriminant, primes for its nonidentity
automorphism $\sigma$, and $W=U_\sigma$.
Maximize $E$ among conjugates. Assume that there is no spherical
section, so $E<D$. Thus
\begin{equation}\label{eq:qgap}
 0<\alpha<1<\alpha',\qquad
 \alpha'-\alpha\in\sqrt c\,\Z_{>0},\qquad
 \frac ts=\frac{1+E'/E}{\alpha'(1+D'/D)}<\frac2{\sqrt c}.
\end{equation}
A matrix block in $T$ would leave just the two scalar dimension
rows. Its codegree would be rational, contradicting
Lemma~\ref{lem:mixed}. If $R$ has a matrix block of codegree $h$,
then $s+2/h=1$ and $D\ge 2h$. By Lemma~\ref{lem:projection},
\[
     1-3/h\le x'-x\le\sqrt{\gcd(c,2)/c}\le1/2,
\]
so $h\le6$. The tensor $\tau([X,Y]Z)$ of commutators in the
simple basis is alternating, and even since $R,T$ agree modulo
two. Its squared norm is $12h$. Indeed in a block of size $b$
the orthonormal basis of matrix units scaled by $\sqrt{f}$
gives $2(b^3-b)f$ by taking commutators. Each pair of positions
in a nonzero triple must occur in another triple, by contraction
with the positive Perron vector, which represents a central
class. Thus at least four unordered triples occur, giving
$12h\ge4\cdot6\cdot4$, impossible. Both orders are commutative.

Every codegree is at most $D$, and $D$ occurs just once, in $R$,
by Lemma~\ref{lem:fields}. For each codegree $F$ we have
$F\mid E$, $F/F'\le D/D'$. On its row $W$ takes the value
$F/F'$ and $V$ the totally positive value $\beta\in K$ of
\eqref{eq:uv}. There is also a common integral class
$V^\sigma=W^{-1}V_\sigma$ with values $\beta'$.

\subsection{Pair parameters}\label{sec:pair}
Let $u>1$ be the least totally positive unit. For $h\ge0$ set
\[
 T_h=u^h+u^{-h},\qquad T_h+2=B_h C_h^2,\qquad
 P_h=(1+u^h)/C_h,\qquad \rho_h=(T_h-2)/(T_h+2),
\]
with $B_h$ squarefree and $C_h>0$. Then $P_h^2=B_h u^h$,
$N_K(P_h)=B_h$. Thus $P_h$ is integral and primitive, since
its norm is squarefree. The primes of $B_h$ ramify, as $(P_h)$
is invariant. At even indices $B_h=1$, at odd ones $B_h=B_1$
by the square identity. Moreover $B_1>1$ by minimality of $u$.

Group irrational codegrees in conjugate pairs $F>F'$,
called moving pairs. For $F/F'=u^h$ write
\[
 F=k_F P_h,\qquad w_F=1/F+1/F'=C_h/k_F,\qquad
             (1/F'-1/F)^2=\rho_h w_F^2 .
\]
Indeed $F/P_h$ is rational and $P_h$ primitive, so $k_F$ is
a positive integer. Use the same convention for the dimension
pair if $E=E'$, with $h=0$ and $P_0=1,C_0=2$. Other rational
codegrees are called static. For a pair whose rows have field
$K$, the squared distance of the rows is
$\Tr_K F=c\sum b_i^2$ with $b_i\in\Z$. In a complementary
pair at least two entries differ by orthogonality to the dimension
vector, so $\Tr_K F\ge2c$. We only need $c\mid\Tr_K F$ for the
dimension pair.
For every moving pair $c\mid N_K(F)$, even if its rows have
larger field $L$, by Lemma~\ref{lem:index} and
$c^{[L:K]}\mid\disc L$.

In this section write
\begin{equation}\label{eq:Dparameters}
             E=bP_e,\qquad D=(b/j)P_n,\qquad n>e,\qquad j\mid b .
\end{equation}
Here $e$ denotes an exponent. Indeed $D/D'>E/E'$ by
\eqref{eq:qgap}. For any pair $F\mid E$ implies $k_F\mid b$
and $B_h\mid (b/k_F)B_e$, by taking valuations, as the
primitive factors have squarefree ramified norms. Static
codegrees divide $b$. All indices are at most $n$.

In each order write
\[
 H=\sum_{\rm pairs}\rho_h w_F^2,\qquad
 L=\sum_{\rm pairs} w_F^2+2\sum_{\rm static}1/g^2 .
\]
The formulas of Lemmas~\ref{lem:projection} and~\ref{lem:constant}
give
\begin{align}
 cH_R&\le\gcd(c,2),\quad cH_T\le\gcd(c,4),\quad
 c(2H_R+H_T)\le4,\label{eq:qenergy}\\
 1-t&\le2(1-L_R),\qquad Q\ge1/3-2t. \label{eq:qconstant}
\end{align}
A signed pair contributes $\Tr_K(\beta/F)$ to $\tau(V)=1$.
If a pair repeats, match the values with their conjugates using
Galois covariance. By AM--GM and the codifferent this contribution
is at least $\lceil2/\sqrt{B_h}\rceil/k_F$. Indeed
$1/P_h=P_h'/B_h$ belongs to the codifferent since $B_h\mid c$
is squarefree. Static rows contribute at least their reciprocal
mass in total. The dimension pair contributes $s>t$.
Thus some supplementary signed pair is moving. For $c=5,8,12$
an index-one pair costs its full mass since
$C_1=\lceil2/\sqrt{B_1}\rceil$. In these fields the greatest
supplementary signed index is at least two.

\subsection{A bound for the gap}
The projection of the unit onto the signed dimension plane has
squared norm and unit coordinate $t$. Its inner product with
$z$ equals $Q$. Since $z$ has unit coefficient one and at most
five other entries of modulus one, we obtain
\[
  1/3-2t\le Q\le t+\sqrt{5t(1-t)},\qquad t>1/64.
\]
The last inequality uses $3/64+\sqrt{5/64}<1/3$.
Consequently, with $a=N_K(\alpha)$ and $d=(\alpha'-\alpha)^2$,
\begin{equation}\label{eq:gaprange}
 \alpha'<128s,\qquad a=j^2 B_e/B_n<128,\qquad
 d=a(T_{n-e}-2)<128^2,\qquad c\le404 .
\end{equation}
Indeed $\rho_n\ge1/5$ gives $s^2\le5\gcd(c,2)/c$, so
$c<128\sqrt{10}$. Also $T_1-1<u\le(\alpha')^2$.
The bounds $jC_n<b<64 C_e$ make the search finite as soon
as $T_e$ is bounded.

\subsection{The large exponents}
Suppose $T_e>5000$.
Choose a supplementary signed pair $J$ of greatest index $l$,
mass $v$. Here $J$ denotes a codegree. If the two remaining
rows are static with rational $\beta$, call this case I.
Otherwise they form a pair $I$ of index $0\le i\le l$
and mass $z_0$. Index zero means conjugate irrational values
of $\beta$ on a common static codegree. Then the two characters
have field $K$. In this case II,
\begin{equation}\label{eq:smallpair}
 t+v+z_0=1,\qquad c\in\{5,8,12\},\qquad
 i\le1\ \text{or}\ (c,i)=(8,2),\qquad 1/5<z_0\le1/2 .
\end{equation}
We justify the restrictions. Here $\rho_n,\rho_e>0.999$ and
$t/s<1.00021/\sqrt c$ by \eqref{eq:qgap}. If positive-index
supplements of total mass $w$ are selected, put
$X=\sum 1/\rho_h$ over them. Cauchy--Schwarz and
\eqref{eq:qenergy} give
\[
 (t+w)^2\le\Phi(X):=\frac1c\min\left\{
    \gcd(c,4)(1.002+X),\ 4(0.502/c+X)\right\}.
\]
Indeed the coefficient of $t^2$ in $2H_R+H_T$ is at least
$0.999(1+2c/1.00021^2)$. For odd $c\ge13$ one has
$T_1\ge5$, hence $1/\rho_1\le7/3$, and for even $c\ge24$
one has $T_1\ge8$, hence $1/\rho_1\le5/3$. In each case
$\Phi(2/\rho_1)<1$ and $\Phi(1/\rho_1)<(1-2/c)^2$.
This also excludes $i=0$, since then $z_0\le2/c$ by the row
distance. At five and twelve the inequality $i\ge2$ fails since
$\Phi(18/5)<1$ and $\Phi(8/3)<1$, respectively.

At eight, suppose $i\ge3$. Sum over the three larger members
$F$ of the pairs. Put $p_F=1/F$ and $y_F=\chi_F(z)/F$,
with $\chi_F$ the corresponding row. Then
$P=\sum p_F\le1/(1+u^3)<1/198$.
Corollary~\ref{lem:allmodes} with $(2,1)$ gives
\[
 \sum_F |p_{F'}-p_F+y_{F'}-y_F|^2\le4/c-2H_R .
\]
The conjugate matching applies to $y_F$ by Lemma~\ref{lem:projection}.
The unit coefficients of $\one,z$ are both one and
$\sum|y_F|\le\sqrt{6P}$ by orthogonality. Hence
$2\le2P+\sqrt{24P}+\sqrt{12/c}<2$.

For $c=5,8,12$ use $\Phi(1/\rho_2)<0.64$ on $J$ alone.
Thus $z_0>1/5$. For coincident supplementary moving pairs
we already have $z_0=v=(1-t)/2<1/2$. Otherwise the two rows
of $I$ have field $K$ and we may use trace divisibility.
For $i=1$ one has $z_0\le1/2$ since
$C_1=1,2,1$ respectively and at eight $8\mid\Tr I$ forces
the scale even. At $(8,2)$, $C_2=6$ and $4\mid k_I$ by
the trace. The mass $3/4$ already exhausts the signed bound,
with no room for the other pairs. This proves \eqref{eq:smallpair}.

\subsection{An integral modulus}
Put $L_*=1$ in case I and $L_*=k_I$ in case II, so $L_*<30$.
Write $r_0=b/k_J$ and $m=N_K(E/J)=r_0^2 B_e/B_l$. Set
\[
 \mu_h=C_h(T_h-2),\qquad
 g_*=\gcd\left(d/B_e,\sqrt{d(T_e-2)/B_e},\mu_e\right).
\]
We claim
\begin{equation}\label{eq:modulus}
 r_0\mid L_*g_*,\qquad b\mid L_*g_*(T_e-T_l),\qquad
 bB_e\mid4L_*d^2(m-1).
\end{equation}

Let $A=V-V^\sigma$ have values $\delta,-\delta$ on the
dimension pair and $\gamma,-\gamma$ on $J,J'$, where
$\delta=\alpha-\alpha'$, $\gamma=\beta_J-\beta_J'$.
Write $h=\gamma^2$, $U=E/E'$, $p=E/J$, $p_*=E/J'$, so
$pp_*=mU$. For any integral class $X$, allowing algebraic
integer coefficients, take $EL_*\tau(AX)$ modulo the ideal $(E)$.
Writing $X_F$ for its evaluation on a row gives
\begin{equation}\label{eq:congr}
 L_*\{\delta(X_E-U X_{E'})+\gamma(pX_J-p_*X_{J'})\}
                 \equiv0\pmod E .
\end{equation}
Indeed all other terms of $L_*\tau(AX)$ are integral separately.
Rational $\beta$ kills $A$, and on $I,I'$ its value is divisible
by $P_i$, being in $\sqrt c\,\Z$.

Divide by $P_e$, changing the modulus to $b$. The last two
terms are divisible by $r_0$, as $\gamma$ is divisible by
$P_l,P_l'$. Substitute $X=V-\alpha',\one$ to get divisibility
by $r_0$ of $L_*d/B_e$ and $L_*\sqrt{d(T_e-2)/B_e}$. Here
an integer is divisible by $P_e$ exactly when it is divisible
by $B_e$, and $\delta(1-U)/P_e$ has the stated integral
absolute value. The third entry of the gcd follows by applying
$bL_*\tau$ to $W+W^{-1}-2$, which gives a multiple of $b$.
In fact the $E$ and $J$ contributions are $L_*\mu_e$ and
$L_*r_0\mu_l$, and the remaining contributions are multiples
of $b$. Multiplying each test class by $W+W^{-1}-T_l$ kills
the $J$-terms, replacing the divisibility by $r_0$ with that
by $b$ and introducing the factor $T_e-T_l$.

For $X=\one,A$, square the two sides after moving the $J$-terms
to the right, retaining one $L_*$ by taking a difference of
squares. Multiplying the first by $h$ gives, modulo $E$,
\[
 L_*dh(1-U)^2\equiv L_*h^2(p-p_*)^2,\qquad
 L_*d^2(1+U)^2\equiv L_*h^2(p+p_*)^2 .
\]
The tests $X=(V-\alpha')(A^2-h),(V-\beta'_J)(A^2-d)$ give
$L_*d(d-h)\equiv L_*ph(h-d)\equiv0$.
Thus we can replace $L_*dh$ by $L_*d^2$ and
$L_*pp_*h^2$ by $L_*pp_*d^2$. Subtraction gives
$4L_*d^2 U(1-m)\equiv0$. Since $U$ is a unit this proves
\eqref{eq:modulus}.

If $m=1$, squarefreeness forces $r_0=1$, $B_e=B_l$, hence
$e,l$ have the same parity. Also $l<n$, since otherwise
$J=jD$ contradicts the signed codegree bound. At even gap
both indices are at most $n-2$. At odd gap $a\ge B_1$.
Consequently
\[
 \frac{t+v}{s}=\frac{\sqrt{T_e+2}+\sqrt{T_l+2}}{\sqrt{a(T_n+2)}}
 \le1.00021\max(2/u,2/\sqrt{B_1u})<0.765.
\]
Use $\sqrt{T_h+2}=u^{h/2}(1+u^{-h})$ at the largest permitted
index, which is at least $e$. At $T_1=3,4,5$ use $B_1=5,6,7$,
and thereafter $B_1\ge2$. In case I this contradicts the signed
unit coefficient since $t+v\ge s$. In case II it contradicts
$t+v\ge1/2$ since $s\le\sqrt{\gcd(c,2)/(0.999c)}$.
Therefore $m>1$, and
\[
       b\le4L_*^3d^2g_*^2<4\cdot30^3\cdot128^8<10^{23}.
\]
Thus $T_e\le404\cdot10^{46}$ and $T_n\le T_e T_{n-e}<10^{64}$,
also at small height.

\subsection{The finite calculation}\label{sec:qcheck}
Here and in subsequent finite arguments we specify the enumeration
so that the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/Verification.md}{accompanying code} can be replaced independently.
The check for this section is \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/descent.py}{\code{checks/descent.py}}.

\begin{enumerate}
\item For each positive fundamental discriminant $5\le c\le404$,
solve $T_1^2-cy^2=4$ in increasing $y>0$ up to
$T_1\le\min(128^2+2,1+5\cdot128^2\gcd(c,2)/c)$.
There are 57 fields. Use
$T_{h+2}=T_1T_{h+1}-T_h$ through $10^{64}$.
Take $0\le e<n$ with $C_e<10^{23}$ and
$T_{n-e}\le128^2+2$. Take $j$ with $B_n\mid jB_e$ satisfying
\eqref{eq:gaprange} and $a^2+1<aT_{n-e}$, the condition
$\alpha<1$.

\item At $T_e\le5000$ take all scales $b$ divisible by $j$ in
$jC_n<b<64C_e$. Otherwise use \eqref{eq:modulus}, looping over
$l\le n$ with the stated lower bounds and $r_0\mid L_*g_*$
with $B_l\mid r_0 B_e$ and $m>1$. In case I,
$C_e+r_0 C_l\ge j C_n$, strictly since the static rows contribute
their mass or more and $\beta_J>0$. Also $b\mid\mu_e+r_0\mu_l$
by the integral $W$-moment below. In case II take $i$ as in
\eqref{eq:smallpair}, $2C_i\le L_*<5C_i$, $L_*\ge c$ at $i=0$.
Then $b=L_*(C_e+r_0 C_l)/(L_*-C_i)$.
Require $L_*,r_0\mid b$ and the same scale bounds.
Drop auxiliary choices and repetitions. Apply \eqref{eq:qenergy}
to the two dimension pairs and require their norms and traces
divisible by $c$. This gives the base counts below.

\item For each spectrum take up to two extra moving pairs
$(h,r_0)$ representing $(b/r_0)P_h$, with $1\le h\le n$,
$r_0\mid b$, $B_h\mid r_0B_e$, $(h,r_0)\ne(n,j)$.
Complete the four remaining positions by static divisors of $b$
at least two, requiring reciprocal sum one on the full order.
Use the signed cost bound including the restriction on the
largest signed index. Impose the norm, trace and individual
energy bounds above. A moving pair occurring once has row
field $K$ so the trace condition applies. An irrational
$\beta$ on two static rows causes no problem here since only
the mass bound is used.

\item In either order require integrality of
\[
 M=\tau(W^2)-1=\tau(W+W^{-1}-2)
                 =\sum_{\rm pairs}\mu_h/k_F .
\]
These equalities follow on expanding \eqref{eq:tau}.
When no moving pair repeats, the squarefree part of
$\prod_{\rm pairs}(cB_h)\prod_{\rm static}g$ must divide
the product of the static codegrees occurring at least twice.
Indeed the regular discriminant has the squareclass of the
product of the codegrees. The known field factors contribute
the displayed copies of $c$. An unknown factor is supported on
a repeated static codegree, and its ramified primes divide that
codegree by Lemma~\ref{lem:index}.

\item Combine spectra using the mixed bound of \eqref{eq:qenergy},
$M_R-M_T\in4\Z_{\ge0}$ by \eqref{eq:norm4} and self-duality of
$W$, and equality of the multisets of odd-norm codegrees by
Lemma~\ref{lem:blocks}. At odd $T_1$ the characteristic
polynomial of $W$ modulo two counts pairs of index prime to
three, each contributing $X^2+X+1$, all other roots being one.
Require these counts equal. Finally test $1-t\le2(1-L_R)$.
\end{enumerate}

\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Range & Bases & Signed spectra & Joint spectra & After last test\\
\midrule
$T_e\le5000$ &14,378&157&1&0\\
$T_e>5000$ &448&2&0&0\\
\bottomrule
\end{tabular}
\end{center}
The sole joint spectrum has $c=8$, $(n,e,j,b)=(3,1,1,56)$.
The signed extra pair is $(2,2)$ with statics $2,4$. The ordinary
statics are $2,4,28,28$. Thus $t=1/28$ and $L_R=519/784$,
which would require $756\le530$. This proves
Theorem~\ref{thm:qdes}.\hfill$\square$

 \section{Cubic fields and the exceptional dimension}\label{sec:cubic}
\begin{theorem}\label{thm:cubic}
In degree three every category admits a spherical structure.
Either it has a positive conjugate or
\[
  E=9,\qquad D^3-81D^2+486D-729=0 .
\]
The possible based rings are $(1,23),(2,124),(2,140)$ and
$(7,2274)$. In the exceptional dimension we reconstruct the
tensor without using positivity of spherical dimensions.
\end{theorem}

By Proposition~\ref{prop:graded} we may assume trivial universal
grading. Both dimension characters have field $K$ and both
orders are commutative. Write $c$ for the conductor of this
cyclic cubic field. It is odd, $\disc K=c^2$, and the three
remaining codegrees in either order are rational or form another
cubic orbit. In the latter case all six rows are $K$-valued,
hence all simples are self-dual. For $a\in K$ put
\[
  P(a)=(3\Tr_K(a^2)-(\Tr_K a)^2)/2.
\]
This is the squared modulus of either nonconstant Fourier
coefficient. In each order the sum of $P(1/J)$ over irrational
codegree orbits is at most $1/c$ by Lemma~\ref{lem:projection}.
Also $c^2\mid N_K(J)$ and $N_K(D)\ge4c^2$ by Lemma~\ref{lem:index}.

\subsection{A gap and three divisibilities}
For an irrational codegree write $J=L/Z$ with $L$ its least
positive rational integer multiple. Then $Z$ is a totally positive integral $d$-number
with no rational prime divisor. Thus its invariant ideal has
cubefree norm $C$, supported on ramified primes. Write $A,B,C$
for its elementary symmetric functions. By equal valuations
$C\mid A^3$, $C^2\mid B^3$, whence $C\mid A^2,B$.
We have
\begin{equation}\label{eq:cubgap}
       P(Z)=A^2-3B\ge A^2/4
\end{equation}
with just one exception. In fact $m=4B-A^2>0$ implies
$Am\le9C$ by Schur's inequality, so $4\le A\le9$ since
$C\mid m$. With $27C<A^3$ and $3B<A^2$ only $(7,14,7)$
and $(9,21,3)$ occur by substitution. The discriminants are
$49,-108$. Thus only the first occurs, at $c=7$, with
$J=nF_7$ up to conjugacy, where $F_7$ is the largest root of
$X^3-14X^2+49X-49$. Then $\Tr_K(1/J)=1/n$,
$P(1/J)=1/(7n^2)$ and $n=L/7\ge2$ since the other three
rows have positive mass. In particular $s\le2/\sqrt c$.

Write $Z'=\sigma Z$, $Z''=\sigma^2 Z$ for a generator $\sigma$
of $\Gamma$. Define the integral vector
\[
 G(Z)=\frac1C
 \big(B^2-3AC,\ A^2B-9AC,\ \Tr_K((Z')^3 Z'')-AC\big).
\]
Indeed $Z'/Z,Z''/Z$ are units. Subtract one from each of
$U_\sigma,U_{\sigma^2}$ in Lemma~\ref{lem:columns}.
On rational-codegree rows these differences vanish. In order,
take the unit coefficients of their product, the square of
their sum and the square of the first. The contribution from the
orbit $L/Z$ is $G(Z)/L$, by expanding the trace. Thus
$L\mid G(Z)$ entrywise for a single moving orbit. With two
orbits $L/Z,M/W$ and $M\mid L$, we obtain
\begin{equation}\label{eq:cubtr}
    L\mid G(Z)+bG(W),\qquad b=L/M\mid\gcd G(Z).
\end{equation}
The Galois representative of each orbit can be chosen independently.

\subsection{Coordinates in the four small fields}\label{sec:cubunits}
For $c=7,9,13,19$ take $m=-1,0,1,2$ respectively,
$r$ the positive root of $X^3-mX^2-(m+3)X-1$ and
$\sigma r=-(1+r)/r$. The polynomial is irreducible by the
rational-root test and has discriminant $c^2$. These are the
indicated cyclic cubic fields and $1,r,r^2$ is an integral
basis. Indeed the prime conductors are minimal, and a cyclic
cubic field ramified only at three has conductor nine.

Put $U=r^2$, $V=(\sigma r)^2$. They generate the totally
positive units. To see this, $r,\sigma r$ have independent log
vectors and with $-1$ give all signatures. Reduce an arbitrary
unit into their centered logarithmic parallelogram. Its squared
trace norm is at most
\[
      (r+1)+(r+1)^2/r+r(r+1)<32
\]
by the three root formulas and $1<r<4$. In the integral basis
$1,r,\sigma r$ we have
\[
 3\Tr_K((i+jr+k\sigma r)^2)
  =(3i+m(j+k))^2+2c(j^2-jk+k^2).
\]
Hence $|j|,|k|\le2$, $|i|\le5$. Substitution shows that every
unit in this box with squared trace norm at most 31 is
$\pm r^a(\sigma r)^b$ with $|a|,|b|\le6$.

Let $p$ be the unique ramified prime. Put $\pi_0=1$,
$\pi_1=r^2+r+1$, $\pi_2=\pi_1^2/U$, except at nine, where
$\pi_1=2+r$, $\pi_2=\pi_1^2/V$. These are totally positive with
$N_K(\pi_j)=p^j$ and $\pi_j^3/p^j=U^{a_j}V^{b_j}$,
where
\[
    (a_0,b_0)=(0,0),\quad(a_1,b_1)=(2,1),\quad(a_2,b_2)=(1,2)
\]
with the last two interchanged at nine. By invariant ideals
every $Z$ above is of the form
\[
 Z=\pi_j U^i V^k,\quad C=p^j,\quad
 g=Z^3/C=U^xV^y,\quad (x,y)=(3i+a_j,3k+b_j).
\]
Here $\delta=p^{[j>0]}\mid L$ and the largest rational integer
dividing $J$ is $L/\delta$. Conjugation sends $(x,y)$ to
$(-y,x-y)$. The unique conjugate with $x>0$, $y\ge0$ has
$i,k\ge0$. To enumerate $A<2^d$ take
$\lambda i+\mu k<4d$ for $(\lambda,\mu)=(2,6),(7,4),(11,3),(14,2)$,
respectively. Indeed $\pi_j\ge1$, $U^4>2^\lambda$ and
$V^4>2^\mu$ in this embedding, locating $100r$ in the unit
intervals starting at $124,187,265,350$. All finite checks for
the cubic field use \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/cubic.py}{\code{checks/cubic.py}}.

\subsection{The signed table}
Take $E$ maximal and suppose $E<D$. Then
$\alpha=E/D$ is irrational. By Lemma~\ref{lem:mixed} the signed
complement has a moving orbit $H$. Put $w=\Tr_K(1/H)=1-t$.

If $E$ is rational, $c^2\mid E^3$ implies $c\mid E$ by the
possible cubic conductors, products of distinct primes
$1\bmod3$ and possibly nine. Now $1-3/E\le2/\sqrt c$ leaves
$E=c=7$ or $9$. At seven $7/H$ is an irrational integer of
trace four, impossible. Its $P$ is at least seven by the trace
form, whereas its second symmetric function exceeds three by
AM--GM. At nine every codegree has odd norm since it divides $E$.
By Lemmas~\ref{lem:blocks} and~\ref{lem:prime} there is a spherical
section and the ordinary spectrum is $9,9,9$ together with the
$H$-orbit, containing $D$. Then $Z=9/D$ has trace six and
$P(Z)=9$ by the gap and projection, so $B=9$. Its norm is
a square since $9^3N_K(H)$ is a square by the discriminant
identity in $K\times K$. It divides $9^3$ and is less than eight,
hence equals one. Thus $Z$ is conjugate to $r^2$, giving the
announced polynomial for $D$. This case passes directly to
reconstruction.

Suppose $E$ irrational. The gap gives $c=7$, since otherwise
$1=(t+w)^2\le8/c$. For the middle value $q_m$ of the three
conjugates of $q$,
\[
 1-3q_m\le w+\max q_i-q_m\le w+\sqrt{P(q)}\le\sqrt{5/7}.
\]
For the last inequality use Cauchy--Schwarz if
$w\le2\sqrt{P(1/H)}$. In the exceptional case use
$w+\sqrt{(1-w^2)/7}\le1/2+\sqrt{3/28}$.
Hence $q_m>1/20$ and $\Tr_K\alpha<1+s/q_m<17$.

\begin{lemma}\label{lem:cubic-pair}
Write $m=N_K(E/H)$ and let $a$ be the positive square root of
the discriminant of the minimal polynomial of $\alpha$. Then
\[
                     m\mid a^2,\qquad E\mid a^2(1+m).
\]
\end{lemma}
\begin{proof}
Both $m,a$ are integers by divisibility and cyclicity.
Work at any prime of $K$, with integral valuation $v$ and
uniformizer $\pi$, extending the signed order to the local
integers. Write $X_i,Y_j$ for the six evaluations, so that
$\tau(z)=\sum_i X_i(z)/E_i+\sum_j Y_j(z)/H_j$. Put $e=v(E)$, $h=v(H)$ and
$d=\min_{i\ne j}v(\alpha_i-\alpha_j)$.
Call evaluations close if they agree on the order modulo
$\pi^{d+1}$. The three $X_i$ are pairwise nonclose, since
\eqref{eq:uv} supplies all three cyclic translates of $\alpha$.
For any nonclose evaluations a difference from an integral
scalar gives an element vanishing at the second with valuation
at most $d$ at the first. Isolate $X_i$ from the other two
$X$'s by two such factors. Integrality of the unit coefficient
gives $e-h\le2d$.

Suppose $e>5d$. Each $X$ needs a close $Y$, since otherwise
isolating it by five factors contradicts integrality. This gives
three pairs. For a pair $X_i,Y_j$ choose four factors vanishing
at the others, whose product $u$ has valuation $b\le4d$ at $X_i$.
The unit coefficient of $u(z-Y_j(z))$ for all integral $z$ gives
agreement of the pair modulo $\pi^{e-b}$. Thus the ratio of
values at $Y_j,X_i$ of each factor, hence of $u$, is one modulo
$\pi^{e-b-d}$. The unit coefficient of $u$ now gives
$E_i/H_j\equiv-1\bmod\pi^{e-5d}$. Multiply over the three
pairs. Since $v(a)\ge3d$ and $v(m)=3(e-h)$ this proves
both divisibilities.
\end{proof}

Write $E=L/Z$, $H=M/W$. Then $M\mid L$,
$m=b^3 C_W/C_Z$ for $b=L/M$, and $b\mid a$ since $C_Z$
is cubefree and $m\mid a^2$. By the unit parametrization the
irrational positive integral $d$-numbers $\alpha$ of trace at
most sixteen are multiples of primitive ones, giving twelve
up to conjugacy, with maximum $a=203$. Thus
$L,M\le a^2(1+a^2)<2^{31}$.
Take the 924 possibilities of trace below $2^{31}$ for $Z,W$,
and $b$ dividing some $a$. Set $L=A_Z+b A_W$, $M=L/b$.
Require both integral, $\delta_Z\mid L,\delta_W\mid M$,
\eqref{eq:cubtr}, $7(P(Z)+b^2 P(W))\le L^2$, and both norm
divisibilities by 49. Require $m$ a square by the discriminant
identity and both tests in Lemma~\ref{lem:cubic-pair} for a
common $a$. If neither shape is exceptional, the gap applied
to the other and Cauchy--Schwarz give $P(Z)/A_Z^2\le1/3$ and
likewise for $W$. Indeed $1\le(1/7)(A_Z^2/P(Z)+4)$.
Only $Z=W=1+r+r^2$, $L=M=14$ remains. Test all three translates
of each admissible $\alpha$ with $7P(\alpha Z)\le L^2$ and
$\Tr_K(\alpha Z)<L$. Both results have $\alpha Z$ conjugate
to $Z$, contradicting maximality of $E$ and $E<D$.
This proves sphericality in degree three.

\subsection{Two positive cubic orbits}\label{sec:double}
Work now in a positive conjugate. If there is a second irrational
orbit with codegree $H$ then $c=7$ as above. For $J=D,H$ put
$y_J=\chi_J(\nu)/J$, $z_J=2/J+y_J$, choosing the largest
conjugate in each orbit. Corollary~\ref{lem:allmodes} gives
\[
       \sum_J P(y_J)\le1/7,\qquad
       \sum_J P(z_J)\le3/7,\qquad
       \sum_J\Tr_K z_J=3 .
\]
Indeed the cubic character at two is a primitive cube root, and
$S,R_2$ fix the induction sum. Put $a=1/D+1/H$.
The sum of the two selected rows scaled by $1/J$ has squared
length $a$ and unit entry $a$. Thus
\[
 3\le 3(z_D+z_H)+2\sqrt{6/7}
     \le 9a+3\sqrt{5a(1-a)}+2\sqrt{6/7}.
\]
This fails for $a\le1/50$, whence $D<200$ or $H<70$.

To list an orbit with largest codegree below $K_0=200$ or $70$,
write $J=M/W$ as before. Then $A_W<M<K_0 C_W^{1/3}<2^{10}$.
Take $\delta_W\mid M$, $49\mid M^3/C_W$, and test positivity
of all three elementary symmetric functions of $K_0-J$.
For $u=1-\Tr_K(1/J)$, $b=1/7-P(1/J)$ require $u^2\le4b$
or $1/u$ integral and $u^2\le7b$, by the other orbit's gap.
There are six and two results respectively.
If $D<200$ then $H\le D$. Pair the six possibilities requiring
total mass one, the variance bound, $M_H\mid M_D$,
$N_K(D)/N_K(H)$ an integral square, and \eqref{eq:cubtr}.
Only $D=H=2F_7$ remains. In general $H<70$ gives $H=2F_7,3F_7$.

For $H=nF_7$ take $\beta=(1,y,y^2-1)$ with $y$ the largest root
of $Y^3-Y^2-2Y+1$. This is an integral basis, and its conjugate
rows are orthogonal with squared norms the conjugates of $F_7$.
Consequently $\chi_H=\beta B$ with $B$ a $3$ by $6$ integral
matrix with first column $(1,0,0)^{\mathsf t}$ and
$BB^{\mathsf t}=nI$. At $n=3$ each row has three signs.
The second and third rows must each meet the two nonunit signs
of the first in zero or two positions. If one avoids them it
meets the other row in an odd number of positions. Otherwise
their partial scalar product is $\pm2$, which cannot be
canceled. Thus $n=2$. Each row of $B$ is orthogonal to the
positive dimension vector. The first gives a nontrivial line
$g$ with values $1,-1$ on the two character orbits. Hence it
acts freely by its trace. The remaining two rows have disjoint
supports since they cannot both be orthogonal to a positive
vector on a common pair. Thus the values occur in pairs
$\pm1,\pm y,\pm(y^2-1)$.

Consequently $7y_H$ is integral by pairing the signs in
$\chi_H(\nu)$ and using $7/F_7$ integral. Also
$\Tr_K y_H=(1-\nu_2(g))/2$ by the weighted orthogonality of
$\beta$, and $P(7y_H)\le7$. The trace form in
Section~\ref{sec:cubunits} shows that trace zero forces
$y_H=0$. Then $\Tr_K z_D=2$, $P(z_D)\le2/7$, impossible for
$D\ge200$ since $2\le9/D+3\sqrt{5/D}+2\sqrt{2/7}$.
At trace one for $y_H$, $7y_H$ is a conjugate of $1+r+r^2$,
saturating the variance bound. Thus $P(y_D)=\Tr_K y_D=0$.

At two the three $H$-characters have distinct reductions since
$y$ generates the inert residue field. Each needs a partner by
integrality of the reciprocal mass. Hence the orbits pair.
Taking $H,D$ in a matched pair, the block version of
\eqref{eq:coprime} in the positive center gives
$y_H=\rho(1/D+1/H)$ for inverse Frobenius $\rho$.
Thus $1/D$ is a conjugate of $2/H$ minus $1/H$. Only the
identity shift gives a totally positive result, since the least
conjugate of $1+r+r^2$ is less than half either other one.
Again $D=2F_7$ at the largest embedding.

The same basis argument on the dimension character gives pairs
of dimensions $1,y,y^2-1$. With representatives $\one,X,Y$,
dimensions and reciprocity give
\[
 X^2=\one+Y,\qquad XY=X+aY,\qquad Y^2=\one+aX+bY
\]
for $a,b\in\{\one,g\}$, choosing $Y$ by the first equation.
Associativity gives $b=\one$. Replacing $X$ by $aX$ recovers
$\cP_5\boxtimes\Vec_{C_2}$, already treated by the grading.

\subsection{Three rational complementary codegrees}
Let $f_1\le f_2\le f_3=F$ be those codegrees,
$v=1-s=\sum 1/f_i$, $L_0=s^2+3\sum 1/f_i^2$,
$\ell=\lcm(f_1,f_2,F)$ and $N=N_K(D)$. By
Lemmas~\ref{lem:ordinary} and~\ref{lem:constant},
\[
 f_1\ge4,\qquad v\le2(1-L_0),\quad
 s+Q\ge3L_0-1,\quad L_0\ge s^2+v^2 .
\]
Thus $s\ge1/4$ and $c\le64$. When two is inert, use
Lemma~\ref{lem:rotation} at $(2,1)$ and Fourier inversion to get
\begin{equation}\label{eq:cubtriangle}
 3L_0+s-1\le 2s+Q
   \le2\sqrt{3/c}+9/D+3\sqrt{5/D}.
\end{equation}
Indeed $d(\nu)\le1+\sqrt{5D}$. Also
$\lcm(c^2,\ell^3)\mid N$ since $f_i\mid D$, and
\begin{equation}\label{eq:cubsize}
 D\ge\sqrt{N/12},\qquad D\ge N(s^2-1/c)/9
\end{equation}
by the least conjugate being at most $3/s$ and
$\Tr_K D=N(s^2-P(1/D))/3$.

Since $s\ge1/2-1/F$, at $c\ge31$ we have $s<0.36$ and $F\le7$.
At $c=63$ we have $s<0.253$, forcing three fours.
If two splits, every prime dividing $N$
divides $\ell$. Otherwise by Lemma~\ref{lem:prime} a central
label has twist order divisible by a missing prime. All three
complementary induction columns vanish there by
Lemma~\ref{li:support}. Invariance of $I(\one)$ then gives
$\Tr_K(S_{\one,Y})=0$. Yet $S_{\one,Y}^{-2}$ is a modular
formal codegree by unitarity and the modular character formula.
Thus $S_{\one,Y}$ has equal valuations at the three dyadic
primes, by the $d$-number property \cite{ostrikcode}. Dividing
by the corresponding power of two gives three residues one,
impossible.

The cubic conductors between 31 and 64 are $31,37,43,61,63$.
At $31,43$ two splits, and the same obstruction excludes the
split character pair at 63. In the inert cases $N\ge37^2\cdot4^3$
since $\ell\ge4$ and $c,\ell$ are coprime. Thus $D>345$ by
\eqref{eq:cubsize}, contradicting
\[
 23/24\le 6s^2-5s+2\le3L_0+s-1
            \le2\sqrt{3/37}+9/D+3\sqrt{5/D}.
\]
At the remaining conductors $7,9,13,19$ two is inert.
Now $L_0\ge s^2+3(v-1/F)^2/2$ gives
\[
  2s+Q\ge3-7v+\tfrac{15}2v^2-9/F\ge41/30-9/F .
\]
If $F\ge4096$ then $D\ge\sqrt{F^3/12}>75000$,
contradicting \eqref{eq:cubtriangle}. Thus $\ell<2^{36}$.
We next bound the excess of $N$ over $\ell^3$.

\subsection{Excess at the unramified primes}
Write $D=L/Z$, $L=n\delta$ and $g=Z^3/C=U^xV^y$ as in
Section~\ref{sec:cubunits}. Set $h=\gcd(x,y)>0$ and
$u=D/\sigma D$. On the three Perron positions $U_\sigma$ takes
the three conjugate values of $u$. It takes the value one
elsewhere. The unit coefficient of
$(U_\sigma-1)(U_\sigma-\sigma u)(U_\sigma-\sigma^2 u)$ is
integral over $\Z$, giving
\begin{equation}\label{eq:cubdiff}
                 D\mid (u-1)(u-\sigma u)(u-\sigma^2u).
\end{equation}

Let $l$ be an unramified prime, $e=v_l(D)>v_l(\ell)=e_0$.
At a fixed place above $l$ put $b_i=l^e/\sigma^iD$. The three
Perron characters coincide in residue, since a block containing
just one of them would have a pole in its reciprocal mass.
Thus the ratios $b_{i+1}/b_i$ reduce to the same cube root
of unity, since these are the values of $U_\sigma$.

For $l=3$ and $e\ge3$, write $b_i=B_0+3z_i$ with $B_0$
a rational local unit. This is possible because the common
residue is fixed by Frobenius. Take the unit coefficient of
$(U_\sigma-1)^2$ to get
\[
             \sum_i b_i(b_{i+1}/b_i-1)^2\in 3^e\Z_3 .
\]
Divide by nine and reduce. This gives
$\sum(\bar z_{i+1}-\bar z_i)^2=-(\sum\bar z_i)^2=0$.
Consequently $v_3(s)=1-e$ and $e\le e_0+1$. In all cases the
excess at an unramified three is at most two.

\begin{lemma}\label{lem:cubexception}
For $l\ne3$ the only possibilities for $(c,l)$ are
$(7,61),(9,7),(19,67)$.
\end{lemma}
\begin{proof}
The $b_i$ sum to zero in residue, so their common ratio is
primitive. Thus $U_\sigma$ separates all three Perron characters
from the other rows. In the positive center put
$z_Y=S_{\one,Y}=d(FY)/D$. For every label $Y$ with nontrivial
$l$-primary twist, $\Tr_K z_Y=0$ by Lemma~\ref{lem:blocks} on
the Perron block.

Since $l$ divides the norm of $D$, Lemma~\ref{lem:prime}
and Corollary~\ref{lem:modblock} give such a $Y$ in the vacuum
block of the center, with twist of $l$-power order.

Now $a=\sigma(z_Y)/z_Y$ is a unit by the modular $d$-number
property. Evaluating the vacuum translate $P_\sigma$ at $Y$
and at the vacuum shows $a\equiv u$ in residue. The zero trace
gives $\sigma a=-(1+a)/a$, $\sigma^2 a=-1/(1+a)$.
Thus $a$ generates $K$ with polynomial
$X^3-tX^2-(t+3)X-1$, $t=\Tr_K a$. Replacing $a$ by its inverse
replaces $t$ by $-3-t$ and preserves
$N_K(a^2+a+1)=t^2+3t+9$. Take $t\ge-1$. Since $-1,0,1,2$
give our four fields, the coincidence theorem for simplest cubic
fields \cite[Theorem~5.2]{Hoshi12} gives the respective lists
\[
 (-1,5,12,1259),\qquad(0,3,54),\qquad(1,66),\qquad(2,2389).
\]
The prime $l$ divides $t^2+3t+9$. Factoring these eleven
integers proves the claim.
\end{proof}

At each place above one of these $l$, the two smallest
valuations of differences among the three conjugates of $u$
coincide. Apply \eqref{eq:cubdiff} at their common vertex.
Since $u/\sigma u=\sigma g$ this gives
$g\equiv1\bmod l^{\lceil e/2\rceil}$, at all places.
For $W=U,V$ compute
\[
    d_W=(W^{l^3-1}-1)/l,\qquad L_W=d_W-ld_W^2/2\bmod l^2.
\]
The minors of size two of the columns $L_U,L_V$ in the
integral basis have gcd with $l^2$ exactly $l$ in all three
cases. This uses powering modulo $l^3$ only. Since
$1+ld\mapsto d-ld^2/2\bmod l^2$ is additive on products,
$U^iV^j\equiv1\bmod l^3$ forces $l\mid i,j$ by the minors.
Writing $g=w^{l^t}$ with $t=v_l(h)$ gives $w\equiv1\bmod l$
by injectivity of Frobenius. At some place $v_l(w-1)\le2$
by the calculation just made. Taking an $l$th power increases
this valuation by one. Thus $e\le4+2v_l(h)$.

\subsection{The ramified prime and the global bound}
Write $b=v_{\mathfrak p}(D)$ with $v_{\mathfrak p}(p)=3$
at the ramified prime. Suppose first $p\ge7$. If $3\mid b$,
the three units $p^{b/3}/\sigma^iD$ have equal residue. Thus
$v_p(s)=-b/3$, giving $v_p(n)\le v_p(\ell)$. Otherwise
$u$ has primitive cube-root residue by tame ramification.
The three differences of conjugates have the same valuation,
so \eqref{eq:cubdiff} gives $g\equiv1\bmod p^{\lfloor b/6\rfloor}$.

To extract powers, reduce the integer ring modulo $p$, obtaining
$\F_p[t]/(t^3)$ with $t=r-d_0$, $d_0=m/3$. On $1+(t)$ take
the logarithm $1+a\mapsto a-a^2/2$. For $U^{p-1}$ it is
$-2t/d_0+t^2/d_0^2$. For $V^{p-1}$ substitute
$\sigma t=t/d_0^2-t^2/d_0^3$. These vectors are independent
since $d_0^2+d_0+1=0$. Thus $g\equiv1\bmod p$ forces $p\mid h$.
For $w\equiv1\bmod\mathfrak p$ the binomial theorem gives
$v_{\mathfrak p}(w^p-1)=3+v_{\mathfrak p}(w-1)$.
Hence $p^{\lfloor b/6\rfloor}\mid h$ by iteration, yielding
$v_p(n)\le v_p(\ell)+1+2v_p(h)$.

At conductor nine take $t=1-r$. Then $v_{\mathfrak p}(t)=1$,
$\sigma t=-2t+t^2$ and $\sigma$ fixes units modulo $t^2$.
If $w-1$ has valuation $j$ prime to three, then
$v_{\mathfrak p}(w-\sigma w)=j+1$ by writing $w-1=t^j w_0$
and using $\sigma t/t\equiv1+t\bmod t^2$.
If $3\nmid b$ then $v_{\mathfrak p}(u-1)=1$ by the same
expansion, so $b\le5$ by \eqref{eq:cubdiff}. Otherwise put
$D=3^{b/3}w$ for a local unit $w$. The traces of $1,t,t^2$
are $3,3,9$. If $9\mid\Tr_K(1/w)$, the linear coefficient
of $1/w$ is a unit, giving $v_{\mathfrak p}(u-1)=2$ and
$b\le2+3+3=8$. Otherwise $v_3(s)=1-b/3$. This proves
$v_3(n)\le2+v_3(\ell)$.

Combining these bounds gives $n\le9\cdot19\cdot67^4\ell h^2
<2^{68}h^2$. Some conjugate of the nontrivial totally positive
unit $g^{1/h}$ exceeds three. Indeed the squared Vandermonde of
three numbers in $[0,3]$ is at most $3^6/16<49$. Since
$g=N/D^3$ and every conjugate of $D$ exceeds one, we have
\[
     3^h<N\le(19n)^3<2^{219}h^6 .
\]
Therefore $h<200$ and $A<L<2^{89}$.

\subsection{Finishing the spectrum}
Take the primitive $Z$ with $A<2^{89}$ and $\gcd G(Z)>A$.
For each divisor $L>A$ of $\gcd G(Z)$ require
\[
   \delta\mid L,A,\quad c^2\mid N=L^3/C,\quad N\ge4c^2,\quad
                4A\ge L,\quad cP(Z)\le L^2.
\]
Write $(L-A)/\delta$ as a sum of three positive divisors
$n/f_i$ of $n=L/\delta$ in decreasing order with repeats.
Take $f_i\ge4$ by Lemma~\ref{lem:ordinary}. The successive counts in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/cubic.py}{\code{checks/cubic.py}} are
\[
\begin{array}{c|rrr}
c& Z & (Z,L)&(Z,L,(f_i))\\\hline
7&33&24&4\\9&20&10&3\\13&17&4&2\\19&14&3&0 .
\end{array}
\]
For odd $L$, Lemma~\ref{lem:coprime} gives
$\chi_i(\nu)=1$ off the Perron orbit and
$d(\nu)/D=\rho(1/D)$ for inverse Frobenius $\rho$.
Apply character orthogonality to $\nu-\one$, of squared norm
at most five. This gives $\Tr_K((\rho Z-Z)^2/Z)\le5L$.
We allow either nonidentity shift.

For even $L$ none of the spectra listed has $f_1=f_3$.
Thus $a_i=\chi_i(\nu)$ is integral since it belongs to $K$
by translation and its character field has degree at most two.
At odd $f_i$ it is one, and at a singleton even $f_i$ it is
even by Lemma~\ref{lem:constant}. Let $k_0$ count self-dual
simples. It is four or six since duality has the same trace on
simples and characters and the Perron orbit is real. Pairing
dual columns gives $d(\nu)^2\equiv D\bmod2$, so $d(\nu)$ is
even by nonramification. Put $Y=Zd(\nu)$. Then
\begin{align*}
 \sqrt{cP(2Z+\varphi Y)}+2\sqrt{cP(Z-\varphi Y)}&\le3L,\\
 \Tr_K Y=L-\sum_i (L/f_i)a_i,\qquad
 \Tr_K(Y^2/Z)&=k_0L-\sum_i(L/f_i)a_i^2
\end{align*}
for direct Frobenius $\varphi$. The last two identities are
orthogonality. For the first, in Lemma~\ref{lem:rotation} let
$A'=l+\eta(2)m$ and $B'=-l/2+\eta(2)m$ vary independently
in the unit disk. Then $|m|\le1$ and
$\widehat{\varphi Y}=\eta(2)^{-1}\widehat Y$.
Maximizing over the two phases proves the inequality, which
also implies $cP(Y)\le L^2$.

Take $|a_i|\le\sqrt{6 f_i}$ and $Y=2(i+jr+l\sigma r)$
with $4c^2(j^2-jl+l^2)\le L^2$. Its trace fixes $i$.
Test the displayed conditions, $Y/Z$ even integral and
$3L_0-1-s\le\Tr_K Y/L\le1$. The odd and even calculations
together leave
\[
 (c,Z,L,(f_i))=(9,r^2,9,(9,9,9)),\qquad
                (13,7+5r,65,(5,5,5)).
\]

\subsection{Recovering the products}\label{sec:cubproducts}
The first spectrum includes the case $E=9$ from the signed
table. The following argument works directly in $R$ for either
spectrum. Choose the conjugate minimizing $Z$ and write $b=(1,r,r^2)$.
For the matrix $W$ of coordinate columns of the five nonunit
Perron dimensions we have
\[
  WW^{\mathsf t}=L\,\big(\Tr_K(Z b_i b_j)\big)^{-1}
                       -\operatorname{diag}(1,0,0).
\]
Indeed the embedding matrix times the full six-column matrix
has three orthogonal rows of squared norms the conjugates of
$L/Z$. Inverting this identity gives the formula. Replacing $W$
by $MW$ gives the following smaller forms.
\[
\begin{array}{c|cc}
c&M&MWW^{\mathsf t}M^{\mathsf t}\\\hline
9&\begin{pmatrix}1&-1&1\\1&-1&2\\0&1&-1\end{pmatrix}
 &\operatorname{diag}(1,1,3)\\[2mm]
13&\begin{pmatrix}1&0&0\\-1&1&-1\\0&0&1\end{pmatrix}
 &\begin{pmatrix}4&1&0\\1&4&0\\0&0&5\end{pmatrix}
\end{array}
\]
Enumerate the three integral rows by their norms and scalar
products. Sort each new row within identical column prefixes
and insist on nonnegative entries below zero prefixes, using
column signs and permutations. Undo $M$ and sign each dimension
positively. Require it to be at least one and to dominate the
other conjugates in modulus. This gives one dimension multiset
at nine and two at thirteen.

Choose each involution $i\mapsto i^*$ on the six indices
preserving dimensions and fixing the unit $0$. The tensor
$T_{ijk}=\tau(X_iX_jX_k)$ is symmetric and invariant under
simultaneous duality. For each $i,j$ solve in integers
\[
  T_{ij0}=\delta_{i,j^*},\qquad
  0\le T_{ijk}\le\min(d_i,d_j,d_k),\qquad
              \sum_k T_{ijk}d_k=d_i d_j.
\]
The bound follows by taking all three dimension inequalities
and multiplying them in pairs. The linear equations leave
two free entries. Match slices on common triples, test
associativity of $N_{ij}^k=T_{ij\,k^*}$ and identify by
dimension-preserving permutations. To decide signs \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/cubic.py}{the script}
first tests equality in the integral basis, then uses a rational
interval of width $10^{-12}$ for $r$.

This gives two tables at nine, distinguished by whether none or
all of the three smallest nonunit simples occur in their own
squares, and one at thirteen. The models are the adjoint $B_2$
example $(2,124)$, the local modules of the $D_{10}$ algebra
at level sixteen $(2,140)$ and extended Haagerup
$\mathcal{EH}_1$ $(7,2274)$. Together with the graded case,
this proves Theorem~\ref{thm:cubic}.

 \section{The quartic field}\label{four:start}
Suppose $k=4$. We prove the following assertion before recovering
any multiplication tables.
\begin{theorem}\label{four:descent}
Every rank-six fusion category with $[\Q(D):\Q]=4$ has a
pseudo-unitary Galois conjugate.
\end{theorem}

Both dimension character fields equal $K$ by Lemma~\ref{lem:fields}
and the rank bound. In each algebra two dimensions remain, so both
are commutative. The three nontrivial characters of $\Gamma$ have
conductors $a\le b\le c$. Put $\Delta=\disc K=abc$. Throughout,
$i=0$ denotes the identity place, and
\[
      x_i=i(1/D),\quad q_i=i(1/E),\quad
      \alpha_i=x_i/q_i .
\]
Maximize $E$ as in Section~\ref{sec:central}. We continue to write
composition of automorphisms by juxtaposition. We will use a single list of
69 possible spectra for two purposes. A comparison with the signed
order proves descent. A second calculation then reconstructs the
basis in the positive model.

\subsection{The two complementary rows}
\begin{lemma}\label{four:mass}
Rational complementary codegrees are at least four in both orders.
We have $s,t\ge1/2$. For a pair of distinct quadratic complementary
codegrees $F,F'$ put
\[
       h=\disc\Q(F),\quad u=1/F+1/F',\quad v=1/F-1/F',
       \quad B=F/F'+F'/F .
\]
Then $F+F'\in h\Z_{\ge2}$, $B\in\Z_{\ge3}$ and the pair
contributes $2v^2$ to $P_R$ or $P_T$ at conductor $h$.
\end{lemma}
\begin{proof}
For rational complementary codegrees Lemma~\ref{lem:ordinary}
gives the lower bound four in both orders, so their reciprocal
mass in either order is at most $1/2$.

For a distinct quadratic pair the two rows are conjugate in
$\Q(F)$ and differ in at least two positions by orthogonality
to the nowhere-zero dimension character. Their squared distance
$F+F'$ gives the divisibility. The ratio $F/F'$ is a totally
positive unit. Direct Fourier transformation and
Lemma~\ref{lem:projection} give
\[
  2h v^2\le\gcd(h,4),\qquad
  v^2=u^2(B-2)/(B+2),\qquad
  h u^2\le\gcd(h,4)/2+2u ,
\]
using $u^2-v^2=4u/(F+F')$. Hence $u\le1/2$ for $h\ge12$.
At five any excess would require $B=3$ (the trace four gives
field discriminant twelve), hence $u=5/(F+F')\le1/2$.
At eight, $B\equiv2\bmod4$ by powers of $3+2\sqrt2$.
An excess gives $F+F'<2(B+2)$, so $F+F'\le2(B-2)$ by
divisibility by eight. Yet $(F+F')^2\ge4(B^2-4)$ by the
bound on $v$. This proves the lemma.
\end{proof}

\subsection{A primitive dimension ratio}
Assume $E<D$. We claim $\alpha=E/D$ generates $K$.
It cannot be rational by integrality. If it generates a quadratic
field $H$, let $j\ne0$ fix $H$. By Lemma~\ref{lem:fields} the
subcategory $\cA$ where $e_X=d_X$ is proper and its dimension
character field $F$ contains $D/j(D)\ne1$, the dimension of
$U_j$. This quotient is inverted by $j$. Since $[F:\Q]\le3$
and $F\subset K$, $F$ is a second quadratic field. Writing
$\delta=1+D/j(D)$ gives
\[
         D=\delta w,\quad E=\delta v,\qquad
         w,v\in H,\qquad \Tr_F(1/\delta)=1.
\]

Each simple of $\cA$ acts by identical matrices in the two orders.
Indeed the ordinary matrix dominates the signed one entrywise,
and their difference pairs to zero between the positive Perron
left and signed dimension right eigenvectors. Hence the regular
idempotent of $\cA$ has the same rank in both, one per action
component by Perron--Frobenius. It selects the two dimension
embeddings fixing $F$ in each quartic factor. If these exhaust
its rank, its unit coefficients give
$\Tr_{K/F} x=\Tr_{K/F} q$ and $s=t$.

Otherwise there are three components of rank two, as each
affords both embeddings of $F$. Thus $\cA$ has the Fibonacci
ring \cite{ostrik2}. Now $D/j(D)=1+n\phi$ with
$n\in\Z_{>0}$ by restriction of $U_j$, and norm one gives
$n=1$. So $\delta=2+\phi=\FPdim\cA$. The signed complement
contains $F$ and thus equals it. Its character selected by
the idempotent has reciprocal codegree
$1/\delta-\Tr_{K/F}q=(1-t)/\delta$. Its value $\beta$ on $V$
is a totally positive integer of $F$, so
$\Tr_F(\beta/\delta)\ge1$ by the unit coefficient in
$\Z[\phi]=\cO_F$. Taking the unit coefficient of $V$ now gives
$1-s=(1-t)\Tr_F(\beta/\delta)\ge1-t$.

In either case $s\le t$. On $H$ we have $v\ge v'$ by maximality
of $E$ and $\alpha\le\alpha'$ by \eqref{eq:min}. Consequently
\[
  \Tr_H\alpha\le
   2\Tr_H(\alpha/v)/\Tr_H(1/v)=2s/t\le2 ,
\]
contrary to its positive integral norm. Thus $\alpha$ is primitive
and $\alpha_0<\alpha_i$ for all $i\ne0$.

\subsection{Bounds on the other three embeddings}
For a pair of places use the quadratic character whose kernel
contains their difference, or either faithful character when
their difference generates a cyclic quartic group. Write
$d_0$ for its conductor, $m=1$ in the quadratic case and
$m=\sqrt2$ otherwise. For any real four-vector $z$, the absolute
difference of the sums on the pair and its complement is
at most $m|\wh z|$. For adjacent pairs on the cycle use the
sum or difference of real and imaginary parts. Quadratic
conductors start at five, even ones at eight. A faithful
conductor is at least fifteen, and if even at least sixteen,
since the character is even of order four.

In a positive model it follows at once that
\[
       x_i\ge(1/2-1/\sqrt5)/4>1/76\quad(i\ne0).
\]
Suppose $E<D$ and let $v$ be the sum of $q$ on the pair.
At odd conductor $t\le2v+m/\sqrt{d_0}$ gives $v>0.026$.
At even conductor the sum of $y$ on the pair is at most
$v+\sqrt{5v}$ by Cauchy--Schwarz, since orthogonality on
$z-\one$ for the indicator class gives
$\sum_i(y_i-q_i)^2/q_i\le5$. Lemmas~\ref{lem:constant}
and~\ref{lem:rotation} at $(l,m)=(2,1)$ give
\[
  1\le t+Q\le m|\wh q+\wh y|+4v+2\sqrt{5v}
     \le1/\sqrt2+4v+2\sqrt{5v}.
\]
Thus $v>1/300$, giving $q_i>1/600$ for $i\ne0$.

Also $x_i>1/1000$ for $i\ne0$. Otherwise
$m|\wh x|\ge s-0.004\ge0.496$ for the pair $\{0,i\}$.
By Lemma~\ref{lem:projection} this requires conductor eight
or faithful conductor sixteen, and $s\le0.504$. At either,
\[
 m^2|\wh q|^2\le1/2-2(0.496)^2<(0.09)^2 .
\]
Both pairs therefore have $q$-mass above $0.2$. With $j,l$ the
other places, $N_K(\alpha)\ge1$ and $\alpha_0<\alpha_i$ give
\[
 x_i\ge q_i\sqrt{q_jq_l/(x_jx_l)}
    >0.1\sqrt{(0.2-1/600)/600}\,/\,0.252>0.001 .
\]

\begin{lemma}\label{four:bound}
For $E<D$ at all dimensions and for $E=D$ through $D=10^{35}$,
\[
                  D\le N_K(D)<10^{41}.
\]
In both branches, at all dimensions, $b<500$.
\end{lemma}
\begin{proof}
All conjugates exceed one by the reciprocal sum. In the positive
case $N_K(D)<76^3D$. Otherwise choose a nonidentity involution $j$
fixing the two signed complementary values of $V$. Such a $j$
exists by \eqref{eq:uv}, since these values lie in $K$ and
form a Galois-stable pair. Then $V-U_j^{-1}V_j$ is supported
on the quartic factor with value $w=\alpha-j(\alpha)\ne0$.
Multiply by $V^i$ to get $\Tr_K(w\alpha^i/E)\in\Z$.
If $P$ is the minimal polynomial of $\alpha$, then
\[
          \sum_g g(w/E)\frac{P(X)}{X-g(\alpha)}
\]
has integral coefficients by synthetic division. Its value at
$\alpha$ shows $wP'(\alpha)/E$ integral. In decreasing order
the four values of $\alpha$ are below $600,600,8,1$, using
$\max q_i\ge1/8$. The norm of $wP'(\alpha)$ is the product of
the six squared differences and two more on disjoint pairs.
Thus $N_K(D)\le N_K(E)<600^{14}8^2<10^{41}$.

For the conductor bound suppose $b\ge500$. Lemma~\ref{lem:index}
gives $\Delta\mid N_K(D)$ and $N_K(E)\ge N_K(D)\ge3\Delta$,
so $x_0,q_0\le(8/(3\Delta))^{1/3}<0.013$. Let $j$ be the
involution in the kernel at $a$ and $i,l$ the other nonidentity places.
By Fourier inversion, using subscripts on transforms for conductors,
\[
 \begin{split}
 x_j-x_0&\le\sqrt{2/b}<0.064,\qquad
 |\wh x_a|\ge s-4x_0-2\sqrt{2/b}>0.320,\\
 x_i-x_0,\ x_l-x_0&\le(|\wh x_a|+2/\sqrt b)/2<0.295,\\
 q_i,\ q_l&\ge t/2-q_0-\sqrt{2/b}>0.173 .
 \end{split}
\]
Thus $a<20$. For $E<D$, take the relative discriminant
over the field of conductor $a$, using the order generated
by $\alpha$. Since
$\alpha_h-\alpha_0\le(x_h-x_0)/q_h$,
\begin{equation}\label{four:relative}
  \sqrt{bc/a}\le|(\alpha_0-\alpha_j)(\alpha_i-\alpha_l)|
   \le \frac{(x_j-x_0)\max(x_i-x_0,x_l-x_0)}
              {q_j\min(q_i,q_l)}<66 ,
\end{equation}
a contradiction. In the positive case
$x_i,x_l\ge(0.5-\sqrt{2/b})/4>0.109$ and $x_j>1/76$.
Hence $D\ge3\Delta x_i x_j x_l>550$. But Fourier inversion
and $|y_0|\le1/D+\sqrt{5/D}$ give
\begin{equation}\label{four:positive}
  \tfrac53\le 2s+Q\le
  12/D+4\sqrt{5/D}+\sum_{\eta\ne1} H_\eta(2,1).
\end{equation}
The term at $a$ is below $0.895$ (check $5,8,12$, then
use $3/\sqrt{13}$) and the others are at most $3/\sqrt b$,
giving a contradiction.
\end{proof}
 \subsection{The finite calculation in degree four}
The calculation in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic.py}{\code{quartic.py}} uses only integers and rational
numbers. We describe it in detail to make the bounds reproducible.
First we enumerate the fields, then the dimensions up to rational
scaling. We use the induction units to determine the scale and
compare the two spectra. Only after this comparison will we search
for the basis of simple classes.

\subsubsection*{Fields}
For a biquadratic field enumerate the two smallest positive
quadratic discriminants $a<b<500$. The third is the discriminant
of $\Q(\sqrt{ab})$. For a cyclic field write the quadratic
subfield as $\Q(\sqrt k)$ with $k>1$ squarefree of discriminant
$a$. Every odd prime of $k$ is one modulo four. For squarefree
$n$ prime to $k$ take $b=c<500$ given by
\[
 c=\begin{cases}
    2an & k\text{ even},\\
    an & kn\text{ odd and } [(k\equiv1\bmod8)\iff(n\equiv1\bmod4)],\\
    4an & \text{otherwise}.
 \end{cases}
\]
Indeed an order-four local character at an odd prime
is tame, has quadratic square and is even exactly at primes one
modulo eight. Extra odd factors are quadratic. The dyadic character
has conductor sixteen if its square is nontrivial, and conductor
one, four or eight otherwise. The product of the odd quartic factors is even exactly when
their primes multiply to one modulo eight. Even parity of the full character
gives the formula. For instance, at $(a,c)=(5,40)$ the quartic
character at five is odd. The factor at two must be the odd
primitive character of conductor eight, $\bigl(\frac{-8}{\cdot}\bigr)$.
The product is even.

Here are two quick tests on these fields. For a character of
conductor $d_0$ put
\[
 B_{d_0}=\sqrt{\gcd(d_0,2)/d_0},\qquad
 C_{d_0}=m\sqrt{\gcd(d_0,4)/d_0}.
\]
For $E<D$, let $u\le v\le w$ be the three lower bounds
on $q_i$ for $i\ne0$ given by
\[
 \max\{1/600,\ (1/2-C_{d_0})/4,\
                (1/2-C_{d_0})/2-(8/(3\Delta))^{1/3}\}.
\]
Any two of the actual $q_i$ with $i\ne0$ sum to at least
$2w_*=\max(2/600,\max_{d_0}(1/2-C_{d_0})/2)$.
Indeed this bound holds on both complementary pairs for the
strongest character, and $q_0$ is least. Thus the product of
any two is at least $u\max(v,2w_*-u)$.
Require the first two inequalities of \eqref{four:relative},
using this product and bounding twice the two numerator factors
by $B_b+B_c$ and $B_a+m_b\max(B_b,B_c)$ respectively,
where $m_b=\sqrt2$ for cyclic fields and one otherwise.

In the positive case start with $D_0=\lfloor(3\Delta)^{1/4}\rfloor$.
Five times increase $D_0$ to at least the floor of $3\Delta$
times the product of the three lower bounds
\[
        \max\{(1/2-m/\sqrt{d_0})/4,\
                         (1/2-m/\sqrt{d_0})/2-1/D_0\}
\]
on $x_i$, using $D=N_K(D)\prod_{i\ne0}x_i$. Test
\eqref{four:positive} and $1/2\le4/D_0+\sum 1/\sqrt{d_0}$,
using $D_0$ for $D$. In $H_\eta(2,1)$ use numerators two at even
conductors and quadratic conductors five modulo eight, $\sqrt5$
at odd faithful conductors with $a\equiv5\bmod8$ since
$\eta(2)=\pm i$, and three otherwise.
Round bounds outwards on the $10^{-6}$ grid.

The union of these tests gives 72 biquadratic and 20 cyclic
triples. For the cyclic ones $a\in\{5,8,13,17\}$, with one
field per triple since only one local factor has order four.
Its coordinates use $1,\sqrt a,Y,Z$, with
\[
 Y^2=r+(rh/a)\sqrt a,\quad Z^2=r-(rh/a)\sqrt a,\quad
 YZ=(rl/a)\sqrt a,\qquad
 \begin{array}{c|rrrr}
 a&5&8&13&17\\\hline
 h&1&2&3&4\\
 l&2&2&2&1\\
 r/n&10&8&26&17
 \end{array}
\]
and positive radicals. A generator $\sigma$ sends $(Y,Z)$ to
$(Z,-Y)$. To verify the field at $n=1$, note that $a=8$
gives the real field of conductor sixteen by the cosine formula.
At $5,13$ the radicand $Y^2/4$ is integral of norm $a$, so
the relative discriminant divides $4(Y^2/4)$, forcing $c\mid4a$
and hence $c=4a$ by parity. At $17$ the radicand $Y^2$ of norm
$17$ is one modulo four, giving odd conductor. Multiplying both
radicals by $\sqrt n$ twists the faithful character by the
corresponding quadratic character.

All integral elements have coordinates in $\tfrac1{16}\Z^4$.
This follows from the trace determinant, giving index $16r/c$
for the span. When this is greater than sixteen, $Y/2,Z/2$
are integral and the enlarged span has index eight. For
biquadratic fields use $1,\sqrt a,\sqrt b,\sqrt c$ and take the
three relative traces. In either basis \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_fields.py}{the script} tests integrality
by the characteristic polynomial. Signs are exact by comparing
squares of the parts fixed and negated by an involution, after
determining the sign of the latter by multiplying by a positive
radical negated by that involution.

\subsubsection*{Positive elements up to scale}
In \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_fields.py}{\code{quartic_fields.py}} let $W$ now be a totally positive
integral $d$-number, with
\[
       1<W_i\le W_0\le P,\qquad W_i\le T\quad (i\ne0).
\]
For $D$ take $P=10^{41}$ and $T=1000$, and for $E$ take
$P=\Tr_K D$, $T=\min(P,600)$. Here a norm, product or trace is computed in the indicated
field, with repetitions if necessary. We want only the ray, represented
by the primitive integral point. To obtain that point remove
the gcd from integral coordinates of any representative after
clearing denominators. Then test the divisors of sixteen as
denominators in decreasing order.

For a real quadratic discriminant $d_0$ enumerate positive
norm-one units $\rho=(u+v\sqrt{d_0})/2$ in the indicated size
range. For $1/L\le\rho\le H$ the trace bound is $H+1$ if
$v\ge0$, $L+1$ otherwise. At $5,8,12,13$ take powers of the
least solutions $(u,v)=(3,1),(6,2),(4,1),(11,3)$ of
$u^2-d_0v^2=4$ with $v>0$. Otherwise $u/|v|$ differs from
$\sqrt{d_0}$ by less than $1/(2v^2)$, so use continued fraction
convergents by Legendre's criterion, allowing also their doubles
since the gcd divides two. Write
\[
 u+2=m z^2,\qquad B=(mz+(v/z)\sqrt{d_0})/2,\qquad B^2=m\rho .
\]
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_fields.py}{The script} checks $m$ squarefree dividing $d_0$ and $z\mid v$
in every use. Thus $B$ is integral of norm $m$. Every positive
integral element with quotient $\rho$ by its conjugate is an
integer multiple of $B$ by the squarefree norm.

In a biquadratic field label the involutions by the subfields
they fix. For $\{i,j,l\}=\{1,2,3\}$ enumerate
\[
            \rho_i=\frac{W_0W_i}{W_jW_l}\in [1/T,PT] .
\]
These are quadratic units by the $d$-number property. The
corresponding $B_i$ have common norm $m$, with $W_0W_i=hB_i$
since $N_K(W)=mh^2$. Require $\rho_i/\rho_j\le T^2$.
Set $A=B_1B_2B_3/m$ and $B=A+B_1+B_2+B_3$. Then
$W_0^2=hA$ and $W_0\Tr_K W=hB$. Test $B^2=A\Tr_K B$
and take the ray of $B$.

\subsubsection*{The relative units in a cyclic field}
Write the embeddings in order $1,\sigma^2,\sigma,\sigma^3$.
The totally positive units $R$ with $\sigma^2R=1/R$ give a
discrete subgroup of the plane via $(\log R,\log\sigma R)$,
since bounded conjugates allow only finitely many algebraic
integers. It is invariant by a quarter turn. Each nonidentity
$R$ generates the field. By the relative discriminant argument
of \eqref{four:relative},
\[
              |(R-1/R)(\sigma R-1/\sigma R)|\ge c/\sqrt a ,
\]
so any nonzero vector has length above $\log(c/\sqrt a)/\sqrt2$.
A shortest vector and its quarter turn generate, by nearest-integer
rounding in those orthogonal coordinates.

For each field \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_fields.py}{the file} supplies $4U$ for a proposed generator
of this square lattice. It checks integrality, positivity,
$U\sigma^2 U=1$, $U>1$ and
\[
       U+1/U=(x+y\sqrt a)/2,\qquad y>0,\qquad x^2 a^3<c^6 .
\]
Thus $|\log\sigma U|\le\log U<3\log(c/\sqrt a)$, so the
sublattice generated by $U,\sigma U$ has index below 36 by
the squared length comparison. If an odd prime $p$ divides that
index, some $U^i(\sigma U)^j$ for a projective point $(i:j)$
over $\mathbb F_p$ is a $p$th power. Test each line at auxiliary
primes $\ell\le1009$ prime to $2\Delta$ with $p\mid \ell^4-1$.
A $p$th power raised to $(\ell^4-1)/p$ must reduce to one, since all
residue degrees divide four. These tests exclude all lines.
At two the kernel is stable by interchange, so would contain
$(1,1)$. If $U\sigma U=V^2$ in the relative group, then
$B=2+U\sigma U+(U\sigma U)^{-1}=(V+1/V)^2$ in the quadratic
field. Both $N(B)$ and $\Tr B+2\sqrt{N(B)}$ must be integer
squares. This fails in every field.

Now enumerate
\[
 R=W_0/W_1=U^i(\sigma U)^j,\qquad
 R_*=\max(\sigma R,1/\sigma R),\qquad
 \rho=W_0 W_1/(W_2 W_3).
\]
Since $1\le R\le P$ and $R_*\le T$, inversion in the
orthogonal logarithm basis gives
$\max(|i|,|j|)\le\log(PT)/\log U$. Use the integer lower
bound $\lfloor U+1/U\rfloor-1$ on $U$.
Take $\rho\in[1/T,PT]$ as in the biquadratic case and require
$T^{-2}\le \rho R_*/R\le T^2$. The associated quadratic $B$
gives $A=B(2+R+1/R)$ proportional over $\Q$ to $(W_0+W_1)^2$.
Thus $N(A)$ in the quadratic field is square. Take the ray of
\[
                  B(1+R)\big(A'+\sqrt{N(A)}\big),
\]
proportional to $W_0$ by multiplying out.

Size tests may enlarge the lists. Bound $\rho\ge1$ by half
its trace and the full trace, and invert for $\rho<1$.
For $R,R_*$ use $\lfloor R+1/R\rfloor\pm1$ and its analogue.
To discard oversized power products before multiplication use
$\lfloor\log_2(A+1/A)\rfloor$ for the absolute binary logarithm
of a positive factor $A$. The error is at most one per factor
and the floors use integer bit lengths.

\subsubsection*{The scale}
For a primitive ray $W$ put $n=N_K(W)$, $s_0=\Tr_K(1/W)$.
In \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_spectra.py}{\code{quartic_spectra.py}} set $D=hW$, so
\[
 s_0<h\le 2s_0,\quad 3\Delta\le nh^4\le10^{41},\quad
 \Delta\mid nh^4 .
\]
Require $W_0$ strictly largest and the projection bound of
Lemma~\ref{lem:projection} on the dimension orbit.
For a nonidentity involution $j$ fixing both complementary
codegrees, $U_{gj}-U_g$ is supported on that orbit. Thus $h$
divides every number
\[
 \Tr_K\left((gj(1/W)-g(1/W))
                  \prod_{i\ne0}(W/i(W))^{e_i}\right),
               \qquad 0\le e_i\le3 .
\]
Use both cosets of $j$, rejecting any nonintegral trace. Their
gcd is nonzero by the positive squared length of $U_j-1$.
Test divisors in the stated interval directly or by complementary
divisors. A rational complement requires this for every $j$.

With rational complementary codegrees enumerate $4\le f\le g$
by $1/f+1/g=1-s$, starting with $f\le2/(1-s)$.
For an irrational pair use the quadratic field fixed by $j$,
enumerating $F/F'>1$ through $\Tr_K D$ since $1<F',F\le D$.
The multiple of its quadratic $B$ is determined by the sum
of reciprocals. Test Lemma~\ref{four:mass}, $F+F'\le2\Tr_K D$,
the full ordinary projection bound, and
$N_K(D)FF'/(\Delta\disc\Q(F))$ an integer square by the order
discriminant. In both cases require $\tau(U_iU_l)\in\Z_{\ge1}$
for $i,l\ne0$ using \eqref{eq:uv}. The complementary contribution
is $1-s$, multiplied by $B-1$ in the notation of
Lemma~\ref{four:mass} when both indices move the codegrees.

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
&Fields&Rays&Scaled $D$&Rational pairs&Mixed pairs\\
\midrule
Biquadratic&72&30716&164&31&15\\
Cyclic&20&17975&30&18&5\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Conclusion of the proof of Theorem~\ref{four:descent}]
For all 69 spectra suppose $E<D$. Use the rays above, including
those with repeated conjugates, now $E=hW$, with
\[
     s_0<h\le 2s_0,\qquad E_0=\max E_i<D,\qquad
     \Tr_K E\le 4\Tr_K D,\qquad N_K(D)\mid N_K(E).
\]
Require $\alpha=E/D$ integral with strict minimum at zero.
There are 470 pairs of proposed dimensions counted with spectra.
The bounds $d_0|\wh q|^2\le\gcd(d_0,4)$ and
$d_0(2P_R+|\wh q|^2)\le4$ from Lemma~\ref{lem:projection}
at each conductor $d_0$ leave eight. Requiring also $i(E)<600$
at each $i\ne0$, as proved above, leaves two, both at
$(a,b,c)=(8,12,24)$ with ordinary pair $(4,4)$.
In the basis $1,\sqrt8,\sqrt{12},\sqrt{24}$ the reciprocals are
\[
 480x=(60,-15,2,-5),\qquad
 480q=(60,-12,-16,6)\quad\text{or}\quad (60,-21,-10,7).
\]
At conductor $24$ the transform retains four times the last
term, so $\sqrt{24}\,\wh x=-1$ and $\sqrt{24}\,\wh q$ is
$6/5$ or $7/5$. Since the rational pair contributes zero,
$24P_R=1$, contradicting the joint bound
$\sqrt{24}\,|\wh q|+24P_R\le2$ in the same lemma.
\end{proof}
 \section{Recovery of the quartic rings}\label{four:products}
\begin{theorem}\label{four:list}
For $[\Q(D):\Q]=4$ the only possible rings are
\[
   (2,127),\ (4,22),\ (4,91),\ (4,322),\
   (4,629),\ (8,1660),\ (16,\text{--}) .
\]
\end{theorem}

We work in the positive conjugate given by Theorem~\ref{four:descent}.
The proof has two parts. We recover the products for $D\le10^{35}$
and then exclude all larger dimensions by comparing the first
three rotations.

\subsection{Reconstruction from the spectrum}
Keep the ordinary spectra satisfying $d_0 P_R\le1$ at all
conductors $d_0$. The rational algebra is $K\times B$ with
$B$ of dimension two. For complementary codegrees $f,g$ the
number
\[
              N_K(D)fg/(\Delta\,|\disc B|)
\]
must be an integer square, using $\disc B=1$ in the split case.
Distinct conjugate codegrees determine $B$. For rational $f,g$
try the split case and, when $f=g$, also all quadratic fields
of fundamental discriminant $h$ with
$|h|\mid2f$ and $|h|\le f$. Indeed the squared distance of the
two rows is $2f$ and at least two entries differ. For $h<0$
there is just one dual pair of simples by the trace of duality.
Only those two entries differ, so $f/|h|$ is an integer square.

\paragraph{An integral lattice.}
The file \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_lattice.py}{\code{quartic_lattice.py}} uses the maximal order $\cO$
of $K\times B$ and the positive form
$(u,v)=\tau(uv^*)$ of \eqref{eq:tau}. For $K$ take all integral
residue classes modulo the radical span on the denominator-sixteen
grid, checking their count by the trace determinant. For quadratic
$B$ take the standard basis $1,(e+\sqrt h)/2$ with $e=h\bmod 2$.
The common units $U_i$ are explicit by \eqref{eq:uv}. Closing
their span under multiplication by the generators gives the
sublattice $A=\Z[U_i:i\in\Gamma]$ by row Hermite form.
Require integral pairings in $A$. Every possible based order
lies between $A$ and
\[
       \{v\in\cO:(v,A)\subset\Z\}.
\]
For a basis $v_i$, to impose $(v,u)\in\Z$ clear its denominator
$m$, prefix $v_i$ by $m(v_i,u)\bmod m$, and add $(m,0,\ldots,0)$.
The Hermite rows of leading coordinate zero give the new basis.
Impose $\tau(v)=0$ exactly in the same way, omitting the added row.

In this rank-five lattice enumerate every unit vector. Reduce a
basis by integral transvections and interchanges and recheck its
Gram matrix. With Gram--Schmidt coefficients $\mu_{ji}$ and
squared lengths $h_i$, assign integer coordinates from last to
first, requiring
\[
      h_i\left(x_i+\sum_{j>i}\mu_{ji}x_j\right)^2
               \le\text{remaining squared length}.
\]
An integer square root rounded out by one suffices before the
exact test. Keep vectors with Perron value at least one. Take
all orthonormal five-element subsets stable under duality.
Adjoin the unit and test that every coefficient $(XY,Z)$ is a
nonnegative integer.

\paragraph{The second indicators.}
Fix $\nu_2(\one)=1$, try both signs on each other self-dual
simple, and take zero on non-self-dual simples.
Require \eqref{eq:constant}, $Q\le1$ and, if $Q=1$, that the
sum of $z_\chi=\chi(\nu)/f_\chi$ on each complementary orbit
vanish. Indeed $R_2$ then fixes the normalized sum over the
dimension orbit.

For a real quadratic pair put $b_\pm=1/f_\pm$ and
$w_\pm=l b_\pm+m z_\pm$. The $z_\pm$ lie in $K$ by symmetry
and \eqref{eq:insert} at the twist-one insertion. If the two differ
their field is therefore contained in $K$. For a quadratic
character field contained in $K$, at its mode one can strengthen Lemma~\ref{lem:rotation} to
\begin{equation}\label{four:extra}
       |l\wh x+m\wh y|^2+2|w_+-w_-|^2\le H_\eta(l,m)^2 .
\end{equation}
Indeed the projection of the same column on the two extra labels
has entries $\pm(w_+-w_-)$. The difference of those labels
has inverse diagonal type by \eqref{eq:galois}. When the two
codegrees coincide and their field of character values is outside
$K$, require $z_+=z_-$ by the same reasoning.
Use the bounds for $(l,m)=(0,1),(1,\pm1),(2,\pm1),(4,\pm1)$.
For odd faithful conductors, $\eta(2)=\pm i$ when $a=5,13$
and $\eta(2)=-1$ at conductor seventeen, since two has order
eight modulo seventeen.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
&Algebras&Bases&Integral tables&After indicators\\
\midrule
Biquadratic&31&114&71&4\\
Cyclic&20&20&16&4\\
\bottomrule
\end{tabular}
\end{center}
Only at this point compare tensors with \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/catalogues/rank6.json}{\code{rings.json}},
taking the lexicographic minimum over the $5!$ permutations
fixing the unit. In the radical coordinates of the preceding
section the results are as follows.
\begin{center}
\begin{tabular}{@{}clrl@{}}
\toprule
$(a,b,c)$&$16D$&$\mu$&Ring\\
\midrule
$(5,15,15)$ & $(1440,600,300,180)$&4&$(4,629)$\\
$(5,20,20)$ & $(480,160,128,96)$&4&$(4,22)$\\
$(8,16,16)$ & $(512,128,192,64)$&4&$(4,91)$\\
             & $(1536,512,640,256)$&14&excluded below\\
$(8,12,24)$ & $(384,96,64,32)$&4&$(4,322)$\\
             & $(2304,768,640,448)$&8,16&$(8,1660),(16,\text{--})$\\
$(5,12,60)$ & $(240,48,40,8)$&2&$(2,127)$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Why the table of multiplicity fourteen fails.}
Write $t=2\cos(\pi/8)$, so $t^4=4t^2-2$ and
$D=-32-16t+64t^2+32t^3$. The power basis is integral
by its discriminant $8\cdot16^2$. In this table an invertible
$g$ of order two fixes a self-dual simple $Y$ of dimension
$a=t^2+2t$, with $[Y^3:\one]=2$. The complementary codegrees
are both four and $N_K(D)=2^{17}$. By Lemma~\ref{lem:coprime},
subtracting the coefficient of $Y$ in $\one$ gives
\[
 \nu_3(Y)=\Tr_K\big((\sigma x-x)a\big)=2,\qquad
        \sigma(t)=3t-t^3 .
\]
Here $\sigma$ is inverse Frobenius at three. The third rotation
on $\Hom(\one,Y^3)$ is therefore the identity.

The fixed point $Y$ trivializes the associator of $\langle g\rangle$
by its rank-one module action. Choose an associative multiplication
$g^2\to\one$ with inverse $\iota$ and normalize $l:gY\to Y$ and
$r:Yg\to Y$ separately by scalar square roots to give actions of
$A=\one+g$. They cannot commute. Otherwise $Y$ would be an
$A$-bimodule of dimension $a/2$ in the dual category
\cite[Exercise~7.16.9(i)]{EGNO}, impossible by the integral
basis. Thus their two composites on $gYg$ differ by a nontrivial
scalar.

On adjacent factors of $Y^3$ apply
$(r\otimes l)(1_Y\otimes\iota\otimes1_Y)$. The two choices
of adjacent pair induce invertible operators on the invariant
space. Their products in opposite orders differ by that same
nontrivial scalar, since only the middle actions change order.
But cyclic rotation conjugates one operator to the other by
naturality on the two-factor block. This contradicts its being
the identity.
 \subsection{The large positive case}
Assume $D>10^{35}$. In particular $x_0<10^{-35}$ and
$|y_0|\le\sqrt{6/D}$. All estimates below allow $10^{-14}$
for the terms involving $x_0,y_0$. We now narrow the list of
complements to four possibilities. A single third-moment
inequality will apply to all four.

\paragraph{Bounding the two remaining codegrees.}
For $0\le l\le30$, $|m|\le1$ we have
\begin{equation}\label{four:sum}
       ls+mQ\le\sum_{\eta\ne1} H_\eta(l,m)+10^{-14}.
\end{equation}
Indeed invert the Fourier transform at zero and use
Lemma~\ref{lem:rotation}. At the quadratic mode of a real pair
one can replace $H_\eta$ by
$\sqrt{H_\eta^2-2(w_+-w_-)^2}$ by \eqref{four:extra}.
At $(2,1)$ use $2s+Q\ge5/3$ as in \eqref{four:positive}.
Of the 92 triples just nine remain, namely
\[
 \begin{array}{ccc}
 (5,15,15)&(5,8,40)&(5,20,20)\\
 (8,16,16)&(8,12,24)&(5,12,60)\\
 (5,13,65)&(17,17,17)&(5,17,85).
 \end{array}
\]
At $(3,1),(4,1)$ the bounds are below $2.752,3.472$,
respectively. Thus $s<0.751$ by $Q\ge2s-1$.
For two rational codegrees $f\le g$ this gives $f\le8$.
If $g\ge100$ then $f=4$, $0.74\le s<0.75$,
$L\ge0.74^2+1/4$ and \eqref{eq:jensen} gives
$Q\ge1-1.04+2(0.25)^2/(1-0.74^2-1/4)>0.577$,
contrary to $3s+Q<2.752$.

For a mixed pair $F_+>F_-$ suppose $F_+\ge100$.
At $(4,1)$ the unit coefficient gives
$5=4s+Q+2w_+-(w_+-w_-)$. Use $|z_+|\le\sqrt{6/F_+}$
and $\sqrt{H^2-2u^2}+|u|\le\sqrt{3/2}\,H$ in
\eqref{four:sum}. Since each $H_\eta(4,1)\le\sqrt2$, we obtain
\[
       5\le3.472+(\sqrt{3/2}-1)\sqrt2+8/100+2\sqrt{6/100},
\]
impossible.

\paragraph{The short finite comparison.}
Here and in the last two estimates the arithmetic is in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic.py}{\code{quartic.py}}, function \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic.py\#L159}{\code{large}}. Round upper square
roots upwards to the next multiple of $10^{-9}$. In the range
just proved require $1/2\le s\le0.751$,
Lemma~\ref{lem:constant} and \eqref{four:sum} at
\[
 (1,0),(1,-1),(2,-1),\quad
   (l,1)\text{ for }l=0,1,2,5/2,3,7/2,4,5,6,8,10,15,30 .
\]

For an orbit of $k=1,2$ rows of common rational codegree $f$
put $t_f=f\sum z_\chi$ on that orbit, distinguishing the two
singletons when necessary. By Lemma~\ref{lem:coprime}, $t_f=k$
at odd $f$. At even $f$ it is even since the sum of rows is
an integral vector of squared length $kf$, whose dot product
with the indicator vector agrees modulo two by duality.
Moreover
\[
                    8t_f^2+(kf-4t_f)^2\le 2kf^2 .
\]
Indeed $R_2$ sends the orbit sum to $t_f/f$ on each of
the four vacuum translates, with the two remaining induction
entries summing to $k-4t_f/f$. Use $Q=1-\sum t_f/f$ over the
orbits. For a common codegree $4,5,6,7,8$ the possible quadratic
discriminants by the preceding row test are respectively
$\{-4\},\{5\},\varnothing,\{-7\},\{8,-8\}$.
Test even valuations of $\Delta f g|\disc B|$ away from
possible total ramification, by the regular discriminant and the
$d$-number property of $D$. Indeed $v_p(N_K(D))$ is divisible
by four divided by the ramification index. For a cyclic field
allow exceptions at primes dividing $a$. For a biquadratic
field allow two if all quadratic conductors are even.

For a mixed pair use the quadratic enumeration with ratio bound
100 and integer multiples with trace $T<200$, imposing
Lemma~\ref{four:mass} and $2h v^2\le1$. Write
$\chi_\pm(\nu)=(A\pm B\sqrt h)/2$. Enumerate integers $A,B$
of the correct parity with $A^2,hB^2\le6T$ by Cauchy--Schwarz
on the sum and difference vectors of squared length $T$.
Use \eqref{four:extra} in \eqref{four:sum}.

Every mixed result has $T=15$, norm $45$ and $Q=1/3$.
But Lemma~\ref{lem:coprime} at two permutes the two reciprocals,
giving $Q=s=2/3$. Among rational codegrees there are two split
cases to discard immediately. At two sixes we get only the first
six conductor triples above. Three is inert in their first
quadratic field. Thus no completion of $K$ there is totally
ramified. At two split fives we get only the first two triples,
with a single prime of $K$ over five in each (two is nonsquare
modulo five). By Lemma~\ref{lem:localfactor} the two rational
rows require distinct totally ramified partners at three or
five, respectively. They cannot pair with each other, since
$2/6$ or $2/5$ would be the nonintegral mass of that block. Here total ramification in the local conclusion
requires residue field $\mathbb F_p$, as in
Lemma~\ref{lem:localfactor}.

All remaining cases have $K=\Q(\zeta_{15})^+$ and
$U=s$ by the coprime formula preceding Lemma~\ref{lem:third}.
The entries $t_f$ below are listed by orbit.
\[
\begin{array}{cclcc}
\toprule
 (f,g)&B&t_f&s&Q\\
\midrule
 (4,5)&\Q^2&0,1&11/20&4/5\\
 (4,16)&\Q^2&0,6&11/16&5/8\\
 (4,20)&\Q^2&0,8&7/10&3/5\\
 (5,5)&\Q(\sqrt5)&2&3/5&3/5\\
\bottomrule
\end{array}
\]

\paragraph{One estimate at conductor fifteen.}
Index by powers of inverse Frobenius at two. For real
four-vectors $X,Y$ write
$\wh X_j=\sum_{k=0}^3 i^{jk}X_k$ with $i=\sqrt{-1}$.
For $h\ge0$ put
\[
 \begin{aligned}
 B_2&=\max_{u,v,r}|ur\wh X_2-vr\wh Y_2-uh|/\sqrt5,\\
 B_1&=\max\left\{\max_{u,v}|u\wh X_1+i v\wh Y_1|/\sqrt{15},
                                  \ h/\sqrt5\right\},
 \end{aligned}
\]
where $(u,v)=(1,1),(-1/2,1),(0,-1)$ and $r=1,-1/3,0$.
Then
\begin{equation}\label{four:support}
 X\cdot x+Y\cdot y+hW\ge
        \big(s\sum X_j+Q\sum Y_j+hU-B_2-2B_1\big)/4 .
\end{equation}
Indeed apply Lemma~\ref{lem:third} to the three nonconstant
Fourier terms, relaxing $3h/(2\sqrt{15})$ to $h/\sqrt5$.
The quadratic character takes value $-1$ at
two and three. The mode paired with $\wh X_1$ in Fourier
inversion has value $i$ at two.

Take $X=(29/20,0,0,0)$, $Y=(47/50,0,0,0)$ and $h=1$.
The scalar contribution is smallest at $s=Q=3/5$, giving
$W>0.15401$ in all cases. Set $\epsilon=10^{-6}$,
$v=W-\epsilon$. All codegrees off $d$ are below 100.
Lemma~\ref{lem:third-gap} gives, for each simple,
\[
                 d_X\le20/\epsilon \quad\text{or}\quad
                 d_X^2\ge vD.
\]
The first set forms a proper fusion subcategory since
$(20/\epsilon)^2<\sqrt{vD}$ and $D>10^{35}$.

In the split cases there is no nontrivial proper subcategory.
Indeed for an integral one the regular idempotent would give
$1/\FPdim\cA\ge s>1/2$ by evaluation at the four dimension
rows. A Fibonacci simple is impossible by the rational row.
If $\cA$ is nonintegral, its Perron entries generate a
nontrivial subfield of $K$ of degree at most its rank and
corank by Lemma~\ref{lem:fields}. Thus the degree is two
and the rank at most four. In the weakly integral case the
lists \cite{RankThreeSeries,rankfour} leave only Ising and Tambara--Yamagami on $C_3$,
both with a nonunit line. In the irrational case
Lemma~\ref{lem:module} and the rank-two classification force a
nonunit line or a Fibonacci simple. Thus each nonunit dimension
is at least $\sqrt{vD}$. The four-row has exactly three signs
outside the unit. Orthogonality to $d$ forces one dimension
at least $2\sqrt{vD}-1$, whence $1\ge8v-4/\sqrt D$, impossible.

\paragraph{The real quadratic pair.}
The two five-rows have indicator evaluation one. All simples
are self-dual, hence
\[
      \sum_j y_j^2/x_j=6-2/5=28/5 .
\]
The faithful mode gives
$x_1,x_3\ge(0.6-\sqrt{2/15})/2-x_0>0.117$ and
$y_2\le y_0+1/\sqrt{15}$. Thus
$\wh y_2=2(y_0+y_2)-0.6<-0.083$.
The quadratic bound $|4\wh x_2+\wh y_2|\le3/\sqrt5$
gives $x_2>0.14$. By Parseval
\[
   \sum_j y_j^2\le(0.36+1/5+2/15)/4,\qquad
   \sum_{j>0}y_j^2/x_j<1.49 .
\]
Consequently $|d(\nu)|^2/D>4.11$. The five nonunit signs agree,
since otherwise the normalized absolute sum is at most
$2+1/\sqrt D$ by Cauchy--Schwarz. Likewise every nonunit
dimension exceeds $0.02\sqrt D$. Thus each of their squares
is at least $vD$, and $0.154\le v\le0.2$.

The sum of the square roots of five numbers summing to one
and bounded below by $v$ is smallest with four equal to $v$.
Apply this to the nonunit squared dimensions divided by $D-1$.
It gives
\[
 \frac{y_0^2}{x_0}
 \ge(1-x_0)\big(1+12v+8\sqrt{v(1-4v)}\big)-6/\sqrt D
 \ge 4.0999+\tfrac92 W .
\]
For the last step the concave expression in parentheses exceeds
or equals $4.1+9v/2$ at both endpoints.
Now take $(c_1,c_2,c_3)=(8/5,13/20,4/5)$ and use
\eqref{four:support} with
\[
 X=(10,-c_1^2,-c_2^2,-c_3^2),\qquad
 Y=(7,2c_1,2c_2,2c_3),\qquad h=9/2 .
\]
Since $y_j^2/x_j\ge2c_j y_j-c_j^2 x_j$, we get
$\sum_{j>0}y_j^2/x_j+9W/2>1.503$. Adding the two bounds
contradicts $28/5$. This proves Theorem~\ref{four:list}.
 \section{Excluding the quintic field}\label{sec:quintic}
\begin{theorem}\label{thm:quintic}
A fusion category of rank six cannot have $[\Q(D):\Q]=5$.
\end{theorem}
\begin{proof}
Both dimension characters generate $K$ by the rank bound.
The ordinary rational algebra must be $K\times\Q$. Write $f$
for the rational codegree, $h$ for the index of the projection
to $K$ and $c$ for the conductor of $K$. Each nontrivial
character has this same odd conductor. The integral kernel of
the projection is generated by the rational character vector,
which has first entry one. Hence
\[
   N=N_K(D)=fc^4h^2,\qquad s=1-1/f\ge3/4,\qquad f\mid D.
\]
Use Lemmas~\ref{lem:index} and~\ref{lem:ordinary}. For the last
assertion use $Ds=\sum_g D/g(D)$, an algebraic integer.

\smallskip
\noindent\emph{A product estimate.}
Write $x_1=1/D$ for the least conjugate, and $x_i$ for the others.
Lemma~\ref{lem:projection} gives $|\widehat x|\le1/\sqrt c$
even before descent. Fourier inversion gives
\[
 x_1\ge (s-4/\sqrt c)/5,\qquad
 x_1+x_i\ge\tfrac25(s-\sqrt{5/c})\quad(i>1)
\]
since $\sum_{j=1}^4|1+\zeta_5^j|=2\sqrt5$. If $x_1\ge b>0$
and all pair sums are at least $m\ge2b$, then
\begin{equation}\label{eq:fiveproduct}
 N^{-1}\ \ge\ (s-3m)\min\{b(m-b)^3,(m/2)^4\}.
\end{equation}
Indeed if $x_1\le m/2$, the last four entries have lower bound
$m-x_1$, so their product is least with three at that bound.
The fourth is then $s-3m+2x_1$. The minimum of
$x_1(m-x_1)^3$ occurs at an endpoint. If $x_1\ge m/2$ apply
the same argument to all five entries with lower bound $m/2$.

For $c\ge31$ take $b=.006$, $m=.139$. Then $N<220000$,
contrary to $N\ge4\cdot31^4$. This leaves $c=11,25$ by the
unit groups of prime powers. Two is inert in both fields.

\smallskip
\noindent\emph{The prime two.}
Suppose $D=2^a W$ with $a>0$ and $W$ a dyadic unit. Write
$j=v_2(f)\le a$, so $2v_2(h)=5a-j>0$. The projected order
in $\F_{32}$ has proper image by Nakayama's lemma, thus
image $\F_2$ and $v_2(h)\ge4$. The units $D/g(D)$ belong
to this order by Lemma~\ref{lem:columns}. Hence $W$ has
invariant residue one. Taking traces, $\Tr_K(1/W)=2^as$ is
odd, forcing $j=a$, so $v_2(h)=2a$ and $4\mid f$.
But $v=f/D$ is one modulo two and its norm is a local unit
square by the norm formula, whereas
\[
       N_K(v)\equiv 1+\Tr_K(v-1)=f-5\equiv3\pmod4 .
\]
Thus $N$ is odd, $f\ge5$ and $s\ge4/5$. Lemma~\ref{lem:prime}
gives a positive conjugate.

\smallskip
\noindent\emph{The last two conductors.}
In the positive center Lemma~\ref{lem:coprime} gives
$\rho(x_1)=d(\nu)/D$ for inverse Frobenius $\rho\ne1$ at two.
Consequently $m\le x_1+\rho(x_1)<2/D+\sqrt{5/D}$ for the
pair bounds below. This gives $D<1/b$. Substitution in
\eqref{eq:fiveproduct} gives the last column.
\[
\begin{array}{c|cccc}
 c & s\text{ at least}&m&1/b&N\text{ less than}\\\hline
25&4/5&.14&300&310000\\
11&4/5&.05&2100&27000000\\
11&10/11&.093&640&1400000
\end{array}
\]
The first row contradicts $N\ge5\cdot25^4$. At eleven the
invariant ideal of $D$ gives $N=H^5 11^j$ with $0\le j<5$
and $f\mid H$. If $11\nmid H$ then $j=4$ and $N\ge5^5 11^4$,
contrary to the second row. As $33^5>27000000$ and $H$ is odd,
we get $H=f=11$. Now the last row gives $N=11^5$.

Thus $v=11/D$ is an integral unit. Write $v=-\sum_i t_i b_i$
in the basis $b_i=\zeta_{11}^i+\zeta_{11}^{-i}$, $1\le i\le5$.
Indeed $\Tr_K b_i=-1$, $\Tr_K(b_i b_j)=11\delta_{ij}-2$
and the Gram determinant is $11^4$. Therefore $\sum t_i=10$
and by Parseval
\[
 11\sum t_i^2-200=\Tr_K(v^2)\le(100+44)/5.
\]
Integrality gives $\sum t_i^2\le20$, forcing every $t_i=2$.
This contradicts the degree.
\end{proof}
 \section{A single orbit of length six}\label{sec:sextic}
\begin{theorem}\label{thm:sextic}
In degree six every category has a positive conjugate.
The rings are $\cP_{11}$ and $\Fib\boxtimes\cP_5$, respectively
$(1,34)$ and $(1,38)$. Each is preserved by categorical
Morita equivalence.
\end{theorem}

Here the two dimension characters identify the rational algebras
with $K$. All simples are self-dual, and
$\Gamma$ is cyclic of order six. Use $x,q,y$ as in
Section~\ref{sec:rotation} for the sphericalization, with $E$
maximized. We have
\[
   \Tr_K x=\Tr_K q=\Tr_K y=1,\quad x\le q,\quad
   |y|\le q+\sqrt{5q},\qquad
   N_K(D)=\Delta h^2,\quad N_K(E)=\Delta H^2 .
\]
The first two traces follow from the orders and the third from
\eqref{eq:insert}, or Lemma~\ref{lem:constant}. The size estimate
uses Cauchy--Schwarz on the five nonunit indicator entries.
Here $\Delta=\disc K$, $h,H$ are the indices of $R,T$ in
$\cO_K$, and $h\mid H$ since $D\mid E$. The strategy is to
bound $H$ unless $q<10^{-6}$, where comparing the two orders
directly gives a contradiction.

\subsection{Three simultaneous estimates}
Let $a,b,c$ denote the conductors of the quadratic, cubic and
faithful characters. Then
\[
       c=\lcm(a,b),\qquad \Delta=ab^2c^2
\]
since characters of coprime orders cannot cancel on a local
subgroup. The quadratic discriminant $a$ is a product of
distinct primes $1\bmod4$, possibly times eight. Indeed the
quadratic subfield $F=\Q(\sqrt m)$ acts by self-adjoint
operators on $R_\Q$, of dimension three over $F$. The rational
pairing is the trace of a symmetric $F$-form $B$ defined by
$\Tr_F(zB(u,v))=\langle zu,v\rangle$. Diagonalize over $F$.
Modulo rational squares the rational discriminant is
$m^3N_F(\det B)$, and it equals one. Thus $m$ is a norm.
Dividing by $N_F(\sqrt m)$ shows $-1$ is a norm, so $m$
is a sum of two rational squares. No prime $3\bmod4$ divides
the squarefree part. Similarly the cubic conductor $b$ is
a product of distinct primes $1\bmod3$, possibly times nine,
by the unit groups of prime powers.

For a nontrivial character $\eta$ of conductor $d$ write
$X=\widehat x$, $Q'=\widehat q$, $Y=\widehat y$. Define
\[
  \Phi(u,v,w)=\max_{0\le t\le1}\{ut+vt^2+w(1-t^2)\}.
\]
For $u\ge0$ it is $u+v$ if $u\ge2(w-v)$, and otherwise
$w+u^2/(4(w-v))$.

\begin{lilemma}[Dyadic projection, {\cite[Corollary~6.21]{LI}}]\label{li:dyadic}
In the sphericalization of Section~\ref{sec:rotation},
even $d$ gives $\sqrt d\,(|Q'|+|Y|)+dP_R\le2$.
For odd $d$ some $h\in[dP_R,1]$ satisfies, for all $B,C\in\C$,
\[
 \sqrt d\,|BQ'+CY|
 \le h|B+\eta(2)C|+(1-h)\max\{|B-\eta(2)C|,|C|\}.
\]
\end{lilemma}

\begin{lemma}\label{lem:sixjoint}
For arbitrary complex $A,B,C$ we have
$\sqrt d\,|AX+BQ'+CY|\le J_\eta(A,B,C)$, where
\[
 J_\eta=
 \begin{cases}
 \Phi\big(|A|,|B+\eta(2)C|,\max\{|B-\eta(2)C|,|C|\}\big),
       & d\text{ odd},\\
 \Phi\big(\sqrt2|A|,0,2\max\{|B|,|C|\}\big),&d\text{ even}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
The Perron orbit exhausts the ordinary rows, so $P_R=|X|^2$.
Apply Lemma~\ref{li:dyadic} and the triangle inequality with
$t=\sqrt h$ for odd $d$, or $t=\sqrt{d/2}\,|X|$ for even $d$.
In both cases $t\in[0,1]$.
\end{proof}

\subsection{The six pairs of conductors}
Set $d_0=\gcd(a,2)$. By Lemma~\ref{lem:projection} each
conjugate of $x$ is at least
\[
     m=(1-\sqrt{d_0/a}-2/\sqrt b-2\sqrt{d_0/c})/6 .
\]
If $m>0$, then $\Delta m^5(1-5m)\le1$ by moving all excess
over $m$ to one entry. For $a\ge578$ we have
$a/d_0,c/d_0\ge289$, giving $m>9/850$, and
$\Delta\ge49\cdot578^3$ contradicts this inequality. For
$b\ge121$ use $d_0/a\le1/4$, $c/d_0\ge b$ to obtain $m\ge1/44$
and $\Delta\ge5\cdot121^4$, again impossible. Within this
rectangle the same test leaves 41 pairs.

Here are the details of the remaining small calculation,
implemented in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/sextic_bounds.py}{\code{checks/sextic_bounds.py}}. For any lower
bound $q\ge w$ estimate the product of the conjugates by their
partial sums. Put
\[
  (A,B,C)=\big(d_0/\sqrt a,1/\sqrt b,d_0/\sqrt c\big),\qquad
  \begin{aligned}
  L_1&=A+2B+2C,\\
  L_2&=\max\{2B+2\sqrt3C,2(A+B+C),4B\},\\
  L_3&=\max\{3A,A+4C,A+2\sqrt3 B+2C\}.
  \end{aligned}
\]
Set $L_{6-j}=L_j$ and $L_6=0$. By Fourier inversion the
sum of any $j$ conjugates of $q$ is at least $(j-L_j)/6$.
Indeed $A,B,C$ bound the three modes by
Lemma~\ref{lem:projection}. For pairs take the three distances
in the cycle. Triples are alternating, consecutive, or contain
an opposite pair. Define
\[
      r_0=0,\qquad r_j=\max\{r_{j-1}+w,(j-L_j)/6\}.
\]
Then $r_6=1$ is necessary and
\begin{equation}\label{eq:sixpartial}
          \Delta H^2\prod_{j=1}^6(r_j-r_{j-1})\le1 .
\end{equation}
Indeed the $r_j$ bound the increasing partial sums below.
Sorting their increments can only lower these partial sums.
Thus the increments majorize the conjugates, proving the
product inequality by concavity of the logarithm.

If $N_K(D)$ is odd, we already have a positive conjugate by
Lemma~\ref{lem:prime}, with $q=x$, $H=h$ and $a$ odd.
Use $w\ge\max(0,m)$. For $b\le19$ two is inert in the
cubic field. By Lemma~\ref{lem:coprime} with inverse Frobenius
$\rho$, pair inversion gives
\[
   2q+\sqrt{5q}\ \ge\ q+\rho(q)\ \ge\
 \begin{cases}
 (1-1/\sqrt b-\sqrt{3/c})/3,&a\equiv5\bmod8,\\
 (1-1/\sqrt a-1/\sqrt b-1/\sqrt c)/3,&a\equiv1\bmod8 .
 \end{cases}
\]
Use the implied lower bound as well. Equation~\eqref{eq:sixpartial}
leaves $(5,7),(5,9),(13,13)$ with $h\le15,2,4$, respectively.

For even norm use the following rule. Any lower bound $M$
on $Ax+Bq+Cy$ for nonnegative coefficients gives
\begin{equation}\label{eq:sixrule}
       (A+B+C)q+C\sqrt{5q}\ge M,\qquad
       M=\frac{A+B+C-\sum_{\eta\ne1}J_\eta(A,B,C)/\sqrt{d_\eta}}6,
\end{equation}
where the indicated $M$ comes from Lemma~\ref{lem:sixjoint}
at the conductors $d_\eta$. For an odd conductor use
$\Re\eta(2)$ equal to $(-1)^{(a^2-1)/8}$ at $a$, to $-1/2$
at $b\le19$, and to their product at odd $c$. At $b>19$
allow both $1,-1/2$ in the cubic position. Take the strongest
lower bound on $q$ from
\[
     (A,B,C)=(0,1,0),(0,1,1),(1,1,1),(2,2,1),
                       (2,1,1),(1,0,0),(3,2,1).
\]
Require $H\ge8$ when $a$ is odd, since equal valuations and
nonramification make $2^6\mid N_K(D)$. Now \eqref{eq:sixpartial}
leaves
\begin{equation}\label{eq:sixtable}
     (a,b)=(5,7),(5,9),(13,13),(8,7),(8,9),(8,13).
\end{equation}
All square roots in the estimates can be rounded upwards with
denominator $10^{10}$, using
$w=(2M/(\sqrt{5C^2+4(A+B+C)M}+\sqrt{5C^2}))^2$
when $M>0$. For $\Phi$ use monotonicity in its three arguments.

\subsection{The residue field at two}
Assume even norm throughout this subsection. Write $L$
for the cubic subfield and $\iota$ for the nontrivial element
over $L$. At two, $L$ is unramified of degree three. For odd
$a$ the quadratic field is unramified of degree two, so in
every case in \eqref{eq:sixtable} there is one dyadic place.

\begin{lemma}\label{lem:sixlocal}
At two both orders have residue field $\F_8$ and contain
the local integers of $L$. For $a$ odd the dyadic valuations
of $h,H$ are three. For $a=8$ they are zero.
\end{lemma}
\begin{proof}
Apply the argument to either order, with corresponding
codegree $D$ or $E$ denoted by $J$. Its reciprocal has trace
one and the order contains $J/g(J)$ by Lemma~\ref{lem:columns}.
In particular $J$ need not generate $K$. The local order
contains the unramified integer ring with its residue field,
by Hensel lifting. Here and below traces and norms in a local
calculation use the completions at two.

For $a$ odd write $J=2^e/v$ with $v$ a unit, $e\ge1$. The
index has valuation $3e$. The norm formula gives
$N_K(v)\equiv1\bmod4$ and $\Tr_K v=2^e$. The residue image is
a proper subfield of $\F_{64}$ by the index. It contains
$\bar v$ by taking Frobenius for $g$. If the image has degree
one or two then $\bar v=1$ by the trace, and $3e\ge4$ by
codimension. But then $N_K(v)\equiv1+\Tr_K(v-1)\equiv3\bmod4$.
Thus the image is $\F_8$. Restrict the integral form
$\Tr_K(v\,\cdot\,)/2^e$ to $\cO_L$. The unimodular trace
pairing there gives $\Tr_{K/L}v\equiv0\bmod 2^e$.
The relative trace is onto with kernel
$\sqrt a\,\cO_L$, so $v\equiv u\sqrt a\bmod2^e$ with $u$ a
unit in $\cO_L$. If $e\ge2$ this gives
$N_K(v)\equiv(-a)^3 N_L(u)^2\equiv3\bmod4$. Hence $e=1$.

For $a=8$ the norm formula gives
$J=2^e(2\sqrt2)/v$ with $e\ge0$ and index of valuation $3e$,
since $v_2(\Delta)=9$ and the residue degree is three.
Write $v=A+B\sqrt2$ in $\cO_L[\sqrt2]$. Then
\[
    \Tr_L B=2^e,\qquad N_L(A^2-2B^2)=N_K(v)\equiv3\bmod4 .
\]
If the residue image were $\F_2$, then $e>0$ by the index and
$\bar A=1$ by $J/g(J)$ for a Frobenius lift. But in that case
$N_K(v)\equiv1-2\Tr_L(B^2)\equiv1\bmod4$.
Thus the residue field is $\F_8$. Restricting the integral
trace form to $\cO_L$ now gives $2^e\mid B$. The norm
congruence forces $e=0$.
\end{proof}

Consequently both orders reduce modulo two to
$\F_8[\epsilon]/(\epsilon^2)$. Indeed for $a$ odd the order
lies in $\cO_L+2\cO_K$ locally, hence equals it by the index
eight. For $a=8$ it is $\cO_L[\sqrt2]$. In the first case
take as $\epsilon$ twice a complementary basis element over
$\cO_L$, and in the second take $\sqrt2$.

\subsection{The cubic component at two}
Let $\zeta=e^{\pi i/3}$. Choose the generator $g$ of $\Gamma$
inducing direct Frobenius at two on $L$ and put
$x_i=g^{-i}x$, similarly for $y,q,\alpha$. Mode $j$ has
$\eta(g)=\xi=\zeta^j$, so that inversion at $i$ uses
$\xi^i$. The three dyadic blocks in either order are the
pairs indexed by $i,i+3$, and matching across the two
orders is a cyclic shift since the reductions commute with
Frobenius. Lemma~\ref{lem:blocks} and \eqref{eq:blockmoment}
give on mode two, for some $r\in\{0,1,2\}$,
\begin{equation}\label{eq:sixcubic}
             X=\zeta^{2r}Q',\qquad Y=\zeta^2 Q'.
\end{equation}
Indeed the pair sums of $x$ and $q$ agree after the matching,
and those of $y$ are inverse Frobenius applied to those of $q$.
We may therefore replace $J_\eta(A,B,C)$ on this mode by
$|A\zeta^{2r}+B+C\zeta^2|$ and use the conjugate phases on
mode four.

With this replacement take $(1,1,1)$ in \eqref{eq:sixrule}
for $a=8$, using the weakest of the three shifts. For odd $a$
we temporarily assume $q\ge10^{-6}$. Then \eqref{eq:sixpartial}
gives, in the order of \eqref{eq:sixtable},
\[
                  H\le784,\ 139,\ 144,\ 51,\ 9,\ 1 .
\]
We next justify the temporary assumption.

\subsection{When the intrinsic dimension exceeds a million}
Suppose $a$ odd, $N_K(D)$ even and $q<\epsilon=10^{-6}$.
We first show $E=D$. Here $\eta(2)=\xi$ at every frequency.
To bound $\alpha_i$ above by $R$ for $i\ne0$, apply
Lemma~\ref{lem:sixjoint} with \eqref{eq:sixcubic} to
\[
                  Ax+Bq+Cy+R q_i-x_i .
\]
Thus in \eqref{eq:sixrule} add $R-1$ to the numerator and
use $A-\xi^i,B+R\xi^i,C$ at each frequency. If the resulting
lower bound exceeds
\[
       (\max(A,0)+B+C)\epsilon+C\sqrt{5\epsilon}
\]
for $B,C\ge0$, then $\alpha_i<R$. A dash in the next table
means a contradiction without the $i$-terms. All the tests
are recorded as rational triples in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/sextic_bounds.py\#L223}{\code{high()}} of
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/sextic_bounds.py}{\code{checks/sextic_bounds.py}}.
\[
\begin{array}{cc|ccc}
 a&b&r=0&r=1&r=2\\\hline
 5&7&(1.6,1.6,1.1,1.2,1.1)&(3,.7,.9,11.6,.6)&-\\
 5&9&-&-&-\\
13&13&(1.4,1.6,1.1,1,.8)&-&-
\end{array}
\]
For instance $(A,B,C)=(10.87,22.64,7.55)$ works for
$i=4$, $R=11.6$ in the middle of the first row.

The integer $\alpha\in T$ and its translate by $\iota$ agree
modulo two since the residue image is $\F_8$ in the unramified
sextic field. Therefore $u=(\alpha+\iota\alpha)/2$ is a totally
positive algebraic integer in $L$. For $r=0$ the trace of $u$
is less than four since $\alpha_0\le1$. Thus $u=1$ and
$\alpha=1$ by AM--GM. For $r=1$ use $\alpha_0\le\alpha_5<.6$.
Then $N_L(u)<.75\cdot7.3\cdot.65<4$. Since two and three
are inert in the cubic field of conductor seven, this norm is
one. As $u^2\ge\alpha\iota\alpha$ at every embedding, equality
holds everywhere and $\alpha=u$. Its trace is less than
$.6+3+.6<5$. Every nonrational integer $w$ in that field has
$3\Tr_L(w^2)-(\Tr_L w)^2\ge14$ by the trace form of
Section~\ref{sec:cubunits}. For a totally positive one of trace
at most four the pair products sum to at least three, giving
at most $2\cdot4^2-18=14$ with equality requiring all conjugates
equal. Hence again $\alpha=1$. The strict bounds
$\alpha_5<.6$ for $(5,7),r=1$ and $\alpha_5<.8$ for
$(13,13),r=0$ exclude those entries. Only $(5,7),r=0$ remains.

\paragraph{The third rotation forces a proper subcategory.}
Use the positive center, retaining the same symbols $x,y$ there.
The cubic Fourier vector is fixed by the full dyadic factor,
since it is a combination of the three pair sums in
Lemma~\ref{lem:blocks}. In Lemmas~\ref{lem:rotation}
and~\ref{lem:third} use only the trivial dyadic summand
on that mode. We give the numerical details since this
restriction makes the subcategory visible.

On mode $j=3,2,1$ of conductor $d_j=5,7,35$ let $(u,v)$ range
through $(1,1),(-1/2,1),(0,-1)$, using only $(1,1)$ for
$j=2$. Write $m_j=1,2,2$ respectively. Fourier inversion of
$2x+y+x_i$ gives
\[
    6(2x+y+x_i)\ge
     4-\sum_{j=1}^3 \frac{m_j}{\sqrt{d_j}}\,
                \max_{u,v}|(2+\xi^i)u+\xi v|.
\]
Here and in the next formula $\xi=\zeta^j$. With
$x<10^{-6}$ and $|y|\le x+\sqrt{5x}$ substitution gives
$x_i>.10$ for $1\le i\le5$ and $x_3>.12$.
Also $\eta(3)=\bar\xi$, since the two Frobenius elements are
inverse on the cubic field and both interchange the quadratic
embeddings. Take $6x+6y+W$, with $W$ as in Lemma~\ref{lem:third}
and $\Tr_K W=1$ by full degree. The three subtracted maxima are
\[
  \max_{u,v,w,t}|6uw+6\xi vw+\bar\xi ut|
       =17/2,\ 5,\ \sqrt{109}
       \quad (j=3,2,1),
\]
where $(w,t)$ runs over $(1,1),(-1/3,1),(0,1)$. Consequently
\[
  6(6x+6y+W)\ge13-\frac{17}{2\sqrt5}
          -\frac{10}{\sqrt7}-2\sqrt{109/35},
  \qquad W>.30 .
\]
Lemma~\ref{lem:third-gap} now gives
\[
             d_X(.30-d_X^2/D)<2\sqrt{10}.
\]
If $d_X\ge22$ then $d_X^2/D>.01$, so $d_X>100$ and applying
the same estimate again gives $d_X^2/D>.2367$ and $d_X>484$.
Thus the simples of dimension below 22 form a fusion subcategory
since $22^2=484$. It is proper since $D>10^6$, and it contains
a nonunit since $5\cdot.2367>1$.

Its rational algebra is a subfield $F$ of $K$ of degree its
rank, thus two or three. By the lower-rank classifications
the subcategory has ring $\Fib$ or $\cP_5$ respectively.
In fact the dimension map is injective and the rational algebra
is a field. Restricting the unit coefficient gives
$\Tr_{K/F} x=1/D_F$, with $D_F$ the dimension of the subcategory.
In rank three this says $x+x_3=1/F_7<.11$, impossible.
In rank two the quadratic coefficient of $x$ is $-1/\sqrt5$.
Saturation in Lemma~\ref{lem:rotation} gives $Y=-X$ on that
mode. At the cubic mode $|X+Y|\le1/\sqrt7$ and at the faithful
one $|X+Y|\le\sqrt{3/35}$. Thus
$6(x+y)\ge2-2/\sqrt7-2\sqrt{3/35}$, another contradiction.
This proves the required bound.

\subsection{Trace lattices of rank six}
It remains to enumerate the possible $x$. The invariant
integral ideal $D\mathfrak D_K^{-1}$ in \eqref{eq:different}
has norm $h^2$. Outside the prime $p$ below $b$ ($p=3$ for
$b=9$) every ramification index is one or two. The valuations
of $h$ there are multiples of three by invariance. Use
$h\mid H$, the bounds after \eqref{eq:sixpartial} and
\eqref{eq:sixcubic}, and Lemma~\ref{lem:sixlocal}. The full
calculation in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/sextic.py}{\code{checks/sextic.py}} is as follows.
\[
\begin{array}{cc|l|r|r}
a&b&h&\text{vectors}&\text{correct norm}\\\hline
5&7&1,7,8,56,216,392&14547&6\\
5&9&1,8,24,72&917&0\\
13&13&1,8,104&192&6\\
8&7&1,7,27,49&4647&0\\
8&9&1,3,9&247&0\\
8&13&1&21&0
\end{array}
\]
We specify the enumeration to make the integrality tests
reproducible. For $(13,13)$ take the power basis of
$u=\zeta_{13}+\zeta_{13}^{-1}$. In the other fields take
$1,u,u^2$ times $1,w$ with $w=\phi,\sqrt2$ for $a=5,8$,
and $u$ a root of
\[
       z^3+z^2-2z-1,\qquad z^3-3z+1,\qquad z^3+z^2-4z+1
\]
at $b=7,9,13$ respectively. Discriminants verify the bases.
Write $h=k^3p^j$ with $p\nmid k$. Then
$D\mathfrak D_K^{-1}=\gamma\cO_K$ with
\[
 \gamma=k\begin{cases}
 (2-u)^{2j}&(a,b)=(13,13),\\
 (2-u)^j&b=7,\\
 (-1-u)^j&b=9,\\
 1&(a,b)=(8,13).
 \end{cases}
\]
This follows from norms and total ramification in the cubic
factor, or in the full field when $a=b$. In the product case
the indicated cubic uniformizer has invariant extended ideal.

Now $x$ belongs to the trace dual of $\gamma\cO_K$. At two
for odd $a$, its trace to $L$ is integral by the inclusion of
the local cubic order, also true at odd index by maximality
at two. Impose this by pairing with $z+\iota z$ for every
integral basis element $z$ and requiring integrality at two.
Impose $\Tr_K x=1$ by the same row operations over $\Z$ after
clearing denominators. On this affine lattice enumerate
\[
        6\Tr_K(x^2)\le1+\gcd(a,2)/a+2/b+2\gcd(a,2)/c
\]
by Parseval. \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/sextic.py}{The script} reduces the basis by integral exchanges
and transvections, then completes squares successively in five
variables. Finally test $N_K(x)=1/(\Delta h^2)$.
Each nonempty answer is a single orbit with $h=1$.
For $(5,7)$ the representative is $(3-\phi)(2-u)/35$ and
for $(13,13)$ it is $(2-u)/13$. These are the reciprocal
dimensions of the two models, by the usual sine formula at
levels $3,5,11$. The norms are odd, so there is a positive
conjugate by Lemma~\ref{lem:prime}. This also shows that
in either example the primes dividing $N_K(D)$ are precisely
the ramified primes.

\begin{proposition}\label{prop:fullmorita}
For a spherical category of rank $r=[\Q(D):\Q]$, every
indecomposable module category and every Morita dual has
rank $r$. The canonical algebras of the duals have the same
underlying object in the common center. All the dimension
orders have conductor $D\mathfrak D_K^{-1}$. If one is maximal,
their based rings coincide.
\end{proposition}
\begin{proof}
The rational ring is $K$. On an indecomposable module it acts
with multiplicity one by Perron--Frobenius on the sum of the
simple action matrices. The module therefore has rank $r$.
The spherical character is an embedding of $K$, so transport
to a positive conjugate. Both $D$ and $E$ are Morita invariant
\cite[Theorem~2.15 and Corollary~8.14]{eno}, so the duals are
pseudo-unitary as well. Identify the braided centers
\cite[Chapter~8]{EGNO} with their unique positive spherical structure.
Each canonical algebra is an integral $S$-fixed vector
containing the vacuum once, by \eqref{eq:transform}. It is
therefore invariant under the signed Galois permutations.
The entire vacuum orbit occurs once. Its dimensions $D/g(D)$
already sum to $D$. Positivity leaves no other constituent.
The multiplicities in central induction now show every dual
has rank $r$ and rational ring $K$. Transport back.

The conductor formula is \eqref{eq:different}. All indices
equal $\sqrt{N_K(D)/\disc K}$. At index one the positive
vectors of squared length one in $\cO_K$ for the pairing
$\Tr_K(uv/D)$ are exactly the basis, since an orthonormal
integral basis has no other unit vectors except their negatives.
Here positive means positive at the distinguished embedding.
\end{proof}

The same uniqueness of the basis applies directly to the two
reciprocal dimensions just found. This proves
Theorem~\ref{thm:sextic}. In particular only the product admits
a proper nontrivial subcategory, since every nonunit of
$\cP_{11}$ generates the label two by its square.

\begin{corollary}\label{cor:spherical}
Every complex fusion category of rank six admits a spherical
structure.
\end{corollary}
\begin{proof}
Apply the weak integrality theorem in degree one and the
preceding arguments one degree at a time for degrees two
through six. Transporting a section or a spherical structure
back along a field automorphism preserves sphericality.
\end{proof}

 \section{Spherical characters outside the Perron orbit}\label{sec:exceptions}
We can now work in the category itself. Write $e$ here for
its spherical character, allowing negative values.

\begin{theorem}\label{thm:exceptions}
The following are all the pairs of a rank-six based ring and
intrinsic dimension for which no conjugate is pseudo-unitary.
\[
 \begin{array}{c|c|c}
  (\mu,j)& D & E\\\hline
 (2,124)&\text{largest root of }z^3-81z^2+486z-729&9\\
 (2,40),\ (2,97)&24+12\sqrt3&12
 \end{array}
\]
Both rings in the second line also have positive realizations.
In particular these three rings, together with the weakly integral
ones, are exactly those admitting a realization with rational
intrinsic dimension.
\end{theorem}
\begin{proof}
In cubic degree the exceptional spectrum from
Theorem~\ref{thm:cubic} has two tensors. In $(2,140)$ the three
rows of codegree nine are rational. On the three smallest
nonunit objects their values are the three permutations of
$(2,-1,-1)$, and on the larger two the values are $1,-1$
in order of increasing dimension. This follows by substitution
in the tensor of Section~\ref{sec:cubproducts}. Thus none can
be the spherical character by Lemma~\ref{lem:fields}.
The adjoint $B_2$ example has $E=9$ by
\cite[Example~2.5]{r5exponents}, and admits no positive
realization by \cite[Example~1 and Theorem~1]{nonpseudo}.
The higher degrees are settled. Suppose now $K$ quadratic.
We can assume trivial universal grading. In a noncommutative
ring the two scalar rows are already the Perron pair, so the
spherical character is a conjugate of $d$. We may therefore
assume the ring commutative.

\paragraph{Comparing two columns.}
Suppose no positive conjugate exists and take $E\ge E'$.
The two pairs $d,d'$ and $e,e'$ are disjoint, all with field
$K$. Retain the notation of Section~\ref{sec:pair} and put
$X=FA_d$, $Y=FA_{d'}$ in the category's own center. By
symmetry,
\[
        \chi(X)/f_\chi=d(FA_\chi)/D .
\]
All evaluations on $X$ are totally positive algebraic integers.
The contribution of $e,e'$ to $\tau(X)=1$ is $s$. That of
$d,d'$ satisfies
\begin{equation}\label{eq:npcost}
 \frac{d(X)+d(Y)}D\ge
 \frac{e'(X)+e(Y)}D=\frac{E'+E}{D'D}=N_K(\alpha)t .
\end{equation}
Here $\alpha=E/D$, with $\alpha<1<\alpha'$.
Static remaining rows contribute at least their reciprocal
mass in total. By the codifferent argument of
Section~\ref{sec:pair} so does a moving pair of index one
at $c=5,8,12$.

We show that this suffices. Suppose the remaining pair $H,H'$
moves with index $i\ge1$ and mass $z$. Denote the indices of
$D,E$ by $n,h$. We have $n>h$, $n\ge i$ by the vacuum
translate in the spherical category, and $D$ occurs just once.
The projection bound in this center gives
\begin{equation}\label{eq:npenergy}
 \rho_n s^2+\rho_h t^2+\rho_i z^2\le1/c .
\end{equation}
In particular the squared total mass of any moving pairs
is at most the sum of their $1/\rho_j$ divided by $c$.
Each codegree divides $E$ by induction.

If $E$ is irrational, our assumption on $H,H'$ makes all three
pairs moving. Thus $c=5$, since
$c\rho_1>3$ for other fundamental discriminants. Suppose
$i\ge2$. If $h\ge2$ then $n\ge3$, impossible since
$2/\rho_2+1/\rho_3=18/5+5/4<5$. Hence $h=1$, $E=kP_1$,
$t=1/k$. Now $s+z\le\sqrt{18}/5$, so $k\le6$. An index-two
scale $k_F$ divides $k$ and $5\mid3k_F$ by the row trace.
Scale five exhausts \eqref{eq:npenergy} by itself. If both
indices are at least three then $s+z\le1/\sqrt2$, giving
$k\le3$, whereas $k(s+z)\ge C_n+C_i\ge4$.

If $E=k$ is rational then $k\ge c$ and $c\mid2k$ by the
distance between $e,e'$, which differ at two or more positions
by orthogonality to $d$. For $c\ge13$ we have $T_1\ge5$, so
$1-2/k>\sqrt{14/(3c)}$, impossible. At $c=8,12$ and $i\ge2$
use $1-2/k>\sqrt{8/(3c)}$. Suppose $c=5$, $i\ge2$. As above
$1-2/k\le\sqrt{18}/5$, so $k=5,10$. An index-two scale would
have to be ten. Two such pairs cannot occur since $D$ occurs
once. A pair of index $j\ge3$ contributes at least $B_j C_j/k$
to the mass by divisibility into $k$. Here $B_j C_j\ge7$ and
$\rho_j\ge4/5$, contradicting \eqref{eq:npenergy}.

We have proved $1\ge s+N_K(\alpha)t+1-s-t$. Thus
$N_K(\alpha)=1$ and $d(X)=e'(X)=\alpha'$ in
\eqref{eq:npcost}. All remaining static evaluations on $X$
are one. Equal pair norms imply equal scales and equal squarefree
parts. Put
\[
    b=(n-h)/2\in\Z_{\ge1},\qquad m=(n+h)/2\ge b .
\]
Then $d(X)=u^b$ and $D/E'=u^m$.

\paragraph{The subcategory generated by the column.}
Equality of $d$ and $e'$ on $X$ implies equality on every
constituent of every product of $X,X^*$ by Perron domination.
Thus $\cB=\langle X\rangle$ is a proper subcategory with
irrational character. Each component of its action outside
has at least two simples. Hence $2\le\rank\cB\le4$.
In ranks three and four the outside action is indecomposable.
The Perron idempotent of $\cB$ has rank one per component,
by Perron--Frobenius. Therefore $d,e'$ are the only extensions
of the Perron character of $\cB$. Taking the unit coefficient
and conjugating gives, with $D_{\cB}=\FPdim\cB$,
\begin{equation}\label{eq:outside}
 \frac1{D_{\cB}}=\frac1D+\frac1{E'},\qquad
 \frac{D-D_{\cB}}{D_{\cB}}=u^m,\qquad
 \frac{D_{\cB}}{D_{\cB}'}=u^b.
\end{equation}

In rank four use Lemma~\ref{lem:module}. For the three rows
of \eqref{eq:four-action}, with $p$ the smaller outside
dimension, the middle quotient in \eqref{eq:outside} is
respectively
\[
            p^2/2,\qquad p^2/(2+\phi),\qquad p^2/2 .
\]
The first gives $p=\sqrt2\,\phi^m\notin K$, and the second
$N_K(p)^2=5$. In the third put $v=1+\sqrt2$. Then
$p=\sqrt2\,v^m$. The smaller outside simple $P$ has
$P^2=\one+g+AP+BQ$, where $Q$ is the other outside simple.
Thus $\sqrt2(v^m-v^{-m})=A+Bv$. For odd $m$ this is purely
irrational, impossible by nonnegativity. For even $m$ it is an
integer at least eight. Hence $B=0$, giving a forbidden rank-three
near-group subcategory by \cite{ostrik3}.

In rank two the subcategory must be Fibonacci. Let $f$ be its
generator, so $u=\phi^2$. The symmetric action of $f$ splits
the six simples into three Fibonacci pairs. Indeed $M^2=I+M$
gives one off-diagonal one per row, and the two diagonal
entries across each edge sum to one. Thus a third row
must extend the Perron character of $\cB$. Its value on $X$
must be $u^b>1$, so the remaining rows are a moving pair
of index one. Write $H=k_H(2+\phi)>H'$. The value $\beta$
on $X$ at $H$ satisfies $\Tr_K(\beta/(2+\phi))=1$ by equality
in the cost. Thus $\beta=1+B\phi$ for an integer $B$, and
total positivity gives $\beta=1,u$. Since $\beta'\le1$, the
row extending the Perron character must have codegree $H$.
Thus $\beta=u$ and $b=1$.

We claim $z=1/k_H=1/2$. Otherwise $z\le1/3$. If $n\ge5$,
$h=n-2$ and \eqref{eq:npenergy} give
\[
 \frac{1-z}{1+z}\le(125/121+5/4)/5<1/2 ,
\]
impossible. For $n=4,3,2$ the common scale $k$ satisfies
$k(1-z)=C_n+C_{n-2}=10,3,5$ respectively, so $k\le15,4,7$.
The first two violate $\rho_n C_n^2/k^2<1/5$. In the last
$E=k$ requires $5\mid k$, giving $z=0$.

The $H$ row has the form $(1,\phi,x,\phi x,y,\phi y)$ on the
three pairs, with $x^2+y^2=1$. Both entries are real quadratic
integers with both conjugates bounded by one. Their norms imply
one is zero and the other a sign. Orthogonality to $d$ gives
the negative sign on a line $g$. There are exactly two lines
since a group of order three cannot have a character taking
value $-1$. Thus $g$ fixes the last pair $Y,fY$ individually
and $e'(g)=1$ since $e'$ is nowhere zero. For $p=d(Y)$
orthogonality gives $e'(Y)=-2/p$. Hence
$u^m=D/E'=(2+p^2)/(2+4/p^2)=p^2/2$, impossible in $\Q(\sqrt5)$.

\paragraph{Two copies of half-$E_6$.}
In rank three \eqref{eq:outside} leaves $\cB=\cH$ at the ring
level. Write its basis as $\one,g,x$, with $w=d_x=1+\sqrt3$,
$u=2+\sqrt3$. Order the outside simples $P,Q,R$ as in
\eqref{eq:half-action}. Put $p=d_P=d_Q$. In the regular case
$d_R=wp$, $p^2=u^m$. Since $u$ is not a square in $K$,
$m$ is even. In $PP^*$ the inside part is just the unit.
Thus $p-1/p$ is a nonnegative integral combination of $1,w$,
impossible since it is purely irrational.

For the second action $d_R=r=(\sqrt3-1)p$, $p^2/u=u^m$, so
$m$ is odd. Then $r=wu^{(m-1)/2}$ and $r'=-2/r$. Rigidity gives
\[
     R^2=\one+g+A(P+Q)+BR,\qquad r-2/r=Aw+B.
\]
The left side is rational. Hence $A=0$ and the rank-three
classification gives $B=2$ since $r\ge w$. Thus $m=b=1$,
$n=2$, $h=0$, giving $D=24+12\sqrt3$, $E=12$.

Now $p=u$, $r=w$ and by dimensions and reciprocity
\[
 xR=P+Q,\quad xP=xQ=R+P+Q,\quad RP=RQ=x+P+Q.
\]
It remains to determine
$P^2=c_0+x+R+AP+BQ$, with $A+B=2$ and $c_0=\one,g$
according as $P^*=P,Q$. In the latter case $P^2=Q^2$ is
self-dual, so $A=B$. In the former take a character with
$g=-1$. Then $x=R=0$, $Q=-P$ in this character, and
$\chi(P)^2=1+(A-B)\chi(P)$. For $A-B=\pm2$ the codegree
$2+2\chi(P)^2$ generates $\Q(\sqrt2)$, impossible.
Thus $A=B=1$ in both cases. These are $(2,97)$ for the
self-dual choice and $(2,40)$ for the dual pair.

\paragraph{Realizations and the duality sign.}
Use a positive half-$E_6$ category $\cH$ with central lift of
$g$ as in Proposition~\ref{prop:graded}. This central line is
a fermion. Indeed its self-braiding is a sign since $g$ fixes
$x$, so the pointed associator is trivial. For sign $+1$ the
central commutative separable algebra $\one+g$ would give
a fusion category of right modules with free tensor functor
\cite[\S8.23]{EGNO}. The free object over $x$ splits into two
simples by adjunction. Their dimensions would be
$(1+\sqrt3)/2$, since their underlying objects are both $x$
and module dimensions divide the underlying dimensions by two.
This is not an algebraic integer.

Take $\cH\boxtimes{}^\sigma\cH$ and the diagonal central boson
$l=g\boxtimes{}^\sigma g$. Form modules over $\one+l$, with
free tensor functor $F_0$. There are four free orbits and
one fixed simple $Z=x\boxtimes{}^\sigma x$. By adjunction its
free image splits into two distinct simples $P,Q$ and these
six simples exhaust the modules. Each factor embeds fully
faithfully, with images $x,R$ of its noninvertible simple,
and $xR=P+Q$. The common line $g$ exchanges $P,Q$. Indeed if
it fixed both, its fixed space would have dimension five, on
which multiplication by $x$ satisfies $t^2-2t-2$, impossible.
By Corollary~\ref{cor:spherical} the quotient is spherical.
Restriction to each factor gives its unique spherical
structure. Hence $g$ has dimension one and $P,Q$ have the same
spherical dimension. For $\sigma(\sqrt3)=-\sqrt3$ this gives
\[
   E=(6+2\sqrt3)(6-2\sqrt3)/2=12,\qquad
   D=(6+2\sqrt3)^2/2 .
\]
For $\sigma(\sqrt3)=\sqrt3$ both dimensions are $D$.
The products of the free images, the equation $xR=P+Q$ and
the two dimensions $w,u$ give the same tables in either case.
Indeed $g$ exchanges $P,Q$ on both sides, by duality.
Since $xg=gx=x$, the identity
$x(P+Q)=x^2R=2R+2(P+Q)$ gives $xP=Px=R+P+Q$.
Likewise $RP=PR=x+P+Q$. Now $Q=gP=Pg$, so multiplication
is commutative and the preceding argument for $P^2$ applies.

We include the sign calculation to see which dualities occur.
In one factor let $c_{g,-}$ be the half-braiding. Fix
the contraction $g^2\simeq\one$ in the center. Indeed the
central lift has order two since the universal grading of
$\cH$ is trivial. Normalize $\lambda:gx\to x$
so that $\lambda(1\otimes\lambda)$ is the chosen contraction
of $g^2$. Put $\mu=\lambda c_{g,x}^{-1}:xg\to x$.
By naturality and the half-braiding equation the composite
$\mu(\mu\otimes1)$ is \emph{minus} the contraction of $g^2$.
In moving both lines to the left one encounters the factor
$c_{g,g}^{-1}=-1$ once. For a nonzero pairing $b:xx\to\one$
define $\xi$ by
\[
                 b(\mu\otimes1)=\xi\,b(1\otimes\lambda)
                        \quad\text{on }xgx .
\]
The space is one-dimensional. Apply the equality twice on
$xggx$ to obtain $\xi^2=-1$.

In the product use the corresponding tensor products of these
maps with their $\sigma$-translates, denoted $\lambda_0,\mu_0,b_0$.
Both iterated actions now contract $l^2$ with sign $+1$.
The endomorphism $v$ of $F_0 Z$ adjoint to
$\mu_0^{-1}:Z\to Zl$ squares to one. Its transpose for
$F_0 b_0$ is $\xi\sigma(\xi)v$. To see this, identify the
$l$-component of the free pairing with a map $ZlZ\to\one$
by moving the middle $l$ to the right and contracting. Inserting
$v$ on the first or second input gives respectively
$b_0(\mu_0\otimes1)$ and $b_0(1\otimes\lambda_0)$.
Thus transposition fixes or exchanges the two idempotents
$(1\pm v)/2$ according as $\xi\sigma(\xi)=1$ or $-1$.
Both choices occur for each prescribed sign of
$\sigma(\sqrt3)$ since $\Q(i,\sqrt3)$ is biquadratic.
This proves the theorem.
\end{proof}

 \section{Noncommutative rings and Fibonacci objects}\label{sec:noncomm}
\begin{theorem}\label{thm:noncomm}
The noncommutative rings are
$\Z[S_3]$, the Haagerup ring and the ring of $\mathcal{TT}_3$,
respectively $(1,14),(1,15),(2,34)$.
\end{theorem}

Write $d,\lambda$ for the two scalar rows and $w$ for the
matrix trace of degree two. Their codegrees are $D,F,h$.
The last row is rational by Galois invariance, hence integral,
and $h$ is an integer. By \eqref{eq:tau}
\[
         1/D+1/F+2/h=1,\qquad h\ge3,\qquad D\ge2h .
\]

\paragraph{Integral dimensions.}
Here $\lambda$ is integral too. In the nonpointed case
$D\ge9$ and $2\le F\le D$. Thus $3\le h\le5$ and
$F\le 2h/(h-2)$. Substitution leaves
$(D,F,h)=(10,2,5),(12,4,3)$. The former cannot be a sum of
six positive squares. The latter gives four lines, on which
$\lambda$ takes signs, exhausting its squared length. By
orthogonality some line $g$ has $\lambda(g)=-1$. But then
$0=\tau(g)=1/12-1/4+w(g)/3$, impossible. Thus we get only
the pointed ring of $S_3$.

\paragraph{Irrational simple dimensions.}
The scalar rows must be conjugate and $F=D'$. If $D=D'$ then
$D=2h/(h-2)\le6$, impossible. By sphericality a conjugate is
positive, since its spherical row must be one of the scalar
rows. For the conductor $c$ Lemma~\ref{lem:projection} gives
\begin{equation}\label{eq:nch}
             1-3/h\le1-2/h-2/D\le1/\sqrt c\le1/\sqrt5 .
\end{equation}
Hence $h\le5$.

On a nonidentity line $g$ the scalar rows are both one, so
$\tau(g)=0$ implies $w(g)=2-h$. The regular trace
$2+2w(g)=6-2h$ counts fixed points, hence $h=3$ and the
action is free. An involution cannot have matrix trace $-1$,
so if there are nontrivial lines they form $C_3$. The left
and right actions on the other three simples are transitive
and commute. They differ, since a central line could not have
matrix trace $-1$ at order three. For a generator $g$ and
a remaining simple $X$ we get $Xg=g^{-1}X$. Writing
$X^*=g^i X$ and dualizing again gives $2i=0$ modulo three.
As $X^2$ commutes with $g$, conjugation and reciprocity give
\begin{equation}\label{eq:haag}
 g^3=\one,\qquad Xg=g^{-1}X,\qquad
 X^2=\one+m(X+gX+g^2X),\qquad m\ge1.
\end{equation}
Then $d_X-d_X^{-1}=3m$ and $D=3(1+d_X^2)$.
Equation~\eqref{eq:nch} gives $m/\sqrt{9m^2+4}\le1/\sqrt c$.
For $m\ge2$ this forces $c\le10$, hence $c=5,8$. The squarefree
part of $9m^2+4$ is one modulo three, excluding both fields.
At $m=1$ use the six-object Haagerup even part \cite{grossman}.
For other approaches to the multiplicity question in the
unitary case see \cite[\S5, (24)--(25)]{huangHI} and
\cite[Theorem~6.1 and Proposition~6.6]{arhHI}.

\paragraph{Only the unit invertible.}
Regard the three rows as vectors and let $e_0$ be the unit vector
at $\one$. The plane of $d,d'$ is rational and contains
$v=he_0-w$ by \eqref{eq:tau}. The perpendicular to $v$ within
the plane has primitive integral generator $b$ with $b_0=0$
since $b\cdot w=0$. As $v_0=h-2$ we have
\[
     (h-2)d=v+\beta b,\qquad
     N_K(\beta)\|b\|^2=-h(h-2)
\]
by orthogonality of $d,d'$. Primitivity makes $\beta$ integral.
Each nonunit $d_i\ge\phi$, by applying the dimension equation
to a least nonunit times its dual. Since $|w_i|\le\sqrt{2h-4}$
we have $(h-2)d_i+w_i>0$. Thus the five nonunit entries of
$b$ can all be taken positive.

Their squares sum to a divisor of $h(h-2)$, excluding $h=3$.
For $h=5$ the sum must be five, since one cannot add ten
using increments $3,8$. Then all $w_i$ off the unit are
congruent modulo three by subtracting two dimension equations.
Their squares sum to six, which forces absolute values
$2,1,1,0,0$, impossible.
For $h=4$ the entries of $b$ are $1,1,1,1,2$ off the unit,
with $N_K(\beta)=-1$. Since $\sum_{i>0}w_i^2=4$ and
$w\cdot b=0$, the corresponding entries of $w$ are
$1,1,-1,-1,0$ up to order. Thus for the algebraic integer
$x=(\beta-1)/2>1$ the nonunit dimensions are
$x,x,x+1,x+1,2x+1$. Taking norms shows
$\Tr_K\beta=-4N_K(x)>0$. Hence
$\beta=2n+\sqrt{4n^2+1}$ with $n$ a positive integer.
But \eqref{eq:nch} bounds $\beta^2<D\le20+8\sqrt5$, forcing
$n=1$ and $x=\phi$.

For a simple $Z$ of dimension $\phi$, we have $ZZ^*=\one+Y$
with $Y$ self-dual of dimension $\phi$. Write $Y^2=\one+f$.
Then $Yf$ contains $Y$ and has room only for the unit besides.
Thus $Y=f$ and $f^2=\one+f$. The following ring argument
finishes Theorem~\ref{thm:noncomm}.

\begin{proposition}\label{prop:fib}
Any noncommutative fusion ring of rank six containing
$f^2=\one+f$ is the ring of $\mathcal{TT}_3$. Among commutative
fusion rings of rank six containing $f$, the only one with a
non-self-dual basis element is $\Fib\boxtimes\Vec_{C_3}$.
\end{proposition}
\begin{proof}
In any such ring the left action of $f$ is a disjoint union of
three ordered pairs with matrix $P$ from \eqref{eq:four-action},
by the diagonal equations in $P^2=I+P$.

Suppose first the ring noncommutative. A central $f$ would have
irrational trace on the unique matrix block. Thus its right action
differs from its left. Between the two outside left pairs the
off-diagonal right block commutes with $P$, so has rows
$(s,t),(t,s+t)$. Each row has at most one off-diagonal one,
so $t=0$, $s=0$ or $1$. If $s=0$ the actions agree. Hence
$s=1$ and the two diagonal blocks are scalar, one zero and
one identity. The four outside basis elements are therefore
$X,fX,Xf,fXf$ of dimensions $u,\phi u,\phi u,\phi^2u$.
The first is self-dual by minimality.

Reciprocity gives
\[
  X^2=\one+aX+b(fX+Xf)+c fXf,\qquad
  [XfX:\one]=[XfX:f]=0.
\]
Dividing the dimension equation for $XfX$ by $\phi u$ shows
$u\in\Z[\phi]$. Also $u-u^{-1}=a+2b\phi+c\phi^2$, so $u$
is a unit. At norm $-1$ this difference is rational, giving
$b=c=0$. At norm one it has trace zero, forcing all three
coefficients to vanish. Thus $X^2=\one+aX$ in either case.
Now $[XfX:X]=[X^2:fX]=0$ and
$[XfX:fX]=[fX^2:Xf]=0$, and likewise for $Xf$ by duality.
Hence $XfX=e fXf$ and $u=e\phi$. Norms give $e=1$ and $a=1$.
The two Fibonacci relations and $XfX=fXf$ reduce every word
to the six displayed basis elements, since an alternating word
of length four can be shortened. These rules occur in the dual
even part of $2D2$ \cite{fibTT,modelsTT}.

In the commutative case a nontrivial duality interchanges the
outside pairs. Write them as $X,fX,Y,fY$ with $Y=X^*$.
Reciprocity gives, with $B,C\in\Z_{\ge0}\{\one,f\}$,
\[
      XY=\one+C(X+Y),\qquad X^2=CX+BY,\qquad Y^2=CY+BX .
\]
Associativity gives $B^2-C^2=1$ in $\Z[\phi]$. If the unit
$B+C$ has norm $-1$, then $B$ has trace zero, impossible.
At norm one $C$ has trace zero, so $C=0$, $B=1$. This gives
the product, realized by the Deligne tensor product.
\end{proof}
 \section{Actions of two or three lines}\label{sec:lines}
The next two arguments apply before any bound on the dimension.
The noncommutative cases have been dealt with, so suppose the
ring commutative.

\subsection{Three lines acting freely}
\begin{proposition}\label{prop:threefree}
If the full group of lines has order three and acts transitively
on the three noninvertibles,
the ring is $\Fib\boxtimes\Vec_{C_3}$.
\end{proposition}
\begin{proof}
Choose a generator $g$ and the unique self-dual member $X$
of the free orbit, since duality on that orbit has the form
$i\mapsto c-i$. Then
\[
    X^2=\one+aX+b(gX+g^2X),\qquad k=a+2b,\quad l=a-b .
\]
For $b=0$ the rank-two classification gives $a=1$.
Otherwise $k\ge2$. Put $d=d_X=(k+\sqrt{k^2+4})/2$.
By Lemma~\ref{lem:twodim} we can take a positive conjugate. We have
$D=3(1+d^2)$ and $K=\Q(\sqrt{k^2+4})$, of conductor $c$.
Each nontrivial character of $C_3$ extends with $X$ taking
either root $z$ of $z^2=1+lz$, giving codegree $3(1+z^2)$.
These lie in $K$ by Lemma~\ref{lem:columns}. This excludes
$k=2$, $l=-1$ by the distinct fields.

Only $\one,X$ have nonzero second indicators, with values
$1,\epsilon$, $\epsilon=\pm1$. Thus the two Fourier coefficients
at the Perron pair are
\[
 \widehat x=-\frac{k}{3\sqrt{k^2+4}},\qquad
 \widehat y=\frac{2\epsilon-k}{3\sqrt{k^2+4}}.
\]
For odd $c$ one has $\eta(2)=-1$ if $c=5$ or $13$. If
$k=3$ then $c=13$. For $k\ge4$ projection alone gives
$c\le9+36/k^2\le11.25$, so the only possible conductors are
five and eight. At eight the choice $(2,1)$ in
Lemma~\ref{lem:rotation} gives
\[
          (3k-2)^2/(k^2+4)\le36/8,
\]
false for $k\ge4$. At odd conductor use $(4,1)$ to obtain
\[
          (5k-2)^2/(k^2+4)\le81/c .
\]
This fails at $k=3$ and at $k>4$. Equality at $k=4$ is
impossible by Corollary~\ref{lem:allmodes}. Indeed $l=1$
or $-2$, and $-2$ has the wrong field. On either remaining
pair for $l=1$ the additional Fourier coefficient of this
combination has modulus $|5-2\epsilon|/(3\sqrt5)>0$.
\end{proof}

\subsection{Lines fixing the whole complement}
\begin{lemma}\label{lem:allfixed}
If the full line group has order $p=2$ or $3$ and fixes every
noninvertible, all simple dimensions are integral.
\end{lemma}
\begin{proof}
Each of the $p-1$ nontrivial characters of the group extends
by zero and has codegree $p$, since the lines in any product
of two noninvertibles occur with equal multiplicities. Suppose
some simple dimension is irrational. There is a positive
conjugate by Theorem~\ref{thm:exceptions}. Indeed $(2,124)$
has no nonidentity line and in $(2,40)$ and $(2,97)$ the
involution exchanges $P,Q$. The two orders now coincide and
$\Q(d)$ has degree at least two. Lemma~\ref{lem:two} excludes
$p=2$. For $p=3$ the two distinct rows of codegree three force
$D$ rational by Theorem~\ref{li:three}.

Write $g$ for a generator. Commutativity gives $FI(U)=U\sum_X XX^*$,
so $I(\one),I(g),I(g^2)$ have squared norms six and mutual
inner products three. The fixed action trivializes the pointed
associator, so $\nu_3(g)=1$. The twist moments on $I(g)$
give each cube root weight $D/3$. Neither label of codegree
three can occur there. It would exhaust the twist-one weight
with a single label, contradicting the overlap three with
the multiplicity-free $I(\one)$. The Perron orbit also avoids $I(g)$, since the vacuum
is absent and \eqref{eq:induct} and symmetry give
$\psi(FA_{d^\sigma})=1$ for each nontrivial group character
$\psi$, excluding nonidentity lines from $FA_{d^\sigma}$.
The same holds for $I(g^2)$. At most two positions in $I(\one)$
remain. With sum three and squared norm at most six, both
multiplicity lists there must be $1,2$ up to order.
Their inner product is at least four, a contradiction.
\end{proof}

\subsection{A free involution}\label{sec:freeinvolution}
\begin{proposition}\label{prop:freeinvolution}
For $D$ quadratic and exactly two lines, a fixed-point-free
involution gives $\cP_{10}$, ring $(1,24)$.
\end{proposition}
\begin{proof}
Let $g$ be the involution. The orbit quotient $R/(g-1)$ is
a rank-three based ring, since the unit coefficient is the
sum at $\one,g$ upstairs and gives the duality delta.
The Perron row $(1,x,y)$ generates $K$ since its field
contains $D$ and has degree at most three. The other rows
are its conjugate and $(1,u,v)$ with integral entries.
All orbits are therefore self-dual. From $1+ux+vy=0$ and
$x,y>1$ we have $uv<0$, $\gcd(u,v)=1$.
Set $F=D/2$, $f=1+u^2+v^2$ and let $h$ be the index
of the image of the quotient in $\cO_K$.
Lemma~\ref{lem:index} gives
\[
 N_K(F)=cfh^2,\qquad \Tr_K(1/F)=1-1/f,
 \qquad c=\disc K .
\]
The involution fixes $x,R$ in both quadratic exceptions of
Theorem~\ref{thm:exceptions}, so a positive conjugate exists here.
Projection on the Perron pair gives
$c(1/D-1/D')^2\le1$. Thus
\[
       c(f-1)^2-4f^2\le4f/h^2,\qquad
       c(f-1)^2h^2-4f=z^2,\quad z\in\Z ,
\]
where the second identity follows by taking
$z=(F-F')/(h\sqrt c)$ and noting that its square is integral.

At $c\ge5$ the first bound gives $f\le13$, leaving $3,6,11$
by coprimality. At $c\ge8$ it gives $f=3$ and $c\le12$.
For $f=11$ we must have $c=5$, $h=1$, $z^2=456$.
For $f=6$, $z^2=125h^2-24$ forces $3\mid h,z$ modulo three,
impossible modulo nine. Hence the last row is $(1,1,-1)$
up to order and $y=x+1$. With orbit classes $U,V$, reciprocity
and this row give
\[
 U^2=\one+k(U+V),\qquad UV=kU+(k+1)V,\qquad
 V^2=\one+(k+1)(U+V).
\]
Thus $x=k+\sqrt{k^2+k+1}$. The radicand is odd and never
divisible by five. Therefore $c=12$ and the first bound gives
$h=1$. As $\Z+\Z x$ is the projected order,
$2\sqrt{k^2+k+1}=\sqrt{12}$ and $k=1$.

The square of a lift of $U$ is self-dual and contains just
one member of each outside orbit, so both orbits consist of
self-duals. Choose lifts $X,Y$ with $X^2=\one+X+Y$.
Reciprocity gives $XY=X+AY$, $Y^2=\one+AX+BY$ with
$A,B\in\{2,\one+g,2g\}$. Associativity gives $A^2=A+B$.
Setting $g=-1$ leaves $A=B=2$ or $A=B=\one+g$. The former
gives a rank-three subcategory excluded by \cite{ostrik3}.
The latter is realized by labels $10,2,4$ for $g,X,Y$ at
level ten.
\end{proof}

 \section{Integral dimensions and extensions by one simple}\label{sec:integral}
\begin{theorem}\label{thm:integral}
There are thirteen integral rings. Twelve are commutative. The
only integral category of rank six with no nontrivial invertibles,
up to tensor equivalence, is $\Rep(\mathrm{PSL}_2(7))$.
\end{theorem}

We first determine the rings without any group-theoreticity
hypothesis. The same calculation controls an inclusion of rank
five in rank six, even when the larger dimension is irrational.
The categorical identification in the perfect case will use
a short criterion for finding a simple of prime-power dimension
in the center.

\subsection{Orbit sums}
By Theorem~\ref{thm:noncomm} the noncommutative integral ring is
$\Z[S_3]$. Consider a commutative integral category $\cB$ of
rank $r\le6$ and dimension $M$. The codegrees are rational by
Lemma~\ref{lem:columns} and divide $M$. Index the Galois orbits
of rows by $i$, with $i=0$ for the dimension row $d$. Let
$m_i,f_i,w_i$ denote the size, common codegree and sum of rows in
orbit $i$. By character inversion
\begin{equation}\label{eq:orbitrows}
 w_i\in\Z^r,\quad w_i(\one)=m_i,\quad
 w_i\cdot w_j=\delta_{ij}m_if_i,\quad
 \sum_i w_i/f_i=\one,\quad t:=\sum_iw_i\ge0 .
\end{equation}
In this section $t$ is the vector of regular traces. For $i>0$ the
simples satisfying $w_i(b)=m_id_b$ span a proper fusion subcategory.
Indeed each summand must attain its Perron bound with positive
sign, a condition inherited by duals and all product constituents.
The subcategory dimension divides $M$ by
\cite[Theorem~7.17.6]{EGNO}. We store the possible dimensions as
we go, starting with dimension one in rank one.

We use the center of $\cB$ or, in a second application, the
center of a positive category containing $\cB$ and exactly one
other simple $X$ of irrational dimension. In the latter setting
\begin{equation}\label{eq:oneoutside}
 X=X^*,\qquad bX=Xb=d_bX,\qquad
 X^2=\sum_{b\in\Irr\cB}d_b b+hX,\quad h\in\Z_{\ge0}.
\end{equation}
These formulas follow by reciprocity, and themselves force
$\cB$ integral. Besides the rows $i>0$, extended by zero,
we now have two rows restricting to $d$, evaluating at the two
roots of $z^2=hz+M$. Their reciprocal codegrees sum to $1/M$.
Let $a=1$ or $2$ denote the number of rows restricting to $d$.

For $i>0$ put $B_i=\sum_{\chi\in i}A_\chi$ and let $Z_i$ be
the part of $FB_i$ supported on $\cB$. For $\psi$ in orbit
$j>0$ set
\[
 v_{ij}=M(SB_i)_{A_\psi},\qquad c_i=m_iM/f_i .
\]
By \eqref{eq:galois} this is independent of $\psi$ and rational,
since $B_i$ is fixed by the diagonal action. By \eqref{eq:induct}
it belongs to $(M/f_j)\Z$, and $m_jv_{ij}=m_iv_{ji}$ by
symmetry. On each of the $a$ exceptional coordinates the analogous
value is $c_i$. For $a=2$ this follows from the vacuum value by
Galois action. Inverting on $\cB$ and using the unit coefficient gives
\begin{equation}\label{eq:orbitZ}
 \begin{gathered}
 M Z_i=a c_i d+\sum_{j>0} v_{ij}w_j,\qquad
 a c_i+\sum_{j>0} m_jv_{ij}=m_iM,\\
 0\le Z_i\le t+(a-1)(d-2\one),\qquad Z_i\in\Z^r.
 \end{gathered}
\end{equation}
Indeed $FI(\one)$ restricts to $t+(a-1)d$, and each of the two
exceptional labels when $a=2$ contributes the unit.

Two bounds make the calculation small.
\begin{equation}\label{eq:orbitmass}
 \begin{aligned}
 2\big(a c_i^2+\sum_{j>0}m_jv_{ij}^2\big)
          &\le m_i M(M+v_{ii}),\\
 2\sum_{i>0}(M/f_i)Z_i(b)&\le M d_b\qquad(b\ne\one).
 \end{aligned}
\end{equation}
For the first, the mass of $SB_i$ on the induction labels
is the parenthesized expression divided by $M^2$. Its coordinates
are real by duality. Its first twist moment is $m_iv_{ii}/M$
by $S\Theta S=\Theta^{-1}S\Theta^{-1}$, and its total mass is
$m_i$. For the second, at most half the dimension of $I(b)$ has
twist one since its twist trace is zero. Divide by the dimension
of the ambient category, using \eqref{eq:induct}. If $b$ is a
line fixing a simple, replace the right side by $2M/\ord(b)$.
Indeed the fixed simple trivializes the associator on the cyclic
subgroup. The first $\ord(b)-1$ moments vanish and the next
attains the full dimension. Thus the roots occur with equal
dimension. In \eqref{eq:oneoutside} every line fixes $X$.

\subsection{Reconstruction from the rows}
Here is the full enumeration for $a=1$, implemented in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/integral.py}{\code{checks/integral.py}}. The bounds involve only ranks and
codegrees.

\begin{enumerate}
\item List nondecreasing codegrees $\ge2$ of reciprocal sum one,
each dividing the largest $M$. With remainder $u/v$ and $l>1$
places left take $v/u<f\le lv/u$, and solve the last place
directly. In even rank $M$ is even by reduction modulo two.
Reserve one copy of $M$ for $d$. Partition each remaining
multiplicity in all ways to obtain the orbit sizes.
\item Order the blocks $i>0$ by $m_if_i$. Enumerate the $r-1$
nonunit coordinates of each $w_i$ by the norm and orthogonality
equations. Use rational elimination against preceding rows, range
over the free variables inside the norm bound, and solve the
last quadratic exactly. We can order columns with identical
prefixes and take the first nonzero entries positive, since
permutations and sign changes preserve these equations. The
unit vector identity recovers $d$ and fixes the signs, discarding
zero dimensions. Test $t\ge0$, the equality subcategories and
$w_i\cdot\nu=m_i$ for $i>0$ with odd $f_i$ by Lemma~\ref{lem:coprime}.
Here use $\nu_\one=1$ and
values $0,\pm1$ elsewhere, disallowing zero at singleton columns
of $(w_i)_i$ since duals have identical columns.
\item Try all involutions $a\mapsto a^*$ fixing the unit and
preserving these columns. Put $T_{abc}=[X_a X_b X_c:\one]$,
symmetric and invariant under simultaneous duality. Take the
unit at index zero. For each nonunit $a,b$ form the list of
integer slices $x_c=T_{abc}$ using
\[
 x_0=\delta_{a,b^*},\qquad
 0\le x_c\le\min(d_a,d_b,d_c),\qquad
 w_i\cdot x=w_i(a)w_i(b)\quad (m_i=1).
\]
Here $w_0=d$ is included. The bounds follow from dimensions
and symmetry. Eliminate the coordinates of largest dimensions
first and enumerate the free coordinates in these intervals.
For $b=a^*$ demand $x\le t$ since $\sum_a T_{aa^*c}=t(c)$.
Also $w_i\cdot x$ is zero or at least $m_i$, by AM--GM on
the conjugate absolute squares.
\item Match the slices on common triples, trying the shortest
remaining list first. Check the trace sums, associativity of
$N_{ab}^c=T_{abc^*}$ and the identities
$w_i^2=f_i w_i,\ Cw_i=f_iw_i$ for the Casimir matrix
$C=\sum_a N_aN_a^{\mathsf T}$. Indeed $w_i/f_i$ is an idempotent
by character inversion. Conversely these idempotents sum to the
unit and have regular traces $w_i\cdot t/f_i=m_i$, so the tests
give $C$ the required eigenvalues with multiplicities.
Identify tables by sorting nonunit indices on dimension,
self-duality and regular trace, minimizing lexicographically
over permutations within ties.
\end{enumerate}

The orbits can now be recovered without field arithmetic.
Project $\mathbf1$ to the $f$-eigenspace of $C$ by interpolation
and multiply by $f$, giving the sum $w$ of all rows of codegree
$f$. To split $w/f$, enumerate integral vectors $u$ with
$1\le u(1)=m\le w(1)/2$, $|u(X)|\le m d_X$,
$u\cdot u=u\cdot w=mf$, $Cu=fu$, $u^2=fu$ in the ring.
Then $u/f$ is a rational subidempotent, by character inversion
and the dot product with $w$. All sums of orbits of size $m$
inside $w$ are tested. Remove a minimal one and iterate until
no splitting is possible.

With these orbits and the actual duality, impose the same
$\nu$ test, using $+1$ for an involution fixing a simple by
Lemma~\ref{lem:sign}.
Finally impose \eqref{eq:orbitZ}--\eqref{eq:orbitmass} together.
For $i,j>0$ unequal take $v_{ij}$ a multiple of
$m_iM/\gcd(m_if_j,m_jf_i)$ by weighted symmetry, with
$m_jv_{ij}^2<m_i M^2$ by unitarity and $c_i>0$. Solve for the
diagonal by the unit equation and require weighted symmetry
on the resulting rows.

The intermediate counts are as follows. The columns after
``rows'' record the trace and subcategory tests, preliminary
indicator test, dualities admitting nonempty slice lists, tensors,
isomorphism classes, final indicator test and simultaneous
restriction test. All the classes pass the test on all proper
based subrings.
\[
\begin{array}{c|rrr|rrr|rrr|rr}
r&\text{lists}&\text{splits}&\text{rows}&t&\text{subcat.}&\nu&
 *&T&\text{classes}&\nu&v\\\hline
2&1&1&1&1&1&1&1&1&1&1&1\\
3&3&4&2&2&2&2&3&2&2&2&2\\
4&12&18&7&7&7&6&11&9&4&4&4\\
5&97&156&44&38&31&27&44&31&14&13&9\\
6&1568&2256&865&642&382&328&241&184&41&38&16
\end{array}
\]
For ranks one through five the possible dimensions are
\begin{equation}\label{eq:small-subrings}
 \{1\},\quad\{2\},\quad\{3,6\},\quad\{4,10,12\},\quad
 \{5,8,14,20,21,24,60\},
\end{equation}
in agreement with \cite[Theorem~1.1]{abdp}.

\subsection{Excluding four tensors by their small central objects}
Of the sixteen tables returned by the even commutative
reconstruction, twelve are realized by the models in Table~\ref{tab:models}. Indeed their dimension multisets and
the dimensions of the non-self-dual simples distinguish them
except at dimension $18$. In the two inversion models on
$C_9$ and $C_3^2$, respectively, precisely one and four
degree-two simples occur in their own squares. This follows
by doubling an inverse pair of nonzero characters of the odd
group. The four remaining tables have the following data.
Here $a$ is the dimension of the only nonunit label of
$I(\mathbf 1)$ of dimension at most $\sqrt D$.
\[
\begin{array}{c|l|l|c|l}
D&d&\text{non-self-dual}&a&\text{proper nontrivial subring dimensions}\\ \hline
30 &1^5,5&1^4&5&5\\
60 &1^2,2^2,5^2&5^2&5&2,10\\
168&1^2,2,3^2,12&\text{none}&6&2,6,24\\
462&1^3,3^2,21&1^2,3^2&21&3,21
\end{array}
\]
In each case all simples smaller than the largest span a proper
fusion subcategory $\mathcal B$. The character of the displayed
label $A$ agrees with FP dimension there. These checks are reproduced
in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/integral.py}{\code{checks/integral.py}}, along with comparison of the twelve
full tensors under unit-preserving permutations.

The smallest exterior dimension is at least $a=\FPdim(A)$ in
each row. Since $FA$ contains the unit, $FA$ belongs to $\mathcal B$.
Write $\chi$ for the character of $A$. For any central simple $Y$
with $FY$ in $\mathcal B$, equation~\eqref{eq:induct} gives
\[
 S_{Y,A}=\chi(FY)/f_\chi=\FPdim(Y)\FPdim(A)/D .
\]
Thus $A$ centralizes $Y$ by the positive-dimension criterion.
Taking $Y=A$ shows that $A$ generates a symmetric subcategory.
Since $\theta_A=1$, its twist is trivial, so it is Tannakian,
say $\Rep(G)$.
Its dimension $|G|$ divides $D$ by the local-module dimension
formula \cite[Corollary~3.32]{DMNOnear}. On forgetting, its
image is $\Rep(K)$ for a subgroup $K\le G$ and the functor is
restriction, by the transitive-$G$-set description of the
connected \'etale algebra right adjoint to the unit
\cite[Lemma~3.5]{DMNOnear}. Every constituent of
$\operatorname{Ind}_K^G(1)$ has dimension at most
$\sqrt{|G|}\le\sqrt D$ and occurs once by unit induction.
Thus this representation is $1+A$. The permutation action
on $G/K$ is faithful since $A$ generates, and doubly transitive
since its endomorphism algebra has dimension two. In particular
$[G:K]=a+1$ and $a\mid|K|$.

At $D=30,462$ this action is sharply doubly transitive of
degree $n=6,22$ respectively. Such a group has just $n-1$
derangements by counting nonidentity elements fixing one point.
The unique element swapping a given ordered pair is an involution,
and fixes no point since $n-1$ is odd. Counting the swaps
gives $n-1$ distinct involutions. Yet an element of odd prime
order dividing $n$ must also be a derangement.

At $60$ the subring dimensions force $|K|=10$, and at $168$
they give $|K|=6$ or $24$. The choice six in the latter case
would give a normal Sylow seven subgroup acting regularly,
hence an embedding $K\hookrightarrow\operatorname{Aut}(C_7)$
by faithfulness. But the rank-three dimension-six subcategory
has a degree-two simple. Thus $|G|=D$ in both cases. The
subcategory $\Rep(G)\subset Z(\cC)$ is Lagrangian. Consequently
$Z(\cC)\simeq Z(\Vec_G^\omega)$ for some associator $\omega$
\cite[Theorem~4.5]{LagDGNO}. Morita equivalence and the classification
of module categories over pointed categories
\cite[\S\S7.12, 7.13 and 8.12]{EGNO} give the presentation
$\mathcal C(G,\omega,H,\psi)$, with $\omega|_H$ trivialized
by $\psi$. Here $H$ is proper since $G$ has an irreducible
self-dual representation of dimension $a$, the augmentation
summand of the permutation action. No such self-dual simple occurs
in the table.
The identity double coset supplies $\Rep(H)$, and no simple
has dimension greater than $|H|$ by the double-coset formula. Indeed, over $HuH$ the simples have
dimension $[H:L]\dim\pi$ for projective irreducibles $\pi$ of
$L=H\cap uHu^{-1}$ with prescribed multiplier. This follows by
transporting a bimodule along the two $H$ actions from the fiber
at $u$ and dividing the total dimension by $|H|$.
Consequently $|H|=10,24$, respectively. We use only this
description, without identifying the two groups $G$.

At $60$, $H$ is dihedral of order ten since its representation
ring has two lines. In the doubly transitive permutation action
on six points, $K$ is also dihedral. Its cyclic subgroup of
order five acts regularly on the other five points, so its
reflections act by $x\mapsto b-x$ on them. Thus $K$ acts
by even permutations. If the subgroup of even permutations
were proper, it would be a nontrivial normal subgroup containing
$K$, contradicting primitivity and faithfulness. All involutions
therefore fix two points, and are conjugate since the reflections
in each point stabilizer are conjugate. A Sylow two subgroup
cannot be cyclic. Indeed there are fifteen involutions, one per
unordered pair of fixed points, and twenty-four elements of
order five, four per fixed point. A cyclic Sylow two group would
require at least thirty elements of order four. Thus a Sylow two
group is Klein.

It follows that $[\omega]$ has odd order. Indeed restriction to
a Sylow subgroup detects the corresponding primary part by
transfer. Every involution is conjugate into $H$, while restriction
to the three order-two subgroups detects
$H^3(C_2^2,\C^\times)=H^4(C_2^2,\Z)$, with basis
$x^2,xy,y^2$ in the two degree-two generators by K\"unneth.
Also $H^2(H,\C^\times)$ has odd order by the same transfer
argument at its cyclic Sylow two group. We can thus take
normalized $\omega,\psi$ valued in odd-order roots of unity.
Indeed roots of unity compute positive-degree cohomology since
the quotient of $\C^\times$ is uniquely divisible, and taking
the odd-primary part preserves the trivialization equation.

The two fives must lie over the same exterior double coset.
Indeed $[H:L]\dim\pi=5$, $\dim(\pi)^2\le|L|$ for a stabilizer
$L$, so $|L|=2$ and the coset has size $50$. At least one of
the two lifts is self-dual, as follows. In the bimodule model
take the lift $X$ having one-dimensional fibers with all
transport scalars odd-order roots. This is possible since its
stabilizer multiplier takes such values, squaring is invertible
on them, and a choice of transports from one fiber recovers the
remaining scalars by the action constraints. Put $B$ for the
twisted algebra on $H$ and $Y=X\otimes_B X$. Its fiber at the
identity has a monomial basis indexed by the five right
$H$-orbits of elements $u$ of the double coset, from the
tensors of fibers at $(u,u^{-1})$. The middle action on
these pairs is free and the relations use odd-order scalars.
Write $l_h,r_h$ for left and right multiplication on $Y$ by
the basis vector of $B$ in degree $h$. On the identity fiber $Y_1$
put $T_h=r_h^{-1}l_h$. This gives an ordinary representation.
Indeed, on $Y_1$,
\[
 r_k r_h T_h T_k=r_k l_h T_k=l_h r_k T_k=l_h l_k .
\]
By normalization of $\omega$, the two products $r_k r_h$
and $l_h l_k$ on $Y_1$ have the same multiplier $\psi(h,k)$.
Thus $T_h T_k=T_{hk}$. Evaluation at the unit identifies
$\Hom_{B\text{-}B}(B,Y)$ with the invariant space.
The maps $T_h$ permute the five lines
transitively with odd-order scalars. The order-two stabilizer
therefore acts trivially on its line, providing an invariant.
Thus $X=X^*$, a contradiction.

At $168$, $H$ has abelianization of order two, hence is $S_4$.
Indeed a normal Sylow three subgroup would give a quotient of
order eight with larger abelianization. Otherwise conjugation on
the four Sylow three groups has kernel dividing six and prime
to three, since it cannot contain all four. Image $A_4$ gives
an impossible quotient of order three, leaving $S_4$.
The unique exterior double coset has size $144$ and stabilizer
of order four, with a unique projective irreducible. Thus the
stabilizer is Klein with nontrivial multiplier. The action on
$G/H$ is faithful: its kernel has order dividing four, whereas
any nontrivial normal subgroup acts transitively on the original
seven points. Hence $H\cap uHu^{-1}$ and $u^{-1}Hu\cap H$
are both nonnormal in $H$, being stabilizers in its transitive
action on the other six points. They are conjugate in $S_4$,
where each nonnormal Klein subgroup comes from a partition into
two pairs.

Now $\omega$ has odd order up to cohomology by transfer from
$H$ of odd index. Choose odd-root representatives
$\omega,\psi_0$ as above and write $\psi=\psi_0\mu$ with
$\mu$ a two-cocycle. In the double-coset multiplier, the
odd-order terms vanish in $H^2(C_2^2,\C^\times)=C_2$. The
remaining part is the quotient of the two transported restrictions
of $[\mu]$ by the left and right algebra actions
\cite[\S5]{schGT}. These agree by conjugacy and triviality of
the automorphism action on this order-two group. This eliminates the last table.

\subsection{Existence and the perfect case}
Here are details to identify the integral models in
Table~\ref{tab:models} without a census. The pointed and product
models are immediate. For a group acting freely on the nontrivial
characters of an abelian normal subgroup, one takes the irreducibles
of the complement and induces once from each free orbit. This
gives the two inversion models of dimension eighteen, the two
fours for $\F_9^+\rtimes C_4$ and the single eight for
$C_3^2\rtimes Q_8$. In the last example take the matrices
$\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$
and $\bigl(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\bigr)$
over $\F_3$. In $\mathrm{Dic}_3=C_3\rtimes C_4$ the central
involution fixes the two nontrivial characters of $C_3$.
Extending over that involution and inducing gives two self-dual
twos. The four lines form $C_4$. The ordinary degrees for
$\mathrm{PSL}_2(7)$ are $1,3,3,6,7,8$, the threes being dual.

Write $\cC(G,H)$ when both cochains are trivial. In
$\cC(A_4,C_2)$ the normalizer contributes four self-dual lines
and the two exterior cosets modulo the normal Klein subgroup
give mutually dual twos. In $A_5$ the normalizer $D_{10}$
of a Sylow five subgroup acts transitively on the other five
such subgroups, giving two exterior fives. They must be self-dual
by the exclusion at $60$. The subgroup $S_3$ stabilizing a pair
of letters has two other orbits on pairs, of lengths three and
six. These give two threes and one six. This leaves just
$(2,71)$, for which we include an explicit twist
\cite[cf.\ Theorem~4.12]{dpw}.

\begin{proposition}\label{prop:twisted-S4}
Take $V$ the standard three-dimensional representation of $S_4$
and $H=\langle(12),(34)\rangle$. The class corresponding to
$2c_2(V)$ under $H^3(S_4,\C^\times)\simeq H^4(S_4,\Z)$ gives
$(2,71)$ for any trivialization over $H$.
\end{proposition}
\begin{proof}
A trivialization exists since $H^4(H,\Z)$ has exponent two.
The normalizer $P$ is dihedral of order eight. On the cyclic
subgroup $L$ of order four in $P$ the three weights of $V$ are
$1,2,3$, so the class restricts to $2u^2\ne0$ for $u$ generating
$H^2(L,\Z)$. If the subcategory on $P$ were pointed the
restricted class on $P$ would lie in filtration $F^2$ for
$H\to P\to C_2$ by \cite[Corollary~3.2]{uribe}. But
$E_2^{2,1}=H^2(C_2,\widehat H)=0$ since $\widehat H$ is the
regular $\F_2[C_2]$-module. Thus $F^2=F^3$ consists of inflated
classes, all restricting to zero on $L$ as $(2u)^2=0$.

The identity coset gives four lines, so the other coset in $P$
has a nontrivial multiplier on $H$ and gives a single two.
The distinct conjugates of $H$ intersect trivially. Hence the
remaining sixteen elements form a single double coset and give
one four. These dimensions identify the ring.
\end{proof}

Here is a short application of the local argument in
Section~\ref{sec:local}. Compare the weak group-theoreticity
result in \cite[Theorem~4.16]{bdpRank}.

\begin{proposition}\label{prop:perfectprime}
Let $\cB$ be a nonpointed fusion category without nontrivial
proper fusion subcategories. Suppose
$D=\FPdim(\cB)=pq^a r^b$ for distinct primes $p,q,r$ and
positive integers $a,b$. Then $\cB$ is tensor equivalent to
the representation category of a finite nonabelian simple group.
\end{proposition}
\begin{proof}
The category is integral. Indeed all conjugates of $d_U$
are $\pm d_U$ by the Perron bound and $\sum_Ud_U^2=D\in\Z$.
Thus the constituents of $UU^*$ have integral dimensions by
equality in the triangle inequality. They generate $\cB$
by simplicity and nonpointedness.

Use positive dimensions in $\cM=Z(\cB)$. These are integers
by restriction and $d_Y\mid D$ for each simple $Y$, since its
modular codegree $D^2/d_Y^2$ is an algebraic integer.
By Lemma~\ref{lem:prime} some $X$ in $\cM$ has twist order
divisible by $p$. If $p\mid d_Y$, the modular codegree is a $p$-unit.
Thus $Y$ is alone in its geometric block and its twist order is
prime to $p$ by Theorem~\ref{li:geometric}.
The local factor therefore fixes $Y$, since the upper unipotents
act trivially on its invariant line. Thus $SY=S_{p'}Y$ is fixed
by $\Theta_p$, giving $S_{X,Y}=0$. Orthogonality gives
\[
  0=1+\sum_{\substack{Y\ne\one\\ p\nmid d_Y}}
                 d_Y\,\frac{S_{X,Y}}{S_{X,\one}} .
\]
All quotients are algebraic integers. Reduction above $q$
forces a nonunit summand with dimension a power of $r$.

No nonunit simple of $\cM$ forgets to copies of the unit.
Indeed a half-braiding on such a sum assigns a matrix to each
simple $U$ of $\cB$. Every constituent of $UU^*$ has the
identity matrix by the hexagon and the unit constituent. These
generate, so the half-braiding is trivial. In particular
$d_Y>1$ for $Y\ne\one$, since a nontrivial line downstairs
would generate a nontrivial pointed subcategory.

By \cite[Corollary~7.2]{enoWGT} the center contains a nontrivial
symmetric subcategory $\cD$. Its dimension is at most $D$ by
the centralizer formula. Forgetting to $\cB$ is dominant on
$\cD$ by simplicity and the observation about the unit.
Thus $\sum_{U\in\Irr\cD}d(FU)^2\ge D$ with equality only when
the $FU$ run through the simples exactly once. This gives a
tensor equivalence. Deligne's theorem
\cite[Theorem~2.1]{enoWGT} identifies the underlying tensor
category with $\Rep(H)$, and $H$ is simple and nonabelian.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{thm:integral}]
Only the ring of $\Rep(\mathrm{PSL}_2(7))$ has just one line.
Its only fusion subcategories are the trivial and full ones,
by simplicity of the group. Apply
Proposition~\ref{prop:perfectprime} with $D=3\cdot2^3\cdot7$.
The resulting group $H$ has nonidentity centralizer orders
$8,7,7,4,3$, the corresponding formal codegrees.

For a quick identification, the eight Sylow seven-subgroups
give a faithful even action. Label one point $\infty$. Its
stabilizer of order $21$ normalizes a seven-cycle, so on
$\F_7$ it consists of translations and square multipliers.
The action is doubly transitive. The stabilizer of
$\{0,\infty\}$ has order six and is the normalizer of
$\langle t\rangle$ for $t(x)=2x$, by its fixed points.
An involution $w$ in it exchanges $0,\infty$. If it commuted
with $t$, then $tw$ would have order six, impossible by the
centralizer orders. Thus $w$ inverts $t$. Preserving its two
three-cycles would give a transposition on each, violating
evenness. Hence $w(x)=c/x$ on $\F_7^\times$ for a nonsquare
$c$. Composing with a power of $t$ gives $x\mapsto-1/x$.
Together with the point stabilizer this generates a transitive
subgroup of $\mathrm{PSL}_2(7)$ of order at least $8\cdot21$.
Thus $H=\mathrm{PSL}_2(7)$.
\end{proof}

 \subsection{One new simple}\label{sec:corank}
\begin{proposition}\label{prop:corank}
If a rank-six category of irrational $D$ has a rank-five
subcategory, that subcategory is pointed. With $D$ integral and
$d_X$ irrational in \eqref{eq:oneoutside}, the rank-five ring
is either pointed or Tambara--Yamagami on $C_2^2$.
\end{proposition}
\begin{proof}
We may work in a positive conjugate. Indeed $d_X$ is quadratic,
$D=2M+h d_X$ and, if $h>0$, $\Tr_{\Q(D)}(1/D)=1/M$. Both
quadratic exceptions in Theorem~\ref{thm:exceptions} have trace
$1/3$, whereas $M\ge5$. Commutativity follows from
Theorem~\ref{thm:noncomm}, or from \cite[Lemma~2.1]{Class6Rank5}
and \eqref{eq:oneoutside}. On the nine integral tables in
\cite[Table~1]{Class6Rank5} apply \eqref{eq:orbitZ} and
\eqref{eq:orbitmass} with $a=2$. Here are the numbers of
simultaneous choices, again from \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/integral.py}{\code{checks/integral.py}}.
\[
 \begin{array}{c|rrrrrrrrr}
 M&5&8&8&14&20&21&24&24&60\\
 \text{self-dual simples}&1&3&5&5&3&1&3&5&5\\
 \text{choices}&1&0&6&0&0&0&0&0&0
 \end{array}
\]
Thus only $C_5$ and the all-self-dual ring at eight survive.

In the latter case let $B$ be the simple of dimension two.
Assume $h>0$. The nontrivial dimension conjugate label has
forgotten dimension $D/D'=1+(h/8)d_X$, so $8\mid h$.
All four lines have positive indicator by Lemma~\ref{lem:sign}.
The row with values $(1,1,1,1,-2,0)$ on the lines, $B,X$
has codegree eight. If $\nu_B=-1$, its contribution
$2(6/8)^2$ already violates Lemma~\ref{lem:constant}. Hence
\[
 s=1/8,\quad y=(6+\nu_X d_X)/D,\quad Q=3/4
\]
since the conjugates of $d_X/D$ are opposite. The quadratic
conductor $c$ is divisible by eight, as the discriminant of
$z^2-hz-8$ has two-adic valuation five. Lemma~\ref{lem:rotation}
at $(2,1)$ gives
\[
 1=2s+Q\le 2/\sqrt c+(16+2d_X)/D.
\]
For $h=8$ use $c=24$ and $d_X=4+2\sqrt6$. For $h\ge16$ use
$c\ge8$ and $d_X>16$. Both right sides are strictly below one.
This also recovers the needed special case of \cite{dpw}.
\end{proof}

\subsection{Eight strictly weakly integral rings}
We give a short derivation of \cite[Theorem~1.1]{wdl}.
Assume $D$ integral with some $d_X$ irrational. Every conjugate of
the dimension row has the same squared length $D$, so all its
entries attain the Perron bound in modulus. They are real, hence
$d_X^2\in\Z$ for each $X$. Equality in the triangle inequality
makes the conjugating signs multiplicative on constituents.
We obtain a grading by the square classes of the $d_X^2$, with
integral neutral category. The support is an elementary abelian
two-group. Each component has the same dimension $M$, so each
squarefree representative divides $M$.

If there are four components the neutral rank is at most three.
By \eqref{eq:small-subrings} only $M=6$ has enough squarefree
divisors. The other three components would each be singletons
of the same dimension, impossible. Hence there are two components,
and the neutral rank is at least three by the bound $d_X^2\ge2$
in odd degree.

At neutral rank three only $M=6$ works, with three odd simples of
dimension $\sqrt2$. The unique nonidentity line fixes all of them
since $XX^*$ must contain both lines. It also fixes the remaining
simple of dimension two, contradicting Lemma~\ref{lem:allfixed}.
At neutral rank five Proposition~\ref{prop:corank} and
\eqref{eq:oneoutside} give $(1,7)$ and $(2,69)$, with $h=0$.
These are realized by the Tambara--Yamagami construction
\cite{nearTY} and the extension of $\Rep(H_8)$ in
\cite[\S7.1, Tables~3--4]{modelsCLS}. A second construction
of $(2,69)$ is in Lemma~\ref{mod:swap}.

At neutral rank four the dimensions in \eqref{eq:small-subrings}
give three possibilities.
\begin{itemize}
\item At twelve the three lines fix the simple of dimension
three and both odd simples. This is impossible by
Lemma~\ref{lem:allfixed}.
\item At ten the neutral ring has two lines and two self-dual
twos $U,V$, fixed by the involution $g$, with
$U^2=\one+g+V$ and $V^2=\one+g+U$. The involution must swap
the two odd simples by Lemma~\ref{lem:allfixed}. Both have
dimension $\sqrt5$. Since $gU=U$ each column of the action of
$U$ is constant, and its sum is two. Likewise for $V$.
\item At four there are four lines and the two odd simples
have dimension $\sqrt2$. They form one orbit with stabilizer
of order two by reciprocity. For either $C_4$ or $C_2^2$ this
determines the action up to group automorphism.
\end{itemize}
In the last two cases one may take either duality on the odd
pair. Reciprocity now determines every odd product. At ten the
two rings are $(1,10),(1,26)$ and at four they are
$(1,1),(1,3),(1,9),(1,20)$. Their models from the Ising and
$\mathrm{SO}(5)_2$ categories and zesting are given in
\cite[\S\S3.6, 4.3, 4.5--4.6]{lpr}, see also
Section~\ref{mod:twists}.
Together with Theorem~\ref{thm:integral} this proves the
degree-one count of Theorem~\ref{thm:main}.

In particular $D\le168$ in the weakly integral case. Only
$\Rep(\mathrm{PSL}_2(7))$ attains equality. The squarefree
values are six and ten. They give the two pointed rings and
$\mathrm{TY}(C_5)$. Inspection of the dimensions in
Table~\ref{tab:models} also rules out $84$.
 \section{Four invertibles}\label{sec:fourlines}
Assume from now on that $D$ is quadratic irrational and that
$|G|=4$. We have a positive conjugate and a commutative ring by
Theorems~\ref{thm:exceptions} and~\ref{thm:noncomm}. The two
noninvertibles form two fixed points or one orbit.

\subsection{Two fixed points}
\begin{proposition}\label{prop:fixedfour}
In the fixed case $G=C_2^2$ and the ring is $(4,249)$.
\end{proposition}
\begin{proof}
Write $P=\sum_{g\in G}g$. The dimensions $x=d_X,y=d_Y$ are
distinct. Otherwise some exterior product has no line summand
and forces the common dimension integral. Thus both objects are
self-dual. By reciprocity
\begin{equation}\label{eq:fixed}
 X^2=P+aX+bY,\qquad XY=bX+jY,\qquad Y^2=P+jX+eY.
\end{equation}
Here $b,j>0$ by Proposition~\ref{prop:corank}, so $x,y>2$ and
both are irrational by $xy=bx+jy$. Both objects occur in
squares, so the adjoint subcategory is the whole category
and $x,y\in K$. There are three characters
of codegree four, the nontrivial characters of $G$ extended by
zero. Besides the dimension pair there is one rational row $\psi$.

If $g$ has order four, neither $I(g)$ nor $I(g^{-1})$ can
contain a label of one of the three group characters. Indeed the
twist-one mass is $D/4$ as in \eqref{eq:orbitmass} and the
overlap with $I(\one)$ is two. One such label would exhaust
the mass by itself. The dimension labels have no $g$ or $g^{-1}$
in their restrictions, since their evaluations at the three
group characters are one by \eqref{eq:uv}. Together with unit
multiplicity one, finite Fourier inversion forces the pointed
part to be just the unit.
So both must contain $A_\psi$ twice, contradicting
$\langle I(g),I(g^{-1})\rangle=2$.

Now $G=C_2^2$. For $T=X,Y$ the left and right identifications
$gT\simeq T\simeq Th$ give a projective action of $G\times G$
in the trivialization of the pointed associator from a fixed
point. Write these maps $L_g$ and $R_h$. Suppressing
reassociation, define the mixed commutator by
\[
 L_g(1\otimes R_h)=B_T(g,h) R_h(L_g\otimes1).
\]
It is a bicharacter, since the scalar discrepancies in composing
two left or two right maps cancel. Dualizing and inverting gives
$B_{T^*}(h^{-1},g^{-1})=B_T(g,h)$. Hence it is symmetric and
$g\mapsto B_T(g,g)$ is a character, trivial on some nonidentity
$g$ which may depend on $T$. On
$\langle g\rangle^2$ the cocycle is a coboundary since the
commutator is trivial. Consequently $T$ underlies a simple
$(\one+g)$-bimodule. Its dimension in the dual category shows
that $x/2,y/2$ are algebraic integers.

The two exterior entries of $\psi$ are nonzero by \eqref{eq:fixed}
and have opposite signs by orthogonality, since $x,y>2$.
Write them as $dm,-dn$ with $m,n>0$ coprime. Then $ny-mx=4/d$
and $2/d$ is an integer. Put
\[
 S_0=m^2+n^2,\quad F_0=S_0+(2/d)^2,\quad f=d^2F_0,\quad
 L=nx+my .
\]
Thus $f$ is the codegree of $\psi$. By $xx'+yy'=-4$,
\[
 LL'=-4F_0,\quad D=(L^2+4F_0)/S_0,\quad D/D'=-L/L'.
\]
The conjugate vacuum has restriction $\one+z(nX+mY)$ with
$z\in\Z_{>0}$, since all four complementary rows take value
one there by \eqref{eq:uv}. Thus
\begin{equation}\label{eq:fixedL}
 L^2=4F_0 zL+4F_0,\qquad K=\Q\big(\sqrt{F_0(F_0z^2+1)}\big),
 \quad s=\tfrac14-1/f,\quad p:=1/D<s/(2+4F_0z^2).
\end{equation}
The bound uses $sD=2+zL$.

Let $\epsilon=\nu_X$, $\delta=\nu_Y$. Since all four lines have
positive indicator, inversion at the unit gives
\[
 Q=1-(4+dm\epsilon-dn\delta)/f,\qquad
 y_0=p(4+\epsilon x+\delta y)\le\sqrt{6p}.
\]
Here $y_0$ denotes the positive-place value of the second
rotation coefficient of Section~\ref{sec:rotation}. Apply
Lemma~\ref{lem:rotation} at $(0,1)$ and $(2,1)$ respectively,
with $c$ the quadratic conductor:
\begin{equation}\label{eq:fixedmodes}
 \begin{aligned}
 Q&\le1/\sqrt c+2y_0&& (c\text{ odd}),\\
 2s+Q&\le2/\sqrt c+4p+2y_0&& (c\not\equiv1\pmod 8).
 \end{aligned}
\end{equation}

If $d=1$ and $f$ is even, both $m,n$ are odd. The row $\psi$
is then alone modulo two since $x/2,y/2$ are integral. Its mass
$1/f$ is not integral there. For odd $f$ use
Lemma~\ref{lem:coprime} to get $Q=1-1/f$ with $f\ge9$.
Now $p<(f-4)/(16f^2)\le5/1296$. In odd conductor the first
bound is below $.752$, in even conductor the second is below
$1.028$ whereas $2s+Q\ge7/6$.

Thus $d=2$. Write $F=F_0$. We have $p<(F-1)/(16F^2z^2)$ and
\[
 Q\ge 1-\frac{2+\sqrt{2(F-1)}}{2F},\qquad
 2s+Q\ge\frac32-\frac{3+\sqrt{2(F-1)}}{2F}.
\]
For $F\ge17$ apply the first bound in \eqref{eq:fixedmodes}
at $c\equiv1\bmod8$, hence $c\ge17$, and the second at all
other $c$. Both fail already at $F=17,z=1$ and improve thereafter.
For $6\le F<17$ the same estimates exclude $z\ge5$. Indeed
$2s+Q\ge1$ by $m+n=3$ at six and $3+\sqrt{2(F-1)}\le F$
thereafter, while $2/\sqrt5+4p+2\sqrt{6p}<.988$.
For $c\equiv1\bmod8$ we have $Q\ge 7/12$ and
$1/\sqrt{17}+2\sqrt{6p}<.335$.

For $6\le F<17$ try both orders of $(1,2),(1,3),(2,3)$ and
$1\le z\le4$. Apply $\psi$ to \eqref{eq:fixed} and compare
coefficients of $L$ in $xy=bx+jy$ to obtain
\[
 \begin{gathered}
 t=\frac{4Fzmn+2(n^2-m^2)-2m^2S_0}{S_0^2},\qquad
 b=tn,\quad j=(t+2)m,\\
 ma=2m^2-2+bn,\qquad ne=2+jm-2n^2 .
 \end{gathered}
\]
Integrality and $b,j>0$, $a,e\ge0$ leave only
$(m,n,z,c)=(2,1,2,24),(3,1,3,44)$. Both violate the second
bound since $2s+Q\ge1$, $c\ge24$ and $z\ge2$.

Finally $F=3$, $m=n=1$, $y-x=2$, $s=1/6$,
$p<1/(72z^2)$. Three ramifies by \eqref{eq:fixedL}, hence
$c\ge12$, and $c\ge33$ if $c\equiv1\bmod8$. For $z\ge2$
the bounds exclude $Q\ge2/3$. The remaining signs
$(\epsilon,\delta)=(1,-1)$ give $Q=1/3$, $y_0=2p$, again
impossible in \eqref{eq:fixedmodes}. Thus $z=1$,
$(a,b,j,e)=(2,2,4,4)$. This is $(4,249)$, realized by the
signed swap of Lemma~\ref{mod:swap}.
\end{proof}
 \subsection{One orbit of size two}
Write $G=\{\one,h,g,gh\}$ where $h$ fixes $X$ and $gX=Y$.
The product $XX^*$ has pointed part $\one+h$. The remaining
rules follow by the action of $G$ and duality. We use the notation
of \cite{mengKlein} with the group specified when necessary:
\[
\begin{array}{lll}
 R(m,n)&X=X^*,\quad Y=Y^*& X^2=\one+h+mX+nY,\\
 R'(M)&X^*=Y&XY=\one+h+M(X+Y).
\end{array}
\]
\begin{theorem}\label{thm:transitive}
For $D$ irrational the list up to exchanging $X,Y$ is
\[
\begin{array}{c|ll}
 G&\text{self-dual}&\text{dual pair}\\\hline
 C_4&R(2,0),\ R(2,2)&\text{none}\\
 C_2^2&R(2,0),\ R(6,4)&R'(2),\ R'(4).
\end{array}
\]
\end{theorem}

The key to treating both groups together is that at each positive
parameter surviving our bounds, a rotation inequality is an
equality. The equality determines the second indicators needed to
distinguish the groups.

\begin{proof}
If one self-dual parameter vanishes, take $n=0$. Then
$\one,h,X$ form a rank-three subcategory, giving $m=2$ by
\cite[Theorem~1.1]{ostrik3} and irrationality. Take positive
parameters henceforth. Write $m=M+k$, $n=M-k$ with $0\le k<M$
in the self-dual case, exchanging $X,Y$ if needed, and take $k=0$
in the dual-pair case. Put
\[
 t=\sqrt{M^2+2},\qquad d=d_X=d_Y=M+t,\qquad D=4td.
\]
Thus $d^2=2+2Md$, $\Tr_K(1/D)=1/4$, and
$\widehat x=-M/(4t)$, where the hat takes the difference of
the two embeddings.

\paragraph{The cubic spaces.}
For $V=X,Y$ the left and right actions of $h$ on $V$ anticommute.
Indeed the existence of the fixed object trivializes the
associator on $\langle h\rangle$. If the two chosen identifications
$hV\simeq V\simeq Vh$ commuted, we could normalize their squares
and obtain a simple $(\one+h)$-bimodule of dimension $d/2$
in the Morita dual. Its norm $-1/2$ makes that impossible.
The mixed commutator on $\langle h\rangle^2$ is a sign, so
it must be $-1$.

On $\Hom(\one,V^{\otimes3})$ insert $hh\simeq\one$ between
two adjacent factors and contract by these identifications. Use
cyclic rotation to define the other two operators. Moving the
cut past the unused leg transports the insertion to the next
pair, using the pivotal identification with the double dual
also for $V^*\ne V$. Each square
is scalar, and any pair anticommutes by the commutator at the
shared factor. Normalize the first square to one and rotate.
The three Clifford generators act on a sum of two-dimensional
modules of two types, preserved by rotation since the volume
element is fixed. On either type the cyclic permutation is
implemented by a matrix of order three and trace $-1$. For
generators $a,b,c$ take $(-1+ab+bc+ca)/2$ or its inverse.
The remaining operator on the multiplicity space has cube one.
Thus the cubic dimension is even and the real part of the
rotation trace is at most one quarter of that dimension. The
dimensions for $X,Y$ are $m,n$ or $M,M$, respectively. Hence
\begin{equation}\label{eq:fourcubic}
 M,k\in\Z,\qquad M\equiv k\pmod2,\qquad
 u:=\Re\nu_3(X+Y)\le M/2 .
\end{equation}

\paragraph{The conductors.}
The two rows with $h=-1$ vanish on $X,Y$ and have codegree
four. The two with $h=1$, $g=-1$ take opposite values on
$X,Y$. The $X$ values are $k\pm\sqrt{k^2+2}$ in the self-dual
case and $\pm\sqrt{-2}$ in the other. If $k>0$, their codegrees
are $4\sqrt{k^2+2}(\sqrt{k^2+2}\pm k)$ and lie in $K$ by
Lemma~\ref{lem:columns}. At $k=0$ both codegrees are eight.
Lemma~\ref{lem:projection} gives for the conductor $c$ of $K$
\begin{equation}\label{eq:fourproj}
 \frac{M^2}{M^2+2}+\frac{k^2}{k^2+2}\le\frac{16}{c}.
\end{equation}

If $M$ is even, $M=2$ gives $c=24,k=0$.
At $M\ge4$, $c$ is a multiple of eight, with $c\le18$, hence
$c=8$. Since the unit is the only line of cube one,
$W=(1+du)/D$. Lemma~\ref{lem:third} at $(l,m,h)=(3,0,1)$,
using $\eta(3)=-1$, gives
\begin{equation}\label{eq:sharpfour}
 \frac{3M}{4t}\le\frac{M-u/2}{t}
       =|3\widehat x+\widehat W|
       \le\frac2{\sqrt8}.
\end{equation}
Thus $M\le4$. At four equality holds, $u=2$, and $k=2$
would put $\sqrt6$ in $K=\Q(\sqrt2)$. Again $k=0$.

If $M$ is odd then $M\ge3$, $k\ge1$ and $M^2+2\equiv3\bmod8$.
Thus $c\ge12$. Equation~\eqref{eq:fourproj} gives $c=12$,
$k=1$. Write $t=r\sqrt3$. Use the normalized differences $v,w$
of the two dimension labels and the two labels with $g=-1,h=1$,
in each case putting the larger codegree first. Both are
twist-fixed and of diagonal type the character of conductor
twelve. On their span the matrix of the compression of
$4\sqrt3\,S$ is
\[
 B=\begin{pmatrix}-M/r&-1\\-1&j\end{pmatrix},\qquad
             j\in\Z,\qquad \|B\|\le2 .
\]
Indeed the difference from the vacuum gives the first column.
For the last entry put $z=\psi(FA_\psi)/(12+4\sqrt3)$ at
$\psi(X)=1+\sqrt3$. Then $j=4\sqrt3(z-z')$ is integral since
$1/(12+4\sqrt3)=(3-\sqrt3)/24$ and $\psi(FA_\psi)\in\Z[\sqrt3]$.
The bound is \eqref{eq:unipotent}. Now $j\le1$ by $2I-B\ge0$,
and $(2-M/r)(2+j)\ge1$ by $2I+B\ge0$. Thus $M/r\le5/3$,
or $M\le5$. Only $M=5$ works, with $r=3,j=1$ and
$B(3,1)^{\mathsf T}=-2(3,1)^{\mathsf T}$.

\paragraph{Equality and the second rotation.}
In all three cases define a vector $v_*$ of the quadratic
diagonal type by
\[
 \begin{array}{c|ccc}
 M&2&4&5\\ \hline
 v_*&v&v&3v+w\\
 \text{operator attaining its compression bound}&S&3S+Z&S .
 \end{array}
\]
Here $v$ always denotes the normalized difference of the dimension
labels. For instance at $M=2$ one has
$|\widehat x|=1/\sqrt{24}$. At two write $2^a\Vert c$.
Since $a\ge2$ the indicated
operators compress to zero off $E_a$ at two by \eqref{eq:kernel}
and the local formula for odd exponents in Lemma~\ref{li:shell}. Equality puts
$v_*$ in $E_a$, where the compression of $R_2$ vanishes. In
particular $\langle v_*,R_2v\rangle=0$ since the local
projection commutes with the representation, even when only
$3v+w$ is known to lie in $E_a$. For $v_*=v$, all
induction coordinates of $R_2v$ vanish since by
Lemma~\ref{lem:projection} their projection already has
inverse diagonal type and twist one.

Set $A=\sum_{s\in G}\nu_s$, $\epsilon=\nu_X$ and $\delta=\nu_Y$.
We have $\nu_h=1$, and $A=2$ in the cyclic case.
In the Klein case $I(g)$ and $I(gh)$ have overlap two. All
their squared twists are respectively $\nu_g,\nu_{gh}$ by
\eqref{eq:insert}, so these are equal and $A=0$ or $4$.
We have
\[
 \langle v,R_2 v\rangle=\widehat y
       =\frac{-AM+2(\epsilon+\delta)}{4t}.
\]
For $M=2,4$ the two further rows have codegree eight.
For self-dual objects their indicator evaluations differ by
$2\sqrt2(\epsilon-\delta)$. They must lie in $K$ and be
fixed by its conjugation, so $\epsilon=\delta$. Thus $M=2$
requires either $A=2$ and positive exterior signs, or $A=0$
and a dual pair. At $M=4$ the equation forces $A=0$ and a
dual pair. At five the additional coefficient is
\[
 \langle w,R_2v\rangle=
      \frac{-(4-A)+2(\epsilon-\delta)}{4\sqrt3}.
\]
Consequently $\langle3v+w,R_2v\rangle=0$ gives
$\epsilon=1+A$, forcing $A=0$. This proves all the exclusions.

\paragraph{Realizations.}
The two axis rings are the half-$E_6$ category times
$\Vec_{C_2}$ and its fermionic zesting, $(2,53)$ and $(2,2)$.
The cyclic $R(2,2)$ is the full module category for
$(G_2)_4\subset(D_7)_1$, giving $(2,4)$
by \S\ref{mod:conformal}.
For the Klein group, $R(6,4)$ is the quantum subgroup category
$\cC_{4,8,4}$ and $R'(2)$ is obtained by de-equivariantization
from $(C_2\times C_4)+8$
\cite[Proposition~5.1 and Corollary~5.8]{mengKlein}. These give
$(6,345)$ and $(2,49)$ by \S\S\ref{mod:conformal}
and~\ref{mod:lift8}. For the last one, $R'(4)=(4,155)$,
we give a construction in Theorem~\ref{thm:construct4}.
\end{proof}
 \section{Five invertibles}\label{near:section}
Write $G=C_5$ additively. Denote the line indexed by $g$
by $L_g$, also writing $g$ when unambiguous.
The remaining simple $X$ has
\[
 gX=Xg=X,\qquad X^2=\sum_{g\in G}g+mX .
\]
Write $d=d_X$, $d'=-5/d=m-d$, $D=5+d^2$.

\begin{theorem}\label{near:five}
The only multiplicities are $0,5,40$. At $40$ every invertible
lifts to the center, the Frobenius--Schur exponent is $30$,
and $\nu_2(X)=-1$ in the positive conjugate.
\end{theorem}

The three realizations are the Tambara--Yamagami model
\cite{nearTY}, the cyclic near-group model \cite[Example~13.8]{modelsIzumi},
and the construction below. We build on the
stretched near-group analysis of \cite{nearSWY}, deriving the
decompositions and moments here. For positive multiplicity and
irrational dimension we prove the lifting statement at every
odd prime order in Proposition~\ref{near:primelift}.

\subsection{The unitary model for \texorpdfstring{$m=5$}{m = 5}}\label{near:unit-five}
For clarity we correct the value of $d$ printed in
\cite[Example~13.8]{modelsIzumi} (arXiv version). Put
$w=e^{2\pi i/5}$, $z=\sqrt5$, $d=(5+3z)/2$, so $d^2=5+5d$.
Use the parameters of \cite[Lemma~7.4 and Theorem~9.1]{modelsIzumi}
\[
 \langle h,k\rangle=w^{hk},\quad a(h)=w^{2h^2},\quad c=-1,
 \qquad z b(h)=w^{-h^2}-(1+z/d)[h=0].
\]
They satisfy $a(h+k)w^{hk}=a(h)a(k)$, $c^3\sum a(h)=z$,
$\overline{b(h)}=a(h)b(-h)$,
$|b(h)|^2=1/5-[h=0]/d$ and
\[
 \sum_g w^{gh} b(g)=-z\overline{b(h)},\qquad
 \sum_g b(g+h)b(g+k)\overline{b(g)}
   =w^{-hk}b(h)b(k)+1/(dz).
\]
The first sum follows by completing the square. For the second,
a zero shift follows from the squared moduli and the first sum.
After multiplication by $z^3$ both sides, at $h=1$ and
$k=1,2,3,4$ respectively, are
\[
    5/d+z w^2,\quad 5/d+z w^{-2},\quad
    5/d+z w^2,\quad 5/d+z w^{-1}.
\]
This is obtained by $w^4=-1-w-w^2-w^3$, $z=1+2(w+w^{-1})$.
Simultaneous negation of the shifts preserves the sum and doubling
conjugates it. Inversion of $G$ preserves the parameters and acts
by an actual involution on Izumi's generators, sending
$S_g,T_g$ to $S_{-g},T_{-g}$ by \cite[Lemma~13.1]{modelsIzumi}.

\subsection{The constituents over a line}\label{near:over-line}
Write $C_p+m$ for the same rule with $G=C_p$ at any odd prime
$p$. Then $d^2=p+md$, $d'=m-d$ and $D=p+d^2$. Work in a positive conjugate
by Lemma~\ref{lem:twodim}. Half-braidings transport under Galois
conjugation, and twist orders are unchanged. For $m>0$ the adjoint
subcategory is the whole category, so the pivotal structure is unique.

The rank-one module on $X$ trivializes the pointed associator,
so for $g\ne0$ the $j$th indicator of $L_g$ is $[p\mid j]$.
Fourier inversion of the twist moments on $I(g)$ gives each
$p$th root weight $D/p$ and no other twists. Also
$\langle I(g),I(h)\rangle=p[g=h]+1$ by adjunction.
Consequently $I(g)$ is a sum of $p+1$ distinct simples, since
at least $p$ squares of positive multiplicities sum to $p+1$.
The same count holds for $I(0)$ by commutativity, all twists
there being one.

Each nontrivial group character $\chi$ extends by zero on $X$
with codegree $p$. If $d$ is irrational, then
$\dim A_\chi=D/p\in\Z+\Z d$ forces $m=pn$ with $n\in\Z$.

Return to $p=5$. If $d$ is integral, $(d-m)d=5$ forces $d=5,m=4$.
The character with $X\mapsto-1$ gives a central label
of dimension five in $I(0)$. Its restriction contains the unit
once, so consists of all five lines. This accounts for every
pairwise overlap. For $g\ne0$ one other label at twist one
has dimension one, and the other four have dimension six and
restrict to $g+X$. Indeed the weight per twist is six and no
second label can contain two different lines. In $I(0)$ the
four labels besides the common one and the unit have dimension
six by their codegree five, so also restrict to $\one+X$.
The twenty labels of dimension six cancel in the second twist
moment of $I(X)$, as each fifth root occurs four times.
The remaining labels $W$ restrict to $u_W X$ with
$\sum u_W^2=(30^2-5^2-5-20\cdot6^2)/25=6$.
Thus
\[
       30\nu_2(X)=5\sum u_W^2\theta_W^2 .
\]
Equality in the triangle inequality forces $\theta_W^2=\pm1$
with a common sign. This contradicts
Lemma~\ref{lem:prime} at three since $D=30$.

\subsection{A quadratic unit}
Suppose $d$ irrational and $m>0$, so $m=5n$. Assume $n\ge2$.
For the field discriminant $c$,
Lemma~\ref{lem:projection} gives
\[
    c\le (1/D'-1/D)^{-2}=25+20/n^2\le30 .
\]
Since $5(5n^2+4)$ has valuation one at five, $5\mid c$.
This forces $c=5$ and $s^2=5n^2+4$ for an integer $s>0$.
If $n$ were odd, the norm $25s^2$ of $D$ would be odd.
Lemma~\ref{lem:coprime} would then give
$1+\nu_2(X)d=1$ or $D/D'=1+nd$, both impossible.
Thus $n$ and $s$ are even. Put
\[
 \phi=(1+\sqrt5)/2,\qquad
 u=d/\sqrt5=(s+n\sqrt5)/2=\phi^h,\qquad
 \alpha=D/5=1+u^2=2+nd .
\]
Indeed $u$ is a totally positive unit, so $h$ is even.
Such units are generated by $\phi^2$ since the trace of any
one greater than one is an integer at least three.
Since $\phi$ has order three modulo two and $u\in\Z[\sqrt5]$,
$6\mid h$. Conversely the coefficients of
$\phi^{6j}=(9+4\sqrt5)^j$ show that either $(n,s)=(8,18)$
or $n\ge144$.

\subsection{Lifting from the principal block}
\begin{proposition}[Central lifts at odd prime order]\label{near:primelift}
Let $p$ be an odd prime. In any complex fusion category with
near-group rule $C_p+m$, $m>0$, and irrational Frobenius--Perron
dimension $d$ of the noninvertible simple, every invertible has
a unique lift to an invertible object of the center.
\end{proposition}
\begin{proof}
Use Section~\ref{near:over-line} for this $p$, with $m=pn$ and
$n>0$. Every two distinct lines $g,h$ share one label, called an
edge. Its restriction is $L_g+L_h+nX$, since at a nonzero
endpoint these two lines exhaust the constant term of the
twist weight $D/p=2+nd$ in the basis $1,d$. Thus the $p-1$
edges over each $g$ are distinct. The remaining pair restricts to
\[
 L_g+b_g X,\quad L_g+(n-b_g)X,\qquad 0\le b_g\le n/2.
\]
For $g\ne0$ this follows from the one unused twist weight.
At zero the pair consists of the vacuum and its Galois translate
$B$, of dimensions $1,D/D'=1+nd$, since the $p-1$ other labels
in $I(0)$ have dimension $D/p$ and hence are the edges. Thus $b_0=0$.

The principal geometric block $\cB$ of the center at $p$ has
defect one, since $D=p(2+nd)$ and $d$ reduces to zero. For any
nontrivial group character $\chi$, its codegree $p$ therefore
gives $SA_\chi=S_pA_\chi$ with support exactly $\cB$ by
Corollary~\ref{lem:modblock}. The entries $\chi(FY)/p$ are
nonzero precisely on edges and pairs, as two $p$th roots cannot
sum to zero. All twists in $\cB$ are $p$th roots. The twist-one
positions are exactly those of $I(0)$, since the edge over $0,g$
exhausts that weight for $g\ne0$.

Let $E_{\cB}$ be the coordinate projection. Both $E_{\cB}$ and
$S_{p'}$ commute with the local action at $p$, so the compression
$E_{\cB}S_{p'}|_{\cB}$ also commutes with that action. It preserves
the twist-one space there, since $\Theta_p=\Theta$ on $\cB$.
The plane of $\one,B$ is preserved as well, since $S_{p'}$ is
unitary and fixes the $p-1$ other induction labels by
Lemma~\ref{li:support}. On this plane the local diagonal
$H_p(a)$ interchanges the two labels at nonsquares and fixes
both at squares modulo $p$ by \eqref{eq:galois}.
Indeed $p$ ramifies in $\Q(d)=\Q(\sqrt{p(pn^2+4)})$, so inertia
acts through the unique quadratic character modulo the $p$-part
of $N$, namely the Legendre symbol. Hence $z=\one-B$ spans the
nontrivial eigenspace there and the compression takes it to
$\lambda z$. Since $z$ is supported on $\cB$ and $E_{\cB}$
commutes with $S_p$, so is $S_pz$, and
\[
      E_{\cB}Sz=\lambda S_pz.
\]
The vacuum column and its conjugate agree at the edges. Use
$(1+b_g d')/D'=(1+(n-b_g)d)/D$. Thus the displayed vector
vanishes at the edges and has entries $\pm(n-2b_g)d/D$
on the pair over $g$. In particular $\lambda\ne0$.

Write $M=nd/(D|\lambda|)$. The largest modulus of a
coordinate of $S_p z$ is $M$, attained on both members of the
pair at zero. These have twist one. In the local representation
$z$ is fixed by $\Theta_p$ and has diagonal character of conductor
$p$. Projecting onto the $\Theta_p$-fixed space by $\Pi$,
Lemma~\ref{li:projection} at $l=1$ gives
\[
       2M^2\le\|\Pi S_p z\|^2\le 2/p.
\]
But $S_p z$ has squared norm two and is supported on at most
$2p$ paired positions. Thus all $2p$ entries have modulus
$1/\sqrt p$, forcing every $b_g=0$. The simple restricting
to $L_g$ is therefore the unique invertible lift of $g$.
\end{proof}

Return to $p=5$ and $n\ge2$ with $s,u,\alpha$ as in the
quadratic unit calculation. Retain $B$ for the nontrivial
member of the pair at zero. Call labels outside $\cB$ pure,
since each restricts to a multiple of $X$.

\subsection{Three twist moments}
Write $\gamma_g$ for the unique invertible lift of $g$.
It belongs to $I(g)$, whose edge over $0,g$ already uses up
the twist-one weight when $g\ne0$. Thus $\theta_{\gamma_g}
=\kappa^{g^2}$ with $\kappa$ a primitive fifth root, by the
quadratic form on invertibles. The monodromy of $\gamma_g$
with the edge over $0,h$ is $\kappa^{gh}$, by bilinearity in
$g$ and balancing at $g=-h$ (the edge moves to $-h,0$).
Consequently the edge over $a,b$ has twist $\kappa^{ab}$.
The label $B$ centralizes all $\gamma_g$ since its translate
is the other member of the pair at $g$.

The pointed factor is nondegenerate, so the center splits
as its product with its centralizer \cite[Theorem~8.21.4(i)]{EGNO}.
In the centralizer we have $\one,B$, the two edges over
opposite lines, and pure labels $W_j$ of twists $\eta_j$
and restrictions $v_jX$. Put $M_r=\sum_j v_j^2\eta_j^r$,
$\nu_r=\nu_r(X)$, and $\varepsilon=(1+2\kappa+2\kappa^{-1})/\sqrt5
\in\{\pm1\}$. By dimensions and the twist moments of $I(X)$,
\begin{equation}\label{near:moments}
 M_0=2+2n^2,\qquad M_r=-n^2/2+\varepsilon_r s(\nu_r-n/2)
 \quad(5\nmid r),
\end{equation}
where $\varepsilon_r=\varepsilon$ for $r\equiv\pm1$ and
$-\varepsilon$ for $r\equiv\pm2$ modulo five.
Indeed $5\alpha^2=1+u^4+2\alpha^2+d^2M_0$, and
\[
 D\nu_r=\varepsilon_r\sqrt5\big(nu^2+
                n\alpha(\kappa^r+\kappa^{-r})+dM_r\big)
\]
by summing over the five translates. This recovers
\cite[Theorem~4.12]{nearSWY} in our case.

Let $A,B_2,C$ be the rational Galois means of $\eta,\eta^2,\eta^3$
for a root of unity $\eta$. With $L=3A+B_2+2$ and $J=1+B_2-A$,
\[
  -3L\le C-4A-3\le-L,\qquad
  -J\le C+2A\le3J .
\]
Equality at the first upper bound occurs just at orders $1,2,3$.
To see this use $A=\mu_{\rm ar}(h)/\varphi(h)$ for order $h$,
where $\mu_{\rm ar}$ denotes the M\"obius function.
Check $h=1,2,3,6$ directly. At $4\mid h$ one has $A=C=0$
and $B_2\ge-1$. Otherwise $|A|\le1/4,\ |C|\le1/2$, with
$B_2=A$ for odd $h$ and $B_2=-A$ for even $h$.
These bounds suffice by substitution, since the potential
extra equality at even $h$ would require $A=-1/4$, impossible
for twice an odd order.

Sum with weights $v_j^2$. At $\varepsilon=1$ use $L\ge0$
and at $\varepsilon=-1$ use $J\ge0$ to get respectively
\[
  (n+\nu_2)s\le 4+2n^2,\qquad
  (n-\nu_2)s\le 2+2n^2 .
\]
Both fail for $n\ge144$ since $s>\sqrt5 n$. Thus $n=8$,
and the inequalities force $\nu_2=-\varepsilon$.

Finally the rational mean of $\nu_3$ is $(3b-40)/2$, with
$b$ the multiplicity of the eigenvalue one on
$\Hom(\one,X^3)$. Hence the rational mean of $M_3$ is
$-32$ modulo $27$ by \eqref{near:moments}. The two intervals above give
\[
\begin{array}{c|rrr|c}
 \varepsilon&M_0&M_1&M_2&\text{range for the mean of }M_3\\\hline
 1&130&-104&58&[-44,-32]\\
 -1&130&40&-86&[-84,-68]
\end{array}
\]
Only the first case survives, with equality at the upper bound.
Thus the pure labels in the centralizer have twist orders $1,2,3$,
with respective weights $1,81,48$ by the first three columns
of moments. This gives exponent $30$ \cite[Theorem~5.5]{NS}
and proves
Theorem~\ref{near:five}.
 \section{Positive quadratic dimension with small invertible group}
\label{quad:positive}

Assume $K=\Q(D)$ is quadratic, the universal grading trivial and
the ring commutative. Work in a positive spherical conjugate.
We treat $|G|\le3$, omitting free actions by groups of order two
or three. We allow Fibonacci objects. We use the pair notation
of Section~\ref{sec:pair}, with
\[
   P=P_1,\qquad P'=P_\sigma,\qquad D=bP_n,\qquad
   \Delta=x'-x,\qquad \gamma=y'-y,\qquad Q=y+y'.
\]
Here $P,P'$ are induction labels and $P_n$ is the algebraic
integer of Section~\ref{sec:pair}. In particular
$D/D'=u^n$, $n>0$, and $s=C_n/b$.
Let $w_h$ denote the mass $1/F+1/F'$ of a pair of index
$h$, counting pairs separately even when they coincide. Put
\[
 L_0=\sum_{\rm pairs} w_h^2+2\sum_{\rm static}1/f^2,\quad
 q(s,L_0)=\max\left\{\frac13-2s,2s-1,3L_0-1-s,
                -3+4s+\frac{2(1-s)^2}{1-L_0}\right\}.
\]
Lemmas~\ref{lem:projection}, \ref{lem:rotation} and~\ref{lem:constant}
give
\begin{align}
 &c\sum_{\rm pairs}\rho_h w_h^2\le1,\qquad
 1-s\le2(1-L_0),\qquad q(s,L_0)\le Q, \label{quad:energy}\\
 &|\gamma|\le c^{-1/2},\quad
 |i\Delta-\eta(2)\gamma|\le(1+i/2)c^{-1/2}
      \quad(i=2,4;\ c\text{ odd}),\label{quad:odd}\\
 &2\Delta+|\gamma|\le2c^{-1/2}\qquad(c\text{ even}).\label{quad:even}
\end{align}
The bound on $|\gamma|$ in \eqref{quad:odd} is for odd $c$.
Using $|y|\le\sqrt{6x}$ and $\Delta=s-2x$ thus gives
\begin{equation}\label{quad:qupper}
 Q\le 2\sqrt{6x}+
 \begin{cases}
 \min(c^{-1/2},3c^{-1/2}-4\Delta),& c\equiv5\pmod8,\\
 c^{-1/2},& c\equiv1\pmod8,\\
 2c^{-1/2}-2\Delta,& 2\mid c .
 \end{cases}
\end{equation}

\subsection{The smallest codegrees}\label{quad:smallthree}
Codegree two is excluded by Lemma~\ref{lem:two}.
For a scalar row of codegree three assume only rank six and irrational $D$.
Theorem~\ref{li:three} and Lemma~\ref{lem:ordinary} give commutativity,
a unique such row in each order and a quadratic field
$K$ where three splits or ramifies. By Theorems~\ref{thm:qdes}
and~\ref{li:three} we may pass to a positive conjugate.

\begin{lilemma}[The split column, {\cite[Corollary~6.14 and Remark~6.16]{LI}}]\label{li:split}
If three splits, let $A$ be the induction label of the
codegree-three row. Then the twist-one part of $3SA$ is
$P+P'+2A-B$, where $B$ indexes a rational scalar row of
codegree $h\ge12$, and $s=1/h$.
\end{lilemma}

In Lemma~\ref{li:split} the rationality of the row at $A$
makes $3SA$ integral. Its squared norm is nine and its first
twist moment is six. The two remaining entries are signs.
Their twists sum to $-1$, so they are the primitive cube roots.
Hence
\begin{equation}\label{quad:three}
   z=A+(I+\Theta+\Theta^{-1})SA=P+P'+3A-B .
\end{equation}
By the twist relation $Sz=z$ since $A$ is self-dual.
Subtracting $3SA$ in \eqref{quad:three} after applying $S$
shows that $S(P+P'-B)$ equals $A$ on induction.
Put $v=(P+P'+2B)/\sqrt6$. On induction $\sqrt6\,Sv$
therefore equals $3S(P+P')-2A$. This gives entries $3/h,3/h,6/h$
at $P,P',B$, and $3\Tr_K(1/f_j)$ at each of the two remaining
positions $j$ outside $P,P',A,B$. The squared coordinates
of $Sv$ have first twist moment $\langle v,Sv\rangle=3/h$,
so their twist-one mass is at most $(1+3/h)/2$.
Since the last two positions have reciprocal mass $2/3-2/h$,
Cauchy--Schwarz gives
\[
      (1+3/h)/2\ \ge\ 9/h^2+3(2/3-2/h)^2 ,
\]
impossible for $h\ge12$.

Thus codegree three requires ramification. We determine its
ring directly in Section~\ref{quad:obthree}. In all enumerations
below we may therefore take every static codegree at least four.
Returning to the hypotheses of this section,
Lemma~\ref{lem:allfixed} leaves $G$ trivial or of order two
with its generator fixing exactly two simples.

\subsection{One moving pair and the integral dimension plane}
\label{quad:plane}
Write $f=(a,b_0,h,k)$ for the statics in increasing order,
$L=\lcm(f)$ and $A=Ls$. Let $v$ be the primitive nonnegative
integer direction of $d-d'$ in the simple basis. This difference
is nonnegative by Perron domination. In an integral basis of $K$
one obtains $d=b_1+\xi v$ with $b_1$ integral and $\xi$
an algebraic integer. Set $B=v^tv$ and decompose
$d=H+\alpha v$ with $H\perp v$. Let $P_0$ project orthogonally
onto the plane of $d,d'$, and put $\delta=B/s$. Then
\begin{equation}\label{quad:coordinates}
 H=P_0\one/s,\quad \|H\|^2=1/s,\quad
 \alpha\alpha'=-1/(sB),\quad
 \alpha^2=u^n/(sB),\quad \alpha+\alpha'=j/s,
 \qquad F(P')=\one+jv .
\end{equation}
Indeed $d,d'$ are orthogonal with squared norms $D,D'$.
This gives the first four formulas by projection.
By Lemma~\ref{lem:columns}, $F(P')-\one$ is in the plane,
with zero unit coordinate, and evaluation at $d$ gives
$j=s(\alpha+\alpha')$. In particular $j$ is a positive integer.

We will use the following constraints, where $\sim$ denotes
equality modulo rational squares:
\begin{align}
 &T_n-2=\delta j^2,\qquad L\mid T_n-2,\qquad
       A^2\mid T_n+2,\qquad
 s^2\le 1/c+4/L^2,\label{quad:scale}\\
 &\delta\mid L^2,\qquad \delta\mid\prod f_i,\qquad
 \delta\sim cB_n,\qquad
 \delta\prod f_i\sim\prod_{\text{static orbits}}|\disc L_i|.
 \label{quad:lattice}
\end{align}
Here $L_i$ is the character field of an orbit.
The first identity follows from \eqref{quad:coordinates}.
Since $D/f_i$ is the dimension of an object, it lies in
$\Z+\Z\xi$. The coefficient of $\xi$ in $D=d^td$ is
$B(\alpha+\alpha')=\delta j$, divisible by $L$.
Also $L^2\mid N_K(D)=(T_n+2)/s^2$, giving the next divisibility
and the last bound of \eqref{quad:scale} via $\Delta^2=s^2-4/N_K(D)$.

The integral plane lattice has basis $b_1,v$ since $v$ is
primitive and $(b_1)_0=1$. Its Gram determinant is $\delta$.
Projection of the full integer lattice onto the plane gives
its dual lattice by primitivity. The matrix $LP_0$ is integral
by subtracting the static orbit sums in character inversion.
Thus the quotient of the dual by the plane lattice has exponent
dividing $L$, proving $\delta\mid L^2$.
Projection onto the perpendicular space gives a lattice
of determinant $1/\delta$ for the Euclidean form, by completing
the plane basis and taking the Schur complement. The integral
form $\sum_{\rm static}\chi(X)\overline{\chi(Y)}$ on that
lattice has determinant $\prod f_i/\delta$, since each
orthogonal direction is rescaled by $f_i$.
Finally $(T_n-2)(T_n+2)$ is $c$ times a square. Apply
Lemma~\ref{lem:index} to the full discriminant, using the
finite index of the order in the product of its maximal orders,
to obtain the two squareclasses.

\subsection{Bounding the last denominator}\label{quad:denominator}
From $T_n\ge\sqrt{c+4}$ and $c\Delta^2\le1$,
$s(\sqrt{c+4}-2)\le1$. Since the four statics are at least
four and at least one exceeds four, $s\ge1/20$, giving
$c\le480$. In \eqref{quad:scale} use $c\ge5$, $L\ge h$
and the two bounds $s\ge1-4/a$ and $s\ge1/2-2/h$.
They give $a\le8$ and $h\le40$, respectively.

Here are two additional bounds valid for large $k$. If the
prefix is $4,5,5$ and $k>5$, then
\[
 Q\ge1/10-\sqrt{6/k}.
\]
The unit coefficient of $\nu$ is one. The fives contribute
$2/5$ by Lemma~\ref{lem:coprime}, the four contributes at most
$1/2$ by parity and Lemma~\ref{lem:constant}, and the last
contribution is at most $\sqrt{6/k}$ by Cauchy--Schwarz.

For prefix $4,4,h$, $h\le7$, $k\ge128$, $c\not\equiv1\bmod8$,
we have
\begin{equation}\label{quad:fours}
   Q\ge 1-b_h-\sqrt{6/k},\qquad
   (b_4,b_5,b_6,b_7)=(1/2,1/5,2/3,1/7).
\end{equation}
We justify this in detail. A rational four-row consists of
four signs. A conjugate pair of four-rows must be Gaussian.
Indeed for a quadratic pair of static codegree $f_i$ write
the rows as $(a_1\pm b_1\sqrt e)/2$ for fundamental discriminant
$e$. Then $|e|\|b_1\|^2=2f_i$ and $b_1$ is orthogonal to
the positive dimension vector, so $|e|\le f_i$.
For negative $e$ the entries of $b_1$ occur in opposite
pairs by duality, giving $|e|\mid f_i$. A cubic orbit at four
is impossible as its discriminant must divide $4^3$ and its
field is abelian.

Two rational four-rows of the same support, or a Gaussian pair,
sum to $2(\one-g)$ for a simple $g$. In the rational case the
two signs agree twice, and positivity of $d$ forces the second
agreement to be negative. In the Gaussian case use the real
part of squared norm two. Character inversion gives $g$
eigenvalues $-1$ on these rows and $1$ elsewhere. Thus $g$
is an involutive invertible fixing two simples by its trace.
By Lemma~\ref{lem:sign}, $\nu_g=1$, so this pair contributes
zero to the unit coefficient. If $h=4$ there must be such
a pair. Otherwise the three distinct rational supports would
meet pairwise in exactly two positions by orthogonality.
Their complements would be three disjoint pairs among five
nonunit positions.

If $h>4$ and the two rational supports differ, they give
different dyadic residue blocks. Neither block is a singleton
by reciprocal integrality. Odd statics split off, and a
rational six cannot share the residue of a four, as congruent
integer vectors have squared norms congruent modulo four.
The two dimension rows cannot occupy two different four-blocks
since two does not split in $K$ and each of the two residues
is rational. Hence one block consists just of a four and $k$.
Its sum has odd twist support after applying $S$ by
Lemma~\ref{lem:blocks}. Applying the replacement in
Lemma~\ref{lem:coprime} to that block yields
\[
              (\chi_4(\nu)-1)/4+(\chi_k(\nu)-1)/k=0.
\]
This is impossible since $\chi_4(\nu)$ is even and
$(1+\sqrt{6k})/k<1/4$. Thus a pair always contributes zero,
and \eqref{quad:fours} follows from the same parity, odd-row
and norm bounds as before.

For clarity we specify the small rational calculation giving
$k<1600$. Try the prefixes in the ranges above and the
fundamental discriminants $c\le480$. Put
$s_0=1-1/a-1/b_0-1/h$. In the range $k\ge1600$ take
$s\in[s_0-1/1600,s_0]$ and $L\ge1600$.
Use the lower endpoint for $s$ in \eqref{quad:scale} and
$s(\sqrt{c+4}-2)\le1$, and omit $2/k^2$ in the lower bound on
$L_0$. Evaluate the lower bounds of \eqref{quad:energy} by
using the weaker endpoint separately in each term.
In \eqref{quad:qupper} use $D\ge L^2s-2/s$ from the norm
and $D\ge(1+\lfloor\sqrt c\rfloor)/s$.
The only prefixes before the two additional bounds are
$(4,4,h)$ for $4\le h\le7$ and $(4,5,5)$. None survives them.

\subsection{Recovering the tensor}\label{quad:staticcheck}
The calculation is specified below. The files
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/spectra.py}{\code{checks/quadratic/spectra.py}}, \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/rows.py}{\code{rows.py}} and
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/static.py}{\code{static.py}} implement the successive steps. Running the
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/static.py}{last file} performs the whole calculation. The common arithmetic
in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/arith.py}{\code{arith.py}} uses integer square roots with outward
rounding to multiples of $10^{-12}$ in the preliminary bounds.

\begin{enumerate}
\item For $h\le k<1600$ use the preceding tests with the actual
$s,L,L_0$ and $\gcd(L,A^2)\mid4$ from \eqref{quad:scale}.
This gives $4,042$ choices of $(f,c)$.
For each parity of $n$ take the divisors $\delta$ in
\eqref{quad:lattice} with $s\delta$ integral and $\delta\sim cB_n$.
Discard $s\delta=1$ if $s\ge1/5$. In that case $v$ has one
nonzero entry, and $H$ has squared norm at least five from
the other five dimensions, with equality requiring five
invertibles.

Compute $T_1$ by continued fractions in $\Z[\sqrt{\operatorname{sf}(c)}]$.
The least positive Pell unit there is the desired unit or its
cube, since this suborder contains $2\cO_K$ and the units
modulo two at odd discriminant have order one or three.
Test the cube possibility at $c\equiv5\bmod8$ by
$T_3=T_1^3-3T_1$ and the Pell equation.
Iterate the reversible recurrence for $T_n$ modulo each prime
power in $\lcm(L,A^2)$ until the initial pair recurs.
Keep the indices satisfying \eqref{quad:scale}, combining by
the Chinese remainder theorem. Each nonempty set is a progression,
checked directly for each period. For its least positive index
lowered to $12$ if larger, put $T=T_{\min(n,12)}$.
Require $cs^2(T-2)\le T+2$ and use $x\le s/T$ in
\eqref{quad:qupper}.

\item Partition equal codegrees into character orbits subject to
the last squareclass of \eqref{quad:lattice}.
For quadratic fields use the discriminant test in
Section~\ref{quad:denominator}. For higher degrees use
$|\disc L_i|\mid f_i^{[L_i:\Q]}$ from Lemma~\ref{lem:index}
and the abelian conductor--discriminant formula.
At this point a triple requires $f_i\le10$, so a cubic can
only have conductor $7$ or $9$, respectively at $7$ or $9$.
A quadruple occurs only at $5$ or $6$. The only possible
quartic fields have conductor $5$ or $12$ respectively,
with discriminants $125$ or $144$. Indeed at six an order-four
character would require conductor divisible by $16$, while
for an elementary abelian group the three quadratic conductors
must have product dividing $6^4$, forcing $3,4,12$.
There remain $63$ progressions with $114$ orbit choices in total.
All these orbits have degree one or two.

\item Construct one integer row at a time, ordering nonunit
columns lexicographically as they become distinguished. For
a rational row the squared norm is $f_i$. For a quadratic
pair take orthogonal $b_1,a_1$ as above with squared norms
$2f_i/|e|,2f_i$, unit entries $0,2$ and
$a_1\equiv e b_1\bmod2$.
Always take rows orthogonal to all earlier orbits.
This gives $10,324$ arrays with repetitions.

Subtract the static projections to obtain $P_0$, then $H$
and the primitive vector $v$ from a nonzero row of
$P_0-sHH^t=vv^t/B$. Require $v\ge0$, $B/s$ among the allowed
$\delta$, positive integral dimensions on the zeros of $v$,
at most two ones and duality given by conjugating columns.
There are $484$ such arrays.

\item In character inversion the term from the plane is
\[
 sH_iH_jH_k+
 \frac{H_i v_jv_k+v_i H_jv_k+v_i v_jH_k}{B}
       +r_*v_i v_j v_k,\qquad r_*=\frac{j_0}{sB},
\]
where $j_0$ denotes the integer $j$ of \eqref{quad:coordinates}.
Indeed the first four moments of $\alpha$ with weights $x,x'$
are $s,0,1/B,j_0/(sB)$.
Contracting three times with a B\'ezout vector of $v$ determines
$r_*\bmod1$. Its denominator divides the numerator of $sB$.
Require integrality of every coefficient and nonnegativity
where the variable term vanishes. Discard a nonunit invertible
of trace zero. There are $198$ arrays left.

\item For both parities of the integral part of $r_*$ take
second indicators respecting duality, Lemma~\ref{lem:sign}
and $\chi(\nu)=1$ at odd statics. Compute $Q=sH^t\nu$.
Require \eqref{quad:energy}'s lower bound on $Q$ and the
following tests. For static orbits of sizes $m_i$ put
$b_i=\sum_{\chi\text{ in orbit }i}\chi(\nu)$. Then
\[
 Q^2+2\sum_i b_i^2/(m_i f_i^2)\le1 .
\]
Indeed the corresponding coordinates of $R_2(P+P')$ are
$2b_i/(m_i f_i)$ by the coordinate formula in
Lemma~\ref{lem:projection}.
In equality the whole image is supported on induction, so its
pairing with $SP$ gives $sQ+2\sum_i b_i/f_i^2=s$.

For $(4,5,5,16)$ with conjugate fives, let $w$ be their label
sum. The entries of $5Sw$ on induction are $2,2$ at $P,P'$,
$3,3$ at the fives and zero elsewhere. Indeed the entries at
four and sixteen are multiples of five by symmetry and
coprimality. Their sum is even since the entries at the fives
agree by Galois symmetry and the induction entries sum to ten.
Any nonzero such pair would cost at least $50=\|5Sw\|^2$,
leaving no room for $P,P'$. The induction
entries of $R_2 w$ agree with those of $Sw$ by
Lemma~\ref{lem:coprime}. On $(P+P')/\sqrt2,w/\sqrt2$ the
positive form $I+\Re R_2-2\Re S$ of Lemma~\ref{lem:constant} has matrix
\[
        \begin{pmatrix}1+Q-2s&-2/5\\-2/5&2/5\end{pmatrix}.
\]
Thus $Q\ge2s-1+2/5$. After these tests there are $398$ signed choices.

\item For each $n<60$ in its progression require
\[
 j_0^2=s(T_n-2)/B,\qquad t^2=(T_n+2)/(sBc)
\]
to give positive integers $j_0,t$. Check the dimensions
$H+(j_0/s+t\sqrt c)v/2$ for integrality and size at least one,
and $r_*$ for its residue, parity and nonnegativity of the
fusion tensor. Apply \eqref{quad:energy}--\eqref{quad:even} with
\[
  \Delta=s\sqrt{\rho_n},\qquad
  \gamma=\bigl(Q-2s v^t\nu/(B j_0)\bigr)\sqrt{\rho_n}.
\]
For $n\ge60$ test these inequalities at $\Delta=s,\gamma=Q$
with slack $10^{-9}$ in each unsquared absolute value. This
is valid since $T_n>(5/2)^{60}$,
$1-\sqrt{\rho_n}\le4/(T_n+2)$ and
$|\gamma-Q\sqrt{\rho_n}|\le2\sqrt{6/(T_n+2)}$.
\end{enumerate}

The following is the output after removing repetitions.
Ring names are checked only at the end by minimizing the full
tensor over the permutations fixing the unit.
\[
\begin{array}{c|r|l|l}
 f&c&n&\text{possibilities}\\\hline
 (4,4,8,8)&5&3&(2,98),\ \text{Gaussian}\\
 (4,4,8,8)&5&\ge60&\text{Gaussian}\\
 (4,4,8,8)&17&1&(6,1764),\ \text{real Morita case}\\
 (4,4,12,12)&12&2&(2,40),(2,97)\\
 (5,5,5,5)&29&1&(2,143)
\end{array}
\]
For the Gaussian and real Morita cases the test matches the
rows and the plane coordinates in Section~\ref{quad:morita}.
We treat these alternatives there.

\subsection{Codegree three and \texorpdfstring{$(G_2)_3$}{G2 at level three}}\label{quad:obthree}
\begin{litheorem}[The ramified dimension list, {\cite[Theorem~6.18 and its proof]{LI}}]\label{li:ramified}
Suppose $\cC$ is spherical of rank six with $D$ irrational
and three ramified in $K$. If $\lambda$ is a scalar row of
$K_0(\cC)$ of codegree three, then $d\equiv\lambda$ at three.
Putting $w=(3+\sqrt{21})/2$, order the nonunit simples so that
\[
 D=21(1+w),\quad w^2=3+3w,\quad
 (d_A,d_B,d_{X_0},d_{X_1},d_{X_2})=(w+2,w+1,w,w,w).
\]
\end{litheorem}

By Section~\ref{quad:smallthree}, Theorem~\ref{li:ramified} applies
whenever $\lambda$ occurs. Since $w$ reduces to zero and
$\lambda$ is integral of squared norm three, $\lambda(A)=-1$,
$\lambda(B)=1$, $\lambda(X_i)=0$.

Compare the constant term of each dimension in the basis $1,w$
and evaluate $\lambda$. With $e=[i=j]$ this gives
\[
      X_i X_j^*=e\one+A+(1-e)B+V_{ij},
\]
where $V_{ij}$ is a sum of $1+e$ of the $X_k$ with repetitions
allowed. For $i\ne j$, commutativity and reciprocity give
\[
  2+\langle V_{ii},V_{jj}\rangle
   =\langle X_i X_i^*,X_j X_j^*\rangle=\|X_i X_j^*\|^2=3.
\]
Thus the three $V_{ii}$ are the three distinct permutations of
$(0,1,1)$, and their self-duality forces every $X_i$ self-dual.
If $V_{ii}$ missed $X_i$, then for both $j\ne i$ reciprocity would
give $V_{ij}=X_i$, so both $V_{jj}$ would miss $X_i$. This is
impossible. The missed positions therefore form a three-cycle.
Number modulo three so that $V_{ii}$ misses $X_{i+1}$. Then
$V_{i,i+1}=X_{i+1}$. Writing $T=\sum X_i$, the same
constant terms, character and reciprocity give
\[
\begin{aligned}
 AX_i&=A+B+T,& BX_i&=A+B+T-X_i,\\
 A^2&=\one+2A+2B+T,& B^2&=\one+A+B+T,\\
 AB&=2A+B+T .
\end{aligned}
\]
These products give $M_{2,6}=58\,863$. This is the ring
$(2,144)$, realized by $(G_2)_3$ in Section~\ref{mod:conformal}.

\subsection{Resolving fixed objects by a Morita equivalence}
\label{quad:morita}
Two further possibilities have the same dimension formula.
Write $w=2t+\sqrt{1+4t^2}$, $t\in\Z_{>0}$. With basis
$\one,g,A,B,U,gU$ the rows apart from the conjugate of $d$ are
\[
\begin{array}{c|rrrrrr}
 d&1&1&w+1&w-1&w&w\\
 8&1&1&-2&0&1&1\\
 8&1&1&0&2&-1&-1\\
 4&1&-1&0&0&\lambda&-\lambda\\
 4&1&-1&0&0&-\lambda&\lambda
\end{array}
\]
where the row labels give the static codegrees. We have either
$c=5,\lambda=i$, or $c=17,\lambda=1,t=2$.
Here $g$ fixes $A,B$, both self-dual, and
\[
 A^2,\ B^2=\one+g+t(A+B)+(t\pm1)(U+gU)
\]
with the plus sign for $A$. We have $D=8(1+2tw)$,
$N_K(D)=64(1+4t^2)$ prime to three. Three is inert in either
field. Lemma~\ref{lem:coprime} on all six rows gives
\[
             \nu_3=F(P')=\one+t(A+B+U+gU).
\]
In particular rotation on $\Hom(\one,X^3)$ is the identity for
$X=A,B$, since its trace equals the dimension $t$.

We give details of the consequences for the category $\cD$ of
bimodules over $R_0=\one+g$. The pointed associator is trivial
in cohomology, since either fixed object gives a rank-one module
over the pointed subcategory. Use its regular algebra, so the
$g$-cup and cap can be chosen mutually inverse and invariant
under pivotal transposition. Work in the positive spherical
structure. We use the standard description of Morita duality
by bimodules, with dimension the underlying dimension divided
by two. The induced equivalence of centers sends $Z$ to the
central bimodule with underlying right module $FZ\otimes R_0$
\cite[Chapters~7 and~8]{EGNO}. It preserves twists by
pseudo-unitarity and uniqueness of the positive pivotal structure
\cite{eno}.

For a fixed $X$ choose left and right $g$-actions on $X$,
normalizing the two squares by the group multiplication.
They commute up to a scalar. On $\Hom(\one,X^3)$ insert the
$g$-cup at a gap between successive legs and absorb the ends by
the right and left actions, respectively. These three invertible
operators are conjugate by pivotal rotation. This follows by
naturality of the pivotal transpose, including at the gap across
the cut, or by sliding the cut past the two actions in the cyclic
diagram. Hence the three operators coincide. Two neighboring
insertions commute up to the commutation scalar on their common
leg, as they have disjoint actions elsewhere. The nonzero space
therefore forces this scalar to be one.

It follows that each fixed simple gives four bimodules by the
two independent signs of the actions. On a free orbit there are
two, with underlying object the orbit sum. Indeed the left
action identifies the two multiplicity spaces, and the commuting
right action then leaves one operator with prescribed nonzero
scalar square, giving two simple choices. Write $h$ for the
invertible bimodule from the nontrivial sign on the unit orbit.
Multiplying by $h$ on either side changes the corresponding
action sign, so on a free orbit either multiplication interchanges
the two choices. The rank of $\cD$ is twelve.

\smallskip
\noindent\emph{The Gaussian rows.}
Write $e=I(\one)$, $m=I(g)$, and $z$ for the sum of the two
four-labels. Directly $Sm=e-2z$, $\|m\|^2=6$ and
$\langle m,e\rangle=2$. Since $\nu_2(g)=1$ the supported twists
on $m$ are signs, each of total $m$-weighted vacuum mass $1/2$.
Write $m_+$ for its twist-one part. Then
\[
       \|m_+\|^2=4-\langle m,z\rangle .
\]
Indeed $\langle m,\Theta m\rangle=\langle Sm,S\Theta S\,Sm\rangle
=\langle Sm,m\rangle$, since $Sm$ is twist-fixed.
In the common center the vector $l$ induced by the unit of
$\cD$ satisfies $l\le e+m_+$ entrywise. Forgetting the left
action embeds the multiplicity space into
$\Hom_{\cC}(\one,FZ\otimes R_0)$, and $l$ has twist one.
Also $\|l\|^2=12$ by adjunction.

The two four-labels have equal multiplicity on $m$ by duality.
If both occur, $\|e+m_+\|^2=12$, forcing $l=e+m_+$, contrary
to their different vacuum pairings $1$ and $3/2$.
Hence both are absent. The two overlaps must be on the
eight-labels since $P,P'$ are absent by the displayed $F(P')$.
Each occurs once, as a double occurrence would exhaust
$\|m_+\|^2=4$ while supplying mass only $1/4$.
At each eight-label $J$ we have $(Sz)_J=0$ by $Sm=e-2z$ and
$S^2m=m$. The two summands are equal since $J$ is self-dual.
Thus for either four-label $L$, writing
$FL=\one+aA+bB+uU+v gU$, the two eight-rows give
\[
          1-2a+u+v=1+2b-u-v=0.
\]
But $a+b+u+v=4t$ by dimension, whereas these equations give
$4a-2$. This excludes the entire Gaussian case.

\smallskip
\noindent\emph{The real rows at $t=2$.}
Choose self-dual lifts $x,y$ in $\cD$ of $B,A$ respectively.
Indeed duality interchanges the two signs up to fixed sign changes,
which must agree since duality squares to the identity. In each
quartet there are exactly two self-dual lifts.
For either $a=x,y$, over the same fixed simple as $a$ the only
possible summand of $a^2$ is $a$, and of $aha$ it is $hah$.

To see this last assertion, compute the multiplicity of
$h^i a h^j$ in $a h^k a$ by bending the output to the third
leg. The invariant space in bimodules is the common fixed
space of the three gap insertions on the underlying trivalent
space with signs changed at the gaps by $k,j,i$, respectively.
Indeed relative tensor product at each interior gap projects
by the separability idempotent, the average of the identity
and the insertion. A map from $R_0$ into the result is specified
by its value at $\one$, with the remaining gap condition exactly
equality of the exterior left and right actions of $g$.
Twisting any one action by the sign reverses just the corresponding
insertion. Since the three original insertions coincide, the
fixed space vanishes unless $k=j=i$. The two eigenspace
dimensions add to two.

In the following count write $[x],[y],[u]$ for unspecified
members of the respective quartets and of the two lifts of
$U+gU$. A coefficient in front of brackets counts summands
with repetitions. The dimensions are $(w-1)/2,(w+1)/2,w$.
We obtain
\[
\begin{array}{rcl}
 x^2&=&\one+r x+(r-1)[y]+(2-r)[u],\\
 xhx&=&(2-r)hxh+(3-r)[y]+(r-1)[u],\\
 y^2&=&\one+s_0 y+(1+s_0)[x]+(2-s_0)[u],\\
 yhy&=&(2-s_0)hyh+(1-s_0)[x]+(1+s_0)[u],
\end{array}
\qquad 1\le r\le2,\quad 0\le s_0\le1 .
\]
Indeed the underlying objects of $a^2$ and $aha$ together
give the ordinary square, by the two complementary projectors.
Only $a^2$ has a unit, and neither has $h$. The counts now
follow by dimensions.

The two products $x h^i y$ have dimensions $2w$ and therefore
have counts $n_i[x]+n_i[y]+(2-n_i)[u]$, with $n_0+n_1=2$
by the same projector argument using $BA$. Here $BA$ has two
copies of each of $A,B,U,gU$.
The squared norms of the products have the same parity, and
each is at least two. By reciprocity they are
\[
 \|x h^i y\|^2=\langle h^i x^2 h^i,y^2\rangle .
\]
The contribution from $[u]$ does not change with $i$.
If $r=2$ and $s_0=0$ one norm is one, since the single $[x]$
of $y^2$ is self-dual. If $r=2$ and $s_0=1$, the single
self-dual $[y]$ of $x^2$ changes the parity. At $r=1,s_0=0$
the single $[x]$ of $y^2$ changes the parity.

Thus $r=s_0=1$. Put $M_{ij}=[xhx:h^i y h^j]$ and
$L_{ij}=[y^2:h^i x h^j]$ for $i,j$ modulo two.
Both matrices are symmetric. By reciprocity $M_{ij},L_{ij}$
count $hxh^j,h^j y$ respectively in $xh^i y$. The other lifts
$xh^j,h^j yh$ cannot occur since $x^2$ has no $[y]$ and $yhy$
no $[x]$. Thus both row sums are $n_i$. If $n_i=2$ then $L_{ii}=2$,
so $x h^i y$ has a doubled $[y]$ and squared norm at least
six, whereas the inner product above is at most four.
Thus $M$ is a permutation matrix. Now $x^2 h x$ contains
$hxh$ via $xhx$. But $x(xhx)$ cannot contain $hxh$.
The term $xhxh$ contributes only $hx$ over $B$, and each
$h^i y h^j$ with $M_{ij}=1$ contributes multiplicity
$[x h^i y h^j:hxh]=M_{i,j+1}=0$. This contradicts
associativity and proves the exclusion.
 \subsection{A bound for several moving pairs}\label{quad:sum}

For a moving pair $F>F'$ put
\[
 p_F=1/F,\ \, w_F=1/F+1/F',\ \, \Delta_F=w_F-2p_F,\quad
 y_F=\chi_F(\nu)/F,\ \, Q_F=y_F+y_F',\ \,
 \gamma_F=Q_F-2y_F .
\]
Use $Q_D=Q$. Even when the codegree repeats we have
$y_F\in K$ by Lemma~\ref{lem:projection} and may match
conjugate values. By Corollary~\ref{lem:allmodes}, summed over moving pairs,
\begin{equation}\label{quad:group}
 \sum_F (a\Delta_F+\epsilon\gamma_F)^2\le C^2/c,\qquad
 \begin{cases}
 (a,\epsilon,C)=(0,1,1),(2,-\eta(2),2),(4,-\eta(2),3)
                  & 2\nmid c,\\
 (a,\epsilon,C)=(2,\pm1,2)& 2\mid c .
 \end{cases}
\end{equation}
For any $r$ pairs write $p=\sum p_F$. By Cauchy--Schwarz,
$\sum|y_F|\le\sqrt{6p}$ using character orthogonality. Thus
\begin{equation}\label{quad:masssum}
      a\sum w_F+\epsilon\sum Q_F
       \le C\sqrt{r/c}+2ap+2\sqrt{6p}.
\end{equation}
When using fewer than all pairs on the left we may first
subtract the known squared contributions from $C^2/c$.

We record some arithmetic valid throughout. For a pair
$F=kP_m$ we have $1\le m\le n$, $k\mid b$,
$B_m\mid (b/k) B_n$ by \eqref{eq:min} and $F\mid D$.
Also $c\mid N_K(F)=k^2 B_m$ as in Section~\ref{sec:pair}.
At an unrepeated pair the character field is $K$.
Finally
\begin{equation}\label{quad:Wmoment}
      \sum_F w_F(T_m-2)=\tau(F(P')^2)-1\in\Z
\end{equation}
by Lemma~\ref{lem:columns}, with $m$ the index of the summand.
In this formula the $F$ on the right denotes the forgetful functor.

\subsection{Three moving pairs}\label{quad:threepairs}

The sole ring here is $(1,37)$, the product of Fibonacci with
$K_0\Rep(S_3)$. We prove this without a dimension search.
By \eqref{quad:energy} we have $c\rho_1\le3$, forcing $c=5$.
Indeed $T_1\ge\sqrt{c+4}$, and $T_1=6$ at eight.
Now $u=\phi^2$ and $P_1=2+\phi$ in the pair parametrization.
Denote this integer by $V$ to distinguish it from the vacuum.
Order the three larger members as $H\le J<D$, with indices
$m,l,n$ and respective scales $k,j,b$.

All three $Q_F$ sum to one by the unit coefficient of $\nu$.
Use $(a,\epsilon,C)=(4,1,3)$ in \eqref{quad:masssum} to get
\[
 5\le3\sqrt{3/5}+8p+2\sqrt{6p},\qquad p>0.12 .
\]
Thus $H<25$. Since $H>1+u^m$, $m\le3$. At $m=3$ the
mass $2/k<1$ gives $H\ge3(1+u^3)/2>25$.
At $m=2$ we have $H=ku$, $5\mid k$ and $k>5$ by the
projection bound. Hence $H=kV$, $2\le k\le6$.

\smallskip
\noindent\emph{A repetition.}
If $H=J$ then $k\ge3$, $s=1-2/k$. At $n=1$ the inequality
$D>H$ fails. At $n\ge3$ the bound
$\rho_n s^2+2/(5k^2)\le1/5$ forces $k=3$.
At $n=2$ one needs $b=3k/(k-2)$ divisible by both $k$ and
five, leaving only $k=5$, excluded by the same projection.

Suppose therefore $H=J=3V$. A row $\chi=a+\phi b_1$ over
$K$ of codegree $kV$ gives two perpendicular integer vectors
of squared norm $k$, with unit entries $1,0$, by orthogonality
to its conjugate. If both pairs are over $K$, their four vectors
are mutually orthogonal. The two $a$-vectors have supports of
size three meeting at the unit and one other position.
Each $b_1$-vector must then use all three nonunit positions of
their union or none. The latter leaves too few positions, and
two sign triples cannot be perpendicular.

Otherwise the four rows form an orbit over an abelian quartic
field $L\supset K$, with $|\disc L|\mid45^2$.
The field must be $K(\omega)$ for a primitive cube root $\omega$.
Indeed there is no extra ramification above five and only three
can ramify otherwise. A cyclic quartic character squaring to
the quadratic character of $K$ would give ramification index
four at five. In the biquadratic case the extra quadratic
field can therefore be taken to have conductor three.
Write $\chi=a+\phi b_1$ with vectors over $\Z[\omega]$,
using coprimality of discriminants. The same orthogonality
with Hermitian products gives $\|a\|^2=3$, and orthogonality
also to the complex conjugates gives $a^ta=0$.
As $a_0=1$, the two other nonzero entries are a conjugate pair
of nonreal units (two is not an Eisenstein norm and duality
conjugates the entries).
Since $a$ is perpendicular to $d$, both corresponding simples
have dimension one. This would give at least three lines.

\smallskip
\noindent\emph{Distinct pairs.}
All characters are now real, so all simples are self-dual.
By the squareclass of the discriminant,
$B_n B_l B_1\sim5^3$, thus $n\equiv l\bmod2$.
If $k\ge3$ we have $J<72$ from $p>0.12$ and $H\ge3V$.
For $n\ge5$ this case is already impossible by \eqref{quad:energy}.
In fact $w_H\le1/3$, $\rho_n\ge121/125$.
For $l=1,2$ respectively $w_J\le1/4,3/10$ by distinctness
and the norm condition at five. The minimum of the weighted
sum of squares on these rectangles is at both upper endpoints
by differentiation. For $l\ge3$ combine $s,w_J$ first.
The three lower bounds are
\[
 \frac{121}{125}\Big(\frac5{12}\Big)^2+\frac1{45}+\frac1{80},
 \qquad
 \frac{121}{125}\Big(\frac{11}{30}\Big)^2+\frac1{45}+\frac1{20},
 \qquad
 \frac1{45}+\frac{4/9}{125/121+5/4}.
\]
Each exceeds $1/5$.

At $k=2$ the two perpendicular vectors at $H$ are
$\one-g,X-gX$ up to ordering, since both are perpendicular
to the positive row. Indeed the second entry of the first
vector must be $-1$ on a line $g$. The character has value
$-1$ there, so the two opposite signs of the other vector
are exchanged by $g$. Write the remaining fixed objects as
$A,B$. Then $\nu_g=1$ by Lemma~\ref{lem:sign},
$Q_H=0$ and $\gamma_H=-(\nu_X-\nu_{gX})/\sqrt5$.
By \eqref{quad:group} this last number vanishes.
Moreover $\chi_H(X^2)=1+\phi$ forces
$[X^2:X]-[X^2:gX]=1$, so both indicators are one.
The $H$ contribution in \eqref{quad:group} at $(4,1,3)$ is
$4/5$. Consequently
\begin{equation}\label{quad:tight}
 (4\Delta_D+\gamma_D)^2+(4\Delta_J+\gamma_J)^2\le1,\qquad
 3\le\sqrt2+8p_0+2\sqrt{6p_0},\qquad p_0=1/D+1/J .
\end{equation}
In particular $p_0>1/20$ and $J<40$.

Still at $k=2$, suppose $n\ge5$. Then $s<1/2$, $D>247$,
so $J<22$ and $J=jV$, $3\le j\le6$.
Here $s=1/2-1/j$ and $D>370$.
If $j$ is odd then $Q_J=1/j$ by Lemma~\ref{lem:coprime};
always $Q_J\le1$ by unitarity on $(P+P')/\sqrt2$.
For $j=3,5,6$ this gives
\[
      4\Delta_D+\gamma_D\ge4/3-8/D-2\sqrt{6/D}>1,
\]
contrary to \eqref{quad:tight}.

Let $J=4V$. Its row, in the order $\one,g,X,gX,A,B$, has
the form
\[
 a+\phi b_1,\qquad
 a=(1,1,0,0,-1,1),\qquad b_1=e(0,0,1,1,-1,-1),
       \quad e=\pm1 .
\]
Indeed both vectors are orthogonal to the two at $H$ and
have squared norm four. A negative pair at $X,gX$ in $a$
would give another line. Positivity and perpendicularity
give the displayed signs after interchanging $A,B$.
Thus $d_A=d_X+1,\ d_B=d_X-1$ and $d_X=\phi^n$ by $D$.
Now $Q_J=a^t\nu/4$, so $Q_D$ is a nonnegative half-integer.
If positive the same estimate with $3/2$ replacing $4/3$
violates \eqref{quad:tight}. Thus $\nu_A=-1,\nu_B=1$ and
$\gamma_J=(4-4e)/(4\sqrt5)$, forcing $e=1$ by
\eqref{quad:group}. Equation~\eqref{quad:tight} then requires
$1-8/D-2\sqrt{6/D}\le\sqrt{4/5}$, excluding $n\ge7$.
At $n=5$, $d_X^2=1+11d_X$. Comparing dimensions in $X^2$
gives equal multiplicities $r$ of $A,B$. If $t$ is the total
multiplicity of $X,gX$, then $t+2r=11$ while the $J$-row gives
$t-2r=e=1$, impossible.

\smallskip
\noindent\emph{The first four indices.}
We give the short enumeration to finish the proof.
At $n=1$ the reciprocal equation
$1/k+1/j+1/b=1$ with $k<j<b$ gives $(2,3,6)$.
At $n=2$ we have $l=2$, $5\mid j$ and $j\ge10$.
Since $s=3/b<3/j$, we must have $k=2$, $j=10$,
but $j\nmid b=15$.
At $n=3$ the case $l=3$ gives $j\ge5$, $b\ge2j$ and
$1/k\ge1-3/j$, forcing $k=2$ and $J>40$.
At $l=1$ we have $1-1/k\le3/j$ since $j\mid b$.
With $k<j$, $s=2/b$ and $1+15s$ integral by
\eqref{quad:Wmoment}, this leaves $(k,j,b)=(2,6,6)$.
At $n=4$, $l=4$ would give $J>72$ since
$\rho_4=45/49$ and $w_J=7/j$. At $l=2$ we have
$j\ge10$, $5\mid j$, $1-1/k\le10/j$. Also $b>15$ since
$\rho_4(7/b)^2<1/5$. Substituting
$k=2,\ldots,6$ in $b=7/(1-1/k-3/j)$ and requiring
$k,j\mid b$ leaves only $k=2,j=20,b=20$, with $J>40$.

For the remaining case at $n=3$, write the row at $6V$ as
$a+\phi b_1$. Now
\[
 a=(1,1,\epsilon,\epsilon,p,q),\qquad
 b_1=(0,0,e,e,2r,0)
\]
with all five letters signs, after possibly exchanging $A,B$.
Indeed the two norms are six and entries at $X,gX$ agree.
A single coefficient of modulus two beyond $\one,g$ in $a$
would force another line. Orthogonality gives $r=-e$,
$d_A=d_X$ and $p=\epsilon$. Hence $d_B=3d_X\pm2$.
From $D=3(1+u^3)$ one gets
$d_X^2\pm d_X=2+\sqrt5$, so $d_X=\phi$ or $\phi^2$.
The former leaves dimension less than one after $\one+g$
in $A^2$. In the latter $X^2$ has residual dimension
$3d_X-2=d_B$ after the unit, but has to contain $X$.
This residual dimension is not an integral multiple of $d_X$.

Finally at $(k,j,b)=(2,3,6)$ the same two vectors at $J$ have
squared norm three. Up to signs and order they are
$\one+g-A$ and $X+gX-B$. Thus $d_A=2$, $d_B=2d_X$
and $d_X=\phi$. We get $X^2=\one+X$, $A^2=\one+g+A$
and $AX=B$ by dimensions and reciprocity. This is the claimed
tensor product.
 \subsection{Two moving pairs}\label{quad:twopairs}

Now write $D=bP_n$, $H=kP_m$ for the two larger members,
$D>H$, with statics $f\le g$. Put
\[
     z=1/H+1/H'=C_m/k,\qquad R=s+z=1-1/f-1/g .
\]
We will obtain exactly $(3,218)$ and $(6,1712)$.
In addition to \eqref{quad:group} use the constant coefficient
of $R_2$ as in Section~\ref{quad:staticcheck}. Group equal
statics, so a group of $r_i$ rows at $f_i$ gives the integer
$b_i=\sum\chi(\nu)$. Put $w=\sum b_i/f_i$,
$N_0=\sum b_i^2/(r_i f_i)$. Then
\begin{equation}\label{quad:twoind}
 Q+Q_H=1-w,\qquad
 (1-w)^2/2+2\sum b_i^2/(r_i f_i^2)\le1,\qquad N_0\le6 .
\end{equation}
Use projection onto each group sum for the inequality.
Moreover in \eqref{quad:masssum} we can replace $6$ by $6-N_0$
by subtracting the statics from Parseval's identity.

\begin{lemma}\label{quad:twobounds}
We have $c\in\{5,8,12\}$, $H\le1024$, $g<128$.
\end{lemma}
\begin{proof}
Now $R\ge1/2$, so $c\rho_1 R^2\le2$ yields $c\rho_1\le8$.
For $c\ge21$ this fails since $T_1\ge\sqrt{c+4}\ge5$.
At $13,17$ use $T_1=11,66$ respectively.

Suppose $H>1024$, so $p=x+1/H<1/512$.
Then $R\le\sqrt{2/c}+2p$, excluding $12$ and forcing
$f=g=4$ at eight. At five use $w\le1$ from \eqref{quad:twoind}
and \eqref{quad:masssum} with $(4,1,3)$ to get
$4R\le3\sqrt{2/5}+8p+2\sqrt{6p}<2.14$.
Thus again $f=g=4$. If $w=1$, the entire vector
$R_2(P+P')$ is the sum of the two four-labels, by equality
in the norm bound. Pairing with $SP$ gives $s=1/2$, impossible.
Hence $Q+Q_H\ge1/4$. This contradicts \eqref{quad:masssum},
using $(4,1,3)$ at five and $(2,1,2)$ at eight.

For the second bound observe that $z\le1/2$.
Indeed $c\rho_m z^2<1$ suffices except at five and $m=1,2$.
There $z=1/k$ at $m=1$, and $z=3/k\le3/10$ at $m=2$
since $5\mid k$ and $k=5$ exhausts the bound.
Suppose $g\ge128$. Then $s>3/20$, hence $x<1/2400$
by $D\ge g^2s-2/s$. Now
\[
       R-2x\le\sqrt{(1+1/\rho_m)/c}
\]
by Cauchy--Schwarz. This excludes $8,12$ and also $m\ge3$
at five. At $m=2$ the lower bound
$(R-2x-z)^2+5z^2/9$ at $z\le3/10$ already exceeds $1/5$.
Thus $c=5$, $m=1$. Since $\Delta_D\le1/\sqrt5$, we have
$k=2,3$, and $f=4$ at $k=3$. Moreover
\[
 1/f=1-1/g-z-\Delta_D-2x
      >1/2-1/128-1/\sqrt5-1/1200>1/23.
\]
Thus $f\le22<g$ and the two static rows are distinct rational
characters.

The $g$-row contributes at most $\sqrt{6/g}<0.217$ to $w$.
The $f$-row contributes at most $1/2$ at four, otherwise
$1/\sqrt2$ by Lemma~\ref{lem:constant}. At $k=3$ we have
$Q_H=z=1/3$ by odd norm. At $k=2$ we have
$Q_H=\gamma_H=0$ as in Section~\ref{quad:threepairs}. The
argument there with the two perpendicular vectors and
\eqref{quad:group} works without any assumption on the statics.
Thus
\[
    4\Delta_D+\gamma_D
       \ge4s+1-w-Q_H-8x-2\sqrt{6x}.
\]
At $k=3$ this exceeds $3/\sqrt5$. At $k=2$ it exceeds one
both at $f=4$ and for $f\ge5$. But then one is the upper
bound after subtracting the $H$ contribution as in
\eqref{quad:tight}. This proves both bounds.
\end{proof}

\smallskip
\noindent\emph{Two fours.}
If two rational four-rows have different supports, they need
separate dyadic blocks. Two does not split in any of the three
fields. Hence if a moving row has a four-row residue then its
conjugate does too, since the residue is rational.
Each block therefore consists of a four and a moving pair.
This requires $1/4+z$ integral at two. Also at five we need
$3\mid m$ since $u$ has order three in the dyadic residue
field and $F(P')$ has value one on the four.
Whenever either requirement fails the four-rows must have
the same support or be Gaussian, and $w=0$ by
Section~\ref{quad:denominator}.

\smallskip
\noindent\emph{Enumeration.}
The check is \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quadratic/two.py}{\code{checks/quadratic/two.py}}.
It uses the following steps.

\begin{enumerate}
\item Loop over $m,k$ in Lemma~\ref{quad:twobounds} with
$c\mid N_K(H)$ and $c\mid\Tr_K(H)$. Both $T_m$ and $k$
are less than $H$. Take $4\le f\le g<128$ by
Section~\ref{quad:smallthree}.
Let $L=\lcm(f,g,k)$ and $A=Ls$.
Use $s>0$ and \eqref{quad:energy}, \eqref{quad:qupper}
with $L_0=s^2+z^2+2/f^2+2/g^2$, bounding $x$ from above by
\[
       1/H,\qquad s(1-\sqrt{\rho_m})/2,\qquad
       (L^2 s-2/s)^{-1}
\]
where the last is used only at positive denominator and follows
from $L\mid b$. To stop either loop early, note that
$\Delta_D=s-2/D\ge s-2/g\ge 1-z-4/f$ by $D\ge g$.
The two lower bounds increase with $g$ and $f$, respectively,
and $\Delta_D^2\le1/c-\rho_m z^2$.
Test \eqref{quad:twoind} with $b_i=r_i$ at odd $f_i$, even
$b_i$ for a single even row and $|b_i|\le f_i$.
For two fours impose also the conditions just proved, including
$w\ne1$. Use \eqref{quad:masssum} with $6-N_0$ and
$(4,1,3)$ at odd $c$, $(2,1,2)$ at even $c$.
At $H=2(2+\phi)$ use also $Q=1-w$ in the constant bounds and
$4s+1-w\le1+8x+2\sqrt{(6-N_0)x}$.
This gives $193$ choices of $(c,m,k,f,g)$.

\item Take both parities of $n$ and let $e$ be one for two
rational rows, or their quadratic discriminant if they form a
pair. Use the restrictions of Section~\ref{quad:denominator}.
By the order discriminant $B_n B_m f g|e|$ is a square.
Since $A\mid C_n$, $T_n\equiv-2\bmod A^2 B_n$.
Thus \eqref{quad:Wmoment} requires
\[
      \gcd(L,A^3 B_n)\mid 4A-Lz(T_m-2).
\]
There are 69 profiles left, including the parity and the field
choice.

\item As in Section~\ref{quad:staticcheck} construct the static
rows. In the two-four case require matching supports when
forced. Write $H=(M+V\sqrt c)/2$ and $\chi_H=(a+b_1\sqrt c)/2$.
Construct $b_1,a$ orthogonal to the statics, with
\[
      \|b_1\|^2=M/c,\quad \|a\|^2=M,\quad a^tb_1=V,\qquad
      a\equiv c b_1\pmod2,\quad a_0=2,\ (b_1)_0=0 .
\]
These equations follow by pairing the two conjugate rows.
There are 2,776 arrays. Use the two pairs of known rows
to project onto the remaining plane. Denote its coordinates
by $d=H_0+\alpha v$, $B=\|v\|^2$ as in
\eqref{quad:coordinates}, with $H_0$ replacing $H$.
Only the formulas involving $j$ change. We now use
\[
      r_*=(\alpha+\alpha')/B,\qquad
      r_*^2=\frac{T_n-2}{sB^3},\qquad
      t^2=\frac{T_n+2}{csB},\qquad
      \alpha-\alpha'=t\sqrt c,\quad t\in\Z_{>0}.
\]
Indeed $v$ is primitive, and $\alpha^2=u^n/(sB)$,
$\alpha\alpha'=-1/(sB)$ still hold.
Thus $s B c B_n$ must be a square. With this test and the
plane checks of Section~\ref{quad:staticcheck} there are
185 arrays. The same tensor formula and residue test apply,
omitting the denominator test that used $j$ integral.
This leaves 103 arrays.

\item Both parities of the integral part of $r_*$, the sign
test, the odd static rows, $Q=sH_0^t\nu\ge q(s,L_0)$
and Lemma~\ref{lem:coprime} at $H$ of odd norm leave
344 choices. Here
\[
   \Delta_H/\sqrt c=V/N_K(H),\qquad
   \gamma_H/\sqrt c=
       (V a^t\nu-M b_1^t\nu)/(2N_K(H)).
\]
Check \eqref{quad:energy} and \eqref{quad:group} on the two
pairs. For $n\ge60$ the same slack as in
Section~\ref{quad:staticcheck} at $\Delta_D=s,\gamma_D=Q$
eliminates every choice.
For $m\le n<60$ use $b=C_n/s$, $D>H$, the scale and norm
conditions preceding \eqref{quad:Wmoment}, $L\mid b$,
$c\mid\Tr_K D$, and \eqref{quad:Wmoment} itself.
Require $r_*$ rational with the prescribed residue and parity,
$t$ integral, dimensions at least one and integral over $\Z$,
and all fusion coefficients nonnegative. Use
$\Delta_D=s\sqrt{\rho_n}$ and
$\gamma_D=Q\sqrt{\rho_n}-2v^t\nu\sqrt{s/(B(T_n+2))}$.
\end{enumerate}

There are just five outputs. In the last column we give the
ring or the group of lines in a Morita dual used to exclude it.
\[
\begin{array}{rrrrr|l}
 c&m&k&(f,g)&n&\text{output}\\\hline
 5&1&2&(5,5)&2&(3,218)\\
 5&1&2&(5,5)&4&D_{10}\\
 5&1&3&(4,4)&3&S_3\\
 5&1&4&(5,5)&4&(6,1712)\\
 8&1&6&(4,4)&1&S_3
\end{array}
\]

\subsection{Two dihedral groups in the Morita dual}
\label{quad:dihedral}
All three unnamed outputs are self-dual with basis
$\one,g,A,B,X,gX$, where the line $g$ fixes $A,B$.
Reuse the bimodule category over $\one+g$ of
Section~\ref{quad:morita}, with its line $h$. A useful
simplification here is that on any one-dimensional trivalent
invariant space with all three legs fixed by $g$, the gap
operators commute automatically. Thus each participating leg
splits into four bimodules, since the commutator on that leg
is the commutator of the two neighboring insertions.

\smallskip
\noindent\emph{Two objects of dimension two.}
In the $D_{10}$ row both $A,B$ have dimension two, with
$[A^2:B]=[B^2:A]=1$. Hence both split into four lines. With
$\one,h$ the dual has ten lines, and the other two objects
$x,hx$ from the free orbit have dimension $w=d_X$ with
$w^2=5+15w$. The group is nonabelian, since conjugation by
$h$ flips both signs on each quartet. It is the dihedral group
of order ten. Left and right multiplication on $x,hx$ have
the same kernel $C_5$. Thus $x$ commutes with the lines and
\[
                xx^*=\sum_{r\in C_5}r+a x+b_0 h x,\qquad
                   a+b_0=15 .
\]
Both objects are self-dual since otherwise $a=b_0$.
Interchange them so that $m_0=a-b_0>0$. The sign character
of the lines extends to scalar characters with $x\mapsto\lambda$,
$\lambda^2=5+m_0\lambda$. Their codegrees $10+2\lambda^2$
belong to $K$ by Lemma~\ref{lem:columns} and divide the
unchanged global dimension. Hence $m_0^2+20$ must be a square
or five times a square. For positive odd $m_0\le15$ this leaves
$5,15$. At five the codegrees $45\pm15\sqrt5$ have norm
$900$, which does not divide $N_K(D)=4900$. At fifteen
$C_5,x$ give a near-group subcategory forbidden by
Theorem~\ref{near:five}.

\smallskip
\noindent\emph{One object of dimension two.}
In the $S_3$ rows we have
\[
 d_A=2,\quad A^2=\one+g+A,\quad AX=B,\quad
 d_X=w,\quad w^2=1+t_0 w,\qquad
 (c,t_0)=(5,4),(8,2).
\]
Thus $A$ gives four lines and together with $\one,h$ they
form $S_3$ by the same noncommutation. Let $x$ be one of the
two bimodules from $X+gX$. Its product with each of the four
lines over $A$ has underlying object a summand of $2B$ of
dimension $2w$, hence $B$. No nonidentity line fixes $x$, so
there are four distinct lifts over $B$ and the six nonlines
are a regular orbit on both sides. They exhaust the dual by
dimension.

Choose $x$ in this orbit commuting with the lines. Indeed
the two regular actions differ by an automorphism of $S_3$,
necessarily inner. The choice is unique since $S_3$ has
trivial center, so $x=x^*$. Consequently
\[
    x^2=\one+(a+b_0 T+d_0 C)x,\qquad
    a+3b_0+2d_0=t_0 ,
\]
where $T,C$ are the sums of the transpositions and the
three-cycles. On an irreducible group representation $\pi$
the central coefficient acts by a scalar $m_\pi$. Extending
by $x=\lambda I$ with $\lambda^2=1+m_\pi\lambda$ gives
codegree $6(1+\lambda^2)/\dim\pi$ by group orthogonality.
For sign and standard these scalars are $t_0-6b_0$ and
$a-d_0$. Both codegrees must lie in $K$.
At $t_0=2$ this rules out $d_0=1$ and at $t_0=4$ it rules
out $b_0=1$ and $d_0=2$. With $b_0=d_0=0$ the object
$x$ would generate a forbidden rank-two ring \cite{ostrik2}.

It remains that $a=2,b_0=0,d_0=1$ at $t_0=4$.
The even permutations and their translates by $x$ form a
commutative rank-six subcategory with three lines acting freely.
Proposition~\ref{prop:threefree} forces $w=\phi$, contradicting
$w^2=1+4w$. This finishes the quadratic case under the
hypotheses of Section~\ref{quad:positive}.
 \section{Recognizing the models}\label{mod:models}

Once necessity has been proved, very little of a model's
multiplication table is needed for sufficiency. For example,
among the possible rings with $78<D<79$ there is just one.
In what follows we use the necessary list of
Table~\ref{tab:models}, comparing $D$ by the characteristic
polynomial in the guide to the table. No bound on multiplicity
is needed in these identifications.

\subsection{Even parts and quotients}\label{mod:even}

For $G=C_n$, $n=4,5$, take the $3^G$ subfactor
\cite{mod:IzumiLR,mod:Izumi3}, using Theorem~9.2 of the latter
for $C_4$. Put $d=(n+\sqrt{n^2+4})/2$ and $r=|G[2]|$.
The even part dual to the generalized Haagerup side
has dimension $n(1+d^2)$ and simple dimensions
\[
       1,\ d\quad(r\text{ copies each}),\qquad
       d+1,\ d-1\quad((n-r)/2\text{ copies each}).
\]
Indeed the calculation through (7.1) of \cite{mod:Izumi3}
gives $\beta_z,\widehat\rho\beta_z$ for $z\in G[2]$,
one $\pi_g$ for each remaining inverse pair, and objects
of dimensions $n_j(d-1)$ with $\sum n_j^2=(n-r)/2\le2$.
Thus $n_j=1$. This uses both families over $G[2]$, one
of which drops out of the printed statement of Proposition~7.4.
Both ranks are six, giving $(2,98)$ and $(2,143)$.
For the first table see also \cite[p.~27]{modelsIMP}.

For $\mathcal{AH}_1$, put $u=4+\sqrt{17}$. In the order
$\one,\psi,\chi,\sigma,\zeta,\tau$ of the multiplication table
in \cite[Table~1]{modelsGS}, the dimensions are
$1,(u-1)/2,(u+1)/2,(u+3)/2,u,(3u-1)/2$.
Indeed they give a positive eigenvector for multiplication
by $\psi$, with eigenvalue $(u-1)/2$. Thus
$D=136+32\sqrt{17}$, giving $(6,1764)$.
For $\mathcal{EH}_1$, rank six, one invertible and $\mu=7$ in
\cite[\S2.1]{ehcat} identify $(7,2274)$.

In the unitary $C_5+5$ model of \S\ref{near:unit-five}
equivariantize by inversion. Each fixed simple, the unit and
the noninvertible, has two lifts and the two other orbits
give one each by \cite{burNat}. Thus the rank is six and
$D=45+15\sqrt5$, giving $(3,218)$.

In Theorem~\ref{thm:exceptions} take $\sigma$ to be the
identity for $(2,40)$ and complex conjugation for $(2,97)$.
These choices preserve unitarity. The latter table is also
the ring $R'$ of the dual even part of $3311$
\cite[\S5.1, Figure~2]{modelsIJMS}.

The relative center $Z_{\Fib}(\mathcal{TT}_3)$ is the dual
of a product \cite[Remark~2.4]{gnn}, so has dimension
$(2+\phi)(20+8\sqrt5)$ with $\phi=(1+\sqrt5)/2$. To see its
rank, use Proposition~\ref{prop:fib} and let $f$ generate
$\Fib$. For induction $I$ and restriction $U$ we have
$UI(Y)=Y+fYf$, the semisimple coend of $aYa^*$ over $\Fib$.
The center $Z(\Fib)$ embeds fully faithfully in this relative center.
Its four simples restrict to $\one,f,f,\one+f$ by the
nondegenerate Fibonacci braiding.
The Gram matrix of the inductions of $X,fX,Xf,fXf$ is
\[
 \begin{pmatrix}
 1&0&0&1\\0&1&1&1\\0&1&1&1\\1&1&1&2
 \end{pmatrix}.
\]
Thus two further simples restrict to $X+fXf$ and
$fX+Xf+fXf$. This exhausts the inductions, giving $(6,1712)$.

For $\cH\boxtimes_f\cP_6$ use the central fermions of
Theorem~\ref{thm:exceptions} and Proposition~\ref{prop:graded}.
The diagonal line acts freely, so the twelve simples yield
six, with $D=(6+2\sqrt3)(8+4\sqrt2)/2$. This gives $(4,322)$.

\begin{lemma}\label{mod:swap}
One signed swap construction gives $(2,69)$ and $(4,249)$.
\end{lemma}
\begin{proof}
Take $\cE=\cI$ or $\cH$, with central fermion $f$ and
remaining simple $x$ of dimension $d$. In $\cE\boxtimes\cE$
take modules over $A=\one+b$ for the central boson
$b=f\boxtimes f$, using the same contraction $f^2\simeq\one$
in both places. The swap of factors together with the algebra
identification acting by $-1$ on $b$ gives a tensor action of
$C_2$ on the modules. Indeed it preserves the central structure
and the algebra identification squares to the identity.
Of the four free orbits the two lines are fixed and the
images of $x\boxtimes\one,\one\boxtimes x$ are interchanged.
The two modules on $x\boxtimes x$ are also interchanged.
Their right $b$-actions are $\pm(t\boxtimes t)$ where $t:xf\to x$
is normalized to contract $f^2$ on iteration. The bare swap
leaves each action unchanged and the chosen sign reverses it.
Thus equivariantization has four lines and two other dimensions
$2d,d^2$. This gives $D=16$ with an irrational simple dimension
or $D=(6+2\sqrt3)^2$, respectively.
\end{proof}

\subsection{Grading twists}\label{mod:twists}
Here is a uniform unitary realization of the twists.
For even $n$, write $\zeta=\exp(2\pi i/n)$ and use
$\Vec_{C_n}^{\omega}$ with
$\omega(a,b,c)=\zeta^{2a\lfloor(b+c)/n\rfloor}$ on least
nonnegative representatives. Then $p=n/2$ is a central fermion
with half-braiding $\zeta^{-x}$ at $x$. Indeed
$\omega(p,x,y)=1$ and $\omega(x,p,y)=\omega(x,y,p)$ give the
half-braiding equation, while $\omega(x,p,p)\zeta^{-2x}=1$
gives the central square. For a boson use trivial data instead.

Given a $C_2$-graded category and a neutral central line $f$
of order two and self-braiding $\pm1$, use $n=4$ with
the same sign as $f$.
Take the subcategory of the product on pairs of equal parity
and condense $f\boxtimes p$. Since the action is free,
simple labels can use representatives of second coordinate
zero or one. Thus exactly the odd-odd product is multiplied by
$f$. This realizes the twists of Proposition~\ref{prop:graded}
and of $\mathrm{SO}(5)_2$ using the nontrivial neutral line.

In the $E_6$ module category over $\SU(2)_{10}$ let $F$ be
the central free functor for $0+6$ \cite[\S7]{kirOstrik}.
The fermion $F(10)$ is a nontrivial line. By adjunction the
six simples are
\[
   F(0),F(10),F(2),\qquad F(1),F(9),F(3)-F(9).
\]
Indeed the first five are orthonormal, $F(3)$ has squared norm
two and meets only $F(9)$, once. The squares of the dimensions
$1,1,1+\sqrt3,\sqrt{2+\sqrt3},\sqrt{2+\sqrt3},\sqrt2$
exhaust $12+4\sqrt3$. All are self-dual, giving $(2,75)$.
The twist makes $F(1)$ and $F(9)$ dual, giving
$(2,14)$. The neutral part gives a unitary $\cH$ with its
central fermion. Indeed $F(2)^2=F(0)+F(10)+2F(2)$ by
reciprocity and dimensions.

For $D=8$ similarly match Ising with a pointed category on
$P$ below, graded by parity in the indicated factor. Use the
fermionic data above on the factor containing $p$ and trivial
data elsewhere, and condense the pair of fermions.
\[
\begin{array}{c|cccc}
 & (1,1)&(1,3)&(1,9)&(1,20)\\\hline
 P&C_8&C_4\times C_2&C_4\times C_2&C_2^3\\
 \text{parity factor}&1&2&1&1\\
 p&4&(2,0)&(0,1)&(0,0,1)
\end{array}
\]
The lines form the parity kernel and the two other simples
are odd elements $y$ modulo $p$. Such a simple is self-dual
exactly when $2y\in\langle p\rangle$.

\subsection{A quotient of an order-eight near-group model}\label{mod:lift8}

For $(2,49)$ use the first $(C_2\times C_4)+8$ solution of
\cite[Table~2]{mod:EG}. Here is a radical form of the data
in the conventions of \cite[Theorem~9.1 and Remark~9.2]{modelsIzumi}.
Write $g=(u,v)$, $h=(x,y)$, $r=\sqrt2$, $s=\sqrt3$,
$z=2r$ and $d=4+2rs$. Set
\[
 \eta=(1+i)/r,\quad c'=(-s-i)/(2z),\quad\chi(g,h)=(-1)^{ux}i^{vy},\quad a(g)=(-i)^u \eta^{-v^2}.
\]
Put
\[
 P=(1+r-s+i(1-rs+s))/2,\, Q=P-1-is,
 \quad H=\sqrt{7+3rs+5r+4s},\quad K=(2r+s-2-rs)H .
\]
For $B_g=zb(g)$ take
\[
 \begin{array}{c|ccc}
   u\backslash v&0&1&2\\\hline
   0&r-s&P(1+iH)/2&i\\
   1&\eta&Q(1-iK)/2&\bar\eta
 \end{array}
 \qquad B_{u,3}=\overline{a(u,1)B_{u,1}}.
\]
Then $a(g)a(h)=\chi(g,h)a(g+h)$, $64(c')^3=\sum a(g)$,
$B_0=-z/d$, $|B_g|^2=1-8[g=0]/d$ and
$\bar B_g=a(g)B_{-g}$. The two sums in the criterion give
\[
 \begin{aligned}
 c'\sum_g\chi(g,h) B_g&=a(h) B_h,\\
 \sum_g \bar B_g B_{g+h}B_{g+k}
   &=z\overline{\chi(h,k)}B_hB_k+B_0/c'.
 \end{aligned}
\]
These small identities can be checked by expanding for
$h,k\in\{0,1\}\times\{0,1,2,3\}$, replacing $H^2$ by its
radicand, then $i^2,r^2,s^2$ by $-1,2,3$ respectively.
Thus a unitary model exists.

All lines lift uniquely by the $k=1$ case
\cite[Corollary~3.12]{nearSWY}.
Their pointed associator is trivial up to gauge since all
lines fix the noninvertible. Their braiding is consequently
a bicharacter, so the square $(0,2)$ of $(0,1)$ is a central
boson. Condense it as in \cite[Corollary~5.8]{mengKlein}.
The four free orbits give the Klein group of lines and the
fixed simple splits into two by adjunction. The dimension
$(8+d^2)/2=24+8\sqrt6$ and the Klein group identify $(2,49)$.

\subsection{Conformal inclusions}\label{mod:conformal}
Write $\cB$ for a WZW category of level $k$, $A$ for the
vacuum algebra of an inclusion, $F$ for the free module
functor and $\cL$ for the local modules. The conformal
inclusions below give connected commutative separable algebras
\cite[proof of Theorem~4.7]{r9CGGH}. Their local modules are the
representations of the extending vertex operator algebra as
braided categories \cite[Theorem~1.3]{mod:CKM}. The conformal
vector is the same, so the twists agree under restriction.
We use
\cite[Corollary~3.32 and \S\S6.1--6.2]{DMNOnear}, in particular
\[
 \FPdim(\cB_A)=\sqrt{\FPdim(\cB)\FPdim(\cL)}
              =d_A\FPdim(\cL).
\]
The WZW extension models are unitary. Use \cite[Theorem~5.5]{mod:Tener}
for WZW and replace a connected separable algebra by a
$Q$-system \cite[Theorem~3.2]{r9CGGH}. For the rigidity hypothesis
there, let $\epsilon:A\to\one$ be projection onto the unit.
The pairing $\epsilon m$ identifies the simple regular right
module with the dual of the simple regular left module, since
it is nonzero and associative. The bimodule
category is unitary and modules over a commutative algebra
embed tensor fully faithfully into bimodules by the braiding.
The same argument for central algebras applies to the quotients
above. The relative center is unitarizable by duality and
\cite[Corollary~3.8]{r9CGGH}. A group action on a unitarizable
category can be taken unitary. Replace each autoequivalence
up to tensor isomorphism and transport the coherence maps,
which are then unitary \cite[Theorems~1--2]{r6Reutter}.
Averaging makes each equivariant structure unitary up to
isomorphism, so the equivariantizations are unitarizable.

We recall the formulas used below. With long roots of
square length two, $\ell=k+h^\vee$ and $\rho$ the Weyl vector,
write $h_\lambda$ for the exponent of the twist modulo one.
Then
\[
 h_\lambda=\frac{(\lambda,\lambda+2\rho)}{2\ell},
 \quad s(\eta)=\prod_{\alpha>0}2\sin\frac{\pi(\eta,\alpha)}{\ell},
 \quad d_\lambda=\frac{s(\lambda+\rho)}{s(\rho)},
 \quad \FPdim(\cB)=\frac{|P/\ell Q^\vee|}{s(\rho)^2}
\]
with weight and coroot lattices $P,Q^\vee$. When the levels
of two labels sum to at most $k$, fusion is classical. Every
classical constituent stays inside the alcove and the ratios
$S_{\lambda\mu}/S_{0\mu}$ are ordinary characters evaluated at
$\exp(-2\pi i(\mu+\rho)/\ell)$, so the assertion follows from
Verlinde's formula \cite[(2.4) and (3.1)]{mod:Gan}.

For $G_2$ use labels $ab$ with long node first and
$2a+b\le k$. At level three the six labels give $(2,144)$.
Indeed put $r_j=2\sin(\pi j/21)$, $a_0=r_1r_4r_5$ and
$b_0=r_2r_8r_{10}$. Then $a_0b_0=1$ by $\Phi_{21}(1)=1$.
Expanding the two triple products gives
\[
 b_0-a_0=2\sum_{\substack{j\bmod21\\j\equiv2\bmod3\\7\nmid j}}
             \sin(2\pi j/21)=\sqrt3,
 \qquad a_0^2=(5-\sqrt{21})/2.
\]
The full progression has sine sum zero, and the omitted term
has $j=14$. Now $|P/7Q^\vee|=147$ and
$s(\rho)=a_0 r_3r_6r_9=\sqrt7\,a_0$.
For label $02$ the six factors of $s(\lambda+\rho)$ have
indices $3,3,6,9,12,15$, so their product is seven.
Hence $D=21(5+\sqrt{21})/2$ and $D/d_{02}^2=3$.
The modular character at $02$ has that codegree by Verlinde
orthogonality, so Section~\ref{quad:obthree} applies.

For $(G_2)_4\subset(D_7)_1$ \cite[\S4.5]{modelsCRT},
the integer weights and the dimension $91-14=77$
at weight one beyond the currents give $A=00+03$.
The local category is pointed cyclic of order four with
generator $g$ of twist exponent $7/8$.
Now $X=F(01)$ is self-dual simple since
$(01)^2=00+01+10+02$. These four labels have exponents
$0,1/4,1/2,7/12$, so $g$ is absent from $X^2$ by adjunction.
Indeed all constituents of the restriction of a local simple
have its twist. Thus $gX\ne X$, and the four lines with $X,gX$
exhaust the dimension $4d_A=24+8\sqrt6=4+2(2+\sqrt6)^2$.
The cyclic group identifies $(2,4)$.

The same argument verifies the model $\cC_{4,8,4}$ of
\cite[Theorem~5.2, displayed equivalence and proof]{mod:EM}. For
$(A_3)_8\subset(D_{10})_1$ take modules of degree zero
for the $C_4$ grading by number of boxes.
All local modules lie there. Indeed, the local exponents are
$0,1/2,1/4,1/4$. In the source, $24h_\lambda$ is congruent
modulo two to $5j(4-j)/4$ in degree $j$. Indeed
$\|\omega_j\|^2=j(4-j)/4$ and $2(\rho,\omega_j)=j(4-j)$.
The congruence is unchanged on adding a root since the lattice
is even and $(\rho,\alpha)$ is integral. Hence only degree
zero occurs in those restrictions.
The adjoint square
\[
 (101)^2=000+2(101)+020+210+012+202
\]
has respective exponents $0,1/3,1/2,2/3,2/3,5/6$.
Thus $F(101)$ is simple and distinct from its translate
by a local spinor. Again these two objects with the four local
lines account for the whole dimension
$\sqrt{4\FPdim(\cB)}/4=4+2(5+3\sqrt3)^2$, giving $(6,345)$.

The non-pseudo-unitary model $(2,124)$ uses parameter
$q=e^{\pi i/9}$ for $\cC(B_2,9,q)_{\rm ad}$
\cite[Example~1]{nonpseudo}. At level sixteen for $\SU(2)$
take local modules over $0+16$.
Even labels give the four free orbits and label eight
splits into two simples by adjunction. The dimension is
$9/(4\sin^2(\pi/18))$. One product distinguishes the
two rings at this dimension. The least nonunit dimension is
$1+2\cos(\pi/9)$, attained by $F(2)$ and the two summands of
$F(8)$. Indeed $\sin(3\pi/18)=1/2$, and those summands each
have half the dimension of label eight. Now
$F(2)^2=\one+F(2)+F(4)$. In $(2,124)$ none of the three
simples of this dimension occurs in its own square
\cite[Example~1]{nonpseudo}. Thus the local modules give $(2,140)$.
At level eight take all modules over $0+8$. Again there are
four free orbits and a split fixed point, now giving
$D=5/(2\sin^2(\pi/10))$ and $(2,128)$.

\begin{lemma}\label{mod:evenincl}
The even module categories of
\[
     (B_2)_7\subset(D_7)_1,\qquad
     (B_2)_{12}\subset(E_8)_1,\qquad
     (C_3)_4\subset(B_{10})_1
\]
realize $(4,22),(4,629),(4,91)$, respectively.
\end{lemma}
\begin{proof}
Use \cite[\S\S3.5--3.6]{modelsCRT} and the adjoint inclusion
\cite{modelsCKMP}. Write $ab=(a+b/2,b/2)$ in type $B$,
$abc=(a+b+c,b+c,c)$ in type $C$, with orthogonal coordinates
of square length $1$ and $1/2$, respectively. Labels have
sum at most $k$. Parity is $b$ or $a+c$ modulo two.
An integer conformal weight requires even parity, so $A$
is even and the grading passes to modules. Both parities
occur on free images. We therefore seek rank six in dimension
$D=\FPdim(\cB_A)/2$.

We find the unit, three further pairwise distinct simples
$U,V,W$ and an actual object $Z$ orthogonal to all four
of squared norm at most two. For $B_2$ put $v=10,e=02,w=20,r=12$.
For $C_3$ write $\one,\psi,\sigma$ for the local Ising simples.
Use
\[
\begin{array}{c|ccc|c}
 &U&V&W&Z\\\hline
 (B_2)_7     &Fv&Fe&Fw-Fe&Fr-Fv-Fe\\
 (B_2)_{12}  &Fv&Fe&Fw&Fr-Fw\\
 (C_3)_4     &\psi&\sigma&F(010)&F(002).
\end{array}
\]

Here are the small inner product calculations. By adjunction
$\langle Fp,Fq\rangle=\sum_{\lambda}[A:\lambda]N_{pq}^\lambda$,
since all source labels are self-dual. The products used have
sum of levels at most $k$, so the ordinary Weyl character
formula suffices. Explicitly extract $e^{\lambda+2\rho}$ in
\[
 \frac{\sum_{u,v\in W_{\rm Weyl}}\det(uv)
        e^{u(p+\rho)+v(q+\rho)}}{\prod_{\alpha>0}(1-e^{-\alpha})},
\]
where the Weyl group consists of signed permutations.
In type $B$ the nonzero labels of integral
conformal weight through level six are $22,50$ at $k=7$
and $32,06$ at $k=12$. In the first case $22$ occurs once
in $A$ by $91-10=81$ at weight one. The label $50$ never
appears in these products. The nonzero multiplicities of $22$
are
\[
       (vr,ew,er,w^2,wr,r^2)\longmapsto (1,1,1,1,1,3).
\]
In the second case $32,06$ occur once each since
$248-10=154+84$ is the unique decomposition at weight one.
The label $32$ occurs once in $wr,r^2$ and $06$ once
in $r^2$, with no other occurrences.

In type $C$ the local exponents are $0,1/2,5/16$.
These modules are even since odd parity gives odd numerator
over $32$. Neither $010$ nor $002$ has local constituents
on induction, by their exponents $3/8,9/8$. The nonzero
integral weights are $210,121,004$. Of these, only $004$
occurs in the three products of $010,002$, once in $(002)^2$.
The sine formula gives $d_{004}=1$, so the multiplicity
$[A:004]$ is at most one by adjunction with the free line.
This gives $\langle Z,Z\rangle=1+[A:004]\le2$.
These calculations prove the table, including positivity of
each difference by subtraction of the indicated summands.

For clarity here are the dimension checks. Put
$t=2\cos(\pi/\ell)$, $\ell=10,15,8$ respectively.
In the preceding sine products $|P/\ell Q^\vee|=(2\ell)^{\rank\mathfrak g}$
and $\FPdim(\cL)=4,1,4$ respectively. Substitution gives
\[
\begin{array}{c|ccc}
 \ell&10&15&8\\\hline
 t^4&5t^2-5&-1+4t+4t^2-t^3&-2+4t^2\\
 d_U&1-2t+t^3&1-2t+t^3&1\\
 d_V&-3-2t+2t^2+t^3&1+2t+t^2&\sqrt2\\
 d_W&1&-2-t+2t^2+t^3&2t+t^2\\
 d_Z&-4+2t+2t^2&4t+2t^2&-2-4t+2t^2+2t^3\\
 D&-20-20t+20t^2+12t^3&30t+45t^2+15t^3&16t^2+8t^3
\end{array}
\]
and $D=1+d_U^2+d_V^2+d_W^2+d_Z^2/2$. If $Z$ were simple the
sum would exceed $D$. Thus $Z$ splits into two distinct
simples. Their squared dimensions sum to at least $d_Z^2/2$.
Equality is forced and no other simples remain. The respective dimensions lie in
$(96,97),(343,344),(105,106)$, proving the identifications.
\end{proof}
 \section{A unitary realization of the dual pair}\label{sec:construction4}
\begin{theorem}\label{thm:construct4}
There is a unitary category of rank twelve with even component
of rank six and ring $R'(4)$. Both have associator entries in a
number field of degree at most $32$.
\end{theorem}

\subsection{Moving the coefficients}
We give a construction that will also be used for the two
quartic rings. Take a unitary fusion category $\cB$ and two
copies of it, writing $x_i$ for $x$ in copy $i=0,1$. Define
\begin{equation}\label{eq:coefficients}
 x_i y_j=\bigoplus_{l=0}^1(xyH_{ij}^l)_l,\qquad
 H_{0i}^l=H_{i0}^l=\delta_{il}\one,\qquad
 H_{11}^0=a,\quad H_{11}^1=P ,
\end{equation}
where $a,P\in Z(\cB)$ have unitary half-braidings and $a$ is
invertible. We use their images in $\cB$ in the product. The indices are copy indices,
not a grading. For three inputs $x_i,y_j,z_k$ move $H_{ij}^s$
past $z$ by the half-braiding. After reassociation the
associator at output $t$ is identity on $xyz$ tensored with
a unitary central map
\[
 \alpha_{ijk}^t:\quad \bigoplus_s H_{ij}^s H_{sk}^t
               \ \longrightarrow\ \bigoplus_s H_{jk}^s H_{is}^t.
\]
Use the canonical unit identifications unless $i=j=k=1$.
The only maps to specify are thus endomorphisms of $Pa$ and
$a\oplus P^2$. The unit is $\one_0$ and we write $Q=\one_1$.

\begin{lemma}\label{lem:coefficient}
Only the two pentagons on $Q,Q,Q,Q$ need to be checked.
For each final index $t$ form
\[
 C_t=\bigoplus_{s,u}(H_{11}^s H_{s1}^u)H_{u1}^t,\qquad
 J_t=\bigoplus_{s,u}(H_{11}^s H_{11}^u)H_{su}^t .
\]
On $C_t$ let $A$ act by $\alpha_{111}^u$ on the first pair
and $B$ by $\alpha_{1s1}^t$ on the last pair. Define
$D:C_t\to J_t$ and $E:J_t\to C_t$ on the last pair by
$\alpha_{s11}^t$ and $\alpha_{11s}^t$, respectively. On $J_t$
let $J$ braid the first two factors and exchange their indices.
Then the equations are
\[
                  A B A=E J D\qquad(t=0,1).
\]
\end{lemma}
\begin{proof}
In each of the five bracketings move all original objects to the
left, preserving their order. The hexagon combines two successive
moves into a move past a product. Naturality of the central maps
commutes them with these moves. Thus each edge acts as the
identity on the original objects, tensored with its map on
coefficients. On the long path these maps act on the first,
last and first pair, respectively. On the short path the two
independent products in the middle tree exchange their
coefficients by the half-braiding. This gives $J$ between the
two last-pair maps. With any copy index zero the two paths
reduce to the same map by the unit constraints. On four
indices one the indicated direct sums and compositions result.
All last-pair maps include the associators in $\cB$ before
and after applying the block.
\end{proof}

\subsection{An Ising category and a semion}
Take $\cB=\SU(2)_2\boxtimes\mathrm{Sem}$. Label the simples
$(i,b)$ with $0\le i\le2$ twice the Ising spin and $b=0,1$
the semion charge. Write $s=(1,0)$, $h=(2,0)$, $g=(0,1)$.
Thus $s^2=\one+h$, $hs=s$. Use the central lift with
half-braiding $c_{y,x}^{-1}:xy\to yx$. Thus the crossing
in $J$ on the ordered pair $A,B$ is $c_{B,A}^{-1}$. Set
\[
                 a=g,\qquad P=s+s+gs+gs.
\]
Every map in $\cB$ between such lifted objects is central with
these choices. To specify a gauge put $\xi=e^{\pi i/8}$,
$C_j=j(j+2)$. The braiding of $(i,b),(j,c)$ at Ising
output $k$ is
\[
       (-1)^{(i+j-k)/2}\xi^{(C_k-C_i-C_j)/2+4bc}.
\]
The associator on semion indices is $(-1)^{b_1b_2b_3}$.
On Ising indices it is one with the following exceptions.
For three ones use $2^{-1/2}\bigl(\begin{smallmatrix}-1&1\\1&1\end{smallmatrix}\bigr)$
in intermediate order $0,2$. For permutations of $1,1,2$
at output two and of $1,2,2$ at output one use $-1$.
These formulas themselves are checked on all triples and
quadruples by \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/klein4.py}{\code{checks/klein4.py}}.

\subsection{Six exact blocks}
Put $z=e^{\pi i/24}$, $w=z^2$ and
\[
 r=4\sqrt{\frac{-2+2\sqrt2-\sqrt3+\sqrt6}{24}}>0 .
\]
The field is $\Q(z,r)$. For instance $w^8=w^4-1$ and
$3r^2=-4+6w-4w^2+6w^3-2w^5+2w^6-4w^7$.
Table~\ref{tab:fourcoeff} specifies the two central maps in full.
It encodes each number as a letter for $p=1,z,r,zr$, respectively
\texttt{A,B,C,D}, then eight coefficients $n_0,\ldots,n_7$.
The number is $p\sum_{j=0}^7 n_j w^j/6$. A dot is zero, uppercase
\texttt{A} through \texttt{R} mean $1$ through $18$,
and lowercase letters are their negatives. Nine dots denote zero.
For example \texttt{B.F...f..} is $z(w-w^5)$.

\begin{table}[p]
\centering
\caption{Associator blocks for $R'(4)$, read from top to bottom.
The two blocks on $Pa$ have outputs $(1,0),(1,1)$.
The four on $a\oplus P^2$ have outputs
$(0,0),(0,1),(2,0),(2,1)$.
Rows index right-associated outputs and columns left-associated
inputs. Use the indicated order of copies of $P$, and on $P^2$
order pairs of copies lexicographically, retaining the prescribed
charge. Prepend $a$ at output $(0,1)$.}
\label{tab:fourcoeff}
\begin{minipage}{0.98\textwidth}
\begingroup\footnotesize
\begin{verbatim}
B.F...f.. .........
......... B.....F..

B...F.... .........
......... B...f...F

BbAaCcAaB C.B.bCacA CCacAcaCA BaAba.AA. CAaCBba.B B.bAAAAaa BAAaaaA.. Cc.C.CCcc
CcB.bCacA Ba..B..c. B.C..b..A CcA.aCbcB BAAaaaA.. C.C.c...C CccC..F.c B.aAaAaa.
CCacA.aCA B.C..b..A BA.Cba..B CCbcB.ACa BaA...bAA CccC..F.c C.c...C.c BAaa.aB.A
BABaAaaBa CCAcacbCB CcbCB.A.a BBBAceaAE C.c.Cc.C. BAaa.aB.A BaB.A.aAa CEbcAdDFe
CCbaB.ABd BaAAAaa.. Baa..B.aa Cc.Cc.C.. BbEcAAcEb CCacBcaCa CcaCa.B.a BAa.abAAB
Baa..B.aa CCCc..f.C C.C.c.... BAaA.A..a C.BcaCa.B BcB...bA. B.Ab...Bc CcbCA.Acb
BB.aaaAAA C.C.c.... CcCCcCCc. BA..abAaA CCa.BcaCa B.Ab...Bc BC.a.cB.. C.AcbCA.A
CCccCc.Cc BA..abAaA BbAaAAaA. CCBeeCBAA Ba.aAaa.A C.A.ACbcA CCbcAcACb BBBeaaCCa

ALr...Rl. C.cc.IFci ......... ......... CIFciicFI C.ICfi.CC ......... ......... Ci.CCIifC
D.ICfi.CC Be.cFC.bd CA.cbA..A CbcCAbC.b BB..d..B. BDB.cfC.E CAa..bBC. CbaC.bB.c BdB.B.b..
......... CbcCAbC.b Ba..B..a. BBab..B.A CacCBaC.d CbBC.Aac. BabBb..aB B.A..b..A CaA..Bb.C
......... Cb.CAA.cb BbA..BbBA BA.Aba..B CBC.aac.B CbB.cDacC B.A..b..A BAbABa.b. CabC.aD.c
D.ICfi.CC Bb.bDB..d CBC.aac.B CB.cBacCB BE.Bfb.CB BD..bdB.B CBb.CaA.c CaD.cBbcC BdE.Cbc.B
DfiIFC.ic BDB.cfC.E CDacCbaC. CbBC.Aac. BdB.B.b.. BeBC.CfB. C.BbcCabC CCBb..aA. BBd...Db.
......... CbaC.bB.c Ba.b..BAb B.A..b..A CBbcCabC. CCBb..aA. BaB...bA. BBABb...A C.bBC.Aac
......... CAac.Aa.. B.A..b..A BABa.abBb CBb.CaA.c CcaD..Bbc BbA.BB.ba BA.a.aB.. CcbB..Dac
DfiIFC.ic BD..bdB.B CabC.aD.c CaA.caA.. BdE.Cbc.B Bb.B.Bd.. CcbB..Dac C.Aa..bBC BEdb.bFc.

BbaCCAaeB CbCBcA.aC CA.aCAca. BAA.abAa. CDDdfAABC B..aAaAaa BaAaaAaB. C..C.cC.c
CA.a.bcBC Bc..B..a. B.cB...bA CaCAcB.b. BaAaaAaB. CC.f..cCC CC.c..... B.AAaaaA.
CbcBCACac B.cB...bA BC.Abc..B CB.b.acAC BAaB...aA CC.c..... CcCCcC.f. BaaA.A.bA
BaBAAaa.a CacA.aCAc CaCAcB.bC BBbEcaAcE CCccC..C. BaaA.A.bA BA.bA.AAa CBaAcdBA.
CdCBAEfdD BaaAaAa.. BAa...BaA CCCcc.c.C BbEAaccAB CbcA.ACbc CACbcA.AC BaaBa.AaB
BAa...BaA Cc...C.c. CcCCcC.f. BaAA.Ab.A CbCAcAcbC BaB...bC. B.A..b..C CaCacBcaC
B.BaAaaAa CcCCcC.f. C..C.c... BAb.A.Aaa CAcbCA.A. B.A..b..C BA.c.aB.. CBcaCa.B.
Cc.C.CCcc BAb.A.Aaa B.AaaaAA. CDCbab.AB BA.AAaabA CaCacB.aC CB.aCacB. BBBaAeCaA

Ba.ADa.b. C.Ba.CdaC C.Bac.aBC B...B.... B.bDA.AdA CbbC.ADcc CAb.CAA.c B......B.
C.Bac.aBC Bc..B..c. B.a...B.A CCAb..AA. CADccAb.C Ba...B.a. B.cB...bC CBa.CdaC.
CcBBc.Ba. B.A...b.A BC.Cbc..B C.Ab.CbbC CAA.cbA.. B.cB...bC BA.A.A... CBac.aBC.
B...b...B C.Ab.CbbC CcbA.CAb. BA.Bdb.aD B..b..... CdaC.BBcc CaBC.aa.. B.aDa.adB
B.bDA.AdA CbA..Ab.C CADccAb.C B......B. BaDa.adB. Cbc.BA..a CA.cBAc.B B.B...b..
CAb.CAA.c BA...b.a. B.cB...bC Caa..Bac. CA.cBAc.B BcB...bC. B.A.b...A CBc.AdCCb
CAb.CbbC. B.cB...bC Ba.A.a... CdaC.BBcc CAC.abc.B B.A.B...a BC.c.cB.. CB.cba.CA
B..b..... CBac.aBC. CBBccBa.C B.aDa.adB B.....B.. CB.cba.CA CB.cABc.A BA.b.bDA.
\end{verbatim}
\endgroup
 \end{minipage}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:construct4}]
Read the six matrices directly from \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/fourcoeff.tex}{\code{fourcoeff.tex}}.
The script \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/klein4.py}{\code{checks/klein4.py}} first checks the two hexagons
and all $6^4$ pentagons in the coefficient category, then the
six unitarity equations. For each $t$ it constructs the simple
summands of $C_t,J_t$ by the indicated products and assembles
the maps of Lemma~\ref{lem:coefficient}. Equality holds on
blocks of sizes $9,8,8,8$ at $t=0$ and $68,68$ at $t=1$.
All entries are rational polynomials in $w$ times one of the
four prefactors above. Multiply by reducing $z^2=w$, $r^2$
and $w^8$, and conjugate by $z\mapsto z^{-1}$, $r\mapsto r$.
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/klein4.py}{The code} checks that the prefactors agree at every nonzero
addition. No numerical recognition of entries is involved.

Put $U=Q$, $V=gQ$. In the block of size nine the distinguished
$g$ entry is $\lambda=-\xi^{-2}(3-2\sqrt2)$. The corners between
unit channels on $UVU$ and $VUV$ are respectively $\lambda$
and $i\lambda=\bar\lambda$. Indeed the carrier charges are
$(0,1,0)$ and $(1,0,1)$. In the latter case moving $g$ past
the last carrier contributes $-i$. The two reassociations for
this crossing cancel, and the right tree contributes
$(-1)^{1\cdot1\cdot1}$. In the former case all these factors
are one. Thus the two zigzags for $U$ with dual $V$ have
the same nonzero scalar, since one uses the inverse associator.
Rescale the cap to get both identities, and interchange $U,V$
for the other duality.
This gives duals for $Q,gQ$, hence rigidity since the original
category and $Q$ generate. The product is a $*$-bifunctor and
the associator is unitary.

Grade $(i,b)_j$ by $i+j\bmod 2$. The even simples are
$\one,h,g,gh,X=sQ,Y=gsQ$. We have $hX=X$, $gX=Y$ and
\[
 X^2=g+gh+4(X+Y),\qquad XY=\one+h+4(X+Y).
\]
This proves the assertion. Complex conjugation reverses the
semion orientation.
\end{proof}

An independent check in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/independent/klein.py}{\code{independent/klein.py}} expands
all $12^4$ pentagons. To reconstruct a channel $x_i y_j\to l_s$
choose $p$ in $xy$ and a copy $h$ in $H_{ij}^s$ with $l$ in
$ph$. On the left tree replace $(((xy)h)z)k$ by
$((xy)z)(hk)$ using $c_{z,h}^{-1}$ and associators.
The right tree goes from $(x((yz)h'))k'$ to $(x(yz))(h'k')$
by associators alone. Between these trees apply the carrier
associator and the indicated coefficient map. The check
compares $43\,812\,864$ scalar pentagon entries.
 \section{An exact construction of the quartic Morita pair}
\label{four:construction}
Write $r=\sqrt2$, $h=\sqrt3$ and set
\[
 d=2+r+h+rh,\qquad c=3+2r+2h+rh,\qquad
 D=(6+2h)(1+d^2)=4(1+c^2).
\]
At this dimension Theorem~\ref{four:list} gives two possibilities.
We call them the half-$E_6$ and Ising extensions. The names refer to
the subcategory in the first column below. Both based rings are
commutative, the simples are self-dual and $g^2=\one$.
The last three classes are obtained by multiplying the first three
by the new generator.
\begin{equation}\label{four:pair}
\begin{array}{@{}lll@{}}
 \cH:\ \one,g,\rho & g\rho=\rho,\quad\rho^2=\one+g+2\rho
              & y^2=\one+(\one+g+2\rho)y\\
 \cI:\ \one,g,s & gs=s,\quad s^2=\one+g
              & x^2=\one+(3+3g+4s)x .
\end{array}
\end{equation}
Here $d_y=d$, $d_x=c$, $d_\rho=1+h$ and $d_s=r$.

\begin{theorem}\label{thm:quartic-pair}
The rings $(16,\text{--})$ and $(8,1660)$ of \eqref{four:pair}
admit Morita-equivalent unitary realizations. The same Morita
class contains a noncommutative rank-eight category.
\end{theorem}

We construct the first category by a pentagon in $Z(\cH)$.
Inside it we give two algebras by radicals. We will identify
their duals by two-dimensional representations on module classes,
without computing the absolute center.

\subsection{One coefficient object and two pentagons}
\label{four:coefficient}
Apply Lemma~\ref{lem:coefficient} to $P\in Z(\cB)$ with
$H_{11}^0=\one$. Denote the two nontrivial central unitary maps by
$a=\alpha_{111}^0:P\to P$ and
$B=\alpha_{111}^1:V\to V$ with $V=\one\oplus P^2$.
Here $a$ is a morphism, the coefficient object for output zero
having been set to the unit.

Two equations suffice for coherence. On $V$ put
$D_a=1\oplus(1_P\otimes a)$ and $C=1\oplus c_{P,P}$.
On $P\oplus P\oplus P^3$ define
\begin{itemize}
\item $L_1$ by $B\otimes1_P$ on the first and third summands
and by $a$ on the second,
\item $L_2$ by $1_P\otimes B$ on the second and third
and by the identity on the first,
\item $J_0$ by exchanging the first two and acting by
$c_{P,P}\otimes1_P$ on the third.
\end{itemize}
The equations are
\begin{equation}\label{four:pent}
         B D_a B=D_a C D_a,\qquad
         L_1 L_2 L_1=L_2 J_0 L_2.
\end{equation}
Indeed in the notation of Lemma~\ref{lem:coefficient} the
output-zero coefficient space is $V$. The long and short paths
use respectively the three factors on either side of the first
equation. At output one order the single copies of $P$ by
$(s,u)=(0,1),(1,0)$ before $P^3$. The same paths give the
second equation.
If the distinguished unit entry $B_{00}$ is positive, the
exterior generator $\one_1$ is self-dual. Indeed the two cup--cap
scalars using the unit channel are $B_{00}$ and
$\overline{B_{00}}$, so scaling cup and cap by $B_{00}^{-1/2}$
gives the two snake identities. This gives rigidity on both copies.

\subsection{The ambient algebras}
Use twice-spin labels in $\SU(2)_{10}\boxtimes\SU(2)_2$,
multiplying the braiding by $-1$ on two odd inputs in the second
factor. This grading bicharacter changes no associator. Take
the real Racah matrices in the standard gauge
$\widetilde F$ of \cite[Appendix A]{r9GarjaniArdonne}, with
positive quantum integers. Before the sign change our braiding in
each level $k$ is
\[
 R_{ab}^t=(-1)^{(a+b-t)/2}
  \exp\left(\frac{\pi i}{4(k+2)}
        [t(t+2)-a(a+2)-b(b+2)]\right).
\]
The boson $J=(10,2)$ centralizes the subcategory $\cK$ of labels
with even sum, which is its full centralizer. Put
\[
 H=\one\oplus J,\qquad
 L=H\oplus (6,0)\oplus(4,2)\oplus(3,1)\oplus(7,1).
\]
We use the connected commutative algebra on $L$ specified below,
and its restriction to $H$. All products have unit the first
inclusion. Write $m$ for each multiplication. We check
commutativity, associativity and
\[
 m^*m=(1\otimes m)(m^*\otimes1),\qquad
 mm^*=\dim(L)\,1_L
\]
for $L$, and similarly for $H$. The first identity and its
adjoint are the Frobenius equations. Choose the inclusion
$H\to L$ with sign $-1$ on $J$, an algebra map.

Write $\cA=\cK_H$, $\cB=\cK_L$ for the two free-module
completions. Then $\cA$ is modular by de-equivariantization and
has dimension $(6+2h)^2$. The algebra induced by $L$ in $\cA$
has dimension $\dim L/2=6+2h$, so it is Lagrangian.
By transitivity of modules and \cite[Corollary~4.1]{DMNOnear},
$\cA\simeq Z(\cB)$, the free functor $\cA\to\cB$ becoming
forgetful. This is the simple-current description of the
half-$E_6$ center, cf.~\cite{r9Bischoff}.
Indeed the free $L$-objects on $(0,0),(0,2),(2,0)$ are pairwise
distinct simples by free-module adjunction. Their dimensions
$1,1,1+h$ account for $\dim\cB=6+2h$, giving $\cH$.
The free $H$-objects $X,W$ on $(1,1),(3,1)$ are distinct simples.
Their restrictions to $\cB$ are $\rho,\one+g+\rho$ by the same
calculation. Take
\[
 P=X\oplus W,\qquad a=\zeta^{28}1_X\oplus1_W,\qquad
 \zeta=\exp(2\pi i/48).
\]
The exterior generator is denoted by $y$.
The central fermion over $g$ on $\cB$, represented by $(0,2)$,
has monodromy $-1$ with both summands of $P$. Consequently it
extends to a central fermion on the new category by multiplying
its half-braiding with $u_i$ by $(-1)^i$. On the $k$th summand
of $u_i v_j$ the required monodromy with $H_{ij}^k$ is exactly
$(-1)^{i+j-k}$.

\paragraph{Coordinates for the two free functors.}
For either algebra $Q=H,L$ put $\Delta=m^*$. A map from the free
object on $u$ to the one on $v$ is represented by $f:Qu\to v$ in
$\cK$. Its lift is $(1_Q\otimes f)(\Delta\otimes1_u)$.
This is the cofree description of free modules by Frobenius
duality. Composing two such lifts amounts to
$f(1_Q\otimes g)(\Delta\otimes1)$. Tensoring $f$ on the right
with an identity just reassociates the source. For $1_v\otimes f$,
first move $Q$ through $v$ by $c_{v,Q}^{-1}$. These rules follow
from coassociativity and braided commutativity of $Q$. Equivalently, the
choice of crossing makes the lifted $c_{v,w}$ natural for all
free-module arrows in $w$, as required for the central functor.
Passing from $H$ to $L$ precomposes with the adjoint of the
inclusion, hence changes the sign of arrows supported on $J$.

Use representatives
\[
       (0,0),\ (0,2),\ (2,0),\ (2,2),\ (4,2),\ (4,0)
\]
in that order. For $V$ at a representative $t$ take the ordinary
trivalent paths $J^e t\to ij$ in lexicographic order
$(i,j,e)$ with $i,j\in\{X,W\}$ and $e=0,1$. At the tensor unit
prepend the distinguished unit. They are orthonormal in the free
$H$-category, since translation by $J$ is unitary and the
representatives have free $J$-orbits. The blocks of $B$ in this
basis have sizes $3,2,4,4,4,4$. Their entries in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{checks/quartic_inputs.json}} satisfy \eqref{four:pent} and
$B_{00}=1/d$. We detail the exact check below. Thus the rules
of \S\ref{four:coefficient} give the first unitary realization,
denoted by $\cE$.

\subsection{Two exact multiplication tables}
Consider an object $\one\oplus Ny$ of $\cE$ with $N$ represented
in $\cK$ by
\[
 (0,0)\oplus(2,0)\quad\text{or}\quad(0,2).
\]
We specify the adjoint of the product. The unit determines the
two insertions. The remaining two components are
$b:\one\to N^2$ and $v:N\to N^2P$ in $\cB$.
On each diagonal pair in $N$, take $b$ to be the unit-channel
isometry multiplied by $\sqrt{d\,d_i}$ for the corresponding
simple $i$ of $N$. In this normalization $v$ lies in the same
radical field as $B$. For the second choice it has just one
coefficient, namely
\[
                 (1+i)\,\sqrt[4]{3}\sqrt{1+r}/\sqrt6 .
\]
For the first choice there are $41$ entries. They appear under
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{ising}} in the \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{certificate}.

Here are the equations checked, with reassociations understood.
Let $v_L$ be $v\otimes1_N$ followed by $1_{N^2}\otimes c_{P,N}$,
and $v_R=1_N\otimes v$. We have
\begin{equation}\label{four:algebras}
 \begin{aligned}
 (1_{N^3}\otimes a)v_L b &= v_R b,\\
 (1_{N^3}\otimes B)
 \binom{b\otimes1_N}{(v_L\otimes1_P)v}
 &=\binom{1_N\otimes b}{(v_R\otimes1_P)v}.
 \end{aligned}
\end{equation}
These are exactly the two outputs of adjoint associativity on
three exterior inputs. The resulting algebras are connected and
the unit pairing is nondegenerate, since each simple in $Ny$ is
self-dual and each displayed diagonal coefficient is nonzero.
Thus they are isomorphic to Q-systems and have unitary Morita
duals by \cite[Theorem~3.2 and Corollary~3.8]{r9CGGH}.

\paragraph{Verification.}
Run the command
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_construction.py}{\texttt{python3 -B checks/quartic\_construction.py}}. We describe its
data format and arithmetic so the identities are reproducible.
\begin{itemize}
\item In \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{canonical}}, a row $(i,j,k,e,t)$ gives the
coefficient of $ij\to k$ in $m_L$, numbering summands from zero.
For $e=1,2,-1,-2$ take $1,i,-1,-i$, respectively, times the
positive square root of entry $t$ in the list, starting at index zero,
\[
             1,\quad 2+h,\quad3+h,\quad 1+h,\quad
             (1+h)/2,\quad(3+h)/2,\quad h,\quad3 .
\]
Unlisted entries vanish.
\item An entry $(p,q)$ of \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{matrices}} is $s_p+i s_q$,
where $s_0=0$, $s_{-j}=-s_j$ and $s_j$ is the positive square
root of \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{radicands}} entry $j$. A tuple $(a,b,c,e,n)$ means
$(a+br+ch+erh)/n$.
\item Each string $lntijup$ in \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{ising}} records an arrow
$ln\to t\to(ij)_u p$ of $LN\to N^2P$, by first-factor labels.
The second-factor labels of $l,t,p$ are $1$ and all others are
zero. In \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{ising}} and \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_inputs.json}{\code{eight}} the two lists for each
entry give real and imaginary parts. Sum the indicated tuples
multiplied by monomials. The prefixed mask in each tuple selects
by bits, least significant first, from the four positive radicals
\[
             \sqrt r,\quad \sqrt h,\quad \sqrt{1+r},\quad\sqrt{1+h}.
\]
\end{itemize}
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/quartic_construction.py}{The program} uses rational arithmetic in these monomials and $i$.
It checks the braiding convention against both hexagons by
the real Racah formula (complex conjugation gives the inverse
braiding).
For radicals occurring in Racah matrices and the input, it finds
a monomial times an element of $\Q(r,h)$, checks the square and
checks the sign by successive squaring. No linear independence is
needed to certify vanishing. It acts on fusion paths by the usual
change from left to right intermediate label. The two sides of
\eqref{four:pent} are compared as free $H$-arrows, so even at
fixed points of $J$ there is no need to choose splittings.
The comparisons in \eqref{four:algebras} use free $L$-arrows.
All differences vanish coefficient by coefficient.

For later use we also check that $\one\oplus y$ supports no
connected separable algebra in this model. Its unit pairing
on $y$ would be nonzero, since otherwise $y$ would be a proper
submodule of the simple regular module. Normalize it as above.
There is one possible cubic coefficient $z$. Let $v$ be the map
represented by the projection of $L$ onto $W=(3,1)$.
For $N=\one$ the second equation of \eqref{four:algebras}
requires $B$ to fix $\sqrt d\,\one\oplus z^2(v\otimes v)$.
Write the difference as $C+z^2 Q$. At the distinguished unit
coordinate, $C$ has value $\sqrt d(1/d-1)\ne0$.

Now take the $WW$ channel over $(6,0)$. Here $C$ vanishes
since the distinguished input is supported on the unit orbit.
The $WW$ coefficients of $\Delta_L$ at $(6,0),(4,2)$ are
$i\sqrt h,ih$ respectively. The last two entries in the last
row of the $(4,2)$ block of $B$ are $-i s_{62},-s_{65}$.
The first of these changes sign on passage to $L$, since only
the output uses the $J$-branch. The coproduct coefficient for
$J\otimes(4,2)$ at $(6,0)$ is $i$. Thus the value of $Q$ is
\[
  (i s_{62})\,i\,(ih)-(1+s_{65})i\sqrt h
       =-i\big(hs_{62}+(1+s_{65})\sqrt h\big)\ne0 .
\]
This forces $z=0$, contradicting the unit coordinate.
 \subsection{Reading the dual from the two-dimensional summand}
The following arguments apply to \emph{any} realization of either
ring of \eqref{four:pair}, using the positive conjugate from
Theorem~\ref{four:descent}. Galois transport preserves module
categories and based duals.

\begin{lemma}\label{four:rank}
Every indecomposable module category $\cM$ has rank six.
Its dual has rank six or eight. In the former case its ring is
one of \eqref{four:pair}. In the latter its complexified algebra
is $\C^4\oplus M_2(\C)$.
\end{lemma}
\begin{proof}
On a component over $\cH$ or $\cI$ let $G,H$ act by the
line and the remaining simple. Then
$GH=H$, $H^2=I+G+mH$ with $m=2$ or $0$. The symmetric
matrix $H$ is irreducible since $G\le H^2$. On the invariants
of $G$ its two quadratic eigenvalues occur once each by
Perron simplicity and rational conjugacy. Thus $G$ has two
orbits. Two singleton orbits would give a symmetric integral
matrix of trace $m$ and determinant $-2$, with off-diagonal
square two or three. Two doubletons would make $H$ twice an
integer matrix on orbit sums, although half its positive
eigenvalue has norm $-1/2$. Each component therefore has rank
three, with the regular Ising action or either of the two
matrices $H_0,H_1$ of \eqref{eq:half-action}, indexed by $a$.

In the whole based module each of the four dimension conjugates
occurs once by the same Perron argument. The other two
characters have $g=-1$, take values $\pm1$ on $x$ or $y$,
and have codegree four. Thus the invariant space has dimension
four. There are two components, and the multiplicities $u,v$
of the remaining characters sum to two.

The dual is pseudo-unitary, since both global and
Frobenius--Perron dimension are Morita invariant
\cite[Theorem~2.15 and Corollary~8.14]{eno}. Transport
the dual's Lagrangian algebra $L'$ to the original
center. The forgetful functor to the dual becomes the central
action on $\cM$, so $L'$ is the internal end of $\id_\cM$.
On forgetting to the original category we obtain the end
$\int_{m\in\cM}\underline{\Hom}(m,m)$ by
\cite[Theorem~18(i) and Example~19, (4.33)]{FSNat}. In a semisimple category
this is the direct sum of the internal ends of the simples.
Indeed a dinatural family is determined by its values on
simples, and on a sum of copies of a simple it acts as the
identity on the multiplicity space. Thus the coefficient at $X$
is $\sum_m\dim\Hom(Xm,m)$ over simple $m$, the trace of $X$.
Since $SL'=L'$, equation~\eqref{eq:induct} gives
\[
 [L':A_\chi]=\chi(F L')/f_\chi=[\C\otimes K_0(\cM):\chi]
\]
by orthogonality of the real characters. The indicated labels
account for the entire dimension since
$\Tr(1/D)+(u+v)/4=1$. The dual has matrix sizes
$1,1,1,1,u,v$, omitting zeros. Its dimension is $D$, so
Theorem~\ref{four:list} gives the rank-six assertion.
\end{proof}

\begin{lemma}\label{four:plane}
Suppose the line $g$ has a central lift of order two. It gives
the same action $G$ from the dual. In rank eight the dual's
simple classes occur in four free pairs under this line, of
respective dimensions
\[
  1,\quad A=\tfrac12(1+h)(1+d)=c,\quad
  B=\tfrac12(1+h)(d-1),\quad C=d .
\]
On the $G$-negative plane, a representative of each of the three
nonunit pairs acts by a traceless signed permutation matrix.
The three matrices are mutually orthogonal for the trace inner
product. The representative of dimension $C$ acts diagonally
when the source is the half-$E_6$ extension. The analogous
statement holds for $A$ when the source is the Ising extension.
\end{lemma}
\begin{proof}
The line acts equally from both sides by transport of the central
lift through the Morita bimodule, and is nontrivial on it.
Write $g$ also for the dual line. Of the dual's scalar characters
at least four are conjugates of dimension, hence all four.
Their common field is $K=\Q(r,h)$ since they already contain
$D$. On these four blocks $g$ acts by $+1$ and therefore on the
matrix block by $-1$. Its regular trace is zero, proving freeness.

The projection by $e=(1+g)/2$ identifies the rational positive
summand with $K$ by dimension, with inner product
$\Tr_K(uv/D)$ from \eqref{eq:tau}. The four pair dimensions are
orthogonal of squared norm $1/2$. So are $1,A,B,C$, by direct
substitution. If $z=aA+bB+c'C$ is integral with rational
coefficients, write $z=z_0+z_r r+z_h h+z_{rh}rh$. In the integral
basis $1,r,h,(r+rh)/2$ of $K$ the relation
$z_{rh}=z_0-z_h$ shows all four coordinates are integers. Here
the basis has discriminant $8\cdot12\cdot24$. Thus
$a=z_h-z_{rh}$, $b=z_r-z_h$ and $c'=z_{rh}-a-b$ are integers.
Only $A,B,C$ have the required norm and positive sign in this
lattice.

On the negative plane the action is the defining representation
of the matrix block, with opposite multiplication for right
actions. Its natural basis consists of the two differences of
interchanged module simples. As they have the same length, the
matrices are integral with duality given by transpose. The
coefficient trace on this block is one quarter of the matrix
trace, by its value at $1-e$. Orthogonality of the three
projected classes to $1-e$ and each other gives three
orthogonal traceless matrices of squared Frobenius norm two.
Each is symmetric or skew since the dual lies in the same pair.
The traceless two-by-two identity now gives orthogonal matrices,
hence signed permutations.

On the invariant space the actions from either side are identified
by dimension. Indeed the positive common eigenline and its three
conjugates span that space. Thus if $R$ is the action of the class
of dimension $C$ and $Y$ the action of $y$ on the left,
\[
                       (I+G)R=(I+G)Y .
\]
At any pair of components, the coefficient at their first
coordinates in $(I+G)R$ is congruent modulo two to the corresponding
entry of $R$ on the differences, by taking the sum and difference
of the two pointed coefficients. In rank eight $Y$ acts by $I$
or $-I$ on the differences by Lemma~\ref{four:rank}.
This proves the diagonal assertion. For the Ising source
replace $y$ by $x$ and $C$ by $A$.
\end{proof}

\begin{proposition}\label{four:dualtest}
For the model above, a connected separable algebra on
$\one\oplus y\oplus\rho y$ has Ising-extension dual.
One on $\one\oplus gy$ has rank-eight dual. These implications
also hold with $y,gy$ exchanged.
\end{proposition}
\begin{proof}
Let $m$ be the simple unit module. Its internal end over $\cH$
is trivial, so its component is regular via $b\mapsto bm$.
Write $Y$ for the action of $y$, with blocks $Y_{ij}$
indexed by the two components, the regular one first.
Then
\[
       Y^2=I+(I+G+2\operatorname{diag}(H_0,H_j))Y ,
       \qquad j=0\ \text{or}\ 1 .
\]
After exchanging $y$ and $gy$ if necessary, the first diagonal
block is $I+H_0$ or $I$, respectively. Indeed its first column
reads the internal end, and it commutes with the regular action.
Both choices give scalar $+1$ on the first difference. Since
$Y$ acts by a symmetric involution on the differences,
$Y_{01}$ kills the second difference. Its first two rows are
equal and have form $(a,a,b)$.

For $Y_{00}=I+H_0$, the Gram matrix $Y_{01}Y_{01}^{\mathsf T}$
is $2I+2G_0+4H_0$ with $G_0$ the transposition. Thus $2a^2+b^2=2$
and the third row starts with two twos. In rank eight the action
$R_A$ of a representative of dimension $A$ would satisfy
\[
                  (I+G)R_A=\operatorname{diag}(H_0,H_j)(I+Y)
\]
by dimension on the invariant space. The off-diagonal block
$H_0Y_{01}$ starts with an even entry. Hence $R_A$ too acts
diagonally on the differences by Lemma~\ref{four:plane}.
Two orthogonal traceless diagonal matrices are impossible.

For $Y_{00}=I$ the corresponding Gram matrix is $I+G_0+2H_0$.
It gives $Y_{01}=H_0$ and then $j=0$ by intertwining.
Normalize relative dimensions to be one at $m$. They are
$1,1,1+h$ on the first component and the same times
$(d-1)/(1+h)=1+r$ on the second, from the first row of $Y$.
There is no pair of ratio $r$, excluding a right Ising subcategory.

Finally neither dual can be a half-$E_6$ extension.
If it were, its $\rho'$ and $g'$ would act as $\rho$ and $g$
on module classes. For the line this follows by transport,
and for $\rho'$ by dimension on the invariant space and
vanishing on the differences. In particular the first component
is regular on both sides. The right functor into endofunctors of
the regular left module is an equivalence since evaluation at $m$
gives the three distinct simples. Thus bimodule endofunctors
of the first component identify with $Z(\cH)$.

The original $y$ commutes canonically with $b\in\cH$ by the
copy rule. Moving $y^2$ past $b$ uses the half-braiding of $P$
on the exterior summand. Thus $y^2=\one+Py$ in the relative
center. Its action $T$ is a self-dual bimodule endofunctor with
$T^2=1+PT$ and $T_{10}\ne0$ by indecomposability. On the first component $P$ corresponds to
$X\oplus W$ in $Z(\cH)$. Both are self-dual, being free on
self-dual labels. Taking multiplicity of the identity
functor in the first block gives
\[
 \dim\End(T_{00})+\dim\End(T_{10})=1+\dim\Hom(P,T_{00}).
\]
The underlying object of $T_{00}$ is one of
$\one,g,\one+\rho,g+\rho$, according to the internal end.
The restriction of $W$ is too large and that of $X$ is $\rho$.
Consequently the Hom dimension is at most one and can be one
only if $T_{00}$ is reducible. In all cases the equality fails.
\end{proof}

This proves Theorem~\ref{thm:quartic-pair}. In fact it identifies
the rank-eight partner also. In the order of Lemma~\ref{four:plane}
take representatives $1,a,b,c'$ of dimensions $1,A,B,C$.
Modulo $g=1$ multiply the dimensions in the basis $1,A,B,C$.
In particular $A^2=1+6A+4B+4C$.
At $g=-1$ take the respective matrices
\begin{equation}\label{four:pauli}
           I,\quad J,\quad JK,\quad K,\qquad
 J=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 K=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\end{equation}
The central lift of $g$ transfers to the Ising extension as a
lift of its nontrivial line, since it acts nontrivially on
the connecting bimodule. By transitivity of Morita equivalence
we can use Lemma~\ref{four:plane} from both rank-six sources.
It gives a diagonal action for $a$ from one and for $c'$ from
the other, so both are self-dual. Their negative projections
are orthogonal involutions,
so they anticommute by the traceless matrix identity and their
product equals the remaining projection up to sign. Exchanging
$b,gb$ fixes the sign. The sums and differences determine the
entire tensor, of multiplicity three, recorded as
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/7550f96fb60396eaf04f1c618f4ea284a810bd9a/site/dist/downloads/fusion-tensors/R8_3_941.txt}{\code{R8_3_941}} in the Fusion Ring Atlas \cite{palatlas}. The corresponding
order of simples is $\one,b,gb,g,c',gc',ga,a$. For instance,
$JK\cdot K=J$ and $K\cdot JK=-J$, so the coefficient at $a$
exceeds that at $ga$ by one in $bc'$ and is smaller by one
in $c'b$.
 \section{A unitary solution for \texorpdfstring{$C_5+40$}{C5+40}}\label{sec:izumi}
\begin{theorem}\label{thm:construct40}
The near-group ring $C_5+40$ has a unitary categorification.
\end{theorem}

We give a direct proof from Izumi's equations. Two commuting
symmetries make the size manageable. A Fourier rotation of order
six separates the input into three short tables, and a grading
by $\F_3^2$ leaves at most one possibility for each missing index.
A norm estimate makes one calculation modulo a prime power
sufficient. No search or approximation enters the proof.

\subsection{The equations}
Let $G=\Z/5$, $\Lambda=\{0,\ldots,7\}$, and
\[
 q=e^{2\pi i/5},\quad \xi=e^{\pi i/3},\quad
 a(g)=q^{2g^2},\quad d=20+9\sqrt5,\quad
 \epsilon_r=(-1)^r,\quad \bar r=r+\epsilon_r .
\]
Put $c_r=\xi$ for $r<4$ and $c_r=\xi^{-1}$ otherwise. Use the
bicharacter $q^{gh}$, the sign $-1$ and eight trivial characters.
On the standard basis of $\C^8$ take the diagonal operators
$A(g)=a(g)I$, $Ce_r=c_re_r$, and the antilinear isometry
$Je_r=\epsilon_re_{\bar r}$. Then $J^2=-I$, $JC=C^*J$,
$JA(g)=A(-g)^*J$, and
\[
 A(g)A(h)=q^{gh}A(g+h),\qquad
 5^{-1/2}\sum_g A(g)=-I=C^{-3}
\]
by the quadratic Gauss sum. This supplies the initial data of
\cite[Lemma~7.4]{modelsIzumi} for $d^2=5+40d$.

Write $b_{rstu}(g)$ for Izumi's $b^{r,s}_{t,u}(g)$,
$B_g[(r,t),(s,u)]=b_{rstu}(g)$ and $v_{rt}=\delta_{rt}$.
Let
\[
 (\mathcal T M)_{rstu}=-\epsilon_r\epsilon_t c_u M_{s\,\bar t\,\bar r\,u},
 \qquad
 (Rf)(g)=\frac1{\sqrt5}\sum_{h\in G}q^{gh-2g^2}f(h).
\]
Here $m=|G|\dim\mathcal K_0=5\cdot8=40$. To distinguish the
flattened matrices $B_g$ from Izumi's maps, the latter send
$e_u$ to
$\sum_{r,s,t}b_{rstu}(g)T_0(e_r)T_0(e_s)T_0(e_t)^*$.
Theorem~8.7 of \cite{modelsIzumi} gives the equivalent coefficient
system below. The character condition is automatic. Theorems~8.6
and~4.9 there give sufficiency by the Cuntz algebra construction.
\begin{gather}
 Rb=\mathcal T b,\qquad B_0v=B_0^{\mathsf T}v=-v/d,\qquad
 B_g^*B_g=B_g B_g^*=I/5-\delta_{g0}vv^*/d,\label{eq:izG}\\
\begin{aligned}
 \overline{b_{rstu}(g)}
 &=\epsilon_s\epsilon_u a(g)b_{t\,\bar s\,r\,\bar u}(-g)\\
 &=\epsilon_t\epsilon_r c_r\overline{c_t}a(g)
       b_{\bar r\,u\,\bar t\,s}(-g),\\
 b_{rstu}(g)
 &=\epsilon_r\epsilon_s\epsilon_t\epsilon_u
       c_t\overline{c_r}b_{\bar t\,\bar u\,\bar r\,\bar s}(g),
\end{aligned}\label{eq:izS}\\
\begin{aligned}
 &c_r\epsilon_r\sum_{g,j,s,t}\epsilon_t
    \overline{c_t b_{vwjs}(g)}
    b_{\bar r\,u\,\bar t\,s}(g+h)b_{pzjt}(g+k)\\
 &\qquad=\epsilon_u\epsilon_w q^{-hk}
       \sum_\ell b_{p\ell vr}(k)b_{z\,\bar w\,\ell\,\bar u}(h)
       -\frac{c_u\epsilon_{\bar p}\epsilon_v}{d\sqrt5}
        \delta_{ru}\delta_{w,\bar v}\delta_{z,\bar p}.
\end{aligned}\label{eq:izC}
\end{gather}
Here $g,h,k\in G$, all other indices lie in $\Lambda$, and a
bar on an index exchanges the adjacent members of each pair.

\subsection{The solution}
The scalar and index rotations satisfy $R^3=\mathcal T^3=-I$.
Indeed, the kernel of $R^2$ is $-q^{-gh+2h^2}/\sqrt5$ by completing
the square. For $\lambda=\xi,-1,\xi^{-1}$ set
\[
 P_\lambda(U)=\tfrac13(I+\lambda^{-1}U+\lambda^{-2}U^2),
 \quad f_\lambda^+=P_\lambda(R)\delta_0,\quad
 f_\lambda^-=P_\lambda(R)\big(iq^{-1}(\delta_1-\delta_{-1})\big).
\]
The odd $-1$ projection vanishes by the kernel formula. We have
$3f_\lambda^+(0)=1+1/\sqrt5$ except at $\lambda=-1$, where it
is $1-2/\sqrt5$. With positive real square roots put
\begin{gather*}
 L=\sqrt5,\qquad V=\sqrt3,\qquad W=\sqrt{10+2L},\qquad
 H=\sqrt{(L-2)/15},\\
 \phi=(1+L)/2,\qquad \rho=\sqrt\phi,\qquad \zeta=(V+i)/2,
\end{gather*}
\[
 x=\sqrt{\frac{-120+60L+V(3L-5)W}{480}},\qquad
 y=x\,\frac{V(L+1)W-4L-8}{8\phi}.
\]
Thus $y^2$ changes the sign before $V$ in $x^2$. Use the tables
$A,S_1,S_5$ below ($A$ without argument denotes $b(0)$). Take
\begin{equation}\label{eq:izb}
 b(g)=\sum_{\lambda} f_\lambda^+(g)\,
 \frac{P_\lambda(\mathcal T) A}{f_\lambda^+(0)}
 +x f_\xi^-(g)S_1+y f_{\xi^{-1}}^-(g)S_5.
\end{equation}
The notation \texttt{rstu/nn} places number $nn$ at $rstu$.
For $0\le k<12$, number $1+12j+k$ in $A$ means $\zeta^k$ times
entry $j$, numbered from zero, of
\[
 \left(H,\ \phi H,\ 1/\sqrt{15},\ 1/(\phi\sqrt{15})\right).
\]
Numbers $49$ through $53$ are, in order, with the plus sign first,
\[
 (5-3L)/10,\qquad \pm i(L-2)/\sqrt{15},\qquad
 (5-2L)/10\pm i/(2\sqrt{15}).
\]
In $S_1,S_5$ number $1+12j+k$ is $\rho^j\zeta^k$ for $0\le j\le4$.
Extend all three tables $M$ by the first two rules below and
the odd tables by the third as well.
\begin{align*}
 M_{\bar t\,\bar u\,\bar r\,\bar s}
 &=\epsilon_r\epsilon_s\epsilon_t\epsilon_u\,c_r\overline{c_t} M_{rstu},
 & M_{t\,\bar s\,r\,\bar u}
 &=\epsilon_s\epsilon_u\overline{M_{rstu}},\\
 (S_e)_{s\,\bar t\,\bar r\,u}
 &=-\epsilon_r\epsilon_t\,\xi^e\overline{c_u}\,(S_e)_{rstu},
 &&e=1,5.
\end{align*}
All unlisted orbits are zero.
\begingroup\small
\begin{verbatim}
A
0000/52 0024/16 0042/20 0056/37 0065/37 0110/51 0123/38 0132/44 0145/46 0154/36
0167/48 0176/34 0202/49 0217/05 0220/48 0236/18 0244/47 0263/06 0314/02 0330/48
0341/22 0352/03 0377/41 0404/53 0416/27 0440/48 0461/37 0475/06 0521/18 0534/31
0543/41 0550/28 0566/13 0606/52 0627/25 0660/46 0672/47 0733/16 0746/09 0751/43
0764/17 0770/30 2020/49 2036/02 2044/47 2063/22 2071/09 2134/09 2150/10 2166/41
2222/52 2257/47 2261/14 2275/47 2332/51 2345/28 2354/42 2367/46 2376/36 2424/53
2437/25 2442/30 2456/17 2465/09 2473/47 2541/41 2552/46 2626/53 2647/04 2653/47
2662/48 2755/19 2760/41 2772/28 4040/53 4057/02 4061/27 4152/25 4177/13 4242/53
4256/05 4265/13 4273/25 4444/53 4463/21 4554/50 4567/48 4576/42 4646/49 4664/38
4670/23 4774/38 6060/52 6072/25 6175/09 6262/53 6274/12 6464/49 6666/53 6776/50
S1
0024/40 0037/43 0056/35 0123/04 0145/32 0236/48 0244/27 0325/39 0377/27 0457/42
0566/15 2257/27 2367/26 2456/21 2577/40 4444/54 4567/30 6666/60
S5
0000/50 0024/14 0037/47 0056/27 0123/26 0167/32 0236/14 0244/25 0325/47 0377/25
0457/44 0566/43 2222/56 2257/31 2345/36 2456/41 2577/38 4567/10
\end{verbatim}
\endgroup
 
\subsection{Reduction of the verification}
Attach to $0,\ldots,7$ the charges
\[
 (\alpha_0,\ldots,\alpha_7)=
 ((1,0),(2,0),(0,1),(0,2),(2,2),(1,1),(1,2),(2,1))
 \quad\text{in }\F_3^2 .
\]
Each seed satisfies $\alpha_r+\alpha_s=\alpha_t+\alpha_u$.
This property persists throughout the construction since
$\alpha_{\bar r}=-\alpha_r$. It allows $8^2+8\cdot7^2=456$
positions. In particular all additive characters give diagonal
symmetries $e_r\mapsto\chi(\alpha_r)e_r$ preserving the data,
including $J$. In \eqref{eq:izC} every term vanishes unless
\[
 \alpha_r+\alpha_v+\alpha_w=\alpha_u+\alpha_p+\alpha_z.
\]
For zero sum there are $8\cdot7=56$ ordered triples
of nonzero charges. Each nonzero sum occurs $57$ times by
the transitivity of $\GL_2(\F_3)$ on nonzero vectors.
This gives $56^2+8\cdot57^2=29\,128$ choices. For each $j$ the only possible charges of $s,t$ are
$\alpha_v+\alpha_w-\alpha_j$ and $\alpha_p+\alpha_z-\alpha_j$.
The charge of $\ell$ must be $\alpha_v+\alpha_r-\alpha_p$.
A zero charge always means an absent term. Thus at most $40$
products occur on the left and one on the right.

\begin{lemma}\label{lem:iznorm}
The equations, including the consistency of the orbit rules, can
be certified by one evaluation modulo $541^{108}$, provided the
homogeneity test below holds.
\end{lemma}
\begin{proof}
Let $F=\Q(q,\xi)=\Q(\zeta_{15})$. Since $iV=2\xi-1$ and
$iW=4q-L+1$, we have $x^2\in F$. Under $L\mapsto-\sqrt5$
its image is negative, since the first two terms of its numerator
sum to less than $-240$ and the last has modulus less than $60$.
Every conjugate of a real element of $F$ is real. Thus
$E=F(x)$ has degree $16$.

We also show that the signs of $i,\rho$ are independent over
$E$. In $F$ the classes of $-1,\phi$ are independent modulo
squares. Indeed $i\notin F$ by ramification at two, and
$\pm\phi$ have mixed signs. If $z\in F$ has real square then
$\bar z=\pm z$ with the same sign at all embeddings, since
conjugation is central. Thus $z^2$ cannot have mixed signs.
Let $\tau$ be the involution of $F/\Q(q)$.
It takes $x^2$ to $y^2$, and the displayed formula gives
$(y/x)\tau(y/x)=-1$. Thus $\tau$ extends by $x\mapsto y\mapsto-x$,
making $E/\Q(q)$ cyclic of order four. If any of $-1,\phi,-\phi$
became a square in $E$, its square root would generate a second
quadratic intermediate field over $\Q(q)$, impossible.

Assign to an expression a factor $U=\zeta^a\rho^b$ with
$a,b\in\{0,1\}$, leaving its quotient by $U$ in $E$. Products
add the exponents modulo two since $\zeta^2=\xi$,
$\rho^2=\phi$. Conjugation preserves both exponents. Give
$i=\zeta^3,V=\zeta+\zeta^{-1},W=(4q-L+1)/i$ the factor $\zeta$,
and use $H=\rho\phi^{-2}LV/15$. The test accepts an addition
only between like factors, allowing an empty sum to have any
factor. In particular the full difference $\Delta$ of each
equation has a single factor $U$, so we can take the norm of
$\Delta/U$ in the smaller field $E$.

The entries of $30A,S_e$ and the numbers $60x,60y$ are algebraic
integers. Indeed $(15H)^2=15(L-2)$ and $3L-5=6\phi-8$ is even.
The vectors $15 f^\pm_\lambda$ are integral by the formulas for
$R,R^2$, and $1/(3f^+_\lambda(0))$ is either $(5-L)/4$ or $5+2L$,
integral after doubling. Hence $900b$ is integral. As
$1/d=(9L-20)/5$, and $U$ is a unit, $900^3\Delta/U$ is integral
in $E$.

Under every complex embedding we have $|A_{rstu}|<2$,
$|(S_e)_{rstu}|<3$ and $|x|,|y|<1$ by their squares. The conjugate
Fourier operator is unitary, so the conjugate $f_\lambda^\pm$
have norms at most $1,\sqrt2$, respectively. Consequently
$|b_{rstu}(g)|<3\cdot6\cdot10+6\sqrt2<200$.
Using the support count above bounds the absolute norm by
\[
 \big|N_{E/\Q}(900^3\Delta/U)\big|
 \le (2\cdot41\cdot200^3\cdot900^3)^{16}<541^{108}.
\]
Here $|U^{-1}|<2$ in all embeddings. The same bound covers
the shorter sums in \eqref{eq:izG}--\eqref{eq:izS}, orbit
comparisons and pairwise differences of like-factor entries.

Lift the following simple roots by successive Hensel steps,
using $q=(L-1+iW)/4$, $\xi=(1+iV)/2$.
\[
\begin{array}{c|rrrrrr}
 &L&V&W&i&\rho&x\\\hline
 \bmod 541 &196&57&45&52&95&114
\end{array}
\]
The two roots of unity have orders five and six in the lift,
so they give an embedding of $F$ into $\Q_{541}$. The lifts of $x,i,\rho$ extend it to $E(i,\rho)$, by the
independence just proved. All denominators are units at $541$.
After division by the assigned factor the quotient belongs to
$E$. If $\Delta$ vanishes modulo $541^{108}$ the integer norm is
divisible by $541^{108}$, and must vanish.
\end{proof}

\begin{proof}[Verification and conclusion of Theorem~\ref{thm:construct40}]
The following loops give the complete check, implemented in
\href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/checks/izumi.py}{\code{checks/izumi.py}}. Complex conjugation is performed on the
input expressions by changing the sign of $i$.
\begin{enumerate}
\item Close each table under the two or three rules, comparing at
every repeated position. The orbit sizes sum to $392,396,396$.
Evaluate \eqref{eq:izb} on the $456$ allowed positions. At each
position the five values have one common factor in the lemma's
test. The nonzero counts are $392,456,456,456,456$.
\item For each position apply $R$ and the indicated permutations.
For each $g$ form both Gram matrices by common support of two
rows or two columns. Check \eqref{eq:izG}--\eqref{eq:izS},
including the two sums at zero.
\item Loop over the $29\,128$ sextuples above. Check that all
summands on both sides have the same factor. For each of the
$25$ shifts $(h,k)$ sum over $j$ and the five translates in $g$,
then subtract the right hand side with its two indicated terms.
\end{enumerate}
The homogeneity test passes and all residuals vanish modulo
$541^{108}$. This proves all $25\cdot8^6$ cubic equations and
completes the reconstruction. As a further check, there are
$598$ distinct values including zero. Different nonzero residues
distinguish entries, and equal nonzero residues have like factors,
so the lemma applies to their differences.
\end{proof}

The alternative check \href{https://github.com/sebastienpalcoux/grothendieck-ring-classification/blob/304f04f6e7c2c1071755376e9f62802caae6c91e/manuscripts/revised/verification/rank6/Rank6_Classification/independent/c5.py}{\code{independent/c5.py}} expands even the
positions outside the charge constraint. It uses polynomial
reduction in $z=e^{2\pi i/60},\rho,60x$ by $\Phi_{60}(z)$,
$\rho^2-\phi$ and the displayed expression for $3600x^2$.
It verifies the same cubic identities directly on $64$ rational
coordinates after clearing denominators by $900^3$.
 \section{Proof of the classification}\label{sec:finish}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The degree $k=[\Q(D):\Q]$ is at most six by the character orbit.
Weakly integral categories are pseudo-unitary
\cite[Proposition~8.24]{eno}. Theorems~\ref{thm:qdes},
\ref{thm:cubic}, \ref{four:descent}, \ref{thm:quintic} and
\ref{thm:sextic} give sphericality in all other cases, since one
can transport a spherical structure back from a conjugate.

In degree one there are thirteen integral and eight further
rings by Section~\ref{sec:integral}. In degrees three through
six Theorems~\ref{thm:cubic}, \ref{four:list},
\ref{thm:quintic} and~\ref{thm:sextic} give $4,7,0,2$ possibilities.
Here is the count in degree two, removing the preceding cases
at each step.
\[
\begin{array}{@{}lrl@{}}
\toprule
\text{Condition}&\#&\text{Reference}\\\midrule
\text{Nontrivial grading}&8&\text{Proposition~\ref{prop:graded} (one row is cubic)}\\
\text{Noncommutative}&2&\text{Theorem~\ref{thm:noncomm}}\\
 |G|=5&2&\text{Theorem~\ref{near:five}}\\
 |G|=4&5&\text{Proposition~\ref{prop:fixedfour}, Theorem~\ref{thm:transitive}}\\
 \text{Free action},\ |G|=2,3&1&\text{Section~\ref{sec:lines}}\\
 \text{Remaining}&9&\text{Section~\ref{quad:positive}}\\
\bottomrule
\end{array}
\]
In the last row, categories with no positive conjugate can have
only the two quadratic rings of Theorem~\ref{thm:exceptions}.
Both occur among the five rings with one moving pair and
static codegrees at least four. Codegree three gives $(2,144)$
by Section~\ref{quad:obthree}. Three moving pairs give one
ring, and two moving pairs give two more.

Every row has a model by Table~\ref{tab:models}. In particular
Theorem~\ref{thm:construct4} supplies $(4,155)$,
Theorem~\ref{thm:quartic-pair} supplies both quartic extensions
of common dimension, and Theorem~\ref{thm:construct40} supplies
$C_5+40$. The $61$ distinct integers $M_{2,6}$ prove that the
bounds on the counts are attained. The models are unitary
except for $(2,124)$, whose ring admits no pseudo-unitary
realization. Neither the argument nor the statement requires
uniqueness of a categorification.

For the bounds, the displayed coefficient is the maximum
over each full tensor. To verify each rounded $D$, let $C$ be
the symmetric matrix in the guide to Table~\ref{tab:models}.
For a proposed interval $(a,b)$ check that $bI-C$ is positive
definite and $aI-C$ is not positive semidefinite, using principal
minors. A rational $D$ can be checked by a positive eigenvector.
The largest three dimension values are in $(1614,1615)$,
$(570,571)$ and $(555,556)$, respectively. The second is the
root specified in the theorem by the cubic calculation, and the
first equals $5+(20+9\sqrt5)^2$.
\end{proof}

\begin{remark}
The sum of the exponents in $M_{2,6}$ is least possible among
single tests $[W_{a_1}\cdots W_{a_l}:\one]$ with positive
exponents. Indeed, on the $58$ commutative rings order does not
matter. Evaluating the products for partitions of $1,\ldots,7$
gives at most $54$ different answers per partition, and for
partitions of eight only $6+2$ separates these $58$. To reproduce
the test, form $X^{n+1}$ from $X^n$ by one matrix multiplication
for each $X$ and $0\le n<8$, sum to get $W_n$ and multiply in
increasing order of the parts.
\end{remark}
 
\section*{Acknowledgments}
The National Natural Science Foundation of China supported this work (Grant~12471031).

 \end{document}